%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.24in,textheight=8.95in,centering,headsep=16pt]{geometry}
\usepackage[final]{microtype}
\usepackage{booktabs,array,enumitem}
\usepackage[hyphens]{url}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2,unicode]{hyperref}
\hypersetup{pdfauthor={Jiaming Zhang},pdftitle={Joint Algebraic Independence of π, Prime Logarithms, Noncritical Dirichlet L-Values, Damped Lerch, Double Polylogarithm and Gamma Values, and Elliptic and Fermat Integrals: Rank Formulas and Simultaneous Approximation by Polynomial Division}}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing}{.34\linespacing}%
  {\normalfont\bfseries\raggedright}}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\@settitle}{\begin{center}\large\bfseries\@title\par\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathcal F}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dist}[1]{\left\|#1\right\|_{\R/\Z}}
\newcommand{\card}[1]{\#\{#1\}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\pinned}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/#1}{#2}}
\allowdisplaybreaks[1]

\newcommand{\A}{{\overline{\mathbb Q}}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ddt}{\mathrm d}
\newcommand{\deR}{\mathrm{dR}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\division}[2]{%
  \clearpage\phantomsection\addcontentsline{toc}{section}{Part #1. #2}%
  \begin{center}\large\bfseries Part #1.\enspace #2\end{center}\medskip}
\title[Joint independence and simultaneous approximation]{%
Joint Algebraic Independence of $\pi$, Prime Logarithms,\\
Noncritical Dirichlet $L$-Values, Damped Lerch, Double Polylogarithm\\
and Gamma Values, and Elliptic and Fermat Integrals\\[3pt]
{\normalfont\normalsize\itshape Rank Formulas and Simultaneous Approximation by Polynomial Division}}
\author{Jiaming Zhang}
\date{December 21, 2026.}

\begin{document}
\begin{abstract}
Under the fixed line test and the stated hypotheses on compatible
realizations, path presentations, geometric markings and open images,
we give an alternative proof of the joint algebraic independence
of $\pi$, the logarithms of primes and the noncritical values of
primitive Dirichlet $L$-functions at positive integers, excluding the pole.
We prove that these numbers, together with the specified selections
of twisted Lerch values, double polylogarithms, Gamma values,
incomplete beta integrals and elliptic integrals of all three kinds,
are jointly algebraically independent over $\A$.

At reciprocal primes we determine the low-order Lerch relations by
valuations and exterior products. The double sums comprise
$\sum_{m>n\ge1}p^{-m}/(m^a n^b)$ for all odd primes $p$ and integers
$a>b\ge2$. A residue matrix gives a relative transcendence basis
for Gamma values at rational arguments away from the poles.
For incomplete beta integrals with rational parameters
$0<a,b<1$, $a+b\ne1$, and algebraic endpoints in $(0,1)$,
the full table has relative transcendence degree $2\dim D_R$.
Here $D_R$ is the identity component of the algebraic subgroup
generated by the tuple of endpoint classes on the product of Fermat Jacobians.

Let $D_4$ be the field obtained from the algebraic closure in $\C$ of
the field generated by the preceding families through the Gamma values
by adjoining the incomplete beta integrals. On a non-CM Legendre curve
with algebraic parameter in $(0,1)$, take $r$ algebraic interior
points independent modulo torsion. Over $D_4$ enlarged by the complete
periods and the first- and second-kind integrals at these points,
the $r(r+1)/2$ upper triangular entries form a transcendence basis
for the field generated by the $r^2$ third-kind integrals.
For dependent points the rank formula includes a logarithmic term.

Assuming also the subspace theorem for curve periods, we determine
sharp exponents for simultaneous approximation by reduced fractions
and by rational numbers obtained by polynomial division. For $\zeta(7)$
the minimum of the larger of the two normalized errors over
$X\le n<2X$ is $X^{-1/2+o(1)}$.
\end{abstract}
\maketitle
\input{intro}
\par
\begingroup
\setcounter{tocdepth}{1}
\linespread{0.94}\selectfont
\tableofcontents
\endgroup
\division{I}{Algebraic relations among special values}
\input{joint}
\input{input}
\input{characters}
\input{lerch}
\input{depth}
\input{gamma}

\input{beta}
\input{elliptic}
\input{assembly}
\division{II}{Polynomial division and simultaneous rational approximation}
\input{approx}
\input{coeff}
\input{analytic}
\input{reduction}
\input{lower}
\input{counts}
\input{fractions}
\input{selection}
\input{applications}
\clearpage
\appendix
\input{radical}
\clearpage

\input{search}
\clearpage
\input{formal}
\clearpage
\input{credit}
\input{versions}
\clearpage

\input{references}
\end{document}

%% file: intro.tex
\section*{Introduction}

Let $D_0$ be generated over $\A$ by $\pi$, prime logarithms and
$L(j,\chi)$ for primitive $\chi$ with $j\ge1$,
$\chi(-1)=(-1)^{j-1}$ and $(j,\chi)\ne(1,\mathbf1)$. This includes
$\zeta(2j+1)$ and $\beta(2j)=L(2j,\chi_{-4})$ for $j\ge1$.
Under the hypotheses of Theorem~\ref{thm:main}, the following values
for all odd primes $p$ are jointly algebraically independent over $D_0$.
\[
 \Li_3(1/p),\qquad
 \sum_{m>n\ge1}\frac{p^{-m}}{m^3 n^2},\qquad
 \int_0^1\frac{\dd x}{2\sqrt{x(1-x)(1-x/p)}}
 .
\]
The first family already requires the restriction to odd primes.
Indeed, by
\eqref{eq:lerch-half}
\[
 \Li_3(1/2)=\frac78\zeta(3)-\frac{\pi^2}{12}\log 2
                    +\frac16(\log 2)^3.
\]

Among the values of Lerch series at reciprocal primes considered in
Theorem~\ref{thm:main}, the only exception in orders at least three
corresponds to $\Li_3(1/2)$. Only the shifts $1/2$ and $1$ require
separate rank calculations in orders one and two. These use differences
of valuations and exterior products, respectively. Over the field $D_1$
obtained by adjoining all the Lerch values in \eqref{eq:damped} to $D_0$,
the following double polylogarithms are algebraically independent.
\[
 \sum_{m>n\ge1}\frac{p^{-m}}{m^a n^b},
 \qquad p\text{ an odd prime},\quad a>b\ge2.
\]
For Gamma values at rational arguments the rank is given
by an explicit matrix of least residues. For incomplete beta integrals, let $R$
be the point defined by the endpoint divisor classes on the product
of Fermat Jacobians, and let $D_R$ be the
identity component of the Zariski closure of $\Z R$.
After adjoining the Gamma values, the table \eqref{eq:beta} at
these algebraic endpoints has relative transcendence degree $2\dim D_R$.

For algebraic $m,s_i\in(0,1)$ with $C_m$ a non-CM Legendre curve,
let $P_{ij}$
denote the integral with upper limit determined by the $i$th point
and poles determined by the $j$th point, as in
Section~\ref{sec:elliptic}. Let $D_4$ be the field reached after adjoining
the incomplete beta integrals. Over $D_4$ enlarged by the complete periods and the corresponding
first- and second-kind integrals, the exchange identity
\eqref{eq:ell-exchange} expresses $P_{ji}$ in terms of $P_{ij}$.
If the marked points are independent modulo torsion, the $P_{ij}$
with $i\le j$ are algebraically independent over this field
(Theorem~\ref{thm:ordinary-triangle}). For dependent points, reduction
to a basis modulo torsion introduces logarithms of algebraic numbers.
Theorem~\ref{thm:dependent} gives the rank of any finite selection
of the $P_{ij}$. Its logarithmic term can be nonzero even when the
points have rank one (Example~\ref{ex:ell-strict}).
Proposition~\ref{prop:kernel} describes how this term changes
when the base field varies.

\medskip
\noindent\textbf{Method and related work.}
We prove the joint algebraic independence of the family
\eqref{eq:Dirichlet} in Sections~\ref{sec:input} and~\ref{sec:dirichlet}. We compute the translation rank in weight one
from the action of complex conjugation on fourth roots, first for
primes and then for a basis of the relevant group of positive elements.
We separate the weights by interpolation. Tensor products of symmetric
powers realize all monomials of bounded multidegree in a single Betti
row. With these compatible geometric realizations,
the fixed line test \cite[Corollary~7.2]{Mon} then rules out any
nonzero polynomial relation. For the larger families we construct
translations that fix the values already adjoined.

This gives an independent proof of the result for \eqref{eq:Dirichlet}
also obtained by Goel \cite[Theorem~1.1]{GoelCatalan}.
Both arguments separate Dirichlet characters over a common cyclotomic
field. Goel then applies a criterion for primitive extension classes
\cite[Lemma~2.1]{GoelCatalan} derived from a period theorem for
mixed Tate motives over number fields.

The subfamilies consisting of $\pi$ together with the logarithms of
primes or with the odd zeta values occur in \cite{Sch,Odd},
respectively. The joint assertion for these two subfamilies also
appears in the Lean development \cite{Joint}.

For elliptic integrals we compute relative transcendence degrees
over the fields of Section~\ref{sec:introduction}. The same points
determine both the endpoints and the poles. We allow relations
among these points and compute the rank of any finite selection
of entries. Long and Le Blanc \cite[Theorem~B and Corollaries~7.1
and~8.1]{LongMotive} give relative period formulas for $1$-motives
and treat an elliptic example with disjoint sets of endpoints and poles.
A related question of Goel \cite[Theorems~1.1 and~1.2, Question~6.2]{GoelPeriods}
concerns the obstruction to linear disjointness from the mixed Tate
period field when one passes from abelian varieties to mixed extensions.

\medskip
\noindent\textbf{Simultaneous approximation.}
The second part of the paper concerns two rational approximations
with a common index. The first is a reduced fraction $b/n$. For
the second we fix a coefficient of a polynomial quotient and sum
the contributions of the individual terms of the dividend.
Retaining the remainder gives a linear form in $1$ and $\zeta(s)$
by \eqref{eq:divide}. At $s=7$ this construction yields a rational
number $R_{7,n}$ whose signed error satisfies
\[
 u_{7,n}=(-1)^nQ_n\bigl(\zeta(7)-R_{7,n}\bigr)
 =\frac{128}{225}(\log 2)^4n+\lambda_7+O(n^{-1}),
 \qquad Q_n=\frac{n^4}{2}\binom{2n}{n}^5 .
\]
For a nonzero integer $a$, the error of the corrected approximation
$R_{7,n}+(-1)^n a/Q_n$ in units of $1/Q_n$ is $|u_{7,n}-a|$.

Let $k\ge1$ and let $\xi_1,\ldots,\xi_k$ be real elements of the
curve-period field such that
$1,\xi_1,\ldots,\xi_k,(\log 2)^4$ are linearly independent over
$\Q$. Assuming the subspace theorem for curve periods \textup{(C)},
Theorem~\ref{thm:common} gives
\[
 \min_{\substack{X\le n<2X,\ a\in\Z\setminus\{0\}\\
                  b_i\in\Z,\ (b_i,n)=1\ (1\le i\le k)}}
 \max\Big\{\max_{1\le i\le k}|n\xi_i-b_i|,\ |u_{7,n}-a|\Big\}
       =X^{-1/(k+1)+o(1)} .
\]
For $\xi_1=\zeta(7)$ and $k=1$ the required linear independence
follows from the algebraic independence of $\zeta(7)$ and $\log 2$.
For the three values at $p=3$ displayed at the start of the
introduction, Theorem~\ref{thm:main} supplies the independence and
Proposition~\ref{prop:realbasis} verifies membership in the
curve-period field. The simultaneous exponent is therefore $1/2$ in the first
case and $1/4$ in the second.

Theorem~\ref{thm:common} allows several polynomial approximations,
arbitrary delays of the starting indices, and prescribed prime powers
and coprimality conditions. Its upper bounds hold on indices for
which the corrected fractions also have the predicted reduced
denominators. For the seventh-order approximation above we may
impose $\log q/n=14+4\log 2+o(1)$ on the reduced denominator $q$.
Among the unconditional results are the individual denominator estimates in Theorem~\ref{thm:single}
and the bounded search for exceptional pairs in
Theorem~\ref{thm:list}.

\medskip
\noindent\textbf{Hypotheses.}
The independence results in Part~I use the fixed line test and
compatible realizations of Section~\ref{sec:input}. For mixed Tate
tensor quotients we prove the injectivity of the standard dyadic
realization on Tate extensions in \eqref{eq:ext-injection}. We
assume that the marked diagrams induce this realization on the
pullback extensions of Section~\ref{sec:dirichlet}. We specify the open image,
path presentation and marking hypotheses at their points of use.
The sharp exponents in Part~II require \textup{(C)}.
We use the stated results of the cited December 2026 preprints
and formal developments without an independent verification of all
their proofs. Appendix~\ref{app:lean} records the hypotheses and
scope of the results checked in Lean.

%% file: joint.tex
\section{Families, relations and the main theorem}\label{sec:introduction}

\subsection{From periodic coefficients to geometric decay}
For a periodic function $c\colon\Z_{\ge0}\to\overline{\Q}$,
an integer $k\ge1$ and $a\in\Q\cap(0,1]$, write
\[
 \Phi_k(z,a;c)=\lim_{N\to\infty}\sum_{n=0}^{N-1}
                    \frac{c(n)z^n}{(n+a)^k}.
\]
We use $|z|<1$ and the point $z=1$. At $z=1$ and $k=1$ the
profile $c$ must have mean zero. We always sum in the indicated order.

Our boundary family is
\begin{equation}\label{eq:Dirichlet}
 \mathcal D=\bigl(\pi,\;(\log p)_{p\ {\rm prime}},\;
                   (L(j,\chi))_{j,\chi}\bigr).
\end{equation}
Here $j\ge1$, $\chi$ runs through the primitive Dirichlet characters
at their conductors, $\chi(-1)=(-1)^{j-1}$ and $(j,\chi)\ne(1,\mathbf1)$.
Both characters of a nonreal conjugate pair occur.
These are values of $\Phi_j$ at $(z,a)=(1,1)$.
For $L(j,\chi)$ the profile is $\chi(n+1)$.
For $\pi$ use $4\chi_{-4}(n+1)$ at order one.
For $\log p$ use $1-p\mathbf1_{p\mid n+1}$ at order one.
Indeed the last partial sum is
$H_N-H_{\lfloor N/p\rfloor}$, with $H_0=0$.
The character of conductor one gives all the odd zeta values from
$\zeta(3)$ on. The choice $(j,\chi)=(2,\chi_{-4})$ gives Catalan's constant $\beta(2)$.

In the open disk the indices $\nu=(p,k,a,\psi)$ specify
\begin{equation}\label{eq:damped}
 F_\nu=\Phi_k(p^{-1},a;\psi)
       =\sum_{n\ge0}\frac{\psi(n)}{p^n(n+a)^k}
\end{equation}
with $p$ prime and $\psi$ primitive of either parity.
Here the character is evaluated at $n$. In particular $\mathbf1(0)=1$
for the character of conductor one. Thus
$F_{p,k,1,\mathbf1}=p\operatorname{Li}_k(1/p)$.

\subsection{The two low orders}
Let $J$ be any finite set of distinct interior indices. The two exceptional
shifts are $a=1/2$ and $a=1$. For $j=1,2$ let $J_j$ consist of the
indices with one of these shifts and $k=j$. Put
\[
 \nu_0=(2,3,1,\mathbf1),\qquad
 J_* = J\setminus(J_1\cup J_2\cup\{\nu_0\}).
\]
The following two column tests involve only algebraic numbers. Write
$\psi(n)=\sum_\lambda\widehat\psi(\lambda)\lambda^n$
for the finite Fourier expansion on one period.
Fix a cyclotomic field $K\subset\mathbb C$ containing $i$ and, for
each index in $J_1\cup J_2$, the positive root $\sqrt p$ and both
square roots $\eta$ of every phase $\lambda$ in that column.
Write $[x]$ for the class of $x$ in
$V=K^\times\otimes_{\Z}\overline{\Q}$, in additive notation.
For $\nu\in J_1\cup J_2$ set $h=2a$ and put
\[
 Z_\nu=\sum_{\lambda}\widehat\psi(\lambda)
                  \sum_{\eta^2=\lambda}\eta^{-h}[\sqrt p-\eta].
\]
For each rational prime $\ell$ fix a place $w_\ell$ of $K$ above it.
Normalize all $v\mid\ell$ by $v(\ell)=1$ and extend them linearly to $V$.
Let $\Delta Z=((v-w_\ell)Z)_{\ell,v\mid\ell}$. Only finitely many
entries are nonzero. Define the two column maps by
\begin{equation}\label{eq:matrices}
 \begin{aligned}
 M_1e_\nu&=-p^{h/2}\Delta Z_\nu &&(\nu\in J_1),\\
 M_2e_\nu&=-p^{h/2}[p]\wedge Z_\nu &&(\nu\in J_2).
 \end{aligned}
\end{equation}
The second map takes values in $\bigwedge^2_{\overline{\Q}}V$.
All primes are tested together in each map. Ranks are taken over
$\overline{\Q}$. An empty map has rank zero.

\subsection{Depth, Gamma values and curves}\label{sec:families}
Put $D_0=\A(\mathcal D)$ and $D_1=D_0(F_\nu:\nu\text{ as above})$.
For odd primes $p$ and integers $a>b\ge2$ set
\[
 B_{p,a,b}=\sum_{m>n\ge1}\frac{p^{-m}}{m^a n^b},
 \qquad D_2=D_1(B_{p,a,b}:p,a,b).
\]
The order of summation determines the word in Section~\ref{sec:binary}.

At a rational argument away from the poles of $\Gamma$, reduce
nonintegral arguments to $(0,1)$ by recurrence. For a common
denominator $N\ge3$ write
\begin{equation}\label{eq:gamma-weights}
 H_c(u)=N-2[cu]_N,\qquad u\in(\Z/N\Z)^\times,\quad 1\le c<N ,
\end{equation}
where brackets denote the least nonnegative residue. Associate this
column with $\Gamma(c/N)$, and the zero column with positive integer
arguments. For a Laurent monomial $M$ in Gamma values let $h(M)$ be the
sum of the columns weighted by the signed exponents. Let $D_3$ be
the algebraic closure in $\C$ of $D_2$ with all these Gamma values adjoined.

For $q\ge3$ and $t\in\A\cap(0,1)$ we consider
\begin{equation}\label{eq:beta}
 B_t(a/q,b/q)=\int_0^t x^{a/q-1}(1-x)^{b/q-1}\dd x,\quad
 1\le a,b<q,\quad a+b\ne q .
\end{equation}
For finitely many $(q_i,t_i)$ let $X_i$ be the smooth projective model
of $x^{q_i}+y^{q_i}=1$, $Q_i=(0,1)$ and
$P_i=(t_i^{1/q_i},(1-t_i)^{1/q_i})$, taking positive roots. Set
\[
 A=\prod_i J(X_i),\quad R=([P_i-Q_i])_i,\qquad
 D_R=(\overline{\Z R}^{\,\mathrm{Zar}})^\circ .
\]
The superscript denotes the identity component. Let $D_4$ be generated
over $D_3$ by all such finite lists of values. Levels and endpoints
may repeat.

For the elliptic terms use the parameter $m$ (modulus $\sqrt m$).
For $0<m<1$ write
\[
 \omega_m=\frac{\dd x}{2\sqrt{x(1-x)(1-mx)}},\qquad
 P_m(s,t)=\int_0^s\frac{\omega_m}{1-mtx},
\]\[
 (F_m(s),G_m(s))=\int_0^s(1,1-mx)\,\omega_m.
\]
Put $K_m=F_m(1)$, $E_m=G_m(1)$ and $K'_m=K_{1-m}$.
For each odd prime $p$ take $m=1/p$ and any sequence of primes
$\ell_1>\max(3,p)$, $\ell_{i+1}>p\ell_i$, with
$\ell_i\equiv1\pmod{p-1}$. Set $s_i=1/\ell_i$ and let
\begin{equation}\label{eq:ell-list}
 \mathcal E_p(r)=
 (K_m,E_m,K'_m,\ (F_m(s_i),G_m(s_i))_{1\le i\le r},\
                         (P_m(s_i,s_j))_{1\le i\le j\le r}).
\end{equation}
Dirichlet's theorem on primes in arithmetic progressions guarantees
such sequences. The argument $s$ corresponds to amplitude
$\arcsin\sqrt{s}$ and the characteristic of the third-kind integral
is $mt$.

\subsection{The joint theorem}
\begin{theorem}[Joint algebraic independence and rank]\label{thm:main}
Assume the fixed line test of Section~\ref{sec:input}, compatible
realizations of the finite diagrams and their subquotients, agreement
with the standard dyadic realization on the pullback extensions of
Section~\ref{sec:dirichlet}, and the geometric markings,
realizations and open image inputs specified in
Sections~\ref{sec:binary}--\ref{sec:elliptic}, including the compatible
presentation of tangential paths in Section~\ref{sec:word-columns}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item
The boundary family $\mathcal D$ is algebraically independent over $\A$.
For each finite $J$,
\begin{equation}\label{eq:lerch-rank}
 \trdeg_{D_0}D_0(F_\nu:\nu\in J)
 = |J_*|+\rk_\A M_1+\rk_\A M_2 .
\end{equation}
The entries indexed by $J_*$ together with any column bases of
the two matrices give a transcendence basis.

\item
All the $B_{p,a,b}$ are algebraically independent over $D_1$.
For any finite list of the Gamma monomials above,
\begin{equation}\label{eq:main-gamma}
 \trdeg_{D_2}D_2(M'_1,\ldots,M'_k)
   =\rk_\Q\bigl(h(M'_1),\ldots,h(M'_k)\bigr).
\end{equation}
In particular the full list $\Gamma(c/N)$, $1\le c<N$, adds
$\varphi(N)/2$ independent entries for every $N\ge3$.

\item
Each finite table in \eqref{eq:beta} has transcendence degree
$2\dim D_R$ over $D_3$. For a subtable take the rank of the
corresponding de Rham classes restricted to $D_R$.
Section~\ref{sec:beta} gives a sufficient condition for $D_R=A$
in terms of rational factorizations.

\item
For each odd prime $p$ choose $r_p\ge0$. The union of the lists
$\mathcal E_p(r_p)$ in \eqref{eq:ell-list} is algebraically independent
over $D_4$. Adjoin to $D_4$ all the first- and second-kind integrals
in these lists. Any finite selection of $P_{1/p}(s_i,s_j)$ with
$1\le i,j\le r_p$ then adds one to the transcendence degree for
each distinct label $(p,\{i,j\})$, including diagonal labels.
Adjoining $E_{1-1/p}$, the transposed entries and $P_{1/p}(1,s_j)$
for $1\le j\le r_p$ leaves the field generated by the full lists
over $D_4$ unchanged.
\end{enumerate}
At each stage choose any subfamily algebraically independent over
the preceding field. The union of the chosen subfamilies with
$\mathcal D$ is algebraically independent over $\A$.
\end{theorem}

For example, take the character $\chi_{-4}$ that gives Catalan's
constant, with $k=2$ and shift $1/3$. The values
\[
 \sum_{n\ge0}\frac{\chi_{-4}(n)}{p^n(n+1/3)^2}
 \qquad (p\text{ prime})
\]
are algebraically independent over $D_0$ by \eqref{eq:lerch-rank},
since every index in a finite selection belongs to $J_*$.

Part~(iii) gives a geometric rank for all endpoints. The extra
arithmetic conditions test whether it is maximal. In part~(iv) we
exhibit a family of independent points. For pairwise geometrically
nonisogenous non-CM curves with arbitrary real algebraic interior
arguments, Theorem~\ref{thm:dependent} gives the rank in
\eqref{eq:dependent-rank}. It combines a symmetric square for each
curve with a single logarithmic space shared by all the curves.
For the effect of changing the base field see
Proposition~\ref{prop:kernel} in Section~\ref{sec:base-change}.
Independence of an infinite family always refers to every finite
subfamily.

Sections~\ref{sec:input} and~\ref{sec:dirichlet} treat the boundary and
the common finite tests. Section~\ref{sec:tensor} determines the
ranks in the open disk and Section~\ref{sec:binary} adjoins iterated
integrals. Sections~\ref{sec:cm} and~\ref{sec:beta} treat Gamma values
and Fermat curves. Section~\ref{sec:elliptic} brings period matrices,
relative paths and moving poles into one test.
Section~\ref{sec:assembly} completes the proof by checking the
coefficient fields at each stage.

%% file: input.tex
\section{A fixed line and the odd zeta values}\label{sec:input}

OpenAI proves the two subfamilies in \cite[Corollary~1.3]{Sch}
and \cite[Theorem~1.1]{Odd}. The argument in \cite{Joint} treats
odd zeta values over a field containing the logarithms. Here we
test both families on one Betti row. The alternative lies in the
arithmetic translates and the choice of this row. For prime logarithms
we use the path, loop and polynomial representations of
\cite[\S\S3.1--3.3]{Sch}.

\subsection{The fixed line test and comparison of realizations}
We use the following form of the fixed line test
\cite[Corollary~7.2]{Mon}.
For a compatibly presented system $U$ over a number field in the
sense of \cite[\S\S5.3 and 8.1]{Mon}, let $c_U$ denote the comparison
from Betti to de Rham coordinates. Let $e$ be an integral Betti row
whose Galois translates span the full dual over $\Q_2$ after every
finite extension. Then
\begin{equation}\label{eq:fixed}
  v\in U_{\rm dR}(\overline{\Q}),\qquad
       e(c_U^{-1}v)=0\quad\Longrightarrow\quad v=0 .
\end{equation}
A rational row suffices after a fixed nonzero integer rescaling.

We use the comparison of realizations in
\cite[Lemma~3.1 and Appendix~A]{Odd} at the prime $2$.
Over a number field the dyadic \'etale realization of rational
mixed Tate motives is an exact tensor functor. Its comparison
with the Betti realization tensored with $\Q_2$ is natural for
motivic morphisms. On finite diagrams of smooth separated schemes
of finite type it is the comparison on cochains before passage to
total complexes, compatible with external products.

At a point transversality is automatic, but the defining maps must
agree under comparison on Betti mixed Hodge structures, algebraic
de Rham spaces and arithmetic dyadic realizations
\cite[\S5.3, p.~33]{Mon}. The presentations in \cite[\S8.1,
pp.~42--43]{Mon} allow Tate objects, cohomology of smooth
quasi-projective varieties and smooth divisor pairs (including
disconnected divisors), finite sums, tensor products and compatible
subquotients. In particular rational symmetrizers give symmetric powers.

\smallskip
\noindent\textbf{Scope of the hypotheses.}
We assume \eqref{eq:fixed} for these presentations and the stated
comparison of realizations. For our finite mixed Tate diagrams
we require this compatibility on subquotients and pullbacks,
including agreement with the standard dyadic realization on the
Tate extensions in Lemma~\ref{lem:finite-tensor}. We prove the
injectivity of the standard map \eqref{eq:ext-injection} in
Section~\ref{sec:dirichlet}. For a marked curve we use the ordinary
Betti, de Rham and \'etale realizations of its smooth pairs,
with the compatible maps in their exact sequences. For paths we
specify the finite realizations used in
Sections~\ref{sec:dirichlet} and~\ref{sec:binary}.
All conclusions using these inputs are relative to them. The
subspace assertion \textup{(C)} in Section~\ref{sec:subspace} is
a separate hypothesis for the quantitative approximation results.
We have not independently verified the proofs of the external
OpenAI results. Appendix~\ref{app:lean} describes the scope of
the formalization.

\begin{theorem}\label{thm:independence}
Under the preceding hypotheses, for any finite set $\mathcal P$ of primes
and any finite set $A$ of odd integers $s\ge3$, the numbers
\[
  2\pi i,\qquad (\log p)_{p\in\mathcal P},\qquad
  (\zeta(s))_{s\in A}
\]
are jointly algebraically independent over $\overline{\Q}$.
Equivalently the full family is algebraically independent, and
one can replace $2\pi i$ by $\pi$.
\end{theorem}

\subsection{The rank-two systems}
Put $T=2\pi i$ and use the disjoint index set
$\mathcal I=\{\ell_p:p\in\mathcal P\}\sqcup A$, where $\ell_p$ is
a label. Write
\[
 (w_{\ell_p},z_{\ell_p})=(1,\log p),\qquad
 (w_s,z_s)=(s,\zeta(s)).
\]
For $\alpha\in\mathcal I$ we use extensions
\begin{equation}\label{eq:ext}
 0\longrightarrow\Q(0)\longrightarrow U_\alpha\longrightarrow
 \Q(-w_\alpha)\longrightarrow0,\qquad
 c_{U_\alpha}^{-1}=
 \begin{pmatrix}1&z_\alpha\\0&T^{w_\alpha}\end{pmatrix}.
\end{equation}
For interpolation we call the Tate index $w_\alpha$ the weight.
The Hodge weight of $\Q(-w_\alpha)$ is $2w_\alpha$.
The distinguished Betti row $e_\alpha=(1,0)$ has value one on the
subobject. For $U_{\ell_p}$ take $H^1(\mathbb G_m,\{1,p\})$.
The interval from $1$ to $p$ and the positive loop give the two
rows. The endpoint class normalized on the interval and $dz/z$
give the columns. This is a smooth divisor pair.

For odd $s\ge3$, use Dupont's zeta motive
\cite[\S\S3.1--3.4, Theorems~4.7 and 4.9, Proposition~4.12]{Dupont}.
It is an extension of $\bigoplus_{j=2}^s\Q(-j)$ by $\Q(0)$ in
the mixed Tate category, unramified over $\Z$. Pull back to the
summand $\Q(-s)$. The weight grading in the de Rham realization
selects the columns $v_0,v_s$ of the cited matrix. The cube row
and the last dual Betti basis vector restrict independently to
these columns and give \eqref{eq:ext}.

Dupont's calculation identifies the period matrix. The diagram
comparison in \cite[Lemma~3.1]{Odd} identifies the arithmetic
realization on which we compute the orbit. Once the orbit spans
the dual, \eqref{eq:fixed} rules out a nonzero algebraic column
in the kernel of the chosen period row.

\subsection{A presentation using smooth varieties}\label{sec:presentation}
We spell out this step since the boundary in Dupont's construction
is a union of divisors. Let $Y$ be the blow-up of $\mathbb A^s$ at
$(1,\ldots,1)$ with the strict transform of $x_1\cdots x_s=1$ removed.
For instance, in the chart $x_i=1+t z_i$ with $z_1=1$, the equation
of the strict transform is $(\prod_i(1+t z_i)-1)/t=0$, where the
quotient is a polynomial and restricts to $\sum_i z_i$ at $t=0$.
The boundary $D$ is the union of the strict transforms of the faces
and the exceptional divisor, restricted to $Y$. It has simple normal
crossings \cite[\S3.1]{Dupont}. The zeta motive is computed from
$H^s(Y,D)$ by the diagram of the boundary strata. By
\cite[Lemma~3.1]{Odd}, its dyadic realization is the cohomology
of the corresponding \'etale cochain diagram.

To meet the presentation requirement in \cite[\S8.1]{Mon}, we
realize this relative cohomology, up to a Tate twist, in the
cohomology of a smooth variety. We adapt the construction of
\cite[pp.~24--25, Eq.~(6.3)]{Susp} from degree two to degree $s$.
For the defining sections $f_j$ of the components
$D_j$, $1\le j\le k$, let
\[
 B=\{u_jv_j=f_j\ (1\le j\le k)\},\qquad
 u_j\in\mathbb A^1,\quad v_j\in\mathcal O_Y(D_j)
\]
in the total space over $Y$. Normal crossings give smoothness.
The variety is quasi-projective since it is closed in a vector
bundle over the quasi-projective variety $Y$. Write $B_D$ for the inverse image of $D$ and $B^\circ$
for the locus where all $u_j$ are invertible. A subscript $*$ denotes
the image of the product of $1-r_j^*$ for the commuting resets
$r_j:(u_j,v_j)\mapsto(1,f_j)$. The maps
\begin{equation}\label{eq:susp}
 H^{s+k}(B)_*\longleftarrow H^{s+k}(B,B_D)_*
 \longrightarrow H^{s+k}(B^\circ,B^\circ_D)_*
 \simeq H^s(Y,D)(-k)
\end{equation}
are isomorphisms. In Betti cohomology apply the projector to
the derived direct images on $Y$ and check the arrows on stalks,
using inverse images of shrinking polydisks. Off $D$ the maps
are isomorphisms. Near a boundary point
the vanishing equations have the form $u_jv_j=t_j$ in distinct
base coordinates. Contract both factors to zero and multiply the
corresponding base coordinates by the square of the contraction
parameter. In the remaining equations keep $u_j$ and adjust $v_j$.
The total space over a small polydisk and its boundary part thus
retract to the same space $\Sigma$, so the relative stalk vanishes.
Write $\iota$ for the inclusion of $\Sigma$ and $h_0$ for the retraction.
For a contracting factor, $h_0 r_j\iota=\mathrm{id}_{\Sigma}$, so $r_j$
acts as the identity on absolute cohomology.
The selected absolute stalk therefore vanishes as well. On
$B^\circ=Y\times\mathbb G_m^k$ the relative stalk vanishes along
$D$, and the projector selects degree one in every torus factor.
This proves \eqref{eq:susp} by K\"unneth.

To apply the comparison to the arrows, resolve each boundary by
its closed components and their intersections. Locally $B_D$ has
equation $\prod_{j\in J}u_jv_j=0$, where $J$ indexes the vanishing
sections. All intersections are smooth, also after restriction to
$B^\circ$. The augmented \v Cech complex is exact on the boundary
by the simplex on the components through each point. Order the two
branches for each $j$ consecutively. The reset $r_j$ sends both
to $v_j=0$ and preserves the other labels. We use the finite
alternating complex indexed by strictly increasing tuples. On a
tuple whose image has a repeated label the pullback is zero.
The two corresponding faces cancel with opposite signs, so this
defines a cochain map. Thus comparison respects the maps of pairs
and the projectors. For de Rham
cohomology use the natural comparison with complex Betti
cohomology on the same smooth diagrams. The isomorphisms descend
by faithful scalar extension, and the Betti maps respect the mixed
Hodge structures. On the product the external cup product is
compatible with both comparisons, so the degree-one factors give
the same Tate twist throughout. Tensoring with $\Q(k)$ removes the twist.
Dupont's quotient map to $\bigoplus_{j=2}^{s-1}\Q(-j)$ is
motivic, so its Betti, de Rham and dyadic realizations are
compatible. Its kernel is the required subobject $U_s$.
We use integral cohomology
modulo torsion, saturated intersections on subspaces and the induced
quotient lattices \cite[\S8.1, p.~43]{Mon}.

\subsection{The odd extensions}\label{sec:oddext}
Let $\Gamma=\operatorname{Gal}(\overline{\Q}/\Q)$ and let $U_{s,2}$
denote the dyadic realization of $U_s$. For odd $s\ge3$ we need
\[
  \operatorname{Hom}_{\Gamma}(U_{s,2},\Q_2)=0.
\]
First, a rational morphism of mixed Hodge structures from the
Betti realization to $\Q(0)$ has a row $(x,y)$ killing $F^s$.
By \eqref{eq:ext} this gives $x\zeta(s)+yT^s=0$. Since $\zeta(s)>0$
and $T^s$ is purely imaginary and nonzero, $x=y=0$. In particular
the motivic extension is nonsplit.

For the relation with crystalline realizations see Hain and
Matsumoto \cite[\S12, Theorem~12.4]{HM}. Our proof of
\eqref{eq:ext-injection} below follows the finite-coefficient
argument in \cite[proof of Lemma~4.1, especially (4.2)]{Odd}.
Dualizing \eqref{eq:ext} gives a nonzero class in
$\operatorname{Ext}^1_{\mathrm{MT}(\Q)}(\mathbf1,\Q(s))$.
Its standard dyadic realization is nonzero by \eqref{eq:ext-injection}
with $K=\Q$ and $r=s$. The assumed diagram comparison
\cite[Lemma~3.1]{Odd} identifies this realization with the dual
of the arithmetic extension above. Thus $U_{s,2}$ is nonsplit.
Any equivariant row to $\Q_2$ vanishing on the subobject factors through
the nontrivial character $\Q_2(-s)$ and is zero. Any other such
row can be rescaled to a retraction, proving the assertion.

\subsection{The logarithmic block on the fourth cover}
Fix $\overline{\Q}\subset\C$. Write $\chi$ for the dyadic cyclotomic
character and $t=\chi^{-1}$. For $q\ge0$ put
\[
  \rho_{p,q}=\exp(2^{-q}\log p),\qquad
  \xi_q=\exp(2^{-q}T).
\]
There is a unique $k_p(g)\in\Z_2$ such that at every level $q$
\begin{equation}\label{eq:deck}
 g\rho_{p,q}=\xi_q^{\,k_p(g)\bmod 2^q}\rho_{p,q}.
\end{equation}
Indeed the ratio is a $2^q$-th root of unity, and squaring gives
compatibility from one level to the preceding one. Acting successively
gives $k_p(gh)=k_p(g)+\chi(g)k_p(h)$.

We recall the geometric meaning of these coordinates
\cite[\S\S3.1--3.2]{Sch}. In the relative homology basis of positive
loop and path, lift the interval through $u\mapsto u^{2^q}$ starting
at $1$. Its endpoint is $\rho_{p,q}$. Adding a loop multiplies the
endpoint by $\xi_q$. The power cover with those two marked lifts
is a relative torsor. Its pairing with the path is zero, and its
pairing with the positive loop generates the deck group. Together
with the boundary map this detects both coordinates modulo $2^q$.
Comparison with finite coefficients for the curve and its two marked
points identifies this transport with the arithmetic action.
Thus in homology the matrix is
$\left(\begin{smallmatrix}\chi(g)&k_p(g)\\0&1\end{smallmatrix}\right)$.
Dualizing and reversing the order of the two coordinates gives
\[
   \rho_{\ell_p}(g)=
   \begin{pmatrix}1&b_{\ell_p}(g)\\0&t(g)\end{pmatrix},
   \qquad b_{\ell_p}(g)=k_p(g^{-1}).
\]

\begin{lemma}[Fourth-root rank]\label{lem:fourth}
For every finite set $\mathcal P$ of distinct primes the vectors
$(b_{\ell_p}(u))_{p\in\mathcal P}$, $u\in\ker t$, span
$\Q_2^{\mathcal P}$. One can take $u$ among commutators with
complex conjugation. The span remains full on intersecting
$\ker t$ with any subgroup of finite index in $\Gamma$.
\end{lemma}

\begin{proof}
Let $c$ be complex conjugation. Define $\epsilon_p(g)\in\mathbb F_2$
by $g\sqrt p=(-1)^{\epsilon_p(g)}\sqrt p$. The vectors
$\epsilon(g)$ span $\mathbb F_2^{\mathcal P}$. Otherwise a nonempty
subset $B\subseteq\mathcal P$ would satisfy
$\sum_{p\in B}\epsilon_p(g)=0$ for all $g$. Then
$\sqrt{\prod_{p\in B}p}$ would be rational, contrary to unique
factorization.

Put $r_p=\sqrt[4]{p}>0$ and $\delta_g=(gc)^{-1}(cg)$. We have
$t(\delta_g)=1$. If $\epsilon_p(g)=0$ then $g r_p=\pm r_p$,
and if $\epsilon_p(g)=1$ then $g r_p=\pm i r_p$. As $c r_p=r_p$,
this gives
\[
 \delta_g r_p=(-1)^{\epsilon_p(g)}r_p,\qquad
 b_{\ell_p}(\delta_g^{-1})\equiv2\epsilon_p(g)\pmod4.
\]
The congruence uses \eqref{eq:deck} at $q=2$.
Choose $|\mathcal P|$ vectors $\epsilon(g)$ forming a basis.
The corresponding translation matrix divided by $2$ is integral
over $\Z_2$ and invertible modulo $2$, proving full rank over $\Q_2$.
This also works for $p=2$. For a subgroup of finite index, replace
each chosen commutator by a positive power in the subgroup.
On $\ker t$ this multiplies its vector by a nonzero integer.
\end{proof}

For general endpoints, \cite[Lemma~3.1]{Sch} describes the Kummer
image in terms of multiplicative relations modulo torsion. Its proof
uses divisibility throughout the tower and finite generation.
For distinct primes, Lemma~\ref{lem:fourth} supplies the required
rank directly. The tower defines the dyadic coordinates, but only
the fourth cover is needed to certify their rank.

\subsection{Combining the weights}\label{sec:weights}
Write the arithmetic matrices as
$\left(\begin{smallmatrix}1&b_\alpha(g)\\0&t(g)^{w_\alpha}\end{smallmatrix}\right)$.
Thus
\[
 b_\alpha(gh)=b_\alpha(h)+b_\alpha(g)t(h)^{w_\alpha}.
\]
Choose $g_0\in\Gamma$ with $\chi(g_0)=3$. Such an element exists by
irreducibility of the cyclotomic polynomials and compactness, since
cubing is realized at each level and the corresponding closed sets
are nested. In particular the powers of $t(g_0)$ are distinct.

Let $W$ be the $\Q_2$-span of the simultaneous vectors $b(u)$
for $u\in\ker t$. For $s\in A$ the projection to coordinate $s$
is nonzero. Otherwise $b_s$ would factor through $t$ and the
matrices on $U_s$ would commute. Comparing $g_0g$ and $gg_0$ would give
\[
 b_s(g)=\frac{b_s(g_0)}{1-t(g_0)^s}\bigl(1-t(g)^s\bigr),
\]
yielding an invariant retraction, which was excluded above.
The projection to the entire weight-one space is surjective by
Lemma~\ref{lem:fourth}.

Conjugation $u\mapsto g_0^{-1}ug_0$ makes $W$ stable under
$D=\operatorname{diag}(t(g_0)^{w_\alpha})$. For any occurring weight $d$,
the operator
\[
 \prod_{\substack{e\ne d\\ e\ {\rm an\ occurring\ weight}}}
       \frac{D-t(g_0)^e\,\mathrm{Id}}{t(g_0)^d-t(g_0)^e}
\]
preserves $W$ and projects onto the whole block of weight $d$.
The surjections just proved imply $W=\Q_2^{\mathcal I}$. Taking
positive powers as in Lemma~\ref{lem:fourth} gives the same span
for $u\in H\cap\ker t$ for every finite-index subgroup $H$.

We need a polynomial consequence on actual group elements. If a
polynomial $f$ over $\Q_2$ vanishes at $(t(g),b(g))$ for every
$g\in H$, then at any such $g$ it also vanishes at
\[
 \left(t(g),\,b(g)+\sum_{j=1}^{m} n_j b(u_j)\right),
 \qquad n_j\in\Z_{\ge0},
\]
by using $gu_1^{n_1}\cdots u_m^{n_m}$, where $u_j\in H\cap\ker t$
supply a basis of translations. Interpolating in each $n_j$ gives
vanishing on the full fiber over $t(g)$. A positive power of $g_0$
belongs to $H$, so infinitely many such fibers occur. Hence $f=0$.

\subsection{What the test says at order seven}
For $U_7$ alone the test is especially short. The identity row
$(1,0)$ and any translate $(1,b_7)$ with $b_7\ne0$ span the dual.
Section~\ref{sec:weights} gives $u\in\ker t$ with $b_7(u)\ne0$.
For each finite-index subgroup some positive power $u^m$ belongs
to it, with $b_7(u^m)=m b_7(u)\ne0$. In the basis of \eqref{eq:ext}
a relation $\zeta(7)=a$ with $a$ algebraic would give the
forbidden column $(-a,1)^t$. To test a relation in $\log 2$ and
$\zeta(7)$ of degree at most one in each variable, the row on
$U_{\ell_2}\otimes U_7$ has translates
\[
 (1,b_{\ell_2},b_7,b_{\ell_2}b_7).
\]
The two independent translation parameters make these rows span
four dimensions. The next argument works in all multidegrees.

\subsection{One row for all monomials}\label{sec:onerow}
\begin{proof}[Proof of Theorem~\ref{thm:independence}]
Fix bounds $a_\alpha$ for the degrees in $z_\alpha$ and $b$ for
the degree in $T$. Use the compatible system
\[
 V=\operatorname{Sym}^{b}\bigl(\Q(0)\oplus\Q(-1)\bigr)\otimes
          \bigotimes_{\alpha\in\mathcal I}\operatorname{Sym}^{a_\alpha} U_\alpha .
\]
On the split factor take the symmetric power of the row $(1,1)$
in normalized Betti bases. On the other factors take the symmetric
powers of the $e_\alpha$. Write $e$ for the tensor product of these
rows and $\rho_V$ for the dyadic action on $V$. In the monomial
bases of the symmetric quotients, the dual translate
$g\cdot e=e\rho_V(g^{-1})$ has coordinates
\[
      t(g^{-1})^j\prod_{\alpha\in\mathcal I}b_\alpha(g^{-1})^{i_\alpha},
      \qquad 0\le j\le b,\quad 0\le i_\alpha\le a_\alpha .
\]
Indeed $(1,b_\alpha)$ evaluates a monomial with $i_\alpha$ second
basis vectors to $b_\alpha^{i_\alpha}$. As $g$ runs through a
finite-index subgroup $H$, so does $g^{-1}$. The interpolation
argument in Section~\ref{sec:weights} therefore rules out any nonzero linear relation
among these coordinates on $H$. Thus the translates span the full
dual after every finite extension. A fixed integer multiple makes
the row integral.

Before rescaling, the entries of $e c_V^{-1}$ are the monomials
$T^j\prod_\alpha z_\alpha^{i_\alpha}$ by \eqref{eq:ext}. The coefficient
vector of an algebraic polynomial relation of the prescribed degrees
would be killed by this row. Equation \eqref{eq:fixed} forces it to
vanish. Each polynomial uses only finitely many coordinates, and
$T/\pi=2i$ is algebraic and nonzero. This proves both assertions.
\end{proof}

%% file: characters.tex
\section{Dirichlet values and a common finite test}\label{sec:dirichlet}

\subsection{Two-dimensional extensions at roots of unity}
For a finite list of conductors take a common multiple $m$ divisible by
four. Put $T=2\pi i$, $\xi=\exp(T/m)$, $K=\Q(\mu_m)$ and
$G=(\Z/m\Z)^\times$. Take representatives $R$ for $G/\{\pm1\}$.
Fix $j\ge2$. We first isolate two weights in the system giving
$\Li_j(\xi^a)$, with the same normalization at every embedding.

\begin{lemma}\label{lem:cyclotomic-cube}
For $z^m=1$, $z\ne1$, the residue quotient of the relative cube
has a canonical summand of highest weight. Its inverse image is
an extension of $\Q(-j)$ by $\Q(0)$ with de Rham to Betti matrix
\begin{equation}\label{eq:cyclotomic-cube}
 \begin{pmatrix}1&\Li_j(z)\\0&T^j\end{pmatrix}
\end{equation}
in the markings below.
\end{lemma}
\begin{proof}
Put $d=j-1$. In the cohomological convention of Dupont and
Fres\'an~\cite[Proposition~2.4 and Appendix~A]{DF} take
\[
 A_d=\{zt_1\cdots t_{d+1}=1\},\qquad
 Z_d=A_d\cap\bigcup_i\{t_i=1\},\qquad V_d=M(A_d,Z_d)[d].
\]
Take the relative boundary along the last face. Omitting this face
leaves a product of $d$ copies of $(\mathbb G_m,\{1\})$ in the first
$d$ coordinates. Relative K\"unneth and the triangle for the face give
\[
 0\longrightarrow V_{d-1}\longrightarrow V_d
 \longrightarrow\Q(-d)\longrightarrow0,\qquad V_0=\Q(0).
\]
Let $r=m+1$. Raising each coordinate to its $r$-th power preserves
the pair, since $z^r=z$. The pullback $P_d$ acts as $P_{d-1}$ on
the subobject and as $r^d$ on the last quotient. Applying $P_d-r^d$
first and using induction gives $\prod_{b=0}^d(P_d-r^b)=0$. Thus
\[
 \Pi_d=\prod_{0\le b<d}\frac{P_d-r^b}{r^d-r^b}
\]
projects to a summand mapping isomorphically onto the last quotient.

Put $Y=\mathbb A^j\setminus A_d$ and
$D=Y\cap\bigcup_i\{t_i=0,1\}$. No point of $A_d$ meets a zero
face or all the one faces. Differentiation in a free coordinate
gives transversality. The residue sequence
\cite[(3.2) and Proposition~A.18]{DF} is
\[
 0\longrightarrow\Q(0)\longrightarrow M(Y,D)[j]
   \xrightarrow{\mathrm{Res}}V_d(-1)\longrightarrow0 .
\]
Take the inverse image of $(\Pi_d V_d)(-1)$.
The power map is needed only on the residue quotient.

With $P=\prod_i t_i$, take the unit column
$\omega_0=\ddt t_1\wedge\cdots\wedge\ddt t_j$ and the column
\[
 \omega=\frac{z\,\omega_0}{1-zP}
        =\bigwedge_{i<j}\ddt\log t_i\wedge\ddt\log(1-zP)^{-1}.
\]
When the normal $\ddt\log(1-zP)$ is placed first the sign is
$(-1)^j$. On $P\ne0$ use $1-zP$ and the first $j-1$ coordinates.
Take the product of the positive normal circle with the remaining
positive circles, with this sign. It pairs to $T^j$ with $\omega$
and to zero with the absolutely exact $\omega_0$. The class of
$\omega$ lies in $F^j$ by the logarithmic complex
\cite[Proposition~3.8]{DF}, and the complementary residue summands
have zero $F^j$. This puts the column in the required inverse image.
The unit cube pairs to $1$ and $\Li_j(z)$ with the two forms. Expand
first inside the disk and pass to the radial limit, using
$\min_{0\le u\le1}|1-uz|>0$. Subtracting a rational multiple of the
unit from the rational Betti lift so that it is killed by the cube
row gives \eqref{eq:cyclotomic-cube}.
\end{proof}

\subsection{Separation by characters}
\begin{proposition}\label{prop:cyclotomic-rank}
For fixed $j\ge2$ the extensions of Lemma~\ref{lem:cyclotomic-cube}
with $z=\xi^a$, $a\in R$, are linearly independent in the rational
extension group.
\end{proposition}
\begin{proof}
Let $\chi$ on $G$ be induced by the primitive character $\psi$ of
conductor $f$. Write $h=m/f$. The root-of-unity sum is
\begin{equation}\label{eq:cyclotomic-fourier}
 \sum_{a\in G}\overline\chi(a)\Li_j(\xi^a)
 =h^{1-j}\tau(\overline\psi)
  \prod_{\ell\mid m,\,\ell\nmid f}
    (1-\overline\psi(\ell)\ell^{j-1})L(j,\psi).
\end{equation}
Indeed use inclusion-exclusion at the primes of $m$ missing from
$f$. For a squarefree divisor $e$ supported there substitute $a=eu$.
Each class modulo $f$ has $h/e$ lifts. Summation leaves only indices
divisible by $h/e$ and gives the factor $(h/e)^{1-j}$. The primitive
Fourier sum at $n$ is $\psi(n)\tau(\overline\psi)$. If $(n,f)>1$,
multiply the summation variable by a unit trivial modulo $f/(n,f)$
on which the character is nontrivial. This proves vanishing in
that case, and Parseval gives $|\tau|^2=f$. Take $\tau=1$ for
conductor one. The Euler product and all the displayed local factors
are nonzero for $j>1$.

Set $\epsilon=(-1)^{j-1}$ and
$f_j(a)=(\Li_j(\xi^a)+\epsilon\Li_j(\xi^{-a}))/2$. A rational
change of lift in \eqref{eq:cyclotomic-cube} adds a rational constant
to the normalized extension parameter. A rational extension relation
would therefore give the same relation among
$\operatorname{Im}(\Li_j(\xi^{ab})/T^j)$ at every embedding $b\in G$.
Up to a nonzero constant depending only on $j$ these entries are
$f_j(ab)$. Inverting one index makes this a convolution matrix.
By \eqref{eq:cyclotomic-fourier} precisely the characters with
$\chi(-1)=\epsilon$ have nonzero eigenvalue. Their number is $|G|/2$.
Opposite columns are proportional, so the columns indexed by $R$
are independent.
\end{proof}

The complementary parity is an algebraic multiple of $T^j$ by
the Fourier expansion of the Bernoulli polynomials. Keeping $T$,
we obtain from \eqref{eq:cyclotomic-fourier} an invertible algebraic
change of coordinates, up to algebraic multiples of $T^j$, between
the half list and the required primitive $L$-values. This treats all
the conductors dividing $m$ in the same group $G$.

\subsection{Weight one and the combination of weights}
When $j=1$ a factor $1-\overline\psi(\ell)$ can vanish. For example
the quadratic character modulo $17$ takes the value $1$ at $2$, so
lifting to modulus $68$ loses this direction. For each nontrivial
even primitive character use its own conductor $f$. Put $\eta=\exp(T/f)$
and define
\begin{equation}\label{eq:unit-vector}
 d_\psi=-\frac1{2\tau(\overline\psi)}
    \sum_{a\in(\Z/f\Z)^\times}\overline\psi(a)[2-\eta^a-\eta^{-a}].
\end{equation}
Expand the Gauss sums inside the disk and pass to the boundary by
Abel's theorem. Pairing $a$ with $-a$ cancels the arguments, so
the real logarithmic reading of \eqref{eq:unit-vector} is $L(1,\psi)$.
Dirichlet nonvanishing makes the vector nonzero. Distinct characters
give distinct eigenspaces. The prime classes lie in the trivial
eigenspace and are separated by valuations.

In the common cyclotomic field these vectors span the nontrivial even
part of the unit space. Indeed the valuations of $1-\eta^a$ at a
fixed finite place are the same for all $a$ prime to $f$, since the
ratios are units. The nontrivial combinations therefore belong to the
unit space. There are $|G|/2-1$ such directions, the unit rank of the
real subfield and also of the full field.

In the real subfield first take a basis of the saturation of the
multiplicative group of the positive arguments and the selected primes
inside the positive elements for the distinguished embedding.
This group is contained in a finitely generated $S$-unit group. Its
basis has independent square classes, since any positive square root
in the field lies in the saturation. Complex conjugation fixes this
field. The fourth-root calculation of Lemma~\ref{lem:fourth} therefore
applies. The commutator coordinates, divided by two, give the full
sign matrix modulo two. We may now extend scalars to include $i$.
Taking suitable positive powers puts the commutators in any prescribed
finite-index subgroup without changing their rank over $\Q_2$.

For $j>1$ the independent classes of
Proposition~\ref{prop:cyclotomic-rank} remain independent after
restriction to any finite extension, by restriction and norm
\cite[(2.16.1)]{DG}. By \eqref{eq:ext-injection}, proved below,
their standard dyadic realizations are independent over $\Q_2$.

For the finite boundary diagrams of the cyclotomic cubes use the
alternating complexes and adjacent reset maps of
Section~\ref{sec:presentation}. After removing the auxiliary Tate
twist take the subquotient of Lemma~\ref{lem:cyclotomic-cube}.
These operations carry the same markings in the three realizations.

Finally conjugate the translations by an element of infinite
cyclotomic order. Its eigenvalues on the distinct weights are distinct,
so Lagrange interpolation gives the projection onto each block as a
polynomial in conjugation. This gives simultaneous full translation
rank. The symmetric-power test of Section~\ref{sec:onerow} rules out
every finite algebraic relation, proving the claim for
\eqref{eq:Dirichlet}.

\subsection{A common row with relations among old coordinates}
We first prove the arithmetic assertion used above. We then apply
it to pullbacks of the weight filtration to handle relations among
the old coordinates.

\begin{lemma}[Dyadic realization of Tate extensions]\label{lem:dyadic-ext}
For every number field $K$ and every integer $r\ge1$, the standard
dyadic \'etale realization induces an injection
\begin{equation}\label{eq:ext-injection}
 \operatorname{Ext}^1_{\mathrm{MT}(K)}(\mathbf1,\Q(r))\otimes_\Q\Q_2
 \lhook\joinrel\longrightarrow H^1_{\mathrm{cont}}(G_K,\Q_2(r)).
\end{equation}
\end{lemma}
\begin{proof}
Put $M=H^1_{\mathrm{mot}}(K,\Z(r))$. Flat change of coefficients in the
motivic complex and the description of extensions in the mixed
Tate heart \cite[\S\S1.1 and~1.6]{DG} give
\[
 M\otimes_\Z\Q\simeq H^1_{\mathrm{mot}}(K,\Q(r))
 \simeq\operatorname{Ext}^1_{\mathrm{MT}(K)}(\mathbf1,\Q(r)).
\]
For $r\ge2$ take $L=M$. Localization identifies $M$ with
$H^1_{\mathrm{mot}}(\mathcal O_K,\Z(r))$ \cite[pp.~7--8]{AM}.
At $r=2$ the adjacent residue groups in degrees $-1,0$ vanish
since $\Z(1)\simeq\mathbb G_m[-1]$. Finite generation follows from
\cite[Conjecture~37(b) and Theorem~40]{Kahn}, using
\cite[Theorem~6.17]{Voev} for Beilinson--Lichtenbaum.
For $r=1$ any finite list in $M=K^\times$ lies in a finitely
generated $S$-unit group $L$ for a suitable finite set of places $S$.
Valuations outside $S$ show that $x^{2^a}\in L$ implies $x\in L$
for $x\in K^\times$.

Write $R=\Z_{(2)}$ and $\widehat R=\Z_2$. Send $c\in M$ to its
class with $R$-coefficients and apply the following functors to
the corresponding morphism $\mathbf1\to\mathbf1(r)[1]$.
\[
 \mathrm{DM}_{\mathrm{Nis}}(K,R)
 \xrightarrow{a_{\mathrm{\acute et}}}
 \mathrm{DM}_{\mathrm{\acute et}}(K,R)
 \xrightarrow{\sim}\mathrm{DM}_h(K,R)
 \xrightarrow{\widehat\rho_2^*}\mathrm{DM}_h(K,\widehat R).
\]
Here the first arrow is \'etale sheafification with transfers,
the second is \cite[Corollary~5.5.5(1)]{CD} and the last is
derived completion \cite[\S\S7.2.7--7.2.10]{CD}. The first two
commute with change of coefficients. The cone of the completion
map is uniquely $2$-divisible, so completion preserves derived
reduction modulo $2^a$. Thus reducing the resulting morphism
gives the \'etale image of $c\bmod 2^a$. For $a\ge1$ the coefficient
sequence, finite comparison \cite[Theorem~6.17]{Voev} and rigidity
\cite[Corollaries~5.5.4 and~5.5.5(2)]{CD} give
\[
 L/2^aL\hookrightarrow M/2^aM\hookrightarrow
 H^1_{\mathrm{mot}}(K,\Z/2^a(r))
 \xrightarrow{\sim}H^1(G_K,\mu_{2^a}^{\otimes r}).
\]
Here the Tate twist modulo $2^a$ corresponds to
$\mu_{2^a}^{\otimes r}$ by the Kummer sequence. In weight one
the composite from $M/2^aM$ is the Kummer isomorphism.
The finite groups $H^0(G_K,\mu_{2^a}^{\otimes r})$ satisfy the
Mittag--Leffler condition, so $\varprojlim_a^1 H^0(G_K,\mu_{2^a}^{\otimes r})=0$.
The Milnor exact sequences for derived Hom
\cite[Proposition~7.2.9]{CD} and for continuous cochains now give
\[
 \Hom_{\mathrm{DM}_h(K,\widehat R)}(\mathbf1,\mathbf1(r)[1])
 \simeq\varprojlim_a H^1(G_K,\mu_{2^a}^{\otimes r})
 \simeq H^1_{\mathrm{cont}}(G_K,\Z_2(r)).
\]
Indeed, the transition maps on continuous cochains are surjective
by lifting their finitely many values. Taking limits therefore embeds
$L\otimes_\Z\Z_2=\varprojlim_a L/2^aL$ in this group.

Rationalizing the Tate morphisms on the motivic side gives the
corresponding morphisms in $\mathrm{DM}_h(K,\Q)$
\cite[Theorem~5.2.2 and Corollary~5.4.11]{CD}. By
\cite[Proposition~7.2.21, \S7.2.23 and Theorem~7.2.24]{CD}, their
rational realization is obtained functorially by inverting $2$
\emph{after} completion of the integral representatives.
This sends the connecting morphism to the realized extension
class, since Tate objects and their successive extensions realize
in degree zero. Continuous $\Q_2(r)$-valued cochains have bounded
denominators by compactness. Inverting $2$ thus proves
\eqref{eq:ext-injection} on each $L\otimes_\Z\Q_2$, which suffices
since every tensor involves only finitely many classes.
\end{proof}

\begin{lemma}[Finite tensor quotient]\label{lem:finite-tensor}
Let $M$ be a finite direct sum of the mixed Tate objects used in a
polynomial test. Include the unit with reading $1$. Write $e$ for
the marked rational Betti row, $W=\Sym^d M$ and $e_d=e^{\otimes d}$.
Let $K_0$ be the sum of the subobjects of $W$ over finite extensions
whose Betti realizations are killed by $e_d$, and put $U=W/K_0$.
Over every required finite extension assume exact compatible
realizations of these diagrams, their subquotients and pullbacks,
with presentations as in \cite[\S8.1]{Mon}. On the Tate layers
and the extensions pulled back along maps from pure layers,
require agreement with the standard dyadic realization of
\eqref{eq:ext-injection}, using the same marked Tate generators.
Then the induced row on $U$ spans the arithmetic dual under
translation after every finite extension of a common field of definition.
Under the fixed line test, if $e_d c_W^{-1}v=0$ for an algebraic
de Rham column, its image in $U$ is zero.
\end{lemma}
\begin{proof}
Use one fixed embedding throughout. The sum defining $K_0$ is a
finite sum by finite dimensionality, so all its terms can be defined
over a common number field. Work over any further finite extension
with absolute group $H$. Put $T_j=\Q(-j)$. Maps from $T_j$ to $U$
factor through $W_{2j}U$, using weight separation, or on the arithmetic
side an element with infinite cyclotomic order. Consider
\[
 U^{[s]}=W_{2j}U/W_{2s-2}U,\qquad
 0\longrightarrow T_s^{m_s}\longrightarrow U^{[s]}
       \longrightarrow U^{[s+1]}\longrightarrow0 .
\]
At $s=j$ the marked pure generators identify the two spaces of maps
into $U^{[j]}$ after extending scalars. For $s<j$ a lift from
$U^{[s+1]}$, if it exists, is unique since the two weights differ.
Pulling back along a map $T_j\to U^{[s+1]}$ and twisting by $\Q(j)$
gives the obstruction in
$\operatorname{Ext}^1_{\mathrm{MT}(K)}(\mathbf1,\Q(j-s))^{m_s}$,
where $K$ is the current field. A lift exists exactly when
this class vanishes. By induction the source of the arithmetic
obstruction map is obtained from the motivic source by extension
of scalars. Compatibility identifies the arithmetic obstruction
on each rational map with its realized class. Since $j-s>0$,
\eqref{eq:ext-injection} is injective on the target. By flatness the two kernels agree after extending scalars. Descending induction gives
all $H$-equivariant maps from $T_{j,2}$ as the dyadic span of the
corresponding rational maps.

If the arithmetic translates fail to span, their common annihilator
is a nonzero invariant subspace. Intersect it with the first step
of the weight filtration giving a nonzero intersection. This gives a
Tate line, since the intersection embeds in a pure scalar layer.
By the preceding paragraph that line has a generator in the dyadic
span of rational columns. Annihilation by the marked row is a rational
linear equation on this space, so it also has a nonzero rational
solution. Its image is a nonzero subobject of $U$ killed by the row.
The inverse image in $W$ contradicts maximality of $K_0$. If $U=0$
there is nothing to prove. On the saturated quotient lattice clear
the denominators of the descended row and apply \eqref{eq:fixed}.
\end{proof}

For any finite set of old coefficients clear common denominators and
homogenize to one degree using the unit column. Lemma~\ref{lem:finite-tensor}
expresses all of them as column readings on one cyclic row. A
polynomial vanishing at the actual period row thus vanishes on the
arithmetic translates as well. We use this implication to separate
successive translation directions.

%% file: lerch.tex
\section{Lerch values in the open disk}\label{sec:tensor}

We prove \eqref{eq:lerch-rank} and keep track of the logarithms needed
in Section~\ref{sec:elliptic}. Put
\[
  V=\A^\times\otimes_{\Z}\A,\qquad
  D_{\log}=D_0(\log u:u\in\A^\times),\qquad T=2\pi i.
\]
Since $T\in D_0$, any choice of branches gives the same field.
The assignment $[u]\mapsto\log u\bmod\A T$ induces a $\A$-linear
map $\mathcal L:V\to\C/\A T$. When adjoining its values to a field
containing $D_0$, we may use any representatives. For algebraic $x$
with $0<|x|<1$ write
\[
 A_x=-[1-x],\qquad B_x=[x],\qquad
 \sigma_k(x)=(A_x\wedge B_x)\otimes B_x^{\otimes(k-2)}
 \quad(k\ge2).
\]
For a given expression as an algebraic linear combination of values
$\Li_k(x)$, we call the same linear combination of these tensors its
symbol. Only the indicated expressions will be used.

\subsection{The finite Fourier expansion}\label{subsec:lerch-filter}

Write $2a=h/e$ in lowest terms. Thus $1\le h\le2e$ and $(h,e)=1$.
We call $1/2$ and $1$ the two endpoints. They are precisely the
shifts with $e=1$. Let $M$ be twice a common multiple of the conductors
under consideration and put
\[
 Q=eM,\qquad \xi=\exp(T/Q),\qquad t=p^{-1/(2e)},\qquad
 x_b=t\xi^b,\qquad\lambda_b=\xi^{2eb}.
\]
For a fixed phase $\lambda$ the sum of $\xi^{b(j-h)}$ over the $2e$
indices with $\lambda_b=\lambda$ vanishes unless $j=h+2en$, in which
case it is $2e\lambda^n$. The condition $j>0$ amounts to $n\ge0$,
also when $h=2e$. Expanding the absolutely convergent series in
\eqref{eq:damped} gives
\begin{equation}\label{eq:root-filter}
 F_\nu=(2e)^{k-1}p^a
       \sum_{b\bmod Q}\widehat\psi(\lambda_b)\xi^{-hb}\Li_k(x_b).
\end{equation}
Define
\[
 C_\nu=\sum_{b\bmod Q}\widehat\psi(\lambda_b)\xi^{-hb}[1-x_b],
 \qquad U_\nu=-p^a C_\nu .
\]
In order one we obtain $F_\nu\bmod\A T=\mathcal L(U_\nu)$.
In higher orders, $B_{x_b}=-[p]/(2e)$ gives
\begin{equation}\label{eq:lerch-symbol}
 \sigma_k(F_\nu)=(-1)^{k-1}p^a
          ([p]\wedge C_\nu)\otimes[p]^{\otimes(k-2)}
          \qquad (k\ge2).
\end{equation}
At the endpoints $[1-\eta/\sqrt p]=[\sqrt p-\eta]-[p]/2$, so that
$C_\nu-Z_\nu\in\A[p]$, where $\A[p]$ denotes the line spanned by
$[p]$. This accounts for the signs in \eqref{eq:matrices}.

\subsection{The marked cubes and their arithmetic action}
\label{subsec:lerch-action}

We use the fixed line test and the compatibility hypotheses of
Section~\ref{sec:input}. The injection \eqref{eq:ext-injection}
proved in Section~\ref{sec:dirichlet} applies to the resulting
Tate extension classes. For each
polynomial relation we take only the finitely many objects it requires.
We work over a number field $k_0$ containing $i$ and the fields of
definition of all parameters and markings in this finite collection.

For an algebraic point $0<|x|<1$ take the relative cube
\[
 Y=\mathbb A^n\setminus\{x t_1\cdots t_n=1\},\qquad
 D=Y\cap\bigcup_i\{t_i=0,1\},\qquad L_n(x)=M(Y,D)[n].
\]
By Dupont and Fres\'an
\cite[Theorems 2.13, 3.3 and 3.4]{DF}, it contains the unit with
quotient $(\Sym^{n-1}\mathcal K_x)(-1)$, where $\mathcal K_x$
is the Kummer object of $\mathbb G_m$ marked at $1/x$ and $1$.
Number the rows and columns from $0$ through $n$. In the bases
of \cite[Proposition 3.8, Theorem 3.9 and Lemma 3.10]{DF} the
comparison from de Rham columns to Betti coordinates is
\begin{equation}\label{eq:lerch-cube}
 \begin{aligned}
 C_x&=
  \begin{pmatrix}
   1 & (\Li_1(x),\ldots,\Li_n(x))\\
   0 & D_n(T)\exp((\log x)J_n)
  \end{pmatrix},\\
 D_n(y)&=\operatorname{diag}(y,\ldots,y^n),\qquad
 J_n=\sum_{j=1}^{n-1}E_{j,j+1}.
 \end{aligned}
\end{equation}
The unit cube gives the first row. Continue from a positive real point
along a path in the punctured disk. The first row keeps its power
series values and the positive block uses the resulting branch of
$\log x$. The signed face maps $(-1)^n\lambda_n$ of
\cite[(3.8), (3.10)]{DF} identify $L_{n-1}(x)$ with the first $n$
columns, so these markings agree under truncation.

We spell out the arithmetic identification. As in
Lemma~\ref{lem:cyclotomic-cube}, take the relative face complex and
the residue along the deleted hypersurface. For $n\ge2$ introduce
coordinates $s_i=t_1\cdots t_i$ on that hypersurface, $1\le i<n$.
The marked faces have equations $s_1=1$, $s_{n-1}=1/x$ and
$s_i=s_{i+1}$. After adjoining all pairwise diagonals and endpoint
faces, the alternating projector and restriction maps give the
symmetric power above \cite[Propositions 2.7, 2.8 and 2.11]{DF}.
These are geometric maps. We may use the same permutation projector
and K\"unneth maps in all three realizations. To check specialization
on the faces, each nonempty closed face with the hypersurface removed
is either affine space or affine space with a smooth split torus
deleted. Products
and the Gysin triangle give the comparison on the pieces, and we
then take the finite alternating complex. We use the construction
of Section~\ref{sec:input} on this face diagram to present the
relative group by cohomology of smooth varieties.

A path from $1/x$ to $1$ and a positive loop give the entry $\log x$
on $\mathcal K_x$. In the symmetric power take the monomial basis
$e_0^{n-j}e_1^{j-1}/(j-1)!$, $1\le j\le n$. Write
$\theta=\chi_2^{-1}$ for the inverse dyadic cyclotomic character and
$b_x(g)$ for the upper right arithmetic entry of the Kummer pair.
By the binomial formula the arithmetic matrix on the positive quotient is
$D_n(\theta(g))\exp(b_x(g)J_n)$. Indeed, if $\kappa_x$ denotes
the Kummer cocycle defined by compatible roots, the inverse transpose
on cohomology gives $b_x(g)=-\theta(g)\kappa_x(g)$.

To check agreement with \eqref{eq:lerch-cube}, let the geometric
isomorphism between the two presentations of the positive quotient
have rational upper triangular Betti matrix $P$ and de Rham matrix
$\Delta'$. The latter is diagonal in the split bases since it
preserves the weight and Hodge filtrations. Write
$C_+=D_n(T)\exp((\log x)J_n)$. From $PC_+=C_+\Delta'$ we get
\[
 P_{jj}=\Delta'_{jj},\qquad
 P_{j,j+1}=(\Delta'_{j+1,j+1}-\Delta'_{jj})\log x/T .
\]
Since $|x|<1$, the number $\log x/T$ is nonreal. Thus both matrices
are the same scalar. The extension on the first two columns is
$L_1(x)$, the Kummer pair for $-\log(1-x)$. It follows that on
$\ker\theta$ the first superdiagonal consists of the Kummer entries
of $A_x,B_x,\ldots,B_x$, and the entire positive quotient is given
by the exponential above at every height.

\begin{lemma}[Translations on a finite family]\label{lem:lerch-translation}
Take a finite direct sum of these cubes, the two-step extensions
of Section~\ref{sec:dirichlet}, logarithm pairs for any nonzero
algebraic numbers, a Tate line and the unit. In suitable upper
unitriangular bases every linear functional $\lambda$ on the finite
space of multiplicative classes gives a homogeneous operator
$D_\lambda$ of degree one. On $L_n(x)$ it is
\begin{equation}\label{eq:lerch-first}
          \lambda(A_x) E_{01}
          +\lambda(B_x)\sum_{i=1}^{n-1}E_{i,i+1}.
\end{equation}
It has the corresponding entry on each logarithm pair and is zero
on the two-step extensions of degree greater than one.
For $j\ge2$ the left-nested bracket of the operators associated
to $\lambda_1,\ldots,\lambda_j$ has matrix
\begin{equation}\label{eq:lerch-bracket}
 \big(\lambda_1(A_x)\lambda_2(B_x)-\lambda_2(A_x)\lambda_1(B_x)\big)
      \prod_{i=3}^j\lambda_i(B_x)\, E_{0j}
\end{equation}
on the whole of $L_n(x)$ for $n\ge j$. It vanishes on shorter
cubes and all two-step extensions. The exponentials of linear
combinations of these operators and their brackets preserve all
the polynomial relations under consideration on the period row.
Consequently, if a set of order-$j$ linear combinations has independent
symbols, we can prescribe arbitrary increments of these values while
fixing every lower order and every two-step period.
\end{lemma}

\begin{proof}
Denote the rational Betti row by $l$, the comparison by $C$
and the arithmetic matrices by $\rho$. Take the first row on each
summand, using separate copies if several rows are required. Clear
denominators in the coefficient field and homogenize by the unit.
Lemma~\ref{lem:finite-tensor} gives, after increasing $k_0$ if necessary,
\begin{equation}\label{eq:lerch-orbit}
          P(lC)=0\quad\Longrightarrow\quad
          P(l\rho(g)C)=0\qquad(g\in G_{k_0}).
\end{equation}
Indeed the column representing $P$ vanishes in the quotient of that
lemma. Its comparison belongs to the invariant subspace killed by
the row. We can take a common finite extension for any finite list
of relations. We make the polynomial calculations in a common
algebraically closed overfield of $\C$ and $\Q_2$, keeping all
coefficients of the de Rham columns fixed.

Choose $a\in G_{k_0}$ with $\theta(a)$ of infinite order. In each
summand the weights are distinct, so we can diagonalize $\rho(a)$
by an upper unitriangular change of basis $R$. Set
\[
  l'=lR,\qquad \rho'=R^{-1}\rho R,\qquad C'=R^{-1}C .
\]
The initial coordinate of the row is unchanged in each cube and $C'$
is upper triangular with the original diagonal. Let $I$ be the ideal
of the set of rows $\{l'\rho'(g):g\in G_{k_0}\}$. To a matrix $D$
associate the derivation on polynomials in the row coordinates given by
\[
  (\partial_D P)(f)=[z]P(f(1+zD)),\qquad
  \partial_D X_v=X_{Dv},\quad X_v(f)=fv ,
\]
where $[z]$ extracts the linear coefficient. Evaluation on the linear
coordinates gives $[\partial_D,\partial_E]=\partial_{DE-ED}$.
Thus the matrices whose derivations preserve $I$ form a vector
space closed under brackets.

For $u\in\ker\theta$ the matrix $\rho'(u)$ is unipotent. Both
$D=\log\rho'(u)$ and $\exp(zD)$ are given by finite polynomials.
For each nonnegative integer $m$, $\exp(mD)=\rho'(u^m)$. Hence
$P(f\exp(zD))$ vanishes identically for $P\in I$ and $f$ on the
orbit. Its linear term gives $\partial_DI\subset I$. Replace $u$
by $a^{-b}ua^b$ for $b\ge0$. The part of $D$ of degree $r$, from
a Tate column $j$ to a Tate column $j-r$, is multiplied by
$\theta(a)^{br}$. Interpolation shows that each homogeneous component
of $D$ separately preserves $I$ in the same sense. Conversely, for
a strictly upper triangular $D$ with $\partial_DI\subset I$ and any
$f$ in the zero set of $I$, the derivative of order $m$ at zero of
$P(f\exp(zD))$ is $(\partial_D^mP)(f)=0$. The polynomial is identically
zero. Thus these exponentials act on the zero set. We take them on
the direct sum, with no restriction on the nilpotence index of the
induced derivations on symmetric powers.

By \eqref{eq:ext-injection}, Kummer cocycles of finitely many
independent multiplicative classes remain independent on $\ker\theta$.
In fact a cocycle vanishing there factors through the abelian
cyclotomic quotient. Comparing its values at $ag$ and $ga$ shows
that it is a coboundary, since $a$ acts by a scalar different from
one. The same argument works in every positive degree. The Kummer
entries on $\ker\theta$ therefore span the dual of the finite space
of classes. Neither taking logarithms nor the unitriangular change
of basis changes the degree-one component, giving
\eqref{eq:lerch-first}.

The positive shifts commute, so the first bracket leaves only the
$(0,2)$ entry. The product of $E_{0r}$ on the right by a first
shift has at most the $(0,r+1)$ entry and the reverse product is
zero. This proves \eqref{eq:lerch-bracket} by induction. Products
of decomposable alternating forms and linear forms on the remaining
factors span the dual of the exterior tensor space in a finite test.
After applying a linear combination of the brackets, the coordinate
of the unit is still one. Hence the change in the value of column
$j$ is the corresponding scalar times $T^j$. All lower columns are
fixed. Higher columns may be adjusted later.
\end{proof}

In particular, if such a combination of brackets pairs to zero with
the symbol at a given argument, its entire matrix on that cube is
zero, however large its height. We will use the same passage to
homogeneous components and brackets in Section~\ref{sec:binary}.

\subsection{The kernel in weight one}\label{subsec:lerch-one}

Let $\Lambda_0\subset V$ be generated by the rational prime classes
and the vectors \eqref{eq:unit-vector}. For a cyclotomic field $K$
containing $i$, set
\[
 V_K=K^\times\otimes_\Z\A,\qquad
 U_K=\langle[\ell]:\ell\text{ prime}\rangle_{\A}
             +\mathcal O_K^\times\otimes_\Z\A .
\]
We have
\begin{equation}\label{eq:lerch-unitkernel}
 \Lambda_0\cap V_K=U_K
   =\ker\left(\Delta:V_K\longrightarrow
                       \bigoplus_{\ell,\,v\mid\ell}\A\right).
\end{equation}
Indeed, if the valuations of $y\in V_K$ agree over each $\ell$,
then $y-\sum_\ell w_\ell(y)[\ell]$ has zero valuation at every
finite place. The sum is finite. The kernel of the principal
fractional ideal map is the unit group and tensoring with $\A$
preserves exactness. The converse follows from the normalization
of the valuations. By Section~\ref{sec:dirichlet} the vectors
\eqref{eq:unit-vector} at the appropriate conductors span the unit
space of $K$. Conversely, every finite combination from $\Lambda_0$
has zero valuation differences in a sufficiently large cyclotomic
field. For an element of $V_K$ this remains true on restriction,
since the normalization is unchanged. In particular the kernel
does not depend on the choice of reference places.

\begin{proposition}\label{prop:lerch-weight-one}
For $v_1,\ldots,v_m\in V$, the transcendence degree of their
logarithmic values over $D_0$ is the rank of the vectors modulo
$\Lambda_0$. For the entries of order one in $J$ this rank is
\[
           |\{\nu\in J_*: k=1\}|+\rk_{\A} M_1 .
\]
\end{proposition}

\begin{proof}
The logarithmic values of $\Lambda_0$ lie in $D_0$ by
\eqref{eq:unit-vector}. For the lower bound keep an independent
selection modulo $\Lambda_0$. Only finitely many old generators
occur in any proposed relation. By Section~\ref{sec:dirichlet} the
higher $L$-values in it are polynomials in two-step periods and $T$,
and its old order-one entries are linear combinations of logarithm
periods and $T$. Express the new values as well by logarithm
columns on finitely many rational multiplicative classes.
Choose a linear functional on this finite space that kills all old
logarithmic vectors in the relation and has prescribed values on
the selected $v_i$. Exponentiating the degree-one operator of
Lemma~\ref{lem:lerch-translation} adds the prescribed values times
$T$ to the new entries and fixes the old generators. By
\eqref{eq:lerch-orbit}, the cleared polynomial vanishes at every
tuple of the new coordinates. Its original denominator is nonzero,
which proves independence.

For $e=1$, the image of $U_\nu=-p^aC_\nu$ in the quotient of
\eqref{eq:lerch-unitkernel} is represented by $M_1e_\nu$. For
$e>1$ the $U_\nu$ of order one are already independent modulo
$V_{\rm ab}=(\Q^{\rm ab})^\times\otimes_\Z\A$ by
Proposition~\ref{prop:radical-rank} of Appendix~\ref{app:radical}.
Both the endpoint vectors and $\Lambda_0$ lie in $V_{\rm ab}$.
\end{proof}

In particular each vector in $\ker M_1$ gives an actual linear
combination of values in $D_0$. Each order-one series contributes
only the single direction given by $U_\nu$. Its constituent
logarithms need not be separately available.

\subsection{The symmetric square in weight two}\label{subsec:lerch-two}

The brackets give a lower bound. For the matching upper bound we
determine where the values of the relations in the exterior square lie.

\begin{lemma}\label{lem:lerch-weight-two}
Fix a cyclotomic field $K$ containing the fourth roots of unity.
Let $x_i\in K$ satisfy $0<|x_i|<1$ and $B_{x_i}\in U_K$. For $w_i\in\A$ one has
\begin{equation}\label{eq:lerch-wedgekernel}
   \sum_i w_i A_{x_i}\wedge B_{x_i}=0
      \quad\Longrightarrow\quad
   \sum_i w_i\Li_2(x_i)\in D_0 .
\end{equation}
In particular, every combination from $\ker M_2$ has value in $D_0$.
\end{lemma}

\begin{proof}
We may take $K=\Q(\mu_m)$ with $4\mid m$. First compute the rational
kernel for the full list of individual arguments. Write
$A_i=A_{x_i},B_i=B_{x_i}$, and take a finite rational subspace
$H\subset K^\times\otimes_\Z\Q$ containing all these classes.
Choose actual logarithms on a basis and extend linearly to a lift
$\ell:H\to\C$. Then
\[
 a_i=\frac{\Li_1(x_i)-\ell(A_i)}{T}\in\Q,\qquad
 b_i=\frac{\log x_i-\ell(B_i)}{T}\in\Q .
\]
In the three by three matrix of \eqref{eq:lerch-cube}, subtract
$b_i$ times row $2$ from row $1$, then $a_i$ times the new row $1$
from row $0$. These rational changes of Betti basis give
\[
 \begin{pmatrix}
 1&\ell(A_i)&q_i\\
 0&T&T\ell(B_i)\\
 0&0&T^2
 \end{pmatrix},\qquad q_i=\Li_2(x_i)-a_iT\ell(B_i).
\]
The order of the two operations accounts for the branch correction.

In the rational mixed Tate category over $K$, identify the units in
the Kummer pairs of a basis by pushout along addition. This gives
\[
 0\longrightarrow\mathbf1\longrightarrow L_H
         \longrightarrow H(-1)\longrightarrow0,
 \qquad H(-1)=H\otimes\Q(-1).
\]
Map the first two columns of the $i$th cube into $L_H$ by the
identity on the unit and by $A_i$ on the quotient. Indeed the
pullback along $A_i$ is that Kummer pair with the indicated marking.
Push the three-column extension out by this map to obtain an
extension of $\Q(-2)$ by $L_H$. Modulo the unit its class is
$A_i\otimes B_i$, since the positive quotient has Kummer class $B_i$.

For rational $w$ in the kernel the tensor
$S=\sum_i w_i A_i\otimes B_i$ is symmetric. Form the Baer sum of
the pushed-out extensions with coefficients $w_i$ and compare it
with the pullback of
\[
 0\longrightarrow L_H\longrightarrow\Sym^2 L_H
     \longrightarrow(\Sym^2 H)(-2)\longrightarrow0
\]
along $\frac12\sum_i w_i A_iB_i\in\Sym^2H$. The inclusion is
multiplication by the unit. Modulo the bottom unit the product
$AB$ gives $A\otimes B+B\otimes A$, so the classes agree.
Their middle entries in the given markings also agree, since
\[
 \sum_i w_i A_i\ell(B_i)=
      \tfrac12\sum_i w_i\big(A_i\ell(B_i)+B_i\ell(A_i)\big).
\]
By the exact sequence for extensions their difference comes from
an extension of $\Q(-2)$ by $\mathbf1$. The splitting modulo the
unit is unique since $\Hom(\Q(-2),H(-1))=0$. Thus the upper
right period of this extension is
\begin{equation}\label{eq:lerch-symmetric-square}
       \sum_i w_i\big(q_i-\tfrac12\ell(A_i)\ell(B_i)\big)
                                \pmod{\Q T^2}.
\end{equation}
The filtration determines the de Rham lift and changing the Betti
lift accounts for the indicated rational multiple.

The mixed Tate extension calculation \cite[\S\S1.1, 1.6]{DG}
and Borel's rank theorem \cite[IV, Theorem 1.18]{Weibel} give
\[
 \dim_\Q\operatorname{Ext}^1_{\mathrm{MT}(K)}(\Q(-2),\mathbf1)
       =\dim_\Q(K_3(K)\otimes_\Z\Q)=\varphi(m)/2 .
\]
By Proposition~\ref{prop:cyclotomic-rank} one primitive $m$th root
from each conjugate pair already gives this many independent classes.
Their periods lie in $D_0$ by \eqref{eq:cyclotomic-fourier} and
the Bernoulli formula for the opposite parity. The same holds for
\eqref{eq:lerch-symmetric-square}.

Finally $B_i\in U_K$ and symmetry give
\[
 S\in(V_K\otimes U_K)\cap(U_K\otimes V_K)=U_K\otimes U_K .
\]
Inside $(H\otimes_\Q\A)^{\otimes 2}$ this says that both factors may
be taken in $(H\otimes_\Q\A)\cap U_K$. Thus the product of logarithms
obtained by applying $\ell\otimes\ell$ and multiplying, as well as
every $a_iT\ell(B_i)$, lies in $D_0$. This proves
\eqref{eq:lerch-wedgekernel} for the rational kernel. The exterior
map on the full list of points is rational, so its kernel commutes
with extension of scalars. We may now insert the Fourier coefficients
in \eqref{eq:root-filter} without treating their linear combinations
as rational subobjects. For $J_2$ every $B_i$ is $-[p]/2$, and
\eqref{eq:lerch-symbol} gives the last assertion.
\end{proof}

The hypothesis on $B_i$ was used to remove the symmetric square
term. For general arguments the vanishing of the exterior class
alone does not dispose of the product of logarithms in
\eqref{eq:lerch-symmetric-square}.

\subsection{The two signs at the endpoints}\label{subsec:lerch-endpoints}

\begin{lemma}\label{lem:lerch-endpoint}
For fixed $p$ the vectors $Z_\nu$ at both endpoints, indexed by
$(h,\psi)$, are independent in $V/\A[p]$ after removing the single
zero vector at $(p,h,\psi)=(2,2,\mathbf1)$.
\end{lemma}

\begin{proof}
In a finite relation write the coefficient of $[\sqrt p-\eta]$ as
\[
 w_\eta=\eta^{-1}A_m(\lambda)+\eta^{-2}B'_m(\lambda),
       \qquad \lambda=\eta^2,\qquad m=\operatorname{ord}(\lambda).
\]
Here $A_m,B'_m$ are combinations of the additive Fourier coefficients
of primitive characters of exact conductor $m$. Suppose some order
$m>1$ occurs and choose one maximal under divisibility. We use
the splitting criterion of Section~\ref{subsec:radical-places}
and the estimates of Sections~\ref{subsec:radical-small}
and~\ref{subsec:radical-large}. They show that the integer $B_m$ in
\eqref{eq:radical-factor} always exceeds $m$, independently of $e$.

In the nonsplit case take any $\ell\mid B_m$. In the split case
of odd order use the norm for the chosen sign to select $\ell$.
In both cases $\operatorname{ord}_\ell(p)=m$. At a given primitive
phase $\lambda$, take a place reducing $\lambda$ to $p$ and
$\eta/\sqrt p$ to $1$. In the nonsplit case one can use the two
extensions of the place in turn. In the split case of odd order
each sign has its own choice of prime from the norm. Any other
phase contributing a positive valuation would have order $m\ell^j$,
$j>0$, contrary to maximality, and $[p]$ has valuation zero there.
Hence $w_\eta=0$ for each tested sign.

When $p=2$ and $m=4b$ with $b$ odd, at least one sign can be
tested for each $\lambda$. Primitivity gives
$A_m(-\lambda)=-A_m(\lambda)$ and $B'_m(-\lambda)=-B'_m(\lambda)$.
For tested square roots $\eta,\eta'$ at $\lambda,-\lambda$ we get
\[
      \eta A_m(\lambda)+B'_m(\lambda)
       =\eta' A_m(\lambda)+B'_m(\lambda)=0 .
\]
As $\eta^2\ne(\eta')^2$, both coefficients vanish. In the other
cases the two signs above the same phase give this conclusion.
Fourier inversion and character orthogonality now remove the entire
maximal conductor. Continue until no $m>1$ remains.

At conductor one we obtain the difference and the sum of
$[\sqrt p-1]$ and $[\sqrt p+1]$. The difference changes sign under
quadratic conjugation and is nonzero because the ratio has absolute
value different from one. The sum $[p-1]$ is invariant and is
independent of $[p]$ for $p>2$. It vanishes for $p=2$.
\end{proof}

\begin{proposition}\label{prop:lerch-symbols}
Fix $k\ge2$. For $k=2$ the rank of the columns in
\eqref{eq:lerch-symbol} is the number of indices at this order
with $e>1$ plus $\rk_{\A}M_2$. For $k\ge3$ the columns are
independent after removing $(2,k,1,\mathbf1)$.
\end{proposition}

\begin{proof}
In the exterior factor pass from $V_{\rm ab}\wedge V$ to the
quotient by $\bigwedge^2 V_{\rm ab}$. This maps
$[p]\wedge C_\nu$ to $[p]\otimes\overline C_\nu$ in
$V_{\rm ab}\otimes(V/V_{\rm ab})$. All endpoints disappear.
The remaining columns are independent by the joint assertion of
Proposition~\ref{prop:radical-rank}, since the other factors are
nonzero. In order two the endpoint columns are precisely $M_2$.
For $k\ge3$ evaluate the last tensor factor at a normalized
valuation over $p$. Only that prime survives. Now the kernel of
$Z\mapsto[p]\wedge Z$ is $\A[p]$, so
Lemma~\ref{lem:lerch-endpoint} applies.
\end{proof}

The endpoint ranks in order two need not add across primes.
For instance, let $\chi_{-4}$ be the nontrivial character modulo four.
Selecting the odd terms and using
$\Li_2(-x/(1-x))=-\Li_2(x)-\frac12\log^2(1-x)$ at $x=1/5$ gives
\[
 F_{2,2,1,\chi_{-4}}=-\tfrac12\Li_2(-1/4)
          =\tfrac1{10}F_{5,2,1,\mathbf1}+\tfrac14\log^2(4/5).
\]

\subsection{The cubic direction at one half}\label{subsec:lerch-half}

For the omitted family we use $F_{2,k,1,\mathbf1}=2\Li_k(1/2)$
directly. Here $A_{1/2}=[2]$ and $B_{1/2}=-[2]$, so every
bracket in \eqref{eq:lerch-bracket} is zero. Put $L=\log 2$ and
$z=\zeta(3)$. We have
\begin{equation}\label{eq:lerch-half}
  \Li_2(1/2)=\frac{\pi^2}{12}-\frac{L^2}2,\qquad
  \Li_3(1/2)=\frac78 z-\frac{\pi^2 L}{12}+\frac{L^3}6 .
\end{equation}
To determine the coefficient in the second identity, let
$0<x\le1/2$, $a'=\log x$, $b'=\log(1-x)$ and $y=-x/(1-x)$.
Differentiating with $\ddt\Li_j(x)=\Li_{j-1}(x)\ddt\log x$ and
taking the limit at zero gives
\[
  \Li_2(x)+\Li_2(1-x)=\zeta(2)-a'b',\qquad
  \Li_2(y)=-\Li_2(x)-(b')^2/2 .
\]
Using these two identities in the derivative and evaluating the
constant at zero gives
\[
 \Li_3(x)+\Li_3(1-x)+\Li_3(y)
      =z+\zeta(2)b'-a'(b')^2/2+(b')^3/6 .
\]
At $x=1/2$, separation of odd and even terms yields
$\Li_3(-1)=-3z/4$, proving \eqref{eq:lerch-half}. Thus $\nu_0$
adds no transcendence degree.

\begin{lemma}\label{lem:lerch-half}
For $k\ge4$ we can prescribe the increment of $\Li_k(1/2)$
independently of those of all the other order-$k$ values of
Proposition~\ref{prop:lerch-symbols}, fixing every logarithm,
every two-step period and all lower orders in the finite test.
\end{lemma}

\begin{proof}
Include $z$ as the upper right entry of a two-step extension.
Use the extension of Lemma~\ref{lem:cyclotomic-cube} at $-1$
multiplied by $-4/3$. It is nonsplit since $z/T^3$ has nonzero
imaginary part. Include $L$ and $T$ as separate coordinates as well.
In addition to the proposed relation apply
Lemma~\ref{lem:finite-tensor} to the second identity in
\eqref{eq:lerch-half}, taking a common finite extension. Since
$\pi^2=-T^2/4$, this is a polynomial identity with rational
coefficients on all the rows of \eqref{eq:lerch-orbit}.

In the diagonalizing bases of Lemma~\ref{lem:lerch-translation},
take the degree-three component of $\log\rho'(u)$ for
$u\in\ker\theta$. It is zero on the positive quotient of every
cube. Indeed, on that quotient first diagonalize the action of $a$
on $\mathcal K_x$, then take the symmetric power in the divided
basis and apply the Tate twist. This gives an upper unitriangular
diagonalizing change of basis. Distinct eigenvalues make it unique.
Thus the logarithm of the action of $\ker\theta$ on the positive
quotient still has only its degree-one part. The degree-three
component on the whole cube can therefore have only an $E_{03}$
term.

By \eqref{eq:ext-injection} and the argument on $\ker\theta$ in
Lemma~\ref{lem:lerch-translation}, the additive entry on the
$z$-extension does not vanish identically on this kernel. Choose
$u$ with nonzero entry there and rescale its degree-three component
to a matrix $D$ with entry one on the $z$-extension. Suppose that
on the cube at $1/2$ it is $cE_{03}$. Under $\exp(vD)$ the
increments of $z$ and $\Li_3(1/2)$ are $vT^3$ and $cvT^3$,
respectively, and $L,T$ remain fixed. This exponential preserves
the zero set of the orbit ideal. Substitution in
\eqref{eq:lerch-half} gives $c=7/8$. The passage of the numerical
identity to the same orbit is essential here.

Take $\lambda([2])=1$ in \eqref{eq:lerch-first} and bracket $D$
on the right with $D_\lambda$ successively $k-3$ times. At $1/2$
the result is precisely
\begin{equation}\label{eq:lerch-half-bracket}
                  \frac78(-1)^{k-3}E_{0k}.
\end{equation}
The first bracket kills all the two-step extensions. On each other
cube the only possible entry is again in position $(0,k)$. By
Proposition~\ref{prop:lerch-symbols} and \eqref{eq:lerch-bracket}
we may correct the increments of the other selected order-$k$
values arbitrarily. All these corrections vanish at $1/2$.
\end{proof}

This argument uses the independence of the remaining symbols in
the joint selection at order $k$. It gives no assertion that
\eqref{eq:lerch-half-bracket} fixes arbitrary additional higher
polylogarithms.

\subsection{Combining the orders and retaining the logarithms}
\label{subsec:lerch-combination}

\begin{proposition}\label{prop:lerch-relative}
Choose any column basis of $M_2$ among the indices in $J_2$. The
corresponding values and every value in $J_*$ of order $k\ge2$
are jointly algebraically independent over $D_{\log}$. Put
\[
 \Lambda=\Lambda_0+
     \big\langle U_\nu:\nu\text{ runs over all indices of order one}
           \big\rangle_\A .
\]
For any $v_1,\ldots,v_r\in V$,
\begin{equation}\label{eq:logquot}
 \trdeg_{D_1}D_1\big(\mathcal L(v_i):1\le i\le r\big)
     =\dim_\A\langle v_i\bmod\Lambda:1\le i\le r\rangle .
\end{equation}
\end{proposition}

\begin{proof}
Suppose first we have a polynomial relation over $D_{\log}$. Its
coefficients involve only finitely many logarithms of algebraic
numbers, $T$ and two-step periods from Section~\ref{sec:dirichlet}.
Clear a common denominator nonzero at their actual values, put
the coefficients and variables on one direct sum, and apply
\eqref{eq:lerch-orbit} to the entire relation. In order two we may
prescribe all the selected values by Proposition~\ref{prop:lerch-symbols}
and Lemma~\ref{lem:lerch-translation}. In order three do the same
with the columns other than $\nu_0$. From order four on, use
Lemma~\ref{lem:lerch-half} if the value at $1/2$ is present and
\eqref{eq:lerch-bracket} alone otherwise. Each step fixes all earlier
orders, the coefficients and the denominator. Each successive row
still annihilates the same orbit ideal. The cleared polynomial thus
vanishes at every tuple, so its original coefficients are zero.
This proves the first assertion.

Returning to $D_0$, first take every order-one entry from $J_*$
and any column basis of $M_1$. Proposition~\ref{prop:lerch-weight-one}
gives independent logarithmic values, all in $D_{\log}$. We may
therefore adjoin all the higher-order values just proved independent.
By Proposition~\ref{prop:lerch-weight-one} and
Lemma~\ref{lem:lerch-weight-two}, the remaining entries in orders
one and two are algebraic linear combinations of the corresponding
selected values plus elements of $D_0$. The entry at $\nu_0$
already lies in $D_0$ by \eqref{eq:lerch-half}. Consequently
\[
 \trdeg_{D_0}D_0(F_\nu:\nu\in J)
          =|J_*|+\rk_{\A}M_1+\rk_{\A}M_2 .
\]
This proves \eqref{eq:lerch-rank} and the assertion about column
bases in Theorem~\ref{thm:main}.

Finally, the logarithmic value of a vector in $\Lambda$ belongs to
$D_1$ by \eqref{eq:root-filter} and \eqref{eq:unit-vector}.
Conversely, take vectors independent modulo $\Lambda$. A relation
between their logarithmic values over $D_1$ involves only finitely
many $F_\nu$. Make the two column selections for this finite set.
Proposition~\ref{prop:lerch-weight-one} proves independence over
$D_0$ of the new logarithms together with all selected order-one
values. The selected higher-order values remain independent over
$D_{\log}$, which contains all these logarithms. Hence there is
no such relation. This proves \eqref{eq:logquot}.
\end{proof}

In \eqref{eq:logquot} the endpoints in order one contribute just
the new linear directions detected by $M_1$. Adjoining every
individual logarithm appearing in \eqref{eq:root-filter} could
change this quotient. On the other hand, \eqref{eq:root-filter}
expresses each interior generator of $D_1$ in terms of depth-one
path integrals. Section~\ref{sec:binary} treats the double sums over
a larger field containing all these integrals and all logarithms
of nonzero algebraic numbers.

%% file: depth.tex
\section{Iterated integrals beyond the sorted words}\label{sec:binary}

The simplest new double sum at $p=3$ is $B_{3,3,2}$. Its word, in
traversal order, is $FZFZZ$. We will see why the middle $ZF$ matters
even when all classical polylogarithms are available as coefficients.

\subsection{The coefficient field}

On $\mathbb P^1\setminus\{0,1,\infty\}$ take
\[
       F=\frac{\dd t}{1-t}< Z=\frac{\dd t}t .
\]
The inequality orders the letters. Write $I_x(w)$ for the iterated
integral of a word $w$ from the unit tangent at zero to $x$. The first
letter is integrated first. Put $\tau=2\pi i$. Write $\mathcal N$ for
the field over $\overline{\Q}$ generated by $\tau$ and
\[
      I_y(F^a Z^b),\qquad a,b\ge0,
\]
on all paths to algebraic points, including regularized paths to
algebraic nonzero tangent vectors at the punctures. Call these words
\emph{sorted}. In particular $\mathcal N$ contains all logarithms of
nonzero algebraic numbers, the Nielsen generalized polylogarithms at
algebraic arguments and all the entries of \eqref{eq:Dirichlet} and
\eqref{eq:damped}, by finite Fourier expansion and the root filters
above. Enlarge it to $\mathcal B$ by the coefficients of the path
series $\Phi$ from the unit tangent at $0$ to the inward unit
tangent at $1$ along the real segment. These are the regularized
multiple zeta coefficients \cite[Lemma~2.2]{BrownMZ}.

A Lyndon word is a nonempty word strictly smaller in lexicographic
order than every nonempty proper suffix. Put
$V_{\rm m}=\overline{\Q}^{\times}\otimes_{\Z}\Q$.
All multiplicative classes in this space are written additively.

\begin{theorem}\label{thm:binary}
Under the hypotheses of Sections~\ref{sec:input} and~\ref{sec:dirichlet}
and the compatibility and admissibility of the marked path presentations
in Section~\ref{sec:word-columns}, suppose the columns
\begin{equation}\label{eq:binarywedge}
                 [1-x]\wedge[x],\quad x\in T,
         \qquad T\subset\overline{\Q}\setminus\{0,1\},
\end{equation}
are linearly independent in $\bigwedge^2 V_{\rm m}$.
For each $x\in T$ retain $I_x(w)$ for every Lyndon word $w$ containing
the consecutive letters $ZF$. These entries are jointly algebraically
independent over $\mathcal B$. One may choose a branch separately for
each retained entry.

For finite $T$ and lengths up to $N$, these entries generate over
$\mathcal B$ the field of all the path values at the indicated points
and lengths. Its transcendence degree is
\begin{equation}\label{eq:binarynumber}
 |T|\sum_{n=2}^{N}\left(\frac1n\sum_{d\mid n}\mu(d)2^{n/d}-(n-1)\right).
\end{equation}
\end{theorem}

Liang's one-pole field \cite[Notation~4.5]{Liang} contains all these
entries. To pass to his convention reverse our words and write
$F$ as $-\dd t/(t-1)$. His Theorem~5.2 uses two distinct nonzero
poles and includes the one-pole field among the coefficients.
His one-pole specialization at $i$ in Theorem~6.6 has $[i]=0$.
Here we work within the one-pole field. We use the related idea of
marked brackets, with a different condition on the words that
must remain fixed.

\subsection{Word columns and first increments}\label{sec:word-columns}

Work with any finite set of the indicated points and any finite
polynomial relation. Include all paths needed for its coefficients and
the path $\Phi$, each to a sufficient finite length. Choose a common number field containing $i$, all algebraic endpoints,
auxiliary points and tangent vectors. Initially fix one
path to each target. We use the finite path torsors and the marked
realizations of \cite[\S\S3--5]{DG}. We require the compatibility
on pullbacks and the admissibility of the marked systems specified
in Section~\ref{sec:input}.

For the finite presentation we use \cite[Appendix~A.1--A.3]{Liang}.
For distinct ordinary endpoints the length-$j$ truncation is obtained
from the relative cohomology in degree $j$ of the $j$-fold product
of the punctured line. The faces identify consecutive coordinates,
including the two fixed endpoints. The construction of
Section~\ref{sec:presentation} gives the smooth presentation in
\cite[(A.1)]{Liang}. Composition through an auxiliary ordinary point
and inversion reduce loops and pairs of tangents to paths with at
most one tangential end. 
Fix an auxiliary point $b$ and a tangent $v$ at a finite puncture $a$,
using inversion first for the puncture at infinity. Write $R$ for
the residue generator and $p$ for the path from $b$ to this tangent.
In the completed path coordinates write $\log p=\sum_{s\ge1}\ell_s$
by homogeneous length. In traversal order the term of length $s+1$
in $pRp^{-1}$ is $[\ell_s,R]$ plus a Lie polynomial in
$R,\ell_1,\ldots,\ell_{s-1}$. The centralizer of $R$ in the free Lie
algebra is the line it spans \cite[Lemmas~4.6 and~4.7]{DG}.
The Kummer path on $\mathbb G_m$ from $b-a$ to $v$ supplies this
remaining direction in degree one. Thus the transported inertia
through length $j+1$ recovers $\ell_1,\ldots,\ell_j$ recursively.

More precisely, let $I$ be the augmentation ideal of the coordinate
algebra of loops at $b$, and let $D$ be the part of $(I/I^2)(1)$
of weight at most $2j$. Each nonconstant factor in the conjugation
and Kummer coordinates has weight at least two. Hence it suffices
to take symmetric powers of $D$ through degree $j$, multiply by the
truncated Kummer path functions and retain total weight at most $2j$.
The recursion on the de Rham image proves surjectivity of the resulting
multiplication map \cite[Appendix~A.3]{Liang}. For this finite
subquotient we assume the compatibility of the markings and the
three realizations, and admissibility for the fixed line test,
as in Section~\ref{sec:input}.

Use logarithms of based loops about $0,1$ as coordinates, changing
the sign at $1$ to agree with $F$. Identify a path torsor with the
loops acting at its starting point. Each loop logarithm maps to a
conjugate of its own scaled generator, by local monodromy and change
of access path. There is a final path factor on the right. Thus the
image of a word is supported on words containing it as a subsequence.
The same description holds for comparison, using the dual generators
of the two logarithmic forms. The inverse transformations satisfy
the same incidence constraint by triangular inversion.

On the cyclotomic kernel the loop at zero is fixed. For the other
loop the conjugator comes from the path between the two unit
tangents. Its two weight-one Kummer classes vanish. Conjugating a
generator by a series with constant term $1$ and zero degree-one part
changes its length by at least two. Thus on the path block at $x$
the first increment is right multiplication by
\begin{equation}\label{eq:firstword}
       \lambda(A_x) F+\lambda(B_x)Z,\qquad
       A_x=-[1-x],\quad B_x=[x].
\end{equation}
Indeed the forms are the logarithmic differentials of $1/(1-t)$
and $t$. The same formula uses leading endpoint ratios for tangents.
For instance, near infinity write $s=1/t=c\epsilon+O(\epsilon^2)$.
Then $F=\dd s/s-\dd s/(s-1)$ and $Z=-\dd s/s$, giving the opposite
classes $[c],-[c]$.

In applying the first-increment calculation of
Lemma~\ref{lem:lerch-translation}, diagonalize the weight element by taking
the row at a word $w$ times the spectral projector for length $|w|$.
The eigenvalues at distinct lengths are distinct. The product of
their distinct linear factors kills the action by successive steps
of the filtration, so the projectors are polynomials in that action.
These rows give a unitriangular matrix and preserve subsequences in
both directions. In the transformed comparison the column of $w$
is therefore its word column times a nonzero scalar plus shorter
columns at the same point. The column of a sorted word uses only
sorted words. Restriction to these columns on the coefficient paths
is allowed after transporting the polynomial to the orbit. It places
no additional demand on geometric subquotients.

\subsection{A bracket supported at one endpoint}

Regard the letters also as shifts on columns. Their ordered product
removes a matching terminal word, with the rightmost letter removed
first. This convention fixes the bracket sign. At a target $x$ the
commutator of two first increments is
\[
  (\lambda(A_x)\lambda'(B_x)-\lambda'(A_x)\lambda(B_x))[F,Z].
\]
Products of pairs of linear functionals, antisymmetrized, span the
alternating tests on the finite Kummer space. By \eqref{eq:binarywedge},
a linear combination of these commutators restricts to $[F,Z]$ at
one chosen $x$ and to zero at the other targets. Call it $D_x$.
Further first increments $X,Y$ can be chosen to give $F,Z$
respectively at $x$, since the two classes there are independent.
All these operators preserve the ideal of the orbit by
Lemma~\ref{lem:lerch-translation}.

In the standard Lyndon bracketing of a retained $w$, replace every
pair of sibling leaves by $D_x$ and the remaining leaves by $X,Y$
according to their letters. Each sibling pair is $FZ$ since it is a
two-letter Lyndon word. The result equals the standard bracket at
$x$ and vanishes on each other target and on $\Phi$. We claim that
it also kills every sorted column at every coefficient point.

On the space of sorted columns write $A$ for the endomorphism
algebra. Here $ZF=0$. Hence
\[
                 (FAZ)(FAZ)=0 .
\]
The space $FAZ$ is stable under left and right multiplication by
$F$ and $Z$. Each sibling bracket acts by a multiple of $FZ$ on
this space of columns, so every nontrivial subtree takes values
in $FAZ$. At a node with two nontrivial children their bracket
vanishes. Such a node exists. Otherwise, removing the singleton child
at each cut peels off only an initial $F$ or a final $Z$, as each
nontrivial Lyndon word starts and ends with those letters. Neither
removal can destroy an inversion. One would end at the sorted word
$FZ$ still carrying an inversion. This proves the claim in arbitrary
coefficient weight.

\begin{proof}[Proof of Theorem~\ref{thm:binary}]
For the standard factorization $w=uv$ one has $uv<vu$. Induction
therefore gives the triangular expansion
\[
                 [w]=w+\sum_{\substack{w'>w\\ |w'|=|w|}}c_{w'}w' .
\]
See also \cite[pp.~580, 589]{MR}. Use increasing length, and within
one length increasing lexicographic order. For a selected word the
operator just constructed kills every earlier column. On the current
column it gives the unit column times the nonzero diagonal of the
comparison. All jumps kill each block's unit column, whose reading
is $1$.

On a truncation at $N$, the $(N+1)$-st power of a positive jump
is zero. Apply the polynomial exponential of
Lemma~\ref{lem:lerch-translation} at each step. Its action on the current
reading is linear in the parameter, with nonzero slope. It leaves
earlier readings and the coefficient columns fixed. Thus every tuple
of target readings is attained on the zero set of the orbit ideal.
A cleared relation would vanish on all tuples, and all its numerical
coefficients would have to vanish.

For the upper bound, the shuffle theorem \cite[\S4]{MR} expresses
each word as a polynomial in Lyndon words of no greater total length.
There are $n-1$ sorted Lyndon words of length $n\ge2$, exactly
$F^jZ^{n-j}$ with $1\le j<n$. Each primitive binary necklace of
length $n$ contains one Lyndon word, its least rotation. Counting
primitive words by M\"obius inversion gives \eqref{eq:binarynumber}.

Finally the two positive generators of the based fundamental group
have series $\exp(\tau Z)$ and $\Phi\exp(-\tau F)\Phi^{-1}$. Their
coefficients and those of their inverses lie in $\mathcal B$. Prefixing
any loop $\ell$ to a path $\gamma$ changes its reading at $w$ by
\[
          \sum_{uv=w,\ u\ne\varnothing} I_\ell(u)I_\gamma(v).
\]
This uses only shorter suffixes. Induction on length together with
the shuffle formula gives the same field for any separate choices of
the retained branches. At each finite cutoff the number of chosen
generators equals its transcendence degree. This proves independence
for those choices too.
\end{proof}

\begin{corollary}\label{cor:double}
Under the same hypotheses as in Theorem~\ref{thm:binary} the whole
family of double sums in Section~\ref{sec:families} is algebraically independent over $\mathcal B$.
\end{corollary}
\begin{proof}
For each odd prime $q$ take $x=1/q$. Its column is
\[
 [1-1/q]\wedge[1/q]=-[q-1]\wedge[q].
\]
Index the rows by odd primes $p$ and apply $v_2\wedge v_p$,
extending the normalized valuations to the algebraic closure.
Since $v_2(q)=0$, the $(p,q)$ entry is $-v_2(q-1)v_p(q)$.
The matrix is diagonal with nonzero entries $-v_2(p-1)$.
Along the real segment, expansion
of $1/(1-t)$ and successive integrations give
\[
          I_{1/p}(FZ^{b-1}FZ^{a-1})
             =\sum_{m>n>0}\frac{p^{-m}}{m^a n^b}.
\]
Indeed the first block gives $\operatorname{Li}_b(t)$, the next
$F$ gives the coefficient $\sum_{n<m}n^{-b}/m$ at $t^m$ and the
remaining integrations divide it by $m^{a-1}$. The two-block word is
Lyndon for $a>b$ by comparison at the second $F$, and is inverted
for $b\ge2$. Apply Theorem~\ref{thm:binary}. At $p=2$ the column is
zero, so this argument gives no conclusion.
\end{proof}

%% file: gamma.tex
\section{Gamma values at rational arguments and complete Fermat periods}\label{sec:cm}

\subsection{The coefficient field and the relative rank}
We prove \eqref{eq:main-gamma} in a form allowing additional logarithms.
Long and Le Blanc \cite[Proposition~9.1 and (9.1)]{LongGamma} treat
Laurent monomials in rational Gamma values, closing the real arc on a
Fermat curve and taking products of beta integrals. Wang
\cite[Theorems~1.1--1.2, Corollary~2.3 and Propositions~4.1--4.2]{WangGamma}
uses a higher-dimensional Fermat hypersurface and computes valuations
at a split prime. Both calculations of the numerical lower bound use
the period orbit theorem of \cite[Theorem~7.3]{Mon}. Goel
\cite[Example~5.3]{GoelPeriods} adjoins rational Gamma values to mixed
Tate periods via linear disjointness of abelian and mixed Tate period
fields. Li Xiang \cite[Theorem~1.2]{LiGamma} intersects pure geometric
and $1$-motive period fields to obtain an equivalent matrix criterion
over a subfield of $D_0$. We shall keep the
values from Sections~\ref{sec:dirichlet}--\ref{sec:binary} in the
coefficient field. A common shift of all the exponents in a finite
relation will allow us to apply the fixed line test \eqref{eq:fixed}
to a rational direct summand.

Put
\[
 D_2^+=D_2(\log\alpha:\alpha\in\A^\times),\qquad
 D_3^+=\overline{D_2^+(\Gamma(x):x\in\Q\setminus\Z_{\le0})}^{\,\C},
\]
where the bar denotes algebraic closure in $\C$. All branches of the
logarithms are allowed since $2\pi i\in D_2$. In this section $T$ may
be either $D_2$ or $D_2^+$.

\begin{theorem}\label{thm:gamma-rank}
Under the compatibility and fixed line hypotheses of
Theorem~\ref{thm:main}, take finitely many Laurent monomials
$M'_1,\ldots,M'_k$ in Gamma values at rational arguments away from the
poles. With the columns $h(M'_i)$ of \eqref{eq:gamma-weights}
computed at any common denominator $N\ge3$, one has
\begin{equation}\label{eq:gamma-rank}
 \trdeg_T T(M'_1,\ldots,M'_k)
       =\rk_\Q\bigl(h(M'_1),\ldots,h(M'_k)\bigr).
\end{equation}
The monomials indexed by any column basis form a transcendence basis.
For the full list $\Gamma(c/N)$, $1\le c<N$, the rank is $\varphi(N)/2$.
\end{theorem}

We specify the property of $T$ that will be used. Given finitely many
$a_i\in T$, take a common nonzero denominator $b$ so that each $ba_i$
is a polynomial in finitely many of the preceding period entries.
For the additional logarithms take a path from $1$ to $\alpha$ on
$\mathbb G_m$. A change of branch adds a loop, and for $\alpha=1$
a loop suffices. Include a column with value one and homogenize all
the polynomials to the same degree. Lemma~\ref{lem:finite-tensor},
applied to the single tensor construction containing all these paths
and columns, gives
\begin{equation}\label{eq:gamma-old-row}
       ba_i=e c_W^{-1}z_i,\qquad z_i\in W_{\deR}(\A).
\end{equation}
Here $e$ is a rational Betti row whose arithmetic translates span
the dual over $\Q_2$ after every finite extension of the field of
definition. We call such a row \emph{cyclic}. The dyadic realization
of $W$ has a flag with integral Tate powers on the diagonal.
The proof of Lemma~\ref{lem:finite-tensor} uses the injection
proved in \eqref{eq:ext-injection} to establish cyclicity on the
quotient by the subobjects annihilated by the row. In particular the construction allows
relations among the preceding entries. The flag alone would give
no assertion of cyclicity.

\subsection{Odd distributions and the upper bound}
Put $U_N=(\Z/N\Z)^\times$. Write $[a]_N$ for the least nonnegative
residue, and set $s_N(0)=0$ and $s_N(a)=N-2[a]_N$ for $a\ne0$ in
$\Z/N\Z$. The matrix with rows indexed by $u\in U_N$ and columns
indexed by $1\le a<N$ has entries $H_a(u)=s_N(ua)$.

\begin{lemma}\label{lem:odd-distribution}
For $N\ge3$, upon adjoining the zero entry at $a=0$, the rows span the space
of odd complex-valued functions on $\Z/N\Z$ satisfying
\begin{equation}\label{eq:gamma-distribution}
       \sum_{j=0}^{k-1} f(a+jm)=f(ka),\qquad mk=N,\quad m,k>0 .
\end{equation}
This space has dimension $\varphi(N)/2$.
\end{lemma}

\begin{proof}
For $0<[a]_m<m$, summing the arithmetic progression of the $k$ least
residues gives \eqref{eq:gamma-distribution} for $s_N$. The fibre
above zero gives zero by oddness. Multiplication by a unit permutes
the fibres and gives the assertion for every row.

Let $F(t)=\sum_{x\bmod N} f(x)\exp(2\pi itx/N)$. Summation over
$t=a+jm$ retains just the terms $x=ky$. Applying
\eqref{eq:gamma-distribution} to $f(ky)$ gives
\[
 \sum_{j=0}^{k-1}F(a+jm)
     = k\sum_{y\bmod m} f(ky)\exp(2\pi iay/m)=kF(ka).
\]
If $F\ne0$, choose the least nonnegative residue $t$ attaining its
maximum absolute value. Oddness gives $t>0$. If $t=ka$ with $k>1$
dividing $N$, the last identity expresses $F(t)$ as an average in
which every term must attain the maximum absolute value. One term
has index $a<t$, a contradiction. Thus restriction of $F$ to the
units detects $f$, and oddness gives the upper bound $\varphi(N)/2$.

Conversely, each odd character of $U_N$ is induced by a primitive
odd character $\chi$ of conductor $d\mid N$. For $u\in U_N$ we have
\[
 \sum_{b\in U_d}\overline{\chi(b)}H_{(N/d)[b]_d}(u)
     =-\frac{2N}{d}\chi(u)\sum_{b\in U_d}[b]_d\overline{\chi(b)}.
\]
The constant on the right is nonzero. Indeed, put
$\xi_d=\exp(2\pi i/d)$. Expand $-\log(1-r\xi_d^b)$ for $0<r<1$,
multiply by $\overline{\chi(b)}$ and sum over $b$. The primitive
Gauss sum formula gives $\tau(\bar\chi)\sum_{n\ge1}\chi(n)r^n/n$.
Letting $r$ tend to one from below and using Abel's theorem and
oddness gives
\[
 \tau(\bar\chi)L(1,\chi)
     =-\frac{\pi i}{d}\sum_{b\in U_d}[b]_d\overline{\chi(b)}.
\]
The left side is nonzero by the Gauss sum formula and Dirichlet's
nonvanishing theorem. The odd characters form a basis of the odd
functions on the units. Thus the column rank is at least
$\varphi(N)/2$. Row and column ranks agree, and extension of scalars
preserves the rank of a rational matrix.
\end{proof}

The real logarithms of positive algebraic numbers form a rational
vector space $L$. In $\R/L$ put
\[
   f(0)=0,\qquad
   f(a)=2\log\Gamma([a]_N/N)-\log(2\pi)\pmod L\quad(a\ne0).
\]
Reflection gives oddness. For $0<a<m$, Gauss multiplication gives
\[
 \prod_{j=0}^{k-1}\Gamma\left(\frac{a+jm}{N}\right)
    =(2\pi)^{(k-1)/2} k^{1/2-a/m}\Gamma(a/m).
\]
Taking twice the logarithm and subtracting the constant terms gives
\eqref{eq:gamma-distribution}, with the zero fibre again handled
by oddness. Apply any rational linear functional on the span of the
finitely many values of $f$. Lemma~\ref{lem:odd-distribution} shows
that every rational relation on the columns annihilates the resulting
function. These functionals separate the values in the quotient.

The recurrence for $\Gamma$ introduces only nonzero rational factors
when one removes the positive integer arguments and moves the
nonintegral arguments to $(0,1)$. Consequently, if $h(M)=0$ and $w$
is the signed sum of the exponents at the nonintegral arguments, then
\begin{equation}\label{eq:gamma-zero}
                            M\in\A^\times\pi^{w/2}.
\end{equation}
Express each remaining column in a column basis and clear the
denominators of its coordinates. Equation~\eqref{eq:gamma-zero}
makes the corresponding monomial algebraic over the field generated
by the basis monomials and $\pi$. This proves the upper bound in
\eqref{eq:gamma-rank}. Replacing $N$ by $lN$ pulls each column back
under the surjection $U_{lN}\to U_N$ and multiplies it by $l$.
In particular the rank is independent of the choice of common
denominator. The half-integer arguments give zero columns.

\subsection{A cycle and a rational projector on simultaneous conjugates}
\label{sec:gamma-projector}
Set
\[
 \beta_j=B(1/N,j/N)\quad(1\le j<N),\qquad
 \beta_{N-1}=\frac{\pi}{\sin(\pi/N)} .
\]
The last entry is an algebraic multiple of the period $2\pi i$ of
$\Q(-1)$. For the other entries use the smooth projective Fermat
curve $X_N$ with affine equation $x^N+y^N=1$. Let
$\xi=\exp(2\pi i/N)$ and let $g_{r,s}$ send $(x,y)$ to
$(\xi^r x,\xi^s y)$. Define
\[
 \begin{aligned}
  \delta(t)&=(t^{1/N},(1-t)^{1/N})\quad(0\le t\le1),\\
  \eta&=\sum_{r,s\bmod N}(1-g_{r,0})(1-g_{0,s})\delta,\qquad
  \omega_{a,b}=x^{a-1}y^{b-N}\ddt x .
 \end{aligned}
\]
Each term in $\eta$ is a cycle since one of the two rotations fixes
each endpoint. For $1\le a,b<N$, $a+b\ne N$, the integral over the
positive arc is $B(a/N,b/N)/N$. Summing the rotation differences
multiplies it by $N^2$, so that
\begin{equation}\label{eq:gamma-cycle}
                 \int_\eta\frac{\omega_{a,b}}{N}=B(a/N,b/N).
\end{equation}
In the notation of \cite[Definitions~4.7--4.8 and Proposition~4.9]{Otsubo},
$\eta=N^2\gamma_N$. The classes of these forms, including those of
the second kind, give all the rotation characters $(a,b)$ on
$H^1(X_N)$, each with multiplicity one. We verify this directly in
Section~\ref{sec:beta-table}. In particular the row $\eta$ is
nonzero on each character line.

Over the coefficient field $\Q(\xi)$ write
\[
          e_{a,b}=\frac1{N^2}\sum_{r,s\bmod N}
                              \xi^{-ar-bs}g_{r,s}^* .
\]
For strictly positive integers $d'_j$ put $D=\sum_{j=1}^{N-2}d'_j$.
On $H^1(X_N)^{\otimes D}$ use the projector
\begin{equation}\label{eq:gamma-projector}
 P_{d'}=\sum_{u\in U_N}\bigotimes_{j=1}^{N-2}
                              e_{u,uj}^{\otimes d'_j}.
\end{equation}
The same $u$ occurs in every factor of each tensor. The summands
are nonzero, mutually orthogonal idempotents. When the sum is
expanded in tensors of rotations, each coefficient is a cyclotomic
trace divided by $N^{2D}$, so the projector is rational. Over a
number field containing the rotations the geometric maps are
compatible in all three realizations. Take the image with the
saturated intersection lattice and tensor it with
$\Q(-1)^{\otimes d'_{N-1}}$. This is a presentation as in
\cite[\S\S5.3 and 8.1]{Mon}. The individual character lines are
used only after scalar extension.

Restrict the product of the cycle rows and the Tate rows to this
summand. On the $u=1$ component choose the algebraic de Rham column
given by the factors $\omega_{1,j}/N$ in \eqref{eq:gamma-cycle}
and the algebraic normalization on each Tate factor. Its value is
$\prod_j\beta_j^{d'_j}$. The row is nonzero on each of the other
components as well. A single integer clears the denominators of
the rational rows in any finite direct sum.

\subsection{One Frobenius at all coefficient places}
Choose a good rational prime $p\ne2$ splitting completely in the
normal closure of a number field of definition of all the finite
data, including the rotations. Then $p\equiv1\bmod N$. Choose a
place above $p$ and take geometric Frobenius on cohomology. Match
the coefficient root $\xi$ with the reduction of the geometric
rotation by choosing a place $\mathfrak p_1$ of $\Q(\xi)$ over $p$.
Put $m=(p-1)/N$, and choose the character $\chi$ with
$\chi(x)\bmod\mathfrak p_1=x^m$ on $\mathbb F_p^\times$, extended
by zero. In the conventions of \cite[(3.3), Theorem~3.3,
Corollary~3.5 and Proposition~3.7]{Otsubo}, the eigenvalue on the
$(a,b)$-line is
\[
 J_{a,b}=-\sum_{x\in\mathbb F_p}\chi^a(x)\chi^b(1-x),
          \qquad J_{a,b}\overline{J_{a,b}}=p .
\]
Here $a,b,a+b$ are nonzero modulo $N$. For
$\sigma_v(\xi)=\xi^v$ put $\mathfrak p_v=\sigma_v^{-1}\mathfrak p_1$.
Divisibility at $\mathfrak p_v$ is tested by reducing $J_{va,vb}$
at $\mathfrak p_1$. With $A=[va]_N$ and $B=[vb]_N$ this gives
\[
       -\sum_{k=0}^{mB}(-1)^k\binom{mB}{k}
                           \sum_{x\in\mathbb F_p}x^{mA+k}.
\]
The exponents lie strictly between $0$ and $2(p-1)$, so a nonzero
contribution requires $mA+k=p-1$. This occurs once for $A+B>N$,
with binomial coefficient nonzero modulo $p$ since $mB<p$. It never
occurs for $A+B<N$. The equality case is excluded. Since
$J\bar J=p$ and $p$ splits completely, a positive valuation is
exactly one when normalized by $v_{\mathfrak p_v}(p)=1$. Put
\[
 b_j(v)=\mathbf1_{\{[v]_N+[jv]_N<N\}}\quad (1\le j\le N-2),
       \qquad b_{N-1}(v)=1 .
\]
The last entry comes from the Tate eigenvalue $p$. For component
$u$ of \eqref{eq:gamma-projector} with its Tate factors, the
valuation is $\sum_j d'_j b_j(uv)$. Tensoring with any graded
factor of $W$ adds an integer independent of $v$. We compare
valuations in the number field of the algebraic eigenvalues.
This requires no action of the cyclotomic conjugations on the
whole dyadic field. Passing throughout to the dual negates the
valuations and leaves the separation argument unchanged.

\subsection{The common shift and the lower bound}
For an integral exponent vector $d$ write
$\beta^d=\prod_{j=1}^{N-1}\beta_j^{d_j}$ and put
\[
          S_d(v)=\sum_j d_j\bigl(b_j(v)-b_j(-v)\bigr).
\]
For $j\le N-2$ we have
$Nb_j(v)=N-[v]_N-[jv]_N+[(j+1)v]_N$. Telescoping gives
\[
 \begin{aligned}
 \sum_{j<a} b_j(v)&=(a-1)+\frac{[av]_N-a[v]_N}{N}
                                    &&(1\le a<N),\\
 \sum_{j=1}^{N-1} b_j(v)&=N-[v]_N .
 \end{aligned}
\]
The second sum includes the Tate term. Thus $S_{\mathbf1}=H_1$.
On the other hand,
\[
 \prod_{j<a}\beta_j=\frac{\Gamma(1/N)^a}{\Gamma(a/N)},\qquad
 \prod_{j=1}^{N-1}\beta_j=\Gamma(1/N)^N .
\]
Computing the values and the valuation differences from these
two pairs of identities gives
\begin{equation}\label{eq:gamma-powers}
 d_{aj}=2a-2N\mathbf1_{\{j<a\}},\qquad
 \Gamma(a/N)^{2N}=\beta^{d_a},\qquad S_{d_a}=2H_a.
\end{equation}

\begin{lemma}\label{lem:gamma-shift}
If the functions $S_{d_i}$ of a finite list of exponent vectors are
pairwise distinct, the numbers $\beta^{d_i}$ are linearly independent
over $T$. After a common shift the single row representing these
terms together with the coefficients in \eqref{eq:gamma-old-row}
is cyclic.
\end{lemma}

\begin{proof}
Consider a relation $\sum_i a_i\beta^{d_i}=0$. Choose an integer
\[
    M>\max_{i,j,v}\{|d_{ij}|,|S_{d_i}(v)|\},\qquad
    d'_i=d_i+M\mathbf1 .
\]
Multiply by $b(\prod_j\beta_j)^M$. All exponents are now positive,
so we may use \eqref{eq:gamma-projector} for each term. Form the
direct sum of the images with their Tate factors and tensor it
with the single system $W$. Over a dyadic splitting field for the
rotations, the blocks are indexed by $(i,u)$ and each is the
tensor product of $W$ with a character line. For any eigenvalue
in the block, the difference of valuations at $v$ and $-v$ is
\begin{equation}\label{eq:gamma-shift}
                    M(N-2[uv]_N)+S_{d_i}(uv).
\end{equation}
For distinct $u$ the leading terms at $v=1$ differ by at least
$2M$ in absolute value, whereas the remaining terms differ by less
than $2M$. For the same $u$ and distinct $i$, multiplication by
$u$ permutes $U_N$, so some $v$ separates the two functions.
This treats all the graded Tate factors of $W$ at once. The open
subgroup attached to any finite extension contains a positive power
of the chosen Frobenius. The valuations are multiplied by the same
positive integer, and the separations persist.

Thus the subgroup contains an operator whose spectra on the different
blocks are disjoint. By the Chinese remainder theorem for the
characteristic polynomials of the blocks, every block projection
is a polynomial in this operator. The span of the translates of the
row is stable under all these projections, even when the operator
on $W$ has nontrivial Jordan blocks. Within each block the row is the
tensor product of $e$ and a nonzero row on a character line.
Translation of the second factor only multiplies it by a nonzero
scalar. By \eqref{eq:gamma-old-row}, the translates span the full
dual in every block. The same matrix of translates has the same
rank before extending scalars, so the rational row is cyclic.

In the $i$th summand take the tensor of $z_i$ with the $u=1$
column of Section~\ref{sec:gamma-projector}. The value of the
resulting column in the direct sum is the relation after clearing
denominators and shifting. By \eqref{eq:fixed} this column is zero.
Projection to each summand gives $z_i=0$, since the chosen column
on the Fermat and Tate factors is nonzero. Hence $a_i=0$ for all $i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gamma-rank}]
Choose a basis among the columns $h(M'_i)$. By
\eqref{eq:gamma-powers} the $2N$th power of each corresponding
monomial is an algebraic multiple of a Laurent monomial in the
$\beta_j$ whose function $S$ is twice the column. Distinct monomials
in these powers therefore have distinct functions $S$.
Lemma~\ref{lem:gamma-shift} excludes any nonzero polynomial relation.
Taking positive integral powers preserves transcendence degree.
Together with \eqref{eq:gamma-zero} and
Lemma~\ref{lem:odd-distribution} this proves the formula and the
rank of the full list.
\end{proof}

The full list includes fractions whose denominator divides $N$
properly. For example, at $N=14$ the coordinates at $u=1,3,5$ are
\[
 \begin{aligned}
 H_1&=(12,8,4), & H_3&=(8,-4,12),\\
 H_5&=(4,12,-8),& H_2&=(10,2,-6).
 \end{aligned}
\]
Here $H_3+H_5=H_1$, whereas $H_1,H_3,H_2$ are independent.
The entries of exact denominator $14$ have rank two, and the full
list has rank three. See also \cite[p.~1]{WangGamma}.

\subsection{Coefficient rows for the next extension}\label{sec:gamma-coeff}
By \eqref{eq:gamma-cycle} the cycle $\eta$ has nonzero projection
on every character line. Applying the character projectors of the
finite rotation group shows that the translates of $\eta$ span all
of homology. The $\omega_{a,b}$ form an algebraic de Rham basis, so
all complete Fermat periods of degree one belong to the field
generated by the Gamma values over $T$. Conversely, by
\eqref{eq:gamma-powers}, all Gamma values at rational nonpoles are
algebraic over the field generated by those periods over $T$.
Consequently the two fields have the same algebraic closure in
$\C$, namely $D_3$ or $D_3^+$ according to the choice of $T$.

We describe the procedure for any finite set of coefficients in
this algebraic closure. Take a common denominator $N$ for a finite
Gamma list over which the coefficients are algebraic, and choose
a column basis in the full list at $N$. Let $Y$ be the $2N$th
powers of the corresponding values. The coefficients still belong
to a finite extension of $T(Y)$. For a nonzero polynomial with
these coefficients, take the field norm with the variables kept
formal. Equivalently take the product of the conjugate polynomials
over all embeddings of the extension fixing $T(Y)$. The product
is nonzero and vanishes at any zero of the original polynomial
since the identity embedding occurs.

We are thus reduced to a relation with coefficients in $T(Y)$.
Clear a common denominator and expand each coefficient in monomials
in $Y$. Collect the distinct monomials over all the coefficients,
including the constant monomial just once if it occurs. Their
functions $S$ are pairwise distinct. Use \eqref{eq:gamma-old-row}
for all the coefficients in $T$ at once and make the single shift of
Lemma~\ref{lem:gamma-shift}. After multiplication by a common
nonzero number, all the resulting coefficients are values of
algebraic columns on one cyclic row. The system is a subquotient of
sums of tensor products of the original mixed Tate system and
finitely many Fermat $H^1$'s. Over a field of definition of the
rotations the pure representations split into character lines after
extension of the dyadic coefficient field. Thus the arithmetic image
of the resulting system is solvable. The Tate diagonal was used in
\eqref{eq:gamma-shift} before adjoining the Fermat factors. The
diagonal of the solvable system obtained here may contain other
characters.

%% file: beta.tex
\section{Incomplete beta integrals and points on abelian varieties}\label{sec:beta}

\subsection{Relative rank and affine coordinates}
Once the complete periods belong to the coefficient field, the
increment from a path depends on the difference of its endpoints.
For several paths the same abelian factor may occur more than once.
We take a single point in a product and use the connected algebraic
subgroup it generates to account for relations across the factors.

\begin{theorem}\label{thm:endpoint-rank}
Let $B=D_3$ or $D_3^+$. Take a finite list of smooth projective
connected curves $X_i$ over $\A$, with algebraic points $Q_i,P_i$
and a path from $Q_i$ to $P_i$ on each curve. Repetitions of a
curve are allowed. Put
\[
 A=\prod_i J(X_i),\quad R=([P_i-Q_i])_i,\qquad
 D=D_R=(\overline{\Z R}^{\,\mathrm{Zar}})^\circ .
\]
Suppose that all periods of $H^1(A)$ belong to $B$. Take finitely
many algebraic differentials of the first or second kind on the
curves, regular at the two marked points, with the paths avoiding
their poles. Write $I_j$ for the corresponding integrals. Use the
Abel maps to regard their absolute classes as elements of
$H^1_{\deR}(A)$ and write $u_j$ for the restrictions to $D$.
Under the realization and fixed line hypotheses of
Theorem~\ref{thm:main},
\begin{equation}\label{eq:endpoint-rank}
 \trdeg_B B(I_j:j)
   =\dim_B\langle I_j+B:j\rangle_{\C/B}
   =\dim_{\A}\langle u_j:j\rangle .
\end{equation}
The middle term is the dimension of the $B$-linear span of the
cosets in the quotient vector space $\C/B$. The integrals indexed
by a basis among the restricted classes are algebraically
independent over $B$. Each remaining integral is a constant
in $B$ plus a $B$-linear combination of the basis integrals.
\end{theorem}

\begin{proof}[Proof of the upper bound and construction of the coordinates]
The Zariski closure of $\Z R$ is an algebraic subgroup with
finitely many connected components. Let $m>0$ kill the component
group. Multiplication by $m$ maps $D$ onto itself and hence maps
the whole closure onto $D$. Thus $\Z mR$ is dense in $D$, which is
the smallest abelian subvariety containing a positive multiple of
$R$.

Take $X=\prod_i X_i$, $Q=(Q_i)$, $P=(P_i)$ and the product path
$\gamma$. The product $f:X\to A$ of the Abel maps based at $Q_i$
induces an isomorphism on $H^1$. Each $I_j$ is the value of an
algebraic relative de Rham class on $(X,\{Q,P\})$. Indeed, for a
differential with poles, first remove just its poles from its own
curve. The residues vanish, so the localization sequence lifts its
absolute class to the complete curve. Lift this class relative to
the markings on the complete curve and compare it on the open curve
with the given form with zero boundary terms. The difference comes
from degree zero on the markings and can therefore be corrected on
the complete curve as well. Now pull back to $X$. The resulting
relative class evaluates on $\gamma$ to the prescribed integral.

Let $\eta_j\in H^1_{\deR}(A)$ correspond to the absolute class.
Choose an algebraic relative lift on $(A,\{0,mR\})$. Pull back by
$[m]\circ f$ and divide by $m$. Since $[m]^*=m$ on $H^1$, the
result differs from the original relative class by a boundary
class, which contributes only an algebraic number. Replace
$[m]f(\gamma)$ by a path inside $D$ from $0$ to $mR$. The two
paths now have the same endpoints, so the discrepancy is a closed
period of $A$ with algebraic coefficients and belongs to $B$. If
$mR=0$, take a singleton marking and the constant path.

Put $n=2\dim D$. Choose an algebraic basis of $H^1_{\deR}(D)$
and algebraic lifts relative to $\{0,mR\}$. Let $Z_1,\ldots,Z_n$
be their integrals on the new path and let $u_{jk}$ be the
coordinates of $u_j$ in this basis. Two relative lifts of the same
class again differ only by boundary constants. Thus
\begin{equation}\label{eq:endpoint-affine}
            I_j=b_j+\frac1m\sum_{k=1}^n u_{jk}Z_k,\qquad b_j\in B .
\end{equation}
The restriction here is taken on the cohomology of the complete
variety. This avoids pulling a meromorphic representative back
along a map whose image could meet its pole locus. The formula
gives both upper bounds and proves the theorem when $D=0$.
\end{proof}

\subsection{Translations fixing the mixed Tate and pure representations}
To fix the coefficients of Section~\ref{sec:gamma-coeff} at the
same time, we take the kernel on the original pure and mixed Tate
representations. It then fixes all the tensor subquotients used for
these coefficients. For the description of the relative Lie algebra
of a $1$-motive $[\Z\to A]$ by endomorphism relations, see
\cite[Definition~2.6 and Theorem~2.7]{Jossen}.

\begin{lemma}\label{lem:compact-translations}
Let $C$ be an abelian variety over a number field and $P_0$ an
algebraic point such that the map
\begin{equation}\label{eq:beta-point}
   \End_{\A}(C)\otimes_\Z\Q\longrightarrow C(\A)\otimes_\Z\Q,
              \qquad u\longmapsto uP_0
\end{equation}
is injective. Let $V=V_2(C)=T_2(C)\otimes_{\Z_2}\Q_2$, and let
$U$ be a finite direct sum of rational dyadic Tate modules of
abelian varieties with $V$ as a marked summand. Let $M$ be a
finite mixed Tate representation with integral Tate powers on its
graded pieces. For the Kummer cocycle $c$ of $P_0$ write the
affine action as
\[
      x\longmapsto g_Cx+c(g),\qquad c(gh)=c(g)+g_Cc(h).
\]
In the Zariski closure of the joint arithmetic image, the kernel
of the action on $U$ and $M$ contains all translations of $V$.
This holds over any number field of definition of the data and
after every finite extension of that field.
\end{lemma}

\begin{proof}
Fix such a number field $K$. Let $G$ denote the joint closure on
$U$, $M$ and $V\oplus\Q_2$, using homogeneous coordinates for the
affine action on the last block. The kernel on $U,M$ acts on that
block by translations. Write $W\subset V$ for this group of
translations. It is a linear subspace defined over $\Q_2$. Indeed,
a closed subgroup of a vector group in characteristic zero contains
all integral multiples of any of its points and hence the whole
line through that point and the origin. Apply this to geometric
points and descend the subspace. Conjugation shows that $W$ is
stable under the linear action of $g_C$.

Choose a place away from two of good reduction for the abelian
varieties in $U$. Write $L$ for the residue cardinality and take a
lift $\gamma$ of arithmetic Frobenius. We only use the action on
the graded pieces of $M$ to compute its eigenvalues, so $M$ need
not be unramified here. By the Weil bounds for abelian varieties
the eigenvalues on $U$ have absolute value $L^{1/2}$ at every
complex embedding. On $M$ they are integral powers of $L$, and on
the affine quotient the eigenvalue is one. We can therefore change
the affine origin over $\Q_2$ to
\[
                         v_0=(1-\gamma_C)^{-1}c(\gamma).
\]
In these coordinates $\gamma$ acts on the last block by
$\operatorname{diag}(\gamma_C,1)$.

We first obtain a point $z\in G$ acting by $-1$ on $U$, by $1$ on
the whole of $M$ and, in the original coordinates, by
$x\mapsto-x+2v_0$ on the affine block. In a generalized eigenbasis
the entries of $\gamma^s$ are sums of terms $p(s)\lambda^s$ with
$p$ a polynomial and $\lambda$ a nonzero eigenvalue. A polynomial
identity on all positive powers, expanded and grouped by products
$\alpha$ of eigenvalues, takes the form
\[
                         \sum_\alpha p_\alpha(s)\alpha^s=0 .
\]
Each $p_\alpha$ vanishes. Indeed, on $\alpha^s$ times polynomials
of bounded degree the shift operator minus $\alpha$ is nilpotent,
whereas the shift minus any other $\beta$ is invertible. Apply
sufficiently high powers of the operators killing the other groups
to isolate a given group.

Within one group the number of factors from $U$ and the $V$ part
of the affine block has constant parity, since the complex absolute
value of $\alpha$ determines its half-integral exponent of $L$.
Evaluate each $p_\alpha$ at zero and multiply by this common sign.
The identity still holds. In the formula for powers of a Jordan
block, evaluation of the polynomial factors at zero kills all
off-diagonal nilpotent terms. The signs replace each odd-weight
eigenvalue by $-1$ and each even-weight eigenvalue by $1$.
For regular functions on the general linear group first clear
determinant denominators. Thus the asserted point belongs to the
closure and its matrix is defined over $\Q_2$. This argument only
produces a point of the algebraic group.

For every Galois element $g$, the commutator $zgz^{-1}g^{-1}$
acts trivially on $U,M$. Computing its affine action gives
\begin{equation}\label{eq:beta-commutator}
                      2(1-g_C)v_0-2c(g)\in W .
\end{equation}
Suppose $W\ne V$. Faltings's semisimplicity theorem gives a
nonzero equivariant projection $u$ killing $W$. By the endomorphism
theorem, $u\in\End_K(C)\otimes_\Z\Q_2$
\cite[\S5, Theorems~3 and 4]{Faltings}. By
\eqref{eq:beta-commutator},
$uc(g)=g_C(-uv_0)-(-uv_0)$, so the Kummer class of $uP_0$
vanishes in $H^1(K,V)$.

For injectivity with dyadic coefficients, clear the dyadic
denominators in the coefficients of $u$ and in the cobounding
vector simultaneously. At each $a\ge1$ the finite Kummer sequence
gives an injection
\[
                 C(K)/2^aC(K)\longrightarrow H^1(K,C[2^a]).
\]
Reduce the coefficients modulo $2^a$ and take integral representatives.
The corresponding combination of points vanishes on the left for
every $a$. By the Mordell--Weil theorem $C(K)$ is finitely generated.
In an integral basis of its free quotient each dyadic coordinate is
divisible by all $2^a$ and hence zero. After tensoring with $\Q_2$
we obtain $uP_0=0$. This contradicts the injectivity of
\eqref{eq:beta-point} restricted to $K$ and extended to $\Q_2$.
Thus $W=V$ over every such $K$.
\end{proof}

Polynomial identities on the arithmetic image extend to the Zariski
closure. Consequently the algebraic translation group just obtained
suffices, without any assertion of equality with an integral Kummer
lattice.

\subsection{The marked relative row and the lower bound}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:endpoint-rank}]
Suppose $D\ne0$, so $mR$ is nontorsion. For $C=D$, $P_0=mR$,
condition \eqref{eq:beta-point} is automatic. An endomorphism
sending $mR$ to a torsion point kills the dense subgroup generated
by a positive multiple of $mR$, and must therefore be zero. For a
rational endomorphism first clear its denominator.

Put $S=\{0,mR\}$. The relative homology sequence reads
\[
  0\longrightarrow H_1(D,\Q)\longrightarrow H_1(D,S;\Q)
    \xrightarrow{\ \partial\ }\widetilde H_0(S,\Q)\longrightarrow0 .
\]
Mark the last line by $[mR]-[0]$. The path in
\eqref{eq:endpoint-affine} is a row with boundary one. Its affine
displacement in the dyadic realization is the Kummer cocycle of
$mR$. Indeed, on the cover $[2^a]:D\to D$ lift the path starting
at zero. Its endpoint is a $2^a$-division point above $mR$. The
difference between its Galois translate and the path gives a
closed cycle whose displacement on this cover is the difference
of the two division points in $D[2^a]$. The transition maps are
multiplication by two. Comparing abelianized \'etale paths with
these covers and taking inverse limits gives the asserted cocycle
in $T_2(D)$. In the dual relative cohomology the corresponding
unit column evaluates to one on the path.

When $\dim D>1$ the two markings have codimension greater than one.
To apply \eqref{eq:fixed}, blow up $D$ along $S$. Write
$\widetilde D$ for the resulting smooth projective variety and $E$
for the exceptional divisor, a disjoint union of two smooth
projective spaces. The natural map
\begin{equation}\label{eq:beta-blowup}
                    H^1(D,S)\longrightarrow H^1(\widetilde D,E)
\end{equation}
is an isomorphism. Indeed, collapse the marked set on either side
to a single point. The induced continuous map of quotients is an
isomorphism away from this point and is a bijection from a compact
space to a Hausdorff space. The pairs are triangulable, so these
quotients compute relative cohomology. This gives the Betti
isomorphism and, by functoriality and strictness, an isomorphism
of mixed Hodge structures. Naturality of comparison gives the
algebraic de Rham and dyadic \'etale isomorphisms. The latter is
Galois equivariant because the blowup map is defined over the
field of the markings. Transport the path row by duality, preserving
the boundary generator. No differentiable lift at the endpoints
is needed. In dimension one use the original divisor pair.
We take this relative object, the exterior products, the symmetric
projectors and the saturated intersection lattices with the
presentations of \cite[\S\S5.3 and 8.1]{Mon}.

Suppose $Z=(Z_1,\ldots,Z_n)$ satisfies a nonzero polynomial relation
over $B$. As in Section~\ref{sec:gamma-coeff}, take the norm with
formal variables, clear denominators and perform the common shift.
All the coefficients of the resulting nonzero polynomial are now
values on a single cyclic row $e$. Let $d$ be its total degree.
Homogenize to degree $d$ with the unit column of the relative
object, take the $d$th symmetric power of relative cohomology and
tensor with the coefficient system.

In Lemma~\ref{lem:compact-translations} include in $U$ both
$V_2(D)$ and the original Tate modules of the Fermat Jacobians
used for the coefficients. Include in $M$ the original mixed Tate
system. The translations of the lemma fix $e$ and carry the
relative path through the entire affine hyperplane of rows with
boundary one. A homogeneous form of degree $d$ vanishing on this
hyperplane becomes the zero polynomial on setting the boundary
coordinate equal to one. Hence all its coefficients vanish.
The $d$th tensor powers of the path translates therefore span
the dual of the symmetric power. As a linear subspace is Zariski
closed, the span of the arithmetic orbit already contains the
tensor of $e$ with this full dual. Applying the whole group, which
acts invertibly on the second factor, and using cyclicity of $e$
gives the full dual of the tensor product. The same argument
applies after every finite extension.

By \eqref{eq:fixed}, the algebraic column representing the
polynomial must vanish. Distinct homogenized monomials are distinct
basis columns of the symmetric power, and at least one coefficient
has nonzero value, so its coefficient column cannot vanish.
This contradiction proves algebraic independence of the $Z_k$
over $B$. Complete any maximal independent sublist of the $u_j$ to
a basis of $H^1_{\deR}(D)$. Apply the corresponding invertible
linear change of coordinates in \eqref{eq:endpoint-affine} to
obtain \eqref{eq:endpoint-rank} and the asserted affine expressions.
\end{proof}

\subsection{Compact differentials at all integral levels}\label{sec:beta-table}
For $q\ge3$ take the points and positive arc of \eqref{eq:beta} on
the smooth projective model $X_q$ of $x^q+y^q=1$. Put
\[
 \mathcal I_q=\{(a,b):1\le a,b<q,\ a+b\ne q\},\qquad
 \omega_{a,b}=x^{a-1}y^{b-q}\ddt x .
\]
Writing $Q=(0,1)$ and $P(t)=(t^{1/q},(1-t)^{1/q})$, the
substitution $v=x^q$ gives
\begin{equation}\label{eq:beta-arc}
 B_t(a/q,b/q)=q\int_Q^{P(t)}\omega_{a,b}.
\end{equation}
At $y=0$ the identity $x^{q-1}\ddt x=-y^{q-1}\ddt y$ shows that
the forms are regular there, hence on the entire affine part.
At infinity, with $s=1/x$, write
$y=\epsilon s^{-1}(1-s^q)^{1/q}$, $\epsilon^q=-1$.
The form is a nonzero constant times
$s^{q-a-b-1}(1-s^q)^{b/q-1}\ddt s$. It is holomorphic for
$a+b<q$. For $a+b>q$ it has zero residues, since no exponent
in this expansion is $-1$, and is of the second kind.

Put $\xi=\exp(2\pi i/q)$ and let $\rho_x,\rho_y$ multiply $x,y$,
respectively, by $\xi$. The cycle obtained by applying
$(1-\rho_x)(1-\rho_y)$ to the complete positive arc $\delta$ gives
the integral
\[
                     (1-\xi^a)(1-\xi^b)B(a/q,b/q)/q\ne0.
\]
The classes on the complete curve are therefore nonzero, with
pairwise distinct characters of the two rotations. By the genus
formula for smooth plane curves their number is
$(q-1)(q-2)=2g(X_q)$, so they form a basis. The translates of the
cycle likewise span homology. By Section~\ref{sec:gamma-coeff}
all complete periods of degree one of the curves and their
Jacobians belong to $D_3$.

\begin{corollary}\label{cor:beta-rank}
For every finite list of levels and endpoints in \eqref{eq:beta}
the full table has transcendence degree $2\dim D_R$ over either
$D_3$ or $D_3^+$. For any subtable the rank is given by restriction
of the corresponding classes to $D_R$, with the linear assertion
of \eqref{eq:endpoint-rank} as well.
\end{corollary}

\begin{proof}
The bases of the factors together give a basis of $H^1_{\deR}(A)$.
By Poincar\'e complete reducibility the inclusion $D_R\hookrightarrow A$
has a left inverse up to isogeny, so restriction on first cohomology
is surjective. Apply Theorem~\ref{thm:endpoint-rank} to the full
table and to the chosen subtable.
\end{proof}

The regularized values obtained by dividing by the nonzero complete
beta values have the same rank. For a common endpoint and $q\mid n$,
the map $X_n\to X_q$ given by $(x,y)\mapsto(x^{n/q},y^{n/q})$
pulls $\omega_{a,b}$ back to $(n/q)\omega_{na/q,nb/q}$, in agreement
with the normalization in \eqref{eq:beta-arc}. Thus overlapping
entries can be considered at a common level. If the original curves
are retained in the product, $D_R$ records the same relations.

For arbitrary positive rational parameters there is a further
reduction. If one parameter is an integer, expansion of the
corresponding polynomial and termwise integration give an
algebraic number. Otherwise integration by parts gives
\[
 \begin{aligned}
 (x+y)B_t(x+1,y)&=xB_t(x,y)-t^x(1-t)^y,\\
 (x+y)B_t(x,y+1)&=yB_t(x,y)+t^x(1-t)^y .
 \end{aligned}
\]
Thus it suffices to treat two proper fractions. If they are
complementary, write them as $a/q,1-a/q$ and substitute
$s=(v/(1-v))^{1/q}$ in the integral with variable $v$. The
differential becomes $q s^{a-1}\ddt s/(1+s^q)$. The roots of
the denominator are simple and lie off the positive segment.
Partial fractions give an algebraic linear combination of
logarithms of nonzero algebraic numbers, with branches chosen
along this segment. The value lies in $D_3^+$. Hence after
adjoining all such logarithms, tables with arbitrary positive
rational parameters reduce to the compact table above, with zero
increment from the complementary entries. Over $D_3$ itself
Corollary~\ref{cor:beta-rank} concerns the range in \eqref{eq:beta}.

The full coefficient field matters. For instance symmetry and
reflection give
\[
 B_{1/2}(1/3,1/3)=\tfrac12 B(1/3,1/3)
              =\frac{\sqrt3\,\Gamma(1/3)^3}{4\pi}.
\]
The increment of this entry over $D_3$ is zero. Its increment
over $D_2(\Gamma(1/2))$ is one by Theorem~\ref{thm:gamma-rank}.

\subsubsection{A common solvable representation for the next extension}
\label{sec:beta-coeff}
Put $D_4^+=D_4(\log\alpha:\alpha\in\A^\times)$. To test a polynomial
relation over $D_4$ or $D_4^+$, take just the finitely many Fermat
endpoints occurring in it and form one product point $R$. By
\eqref{eq:endpoint-affine} every coefficient is a rational function
of the same tuple $Z$ with constants in $D_3$ or $D_3^+$.
After clearing denominators we have a polynomial in $Z$ and the
variables to be tested. At least one coefficient of a monomial
in the latter variables is nonzero at the given $Z$. Now take
a finite field norm on the constants as in
Section~\ref{sec:gamma-coeff}, keeping both $Z$ and the variables
to be tested formal. The norm is a nonzero polynomial. Independence
of $Z$ over the corresponding constant field ensures that it
remains a nonzero polynomial after substitution of the given $Z$.
Clear denominators again and make the common shift. Homogenize
all the monomials in $Z$ to a common degree with the same relative
unit column. By the orbit argument in the proof of
Theorem~\ref{thm:endpoint-rank}, all coefficients of the variables
to be tested are now values of algebraic columns on a single
cyclic row.

The arithmetic image on this row's system is solvable over a
finite field of definition. Indeed, after fixing the rotations
and extending the dyadic coefficient field to split them, the
pure representation of each Fermat Jacobian is a sum of character
lines. The same holds for their product, and the inclusion of
$D_R$ realizes $V_2(D_R)$ as an invariant subspace. Its image is
commutative. Relative homology adds an affine translation group
and a trivial quotient. Together with the preceding mixed Tate
systems these representations admit an upper triangular flag.
Finite sums, tensors, duals and compatible subquotients still
have solvable image. Even when the character lines fail to split
over the original coefficient field, the commutator identities
after scalar extension hold over that field too. The argument
requires no independence of the images of the individual pure
factors. Cyclicity follows from the joint orbit calculation
and persists over every finite extension. To fix the preceding
coefficients in Section~\ref{sec:elliptic} we will fix the action
on this common representation, including its off-diagonal terms.

\subsection{A two-prime test for an endpoint}
The next criterion concerns algebraic points alone. The passage
to numerical independence uses Corollary~\ref{cor:beta-rank}.

\begin{proposition}\label{prop:beta-one}
Let $q\ge3$ and $t\in\Q\cap(0,1)$. Suppose there are primes
$\ell,r$ with
\begin{equation}\label{eq:beta-primes}
 v_\ell(t)=1,\qquad \ell>2q,\qquad v_r(1-t)=1,\qquad r\nmid q.
\end{equation}
Then the multiples of $R=[P(t)-Q]$ are Zariski dense in $J=J(X_q)$.
\end{proposition}

\begin{proof}
For each $p\nmid q$ the Fermat curve has smooth proper reduction
and $J$ has good reduction. Inertia acts trivially on the Tate
module at any auxiliary prime different from $p$. The action of
endomorphisms on this module is faithful, so inertia fixes all
geometric endomorphisms. By complete reducibility each abelian
subvariety is the image of a rational idempotent and is therefore
preserved by inertia. The same argument applies to a product all
of whose factors have good reduction.

At $\ell$ the polynomial $X^q-t$ remains Eisenstein over the
maximal unramified extension, whereas $\xi$ and $(1-t)^{1/q}$
are unramified. Thus an inertia element sends $P(t)$ to
$\rho_xP(t)$. Similarly at $r$ we obtain $\rho_yP(t)$. The
rotation $\rho_x$ fixes $Q$ and $\rho_y$ takes $Q$ to another
cusp. The differences of these cusps are torsion, since for
$j\not\equiv0\bmod q$ one has
\[
 \operatorname{div}\left(\frac{y-\xi^j}{y-1}\right)
           =q\bigl((0,\xi^j)-(0,1)\bigr).
\]
Adding a torsion point leaves the identity component of the
cyclic closure unchanged, as one sees by taking a multiple killing
the torsion point. Thus $D_R$ is stable under both rotations.

If $D_R\ne J$, the holomorphic differentials annihilating its
tangent space form a nonzero space stable under the rotations.
Since the simultaneous characters have multiplicity one, it
contains an $\omega_{a,b}$ with $a+b<q$. Fix an embedding of
$\A$ into $\C_\ell$. Some positive multiple of $R$ lies in $D_R$,
so functoriality of the abelian logarithm gives zero for the
pairing of $\log_J R$ with this differential.

Under the chosen embedding, $P=P(t)$ reduces to the same point
as $Q'=(0,\epsilon)$ for some $\epsilon^q=1$. We must use the cusp
in the residue disc of $P$. Since $[Q'-Q]$ is torsion, replacing
$R$ by $[P-Q']$ leaves the logarithm unchanged. By
\cite[Definitions~3.1(1), 3.8 and 3.22, Lemma~3.23]{KRZB},
the pairing on this disc is the difference of values of a local
primitive. Use the coordinate $x$ and expand
$y=\epsilon(1-x^q)^{1/q}$. This gives
\begin{equation}\label{eq:beta-disc}
 \langle\omega_{a,b},\log_J R\rangle
   =\epsilon^{b-q}x(P)^a
      \left(\frac1a+\sum_{n\ge1}
          \binom{b/q-1}{n}\frac{(-t)^n}{a+qn}\right).
\end{equation}
All binomial coefficients are $\ell$-integral by continuity from
nonnegative integers, since $\ell\nmid q$. The term $1/a$ is
a unit. For $n\ge1$ we have
\[
                  a+qn<(n+1)q\le2^n q<\ell^n ,
\]
so $v_\ell(a+qn)<n$. Also $n-v_\ell(a+qn)\to\infty$ since the
valuation of the denominator grows at most logarithmically.
The parenthesis is a unit. The pairing therefore has valuation
exactly $a/q$, contradicting its vanishing. Hence $D_R=J$.
\end{proof}

Only holomorphic differentials enter \eqref{eq:beta-disc}. The
remaining directions from the second kind come from
\eqref{eq:endpoint-rank}.

\subsection{Isolating successive endpoints, complementary points and exceptions}
\begin{corollary}\label{cor:beta-isolation}
Let $(q_i,t_i)$ be a finite or countable sequence. Suppose
\eqref{eq:beta-primes} holds at every index, and $\ell_i$ is
prime to all earlier $q_j$ and to the numerators and denominators
of all earlier $t_j,1-t_j$. Then $D_R=A$ for every finite sublist.
In particular the compact integrals in all the tables are jointly
algebraically independent over $D_3^+$. One may choose the $\ell_i$
successively as above, choose $r_i\ne\ell_i$ prime to $q_i$, and
take $t_i=\ell_i/(\ell_i+r_i)$.
\end{corollary}

\begin{proof}
Induct on the length of a finite initial segment, with last index
$i$. At $\ell_i$ all factors have good reduction. Inertia preserves
$D_R$ and fixes both coordinates of every earlier point. Subtract
$mR\in D_R$ from its conjugate by an inertia element realizing
$\rho_x$ on the last point. This gives
\[
                m(0,\ldots,0,(\rho_x-1)R_i)\in D_R .
\]
There is no holomorphic differential on the last Jacobian with
trivial $x$-character. Thus $\rho_x-1$ has invertible differential
and is an isogeny. Proposition~\ref{prop:beta-one} implies that the
multiples of the displayed point are dense in the last factor.
Consequently $D_R$ contains that whole factor. Its projection to
the preceding product contains the dense subgroup generated by
$m$ times the preceding product point and is closed by properness.
The projection is surjective, so $D_R=A$. Every finite sublist lies
in some initial segment and the assertion follows by projection.
\end{proof}

Only $\ell_i$ has to avoid the preceding data. Pairwise distinctness
of these primes alone is insufficient. At $q=3$ take $t_1=7/18$
and $t_2=11/18$. Both pass \eqref{eq:beta-primes}, with $7$ and
$11$ interchanged. But swapping coordinates interchanges the
points, and
\[
 B_{7/18}(a/3,b/3)+B_{11/18}(b/3,a/3)=B(a/3,b/3).
\]
Each table separately has increment two, and the two tables
together still have increment two.

\begin{proposition}\label{prop:beta-count}
Fix $h$ levels $q_1,\ldots,q_h$. For reduced fractions
$t_i=c_i/d_i$ with $1\le c_i<d_i\le H$, all but
\begin{equation}\label{eq:beta-exceptions}
                    O_{q_1,\ldots,q_h}(H^{2h-1/2})
\end{equation}
ordered tuples satisfy the hypotheses of
Corollary~\ref{cor:beta-isolation}. Thus outside this exceptional
set the full table has transcendence degree
$\sum_{i=1}^h(q_i-1)(q_i-2)$ over $D_3^+$.
\end{proposition}

\begin{proof}
Suppose an integer $1\le n\le H$ has no prime of exponent one
outside the primes dividing $M$. Extract the product of all its
prime factors of exponent one. The remaining integer is powerful
and hence has the form $a^2b^3$ with $b$ squarefree. The number
of such integers up to $Y$ is at most
$\sum_{b\le Y^{1/3}}\sqrt{Y/b^3}\ll\sqrt Y$. Summing over the
squarefree divisors extracted from $M$ gives the bound
\[
         O(\sqrt H f(M)),\qquad f(M)=\prod_{p\mid M}(1+p^{-1/2})
\]
for the number of exceptional $n$. For $d_i-c_i$ take $M=q_i$.
For $c_i$ take $M$ to be the product of the primes at most $2q_i$,
the earlier levels and $\prod_{j<i}c_jd_j(d_j-c_j)$. As the
fractions are reduced, passing the tests gives the required
$r_i$ and $\ell_i$, respectively. Given an exceptional integer
there are at most $H$ choices of the remaining coordinate of the pair.

To control the variation of $f(M)$ with the earlier pairs, expand
over squarefree divisors to get
\[
   \sum_{n\le H} f(n)^3
       \le H\prod_p\left(1+\frac{(1+p^{-1/2})^3-1}{p}\right)\ll H .
\]
The product converges since the increments are $O(p^{-3/2})$.
Over $c<d\le H$ apply H\"older's inequality to $f(c),f(d),f(d-c)$.
Each sum of cubes is $O(H^2)$, so
\[
                  \sum_{c<d\le H} f(c)f(d)f(d-c)\ll H^2 .
\]
Since $f(ab)\le f(a)f(b)$, the number of tuples failing at position
$i$ is bounded by a constant times
$H^{2(i-1)}H^{3/2}H^{2(h-i)}$. Summation over $i$ proves
\eqref{eq:beta-exceptions}.
\end{proof}

The total number of tuples is of order $H^{2h}$ by the coprime
pair count. A tuple failing the sufficient condition may still have
full rank.

\subsection{Elliptic curves with complex multiplication}
First take $q=4$. Put $z=t^{1/4}$, $s=2z^2/(1+z^2)$ and
$Y=\sqrt{1-z^4}$. With the parameter convention of
Section~\ref{sec:families}, take $m=1/2$. Then
\begin{equation}\label{eq:beta-lemniscatic}
 \begin{aligned}
 F_{1/2}(s)&=\frac{\sqrt2}{4}B_t(1/4,1/2),\\
 2G_{1/2}(s)-F_{1/2}(s)
   &=\sqrt2\left(\frac{zY}{1+z^2}+\frac14 B_t(3/4,1/2)\right).
 \end{aligned}
\end{equation}
Indeed the change of variable gives
$\ddt F_{1/2}=\sqrt2\ddt z/Y$ and
$\ddt G_{1/2}=\sqrt2\ddt z/((1+z^2)Y)$, while
\[
 \ddt\!\left(\frac{zY}{1+z^2}\right)
      =\left(\frac{2}{1+z^2}-1-z^2\right)\frac{\ddt z}{Y}.
\]
Use $\ddt B_{z^4}(a/4,1/2)=4z^{a-1}\ddt z/Y$ and the values at
zero to obtain \eqref{eq:beta-lemniscatic}. At $t=11/14$ take
$\ell=11$ and $r=3$. By Proposition~\ref{prop:beta-one} and
Corollary~\ref{cor:beta-rank} the two incomplete elliptic integrals
are algebraically independent over $D_3^+$. They arise from two
entries of the table by an invertible affine change of coordinates,
so they contribute no further rank over a table containing those
entries.

Every elliptic curve over $\A$ with complex multiplication satisfies
the complete-period hypothesis of Theorem~\ref{thm:endpoint-rank}.
Let the imaginary quadratic endomorphism field $K$ have
discriminant $-d$, class number $h$, unit group of order $w$ and
quadratic character $\epsilon$. Take a nonzero period $\Omega$
of a nonzero algebraic holomorphic differential, and let $\Lambda$
be its period lattice. Since $\Lambda\otimes_\Z\Q=\Omega K$,
the lattice $\Omega\mathfrak a$ is commensurable with $\Lambda$
for each fractional ideal $\mathfrak a$ of $K$. This also covers
curves whose endomorphism ring is a nonmaximal order.

The Weierstrass invariants of $\Omega\mathfrak a$ in this
normalization are algebraic. Indeed, choose a positive integer
$n$ with $n\Lambda\subset\Omega\mathfrak a$. The scaling law gives
algebraic invariants for $n\Lambda$. Quotient the corresponding
elliptic curve by the finite subgroup of torsion points and take
the differential descending from the original one. This gives
the assertion for $\Omega\mathfrak a$. By the scaling law for the
lattice discriminant,
$\Delta(\mathfrak a)\in\A^\times\Omega^{12}$.
Apply this to both lattice factors for each ideal class in the
Chowla--Selberg product formula of \cite[\S3, pp.~4--5]{Gross}.
We obtain
\begin{equation}\label{eq:beta-CM}
   \Omega^{24h}\in\A^\times(2\pi)^{12h}
      \prod_{\substack{0<a<d\\(a,d)=1}}\Gamma(a/d)^{6w\epsilon(a)} .
\end{equation}
Thus $\Omega\in D_3$. To obtain the second-kind periods, use a
nonrational CM endomorphism to split first de Rham cohomology
into the two conjugate eigenlines. Comparison commutes with this
endomorphism, so the period vector of an algebraic generator of
each line is a scalar multiple of an algebraic eigenvector. The
scalar on the holomorphic line is an algebraic multiple of $\Omega$.
The cup product pairs the two lines nondegenerately, so the two
scalars multiply to a nonzero algebraic multiple of $2\pi i$.
The scalar on the other line therefore belongs to $D_3$ as well.
This verifies the complete-period hypothesis.

For instance, on a single CM elliptic curve over the real algebraic
numbers, suppose all the marked differences are real points of
rational rank $r$ modulo torsion. Write $K=\Q+\Q\theta$ with
$\theta\ne\bar\theta$. Conjugate a $K$-linear relation on these
differences and subtract. Division by $\theta-\bar\theta$ gives a
rational relation with the coefficients of $\theta$. Substitution
gives the rational relation with the constant coefficients.
Thus the points have rank $r$ over $K$ as well. An invertible
matrix over $K$ gives a change of coordinates up to isogeny on the
power of the elliptic curve, taking the product point modulo torsion
to one with the first $r$ entries independent and the rest zero.
If the connected subgroup generated in the first $r$ factors were
proper, complete reducibility would provide a nonzero homomorphism
to the original curve killing this subgroup. This would give a
nontrivial $K$-linear relation. Hence $\dim D_R=r$ and the full
first- and second-kind list has increment $2r$. In the presence
of isogenous curves or other Fermat factors one must still take
the joint product point as in Theorem~\ref{thm:endpoint-rank}.
Third-kind differentials with moving poles require the relative
cohomology and pairing of Section~\ref{sec:elliptic}.

%% file: elliptic.tex
\section{Elliptic integrals of three kinds and relations among endpoints}
\label{sec:elliptic}

For algebraic $0<m<1$ let $C_m$ be the smooth projective curve with
affine equation $y^2=f(x)=x(1-x)(1-mx)$, with origin at infinity.
Put
\[
 Q=(0,0),\qquad X_i=(s_i,y_i),\quad y_i=\sqrt{f(s_i)}>0,\qquad
 R_i=X_i-Q .
\]
Here $s_i\in\A\cap(0,1)$. Index the points separately on each curve.
Suppressing $m$, write $\omega=\omega_m$, $\eta=(1-mx)\omega$,
$F_i=F_m(s_i)$, $G_i=G_m(s_i)$ and $P_{ij}=P_m(s_i,s_j)$.
The complete values are $K,E$ and the complementary values are
$K',E'$ at $1-m$. We integrate on the positive real branch
\cite[\S19.2]{DLMF}.

\begin{theorem}[Independent endpoints]\label{thm:ordinary-triangle}
Take a finite list of pairwise geometrically nonisogenous non-CM
curves $C_m$. On each curve take $r_m$ points $R_i$ independent
modulo torsion. Under the hypotheses of Theorem~\ref{thm:main}
the following lists together are algebraically independent over
$D_4^+=D_4(\log\A^\times)$.
\begin{equation}\label{eq:triangle}
 K,\ E,\ K',\qquad F_i,\ G_i\quad(1\le i\le r_m),\qquad
 P_{ij}\quad(1\le i\le j\le r_m).
\end{equation}
The transposed entries, $E'$ and $P_m(1,s_j)$ belong to the field
generated by the displayed lists over the base.
\end{theorem}

Logarithm branches are immaterial here because $\pi\in D_4$.
The full square thus adds $\sum_m r_m(r_m+1)/2$ independent entries
to the ordinary integrals. For dependent endpoints, whether one can
simply replace $r_m$ by the rank of the points depends on the base
field. Theorem~\ref{thm:dependent} gives both formulas.

\subsection{An explicit supply of curves and points}
\begin{lemma}\label{lem:legendre-points}
Every finite list in \eqref{eq:ell-list} satisfies the curve and
point conditions of Theorem~\ref{thm:ordinary-triangle}.
\end{lemma}
\begin{proof}
At $m=1/p$ change coordinates to $X=mx$, $Y=my$. Then
\[
 Y^2=X(X-m)(X-1),\qquad
 j(C_m)=256\frac{(p^2-p+1)^3}{p^2(p-1)^2}.
\]
The $j$-invariant is nonintegral at $p$, which excludes CM.
For an odd prime $p'<p$ the $j$-invariant at $1/p'$ is integral
at $p$. Potential good reduction is equivalent to integrality of
$j$ and is preserved by isogenies and extensions. Thus the two
curves are geometrically nonisogenous \cite{SilAdv,Silverman}.

For fixed $p$,
\[
 f(1/\ell_i)=\frac{(\ell_i-1)(p\ell_i-1)}{p\ell_i^3}.
\]
Its valuation at $\ell_i$ is $-3$, whereas all preceding expressions
are units there by the spacing of the primes. Working backwards shows
that the square classes are independent. Write $c=v_2(p-1)$.
At $X=1/(p\ell_i)$ we have $v_2(X)=0$ and
$v_2(X-1),v_2(X-m)\ge c$. Since $\ell_i\equiv1\bmod(p-1)$,
$v_2(\ell_i^2-1)>c$, and hence $v_2(X^2-m)=c$. The duplication
formula is
\begin{equation}\label{eq:doublecurve}
 X(2P)=\frac{(X^2-m)^2}{4X(X-1)(X-m)} .
\end{equation}
The first doubling gives valuation at most $-2$. Each subsequent
doubling lowers it by exactly two. Thus $X_i$ is nontorsion.
If an integral combination of these points were torsion, changing
one radical sign and subtracting would make twice the corresponding
multiple of the point torsion. All coefficients must vanish.
Since $Q$ has order two, the same holds for the $R_i$.
\end{proof}

\subsection{Periods, relative paths and poles}
The classes of $\omega,\eta$ form a basis of $H^1_{\deR}(C_m)$.
Indeed $\eta$ has a double pole at infinity and residue zero.
If it differed from a holomorphic form by an exact form, a primitive
would have just one simple pole, impossible in genus one.
Take rational half-cycles over $[0,1]$ and $[1,1/m]$, using negative
imaginary $y$ on the second interval. The period matrix and its
determinant are
\begin{equation}\label{eq:legendre-det}
 \begin{pmatrix}K&E\\iK'&i(K'-E')\end{pmatrix},\qquad
 \delta=i\{K(K'-E')-EK'\}=-i\pi/2 .
\end{equation}
For the second row substitute $x=(1-(1-m)u^2)^{-1}$,
then $u=\sin\theta$. After division by $i$ the second integrand is
$(1-m)\cos^2\theta/(1-(1-m)\sin^2\theta)^{3/2}$.
Subtract the derivative of
$(1-m)\sin\theta\cos\theta/\sqrt{1-(1-m)\sin^2\theta}$
to obtain the integrand of $K'-E'$. The determinant follows from
Legendre's relation \cite[(19.7.1)]{DLMF}.

Put $A_j=y_j/s_j$. Since $Q=-Q$,
\[
 S_j=X_j+Q=R_j=\left(\frac1{ms_j},-\frac{y_j}{ms_j^2}\right),
 \qquad \xi_j=\frac{2A_j\omega}{1-ms_jx}.
\]
The residues of $\xi_j$ at $S_j,-S_j$ are $1,-1$, respectively,
and it has no other poles. Both abscissas exceed $1$.

For each row $i$ let $J_i$ be its retained pole labels, counting
each unordered pair at most once, diagonals allowed. In
\[
 H^1(C_m\setminus\{\pm S_j:j\in J_i\},\{Q,X_i\})
\]
take the inverse image of the antisymmetric residue line for each
pair, that is, of their direct sum. Each one-pair cohomology system
contains the compact relative system. Identify these copies in the
direct sum of the one-pair systems. Restricting to the common open
curve induces the identity on the compact subobject and the direct
sum of the residue lines on the quotient, giving precisely the required
inverse image. Dually, in homology take the fibre product over the
common compact quotient. With no poles use the compact system itself.

This gives just one unit and one pair of ordinary columns per row.
The dimension is $3+|J_i|$, and the path reads
\[
       1,\quad F_i,\quad G_i,\quad (2A_jP_{ij})_{j\in J_i}.
\]
Choose endpoint data with difference one for the unit. For $\eta$
remove infinity temporarily and use zero endpoint data. Localization
and the zero residue at infinity give descent to the original
relative system. Here we require compatible realizations of the
marked smooth pairs, residue maps, relative duality and subquotients
in all three theories.

Fix a number field $k$ containing the markings and put
$V_m=T_2(C_m)\otimes_{\Z_2}\Q_2$. On the kernel $N$ of the
joint action on the $V_m$ the displacement $x_i\in V_m$ of the
compact relative path is the restriction of the Kummer cocycle of
$R_i$. Translate the path to start at the origin, lift it by $[2^a]$
starting there and compare the lifted endpoint with its Galois
translate. Their difference is the cocycle modulo $2^a$.
For closed paths this construction identifies the absolute layer
with the Tate module.

The homology of the curve with one pair removed pairs perfectly
into the Tate line with the homology of the compact curve relative
to that pair, by ordinary and compactly supported duality.
The difference on the dual side is $2R_j$, so its displacement on
$N$ is $2x_j$. Pair a lift of an absolute vector $v$ with a lift
of the pole path before and after the action. The puncture loop
annihilates the absolute part on the dual side. Invariance therefore
makes the displacement from the absolute layer to the puncture line
equal to $\pm2\langle x_j,v\rangle$, with the alternating Weil form.
Absorb this nonzero factor in the central coordinates for the group
calculation only. Multiplication on $N$ then has the form
\begin{equation}\label{eq:ell-product}
 (x,z)(y,w)=
 \bigl(x+y,(z_{ij}+w_{ij}+\langle x_j,y_i\rangle)_{i,\ j\in J_i}\bigr).
\end{equation}
Changing lifts adds linear terms to the central coordinates and
does not change the commutator. For the relation between third-kind
integrals and $1$-motives see \cite[Theorems~3.4 and~4.1]{Bertolin}
and \cite[\S\S3--4]{BP}.

\subsection{Moving the new rows while fixing old coefficients}
\label{sec:ell-action}
Over every finite extension of $k$ the joint open image theorem
of Lombardo~\cite[Theorem~1.1]{Lombardo} gives an open absolute image
in the product with equal determinants. For one curve one can add a
geometrically nonisogenous non-CM curve and project. In particular
the image contains a common scalar $aI$, $a\ne1$, and independent
open subgroups of the $\mathrm{SL}(V_m)$.

For each curve the Kummer classes are independent in $H^1(k,V_m)$.
If a combination is a coboundary, clear the dyadic denominators of
the coefficients and the cobounding vector. Reducing modulo $2^h$,
the Kummer sequence makes the corresponding integral combination
divisible by $2^h$ in $C_m(k)$, with coefficients taken modulo $2^h$.
Mordell--Weil finite generation then gives a relation in the dyadic
completion of the free quotient. Independence modulo torsion forces
all coefficients to vanish. The same proof works over any finite
extension. If a combination is zero on $N$, it descends to a
cocycle $b$ on the absolute image. Comparing the two orders of $g$
and $aI$ gives
\[
                     (a-1)b(g)=(g-1)b(aI),
\]
so it is a coboundary, again forcing the zero combination.

The span of the first displacements of $N$ in
$\bigoplus_m V_m^{r_m}$ is stable under the absolute image.
Subtract the identity from upper and lower elementary matrices
in one factor to obtain nonzero multiples of the two off-diagonal
matrix units. Products give the diagonal units, with zero action
on every other factor. Hence the span is a sum of
$V_m\otimes W_m$. If $W_m\subsetneq\Q_2^{r_m}$, a nonzero form
annihilating it gives precisely the excluded combination.
Thus the span is full. Integer multiples of a basis of displacements
give a Zariski dense subgroup of the vector group.

Take now the finitely many old coefficients in a putative relation.
We may remove terminal algebraic extensions when proving independence.
By Lemma~\ref{lem:finite-tensor} and
Sections~\ref{sec:gamma-coeff} and~\ref{sec:beta-coeff}, the old row
may be taken on one system with solvable arithmetic image,
including any finite list of logarithms of algebraic numbers.
Let $H$ be the simultaneous arithmetic image on all systems,
and identify $N$ with its image in $H$. Choose $d$ so that
$H^{(d)}$ in the derived series acts trivially on the old system.
The closure on the absolute and first translation layers contains
\[
              \prod_m\bigl(\mathrm{SL}(V_m)\ltimes V_m^{r_m}\bigr).
\]
Indeed all translations occur in the closure, so we can remove the
translation part of any lift. This product is perfect over an
algebraic closure in characteristic zero. Use commutators of diagonal
and elementary matrices for the linear layers and of diagonal elements
and translations for the vector layers. Since taking commutators is
a regular map, the closure of the image of each fixed derived subgroup
still contains the product.

For the central step we need commutators in the actual kernel.
Set $N_e=N\cap H^{(e)}$. Since $[H^{(e)},N_e]\subset N_{e+1}$,
the next translation span contains all $(g-1)v$ with $g$ in the
linear closure at stage $e$ and $v$ in the current span.
Every $\mathrm{SL}_2$ factor survives, so induction shows that the
displacements of $N_d$ still span. By \eqref{eq:ell-product} the
central commutator is
\begin{equation}\label{eq:ell-bracket}
                \langle x_j,y_i\rangle+\langle x_i,y_j\rangle .
\end{equation}
For $i\ne j$ take $x$ supported on $j$ and $y$ on $i$. For $i=j$
we obtain twice the pairing. Bilinearity allows this calculation on
the spans. These commutators have zero first coordinate and their
central coordinates span the retained triangles on all curves.
Their powers give the corresponding central vector groups in the
closure. Removing first the central coordinates and then the
first displacements now allows all special linear matrices and
arbitrary path rows $(1,v_i,z_i)$ simultaneously with the old row
fixed. This assertion concerns only the specified rows. Pole
coordinates on closed paths need no independent variation.

\subsection{One row for a period matrix}
For $M=\left(\begin{smallmatrix}X&Y\\ Z&W\end{smallmatrix}\right)$ put
\[
 h_{nbj}(M)=[t^b](X+tZ)^{n-j}(Y+tW)^j,\qquad 0\le b,j\le n.
\]
These pair the $j$-th monomial column of $\Sym^n$ with the row
$[t^b](e_1+t e_2)^{\otimes n}$. At $M=uv^{\rm t}$ one gets
\begin{equation}\label{eq:ell-top}
 h_{nbj}(uv^{\rm t})=\binom nb u_1^{n-b}u_2^b v_1^{n-j}v_2^j.
\end{equation}
The kernel of restriction to rank-one matrices is $(XW-YZ)$.
After replacing $XW$ by $YZ$, monomials with no factor $XW$ are
determined by their row and column degrees. Thus \eqref{eq:ell-top}
gives a basis modulo determinant multiples in each degree. Reducing
the degree by two at a time expresses every polynomial as a linear
combination of the $h_{nbj}$ over the polynomial ring in the determinant.

These functions are independent on $\mathrm{SL}_2$. In a relation
take the highest degree $n$ and substitute
$L\operatorname{diag}(t,t^{-1})R$ with $L,R\in\mathrm{SL}_2$.
The coefficient of $t^n$ is given by \eqref{eq:ell-top} with $u$ the
first column of $L$ and $v^{\rm t}$ the first row of $R$. These range
independently over all nonzero vectors, so the top coefficients vanish.
Descend in degree. Taking one copy of $\Sym^n$ for each $(n,b)$,
the sum of the indicated rows has translates spanning the full dual
of the direct sum.

Clear the old denominators in a proposed relation. Substitute $\delta$
for the determinant using \eqref{eq:legendre-det} and expand in these
row functions. A nonzero polynomial in $X,Y,Z$ and the incomplete
integrals remains nonzero, as one sees by putting
$W=(\delta+YZ)/X$ after inverting $X$. Repeat for each curve.
Place the old coefficients on a common cyclic row. For each path
take a sufficiently high symmetric power, homogenizing with the unit
column. By interpolation the rows $(1,v_i,z_i)^{\otimes d_i}$ span
the corresponding dual. Section~\ref{sec:ell-action} allows these
rows and the period matrices to vary together with the old row fixed.
Further arithmetic translates span the dual on the old factor as
well. At least one coefficient has nonzero actual reading, so the
algebraic column of the relation is nonzero. Clear the denominators
of the Betti row and apply the fixed line test \eqref{eq:fixed}.
This contradiction proves independence in \eqref{eq:triangle},
since algebraic extensions of the coefficient field preserve
transcendence degree.

\subsection{An exchange identity and reduction of ordinary integrals}\label{sec:ell-ordinary}
\begin{lemma}\label{lem:ell-exchange}
Let $A(t)=\sqrt{f(t)}/t$. For $0<s,t<1$ we have
\begin{equation}\label{eq:ell-exchange}
\begin{aligned}
 &A(t)P_m(s,t)-(A(t)+G_m(t))F_m(s)\\
 &\qquad =A(s)P_m(t,s)-(A(s)+G_m(s))F_m(t).
\end{aligned}
\end{equation}
The identity extends continuously to $s=1$.
\end{lemma}
\begin{proof}
Take $u=F_m(s),v=F_m(t)$. The derivative of the left-hand side
with respect to $u$ is $ms\sqrt{f(t)}/(1-mst)-G_m(t)$.
Differentiate with respect to $v$. The denominator is $(1-mst)^2$
and the numerator is
\[
 \begin{aligned}
 &msf'(t)(1-mst)+2m^2s^2 f(t)-(1-mt)(1-mst)^2\\
 &\qquad=-1+m(s+t)-2m^2st+m^2st(s+t)-m^2s^2t^2 .
 \end{aligned}
\]
This is symmetric. The original left-hand side tends to zero on
both axes. At $t=0$ use $P_m(s,t)-F_m(s)=O(t)$ and
$A(t)=O(t^{-1/2})$. Integration over a rectangle gives the identity.
\end{proof}

Since $A(1)=0$,
\[
 P_m(1,t)=\frac{(A(t)+G_m(t))K-EF_m(t)}{A(t)} .
\]
As $A(t)\ne0$ for interior arguments, \eqref{eq:ell-exchange}
also recovers the transposed entries. Equation~\eqref{eq:legendre-det}
gives $E'$. This completes the proof of Theorem~\ref{thm:ordinary-triangle}.

For any finite list choose a basis among the points modulo torsion
and write $R_i=\sum_a c_{ia}R_a$ in $C_m(\A)\otimes_{\Z}\Q$.
After clearing denominators and killing the residual torsion,
the corresponding degree-zero divisor on the $X_i,X_a,Q$ is
principal \cite[III, Corollary~3.5]{Silverman}.
For the zero divisor the real paths already cancel in pairs.
Otherwise take a function with this divisor. On the projective line
choose a path from infinity to zero whose interior avoids the branch
values and the image of the pole of $\eta$.
The sum of the lifted paths has the prescribed boundary, with
ramification multiplicities at the endpoints.
The trace of $\omega$ is holomorphic on the line, hence zero.
The trace of $\eta$ has no residues and is the differential of a
rational function over $\A$. Its primitive is regular at zero and
infinity since the support of the divisor avoids the point at infinity
of the curve. The two trace integrals are thus zero and an algebraic
number, respectively. Subtracting the lifted chain leaves a closed
chain with periods given by \eqref{eq:legendre-det}.
All ordinary entries therefore belong to the field of the complete
periods and the ordinary entries at the basis points. In particular
the closed first-kind period here is real, whereas $iK'$ is not.
There is a $q_i\in\Q$ such that
\[
             F_i-\sum_a c_{ia}F_a=q_i K .
\]

\subsection{Arbitrary endpoints and logarithmic terms}
Keep $V=\A^\times\otimes_\Z\A$ and the additive notation $[x]$.
As in \eqref{eq:logquot} let $\Lambda\subset V$ be the $\A$-span of
all $[p]$, the vectors in \eqref{eq:unit-vector} and the logarithmic
vectors of all $F_\nu$ of order one. Each first-order series contributes
the whole linear combination given by its Fourier formula, which
need not supply the individual logarithms. Put
\[
 B=D_4(K,E,K',F_i,G_i:\text{all chosen curves and endpoints}),
 \qquad B^+=B(\log\A^\times).
\]
On each curve put $c_i=(c_{ia})_a$. The pole divisor
$\mathcal D_j=(R_j)-(-R_j)$ has class $2R_j$. Choose $N_j>0$
with integral $N_j c_{jb}$ and
$2N_j R_j-\sum_b(2N_j c_{jb})R_b=0$. Thus there is
$g_j\in\A(C_m)^\times$ such that
\begin{equation}\label{eq:pole-divisor}
 \operatorname{div}g_j=N_j\Big(\mathcal D_j-\sum_b c_{jb}\mathcal D_b\Big),
 \qquad L_{ij}=\frac1{2N_j}\left[\frac{g_j(X_i)}{g_j(Q)}\right]\in V .
\end{equation}
For basis points take $N_b=1$ and $g_b=1$. Raising two choices
to a common multiple of the clearing integers makes the quotient of
the resulting functions constant. With the basis fixed, $L_{ij}$ is
independent of all these choices.

\begin{theorem}[Rank at dependent endpoints]\label{thm:dependent}
Under the curve and realization hypotheses of
Theorem~\ref{thm:ordinary-triangle}, allow arbitrary finite lists of
interior algebraic arguments, including repetitions and torsion.
On each curve take a basis modulo torsion from the listed points
and denote its size by $r_m$.
For any selection of ordered pairs, the joint transcendence degree
of the corresponding $P_{ij}$ over $B$ is the rank of the vectors
\begin{equation}\label{eq:dependent-rank}
 \left(c_i c_j,\ L_{ij}+\sum_b c_{jb}L_{bi}\bmod\Lambda\right)
 \quad\text{in}\quad
 \bigoplus_m\Sym^2(\A^{r_m})\ \oplus\ (V/\Lambda).
\end{equation}
The first component lies in the summand of its curve, with the
product taken as a product of linear polynomials. The second
component uses the same quotient for all curves. Over $B^+$ retain
only the first component. In particular the full squares together
add to the transcendence degree over $B$ the quantity
\begin{equation}\label{eq:dependent-square}
 \sum_m\frac{r_m(r_m+1)}2+
 \dim_{\A}\langle L_{ij}\bmod\Lambda:\text{all curves and pairs}\rangle .
\end{equation}
\end{theorem}
\begin{proof}
By their residues the differentials
$N_j(\xi_j-\sum_b c_{jb}\xi_b)-\ddt\log g_j$ are holomorphic.
Write them as $\lambda_j\omega$, $\lambda_j\in\A$.
Normalize $g_j(Q)=1$. Its divisor and normalizing value are real,
so $g_j$ equals its complex conjugate. It has no zero or pole on the
real oval above $0\le x\le1$ and is positive there. The product
$g_j(P)g_j(-P)$ has trivial divisor and equals one at $Q$.
By positivity, $g_j(1,0)=1$. We may take the real logarithm along the path,
with zero increment over the complete half-period.

Use $\mathcal L([u])=\log u$ on positive algebraic arguments and
extend linearly. For general arguments take readings modulo $\A\pi$.
Set $T_{ij}=A_jP_{ij}-(A_j+G_j)F_i=T_{ji}$.
Integrate the differential identity first up to $1$.
By \eqref{eq:ell-exchange} and $K>0$,
\[
 \frac{\lambda_j}{2N_j}=(A_j+G_j)-\sum_b c_{jb}(A_b+G_b)-q_jE .
\]
Integrating to $s_i$ now gives
$T_{ij}=\sum_b c_{jb}T_{ib}+\mathcal L(L_{ij})-q_j EF_i$.
Exchange the indices of $T_{ib}$ and reduce a second time to get
\begin{equation}\label{eq:ell-affine}
\begin{aligned}
 T_{ij}={}&\sum_{a,b}c_{ia}c_{jb}T_{ab}
       +\mathcal L\Big(L_{ij}+\sum_b c_{jb}L_{bi}\Big)\\
       &{}-q_jEF_i-q_iEF_j+q_iq_jEK .
\end{aligned}
\end{equation}
Symmetry implies equality of the two logarithmic readings. Their
coefficients are rational and their arguments positive. Clearing
denominators and exponentiating proves symmetry of the formal
logarithmic vectors as well.

We check that a finite list of independent vectors modulo $\Lambda$
has algebraically independent readings over $B$. At $D_1$ this is
\eqref{eq:logquot}. In particular the selected weight-two and higher
entries are independent over the field of all algebraic logarithms
and the boundary values, since their detecting translations fix
every such logarithm. At $D_2$ the double sums remain independent over
this enlarged field by Corollary~\ref{cor:double}.
The ranks in Theorems~\ref{thm:gamma-rank} and~\ref{thm:endpoint-rank}
are unchanged by adjoining these logarithms. In both steps choose the
same column basis before and after enlargement. The remaining entries
are algebraic over this basis and the earlier, smaller field.
Finally apply Theorem~\ref{thm:ordinary-triangle} to the ordinary
entries and use the trace reduction above. At every step we used
the following elementary fact. If $z$ is independent over $k$ and
$w$ is independent over $k(z)$, then $z$ remains independent over
$k(w)$ and its algebraic extensions. Only finitely many coefficients
occur in any proposed relation.

Choose a basis for the logarithmic vectors of \eqref{eq:ell-affine}
modulo $\Lambda$. The readings of this basis and the $T_{ab}$ on the
triangle of basis points are jointly independent over $B$, since the
triangle is independent over $B^+$. Affine linear forms in independent
variables have transcendence degree equal to the rank of their linear
parts, by completing independent rows to an invertible matrix.
Each $A_j$ is nonzero, so replacing $T_{ij}$ by $P_{ij}$ leaves the
field unchanged. This proves \eqref{eq:dependent-rank}.
In the full square the basis pairs have zero logarithmic part and
give all the symmetric directions. Subtract these first. The pairs
$(b,i)$ give $L_{bi}$ since $L_{ab}=0$, and subtraction now recovers
each $L_{ij}$ from $(i,j)$. This proves \eqref{eq:dependent-square}.
\end{proof}

The dependence on the choice of basis can be described explicitly.
Write $M_{ij}=L_{ij}+\sum_b c_{jb}L_{bi}$ and set
$U_{ij}=T_{ij}+(E/K)F_iF_j$. Since $\sum_a c_{ia}F_a=F_i-q_iK$,
\eqref{eq:ell-affine} becomes
\[
 U_{ij}=\sum_{a,b}c_{ia}c_{jb}U_{ab}+\mathcal L(M_{ij}).
\]
Use primes for a second point basis. Expanding each $U_{a'b'}$
in the first basis and cancelling the common bilinear part gives
\[
 M'_{ij}=M_{ij}-\sum_{a',b'}c'_{ia'}c'_{jb'}M_{a'b'} .
\]
As above, exponentiation gives the identity in $V$. Since $M$ is
symmetric, the correction is a linear function of $c'_i c'_j$.
The two sets of vectors in \eqref{eq:dependent-rank} thus differ by
an invertible triangular transformation. In particular the correction
vanishes on every relation among the symmetric components.

The formula does not give a uniform algorithm for membership in
the infinite span $\Lambda$.

\subsection{When the point rank alone does not suffice}
\begin{example}\label{ex:ell-strict}
Take $m=1/3$, $d=\sqrt{1-m}$, $t=1/(1+d)$ and $s=1/(2\alpha)$,
where $\alpha>1$ satisfies $\alpha^5-\alpha-1=0$.
In coordinates $X=mx,Y=my$, the tangent at the pole
$S=(1+d,-d(1+d))$ of the $t$-differential has slope $-(1+d)$
and passes through $(1,0)$. Hence $2S=(1,0)$. Take
\[
        g=\frac{Y+(1+d)(X-1)}{Y-(1+d)(X-1)} .
\]
The two tangents have the same third intersection, so
$\operatorname{div}g=2(S)-2(-S)$ and $g$ has degree two.
Substitution gives $g(Q)=-1$ and $g(X_t)=-d$. Thus
$L_{tt}=[d]/4\in\Lambda$, since $d^2=2/3$. On the other hand
$\alpha$ is a unit and the $X$ coordinate of $X_s$ has dyadic
valuation $-1$. By \eqref{eq:doublecurve} each doubling lowers it
by two. The point rank is one, with basis indexed by $s$.

Let $k_{\rm sol}$ be the maximal solvable extension of $\Q$.
Every generator of $\Lambda$ uses only arguments in this field.
Equation~\eqref{eq:unit-vector} uses cyclotomic numbers and the
first-order formula in Section~\ref{sec:tensor} additionally uses
radicals of rational numbers. The polynomial $x^5-x-1$ is
irreducible modulo $3$ and factors modulo $2$ as
$(x^2+x+1)(x^3+x^2+1)$. Both reductions are squarefree.
The Galois group thus contains a $5$-cycle and, by cubing the
second permutation, a transposition. Conjugating the edge of this
transposition by the cycle gives a connected graph, so the group
is $S_5$. Over $k_{\rm sol}$ it becomes $A_5$, which is still
transitive. Thus $s$ has degree five over $k_{\rm sol}$.

If $g(X_s)/g(Q)$ belonged to $k_{\rm sol}$, the degree of $g$ would
bound the degree of $X_s$ by two, a contradiction. Nor does any
nonzero integral power of this quotient belong to $k_{\rm sol}$,
which is closed under radicals. Tensoring first with $\Q$ and then
extending scalars to $\A$ gives $L_{st}\notin\Lambda$.
Here $s$ is the basis index, so $L_{ss}=L_{ts}=0$.
The four entries therefore add two independent values over $B$
and one over $B^+$. A single logarithm accounts for the difference.
This occurs already on the first curve in \eqref{eq:ell-list}.
\end{example}

\subsection{Changing the base field}\label{sec:base-change}
The logarithmic contribution in \eqref{eq:dependent-rank} depends on
the ground field. In general we must first adjoin the ordinary
integrals and then measure the remaining logarithms over that field.

\begin{proposition}\label{prop:kernel}
Let $\A(\pi)\subseteq k\subseteq\C$. On each curve choose a basis
modulo torsion from the listed points. Let $H$ consist of $K,E,K'$
on each curve and the $F_a,G_a$ at the basis points. Put
\[
 F=k_{\rm ord}=k(H),\qquad
 k_{\log}=k\bigl(\mathcal L(L_{ij}):\text{all curves and endpoint pairs}\bigr).
\]
By the trace reduction in Section~\ref{sec:ell-ordinary}, $F$
contains the ordinary integrals at all the listed endpoints.
For each selected ordered pair $\sigma=(m,i,j)$ put
\[
 P_\sigma=P_{ij},\qquad u_\sigma=c_i c_j,\qquad
 \ell_\sigma=\mathcal L\Big(L_{ij}+\sum_b c_{jb}L_{bi}\Big),
\]
where $u_\sigma$ belongs to the corresponding summand of
$\bigoplus_m\Sym^2(\Q^{r_m})$. Define
\[
 \mathcal K=\left\{\sum_\sigma a_\sigma\ell_\sigma:
 a_\sigma\in\Q,\quad\sum_\sigma a_\sigma u_\sigma=0\right\}.
\]
If the basis entries $P_{ab}$ with $a\le b$ on all the curves are
jointly algebraically independent over $k_{\log}(H)$, then
\begin{equation}\label{eq:kernel-rank}
 \trdeg_F F(P_\sigma:\sigma\text{ selected})
    =\rk_\Q(u_\sigma)_\sigma+\trdeg_F F(\mathcal K).
\end{equation}
Thus the $N$ selected values are algebraically independent over $F$
exactly when the right side equals $N$. If, in addition, $H$ is
algebraically independent over $k(\mathcal K)$, then
\begin{equation}\label{eq:kernel-exchange}
 \trdeg_F F(\mathcal K)=\trdeg_k k(\mathcal K).
\end{equation}
In particular, both formulas hold if $k\subseteq D_4^+$ and the
curves and basis points satisfy the hypotheses of
Theorem~\ref{thm:ordinary-triangle}.
\end{proposition}
\begin{proof}
Since $T_{ij}=A_jP_{ij}-(A_j+G_j)F_i$ and $A_j\ne0$, replacing
$P_{ij}$ by $T_{ij}$ preserves the field generated over $F$.
Choose $I$ so that $(u_\sigma)_{\sigma\in I}$ is a basis for
the span of the selected rows. In \eqref{eq:ell-affine} subtract
a rational combination of basis rows from each remaining row
to eliminate its symmetric component. The resulting relations
form a basis of the rational relation space of the $u_\sigma$.
Each remaining value differs from its corresponding logarithmic
sum by an element of $F$. Hence, without any independence assumption,
\[
 F(P_\sigma:\sigma\text{ selected})=F(\mathcal K)(P_\sigma:\sigma\in I).
\]
Over $k_{\log}(H)$ the basis rows are affine forms of full row rank
in the normalized upper triangular entries. Under the first hypothesis
these forms are algebraically independent over that field, hence
over $F(\mathcal K)$. This gives \eqref{eq:kernel-rank}.

Under the second hypothesis, computing $\trdeg_k k(H,\mathcal K)$
in the two orders and cancelling $|H|$ gives \eqref{eq:kernel-exchange}.
In the final case $k_{\log}\subseteq D_4^+$, and
Theorem~\ref{thm:ordinary-triangle} gives joint independence of $H$
and the basis triangle over $k_{\log}$. The change of basis following
Theorem~\ref{thm:dependent} leaves $\mathcal K$ unchanged.
\end{proof}

\noindent\textit{The extra hypothesis in \eqref{eq:kernel-exchange}.}
Take $m=3/4$ and $s_1=2/3$. By the tangent calculation of
Example~\ref{ex:ell-strict}, $R_1$ has order four. Thus the basis
triangle is empty, $u_{11}=0$ and $\ell_{11}=-(\log 2)/4$. Here
\[
               P_{11}=\tfrac34 K_m-\tfrac12\log 2.
\]
Indeed $x\mapsto(1-x)/(1-mx)$ interchanges the two halves of the
integration path, so $F_1=K_m/2$. With $d=1/2$ the function $g$
in Example~\ref{ex:ell-strict} satisfies
$\ddt\log g=(2/(1-x/2)-3)\omega$ by differentiation.
Integrating the logarithmic derivative along the path gives
$2P_{11}-3F_1=\log(g(X_1)/g(Q))=-\log 2$.

Under the hypotheses of Theorems~\ref{thm:independence}
and~\ref{thm:ordinary-triangle}, $K_m$ and $\log 2$ are algebraically
independent over $\A(\pi)$. For $k=\A(\pi,K_m+\log 2)$, the number
$\log 2$ is transcendental over $k$ but belongs to $F$. Both sides
of \eqref{eq:kernel-rank} are zero, while the right side of
\eqref{eq:kernel-exchange} is one.

\begin{example}[A product relation]\label{ex:product}
Put $x=\log2$, $y=\log3$ and $k=\A(\pi,xy)$. On each of $m=3/4$
and $m=5/9$ take one argument $t=1/(1+\sqrt{1-m})$.
The $j$-invariants are nonintegral at $3$ and $5$, respectively,
and the first is integral at $5$, so the curves are non-CM and
geometrically nonisogenous. The tangent calculation of
Example~\ref{ex:ell-strict} holds for every $0<m<1$.
Both symmetric rows vanish. Their logarithmic readings are
$-x/4$ and $(x-y)/4$. By Theorem~\ref{thm:independence},
$x,y$ are independent over $\A(\pi)$, so they add only one to
the transcendence degree over $k$. Yet the automorphisms
$x\mapsto ax$, $y\mapsto a^{-1}y$ for $a\in\Q^\times$ fix $k$
and give infinitely many images of each nonzero algebraic linear
combination of $x,y$. Thus no such combination is algebraic
over $k$. Removing only old linear directions would count two.
Under the hypotheses of Theorem~\ref{thm:ordinary-triangle},
\eqref{eq:kernel-rank} and \eqref{eq:kernel-exchange} show that
the two third-kind integrals together add one to the transcendence
degree over $F$.
\end{example}

%% file: assembly.tex
\section{Proof of the joint theorem}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In Section~\ref{sec:dirichlet} the calculation on fourth roots
controls weight one. The cyclotomic character calculation separates
the higher extensions. Applying the weight projections and the single
row of Section~\ref{sec:input} gives independence of
\eqref{eq:Dirichlet}. Proposition~\ref{prop:lerch-relative} gives
\eqref{eq:lerch-rank} together with the column bases.

The field $\mathcal B$ of Section~\ref{sec:binary} contains
$D_1(\log\A^\times)$, so Corollary~\ref{cor:double} gives the
double sums in part~(ii). Place the finitely many coefficients
in a proposed relation in a common mixed Tate system.
Theorem~\ref{thm:gamma-rank} applies with one common denominator
to give \eqref{eq:main-gamma}. The resulting old coefficients are
algebraic over a field obtained from a finite solvable system.
Over $D_3$, Theorem~\ref{thm:endpoint-rank} and Corollary~\ref{cor:beta-rank} reduce each finite
list of compact incomplete beta integrals to a connected abelian
subvariety, giving part~(iii). The same argument handles any finite
union of tables, so coefficients can come from different levels
and endpoints.

Finally Lemma~\ref{lem:legendre-points} and
Theorem~\ref{thm:ordinary-triangle} give independence of the lists
\eqref{eq:ell-list} over $D_4$. For $1\le i,j\le r_p$ the exchange
identity \eqref{eq:ell-exchange} reduces each label to a single
upper triangular entry over the field of the indicated ordinary
integrals. Any relation uses only finitely many curves and points
from the lists, so Theorem~\ref{thm:ordinary-triangle} excludes it.
Setting $s=1$ in \eqref{eq:ell-exchange} eliminates the complete
third-kind values, and \eqref{eq:legendre-det} eliminates $E_{1-1/p}$.
This proves part~(iv).
Each step selected an independent list over the entire preceding
field, as required for joint independence.
\end{proof}

\subsection{Two independence questions}
The column for $\Li_3(1/3)$ is nonexceptional in
\eqref{eq:lerch-rank}. Corollary~\ref{cor:double} adjoins $B_{3,3,2}$
and Theorem~\ref{thm:ordinary-triangle} adjoins $K_{1/3}$.
These three numbers together with $\log 2$ are therefore
algebraically independent. In particular,
\begin{equation}\label{eq:four-slopes}
       1,\quad\Li_3(1/3),\quad B_{3,3,2},\quad K_{1/3},
                        \quad\tfrac{128}{225}(\log2)^4
\end{equation}
are linearly independent over $\Q$. The last entry is the slope
from polynomial division at order seven.

The approximation problem requires this linear independence and
membership of the slopes in a specified field. We first state the
approximation theorem for real slopes subject to those conditions.
Section~\ref{sec:special} then verifies them for \eqref{eq:four-slopes}
and other lists. For $\zeta(7)$ with the order-seven grid the only
independence input needed from Part~I is Theorem~\ref{thm:independence}.

%% file: approx.tex
\section{Two approximations at the same index}\label{sec:approx}

For each $n\ge1$, polynomial long division gives a rational
approximation $R_{7,n}$ to $\zeta(7)$.
Proposition~\ref{prop:integral} expresses $(-1)^n(\zeta(7)-R_{7,n})$
as a positive integral. We study simultaneous approximation to
$\zeta(7)$ by a reduced fraction $b/n$ and a corrected fraction
$R_{7,n}+(-1)^n a/Q_n$, where $a$ is a nonzero integer and
$Q_n>n$ is defined in \eqref{eq:defR}.
Theorem~\ref{thm:common} determines the optimal order of the two
normalized errors and the growth of the reduced denominator of
the corrected fraction along the same sequence of indices.

\subsection{Approximation on a prescribed grid}
For $P\in\Q[x]$ and an integer $s\ge2$, write
\begin{equation}\label{eq:I}
 I_s(P)=\frac1{(s-1)!}\int_0^1
       P(x)\frac{(-\log x)^{s-1}}{1-x}\dd x .
\end{equation}
In Section~\ref{sec:division} we divide the product of the reversed
polynomial and a truncated series by $x-1$. Passing to the limit
gives a rational linear form in $1$ and $\zeta(s)$. For $s\ge4$
and $n\ge1$ the centered derivative of a fourfold convolution
yields four endpoint values $W_h(1)$, only one of which is nonzero,
namely $W_3(1)=Z_n$ (Lemma~\ref{lem:Z}). This gives $P_{s,n}$. Put
\begin{equation}\label{eq:defR}
 Z_n=\frac{(-1)^n}{2}\binom{2n}{n},\qquad
 R_{s,n}=\zeta(s)-I_s(P_{s,n})/Z_n,\qquad
 Q_n=\frac{n^4}{2}\binom{2n}{n}^{5}.
\end{equation}
The finite formulas \eqref{eq:P} and \eqref{eq:Rfinite} below define
$P_{s,n}$ and $R_{s,n}$ without the use of a zeta value. Set
\[
 u_{s,n}=(-1)^n Q_n(\zeta(s)-R_{s,n}),\qquad
 E_s(n)=\min_{m\in\Z}|u_{s,n}-m|.
\]
On the full grid the least absolute error is $E_s(n)/Q_n$.
For fixed $s$ the minimizing correction is nonzero for all large
$n$, since $u_{s,n}\sim\kappa_s n$ by Proposition~\ref{prop:asymp}.
Throughout, $\T=\R/\Z$ and $\dist{y}$ denotes distance to the nearest integer.

For $\zeta(7)$ the conditional result below gives
\begin{equation}\label{eq:opening}
 \min_{\substack{X\le n<2X,\ b,a\in\Z\\(b,n)=1,\ a\ne0}}
 \max\{|n\zeta(7)-b|,|u_{7,n}-a|\}=X^{-1/2+o(1)} .
\end{equation}
The exponent is unchanged if $R_{7,n}$ is
replaced by the approximation with any later start $N\ge n$,
minimizing also over $N$. A zero correction would permit the
uncorrected tail to tend to zero at fixed $n$.

\subsection{The common index}
For an integer $B\ge2$ put $A=B-1$ and
\[
 Q_{B,n}=|Z_n|\left[An\binom{Bn}{n}\right]^4,\qquad
 U_{s,B}(n,e)=(-1)^nQ_{B,n}(\zeta(s)-R_{s;An+e,n}) .
\]
Here $R_{s;N,n}$ denotes the same polynomial construction started
at $N$, as in \eqref{eq:rectangle}. Thus $Q_{2,n}=Q_n$ and
$U_{s,2}(n,0)=u_{s,n}$. We call $N=An$ the initial start for
this grid. The integer $e\ge0$ delays the start without changing
the spacing. We allow a finite list of $d\ge1$ distinct coordinates
of the following two types,
\[
 \begin{array}{lll}
 \text{ordinary}& y_i=n\xi_i,&\xi_i\in\F\cap\R,\\
 \text{polynomial}& y_i=U_{s,B}(n,e_i),&s\ge4,\ B\text{ prime}.
 \end{array}
\]
Distinctness in the second line refers to the pair $(s,B)$.
Both types may refer to the same value. For each coordinate let
$m_i$ be a nonzero integer and put $E_i=|y_i-m_i|$. In the
second line the approximating fraction is
$R_{s;An+e_i,n}+(-1)^nm_i/Q_{B,n}$.

Let $S$ be a fixed finite set of primes, possibly empty. Write
$m_S=\prod_{\ell\in S}\ell^{v_\ell(|m|)}$ for $m\ne0$ and
$n^{(S)}=n/n_S$ for $n>0$. A positive integer is supported on $S$
if all its prime factors lie in $S$. Prescribe
\begin{equation}\label{eq:mainparts}
 n_S=D,\qquad (m_i)_S=P_i,\qquad M=D\prod_{i=1}^d P_i
\end{equation}
with all parts supported on $S$. We may require coprimality
between any selected pairs of $n,m_1,\ldots,m_d$, provided their
prescribed parts are coprime. In particular the ordinary fractions
may all be required to be reduced when $(D,P_i)=1$ for those indices.

Here $\F$ is the curve-period field defined in
Section~\ref{sec:subspace}. Let $\alpha_{s,B}$ be the coefficient
of $n$ in $U_{s,B}(n,0)$ in Proposition~\ref{prop:rays}, namely
\[
  \alpha_{s,B}
 =\frac{B-1/2}{(s-1)!}
    \frac{(4\log(B/(B-1)))^{s-3}}{1-((B-1)/B)^4}.
\]
The one independence condition is
\begin{equation}\label{eq:initialLI}
      1,\qquad (\xi_i)_{i\ \rm ordinary},\qquad
      (\alpha_{s,B})_{(s,B)\ \rm polynomial}
      \quad\text{linearly independent over }\Q.
\end{equation}
For example, an ordinary $\log 2$ cannot accompany the grid
$(s,B)=(4,2)$, whose slope is a rational multiple of it.
For the grid $(7,2)$ the slope is a nonzero rational multiple
of $(\log 2)^4$, so this linear obstruction disappears.\par

\begin{theorem}[Simultaneous approximation at a common index]\label{thm:common}
Assume the curve-period subspace theorem \textup{(C)} of
Section~\ref{sec:subspace} and \eqref{eq:initialLI}.
Fix the coordinates, the set $S$, the coprimality conditions and
$\delta>0$. Uniformly for $M\le X^{1-\delta}$, under the restrictions
above, one has
\begin{equation}\label{eq:main}
 \inf\prod_i E_i=\frac MX X^{o(1)},\qquad
 \inf\max_i E_i=\left(\frac MX\right)^{1/d}X^{o(1)}
\end{equation}
over $X\le n<2X$, all allowed integers $m_i$ and independently
chosen delays $e_i\ge0$. The lower bounds are uniform in the
delays. The same rows with all delays zero attain both upper
bounds up to factors of $X^{o(1)}$. If each ordinary coefficient
admits rational enclosures to arbitrary precision, a finite search by
rational arithmetic selects such rows for all sufficiently large
integers $X$. The proof gives no effective threshold.

On the selected rows the reduced denominator $q_i$ of each
polynomial approximation can simultaneously be required to satisfy
\begin{equation}\label{eq:mainheight}
 \frac{\log q_i}{n}=sB+H_B+J_B+o(1),
 \qquad H_B=B\log B-(B-1)\log(B-1),
\end{equation}
where $J_B$ is the overlap of two sets of carries, given in
\eqref{eq:carryoverlap}.
\end{theorem}

For $B=2$ and $s=7$, $H_2=J_2=2\log 2$. On the rows selected by
Theorem~\ref{thm:common} for \eqref{eq:opening}, let $q$ be the reduced denominator
of the corrected polynomial fraction. Then
\[
 q\left|\zeta(7)-R_{7,n}-\frac{(-1)^n a}{Q_n}\right|
 =\frac{q}{Q_n}|u_{7,n}-a|
 =\exp((14-6\log2+o(1))n).
\]
Even on the selected rows the reduced denominator exceeds the
reciprocal of the absolute error by an exponential factor.

\subsection{How the two parts enter the proof}
Sections~\ref{sec:coeff} and~\ref{sec:analytic} determine the
slope of each grid. Corollary~\ref{cor:slopes} checks
\eqref{eq:initialLI} for odd zeta values directly from the small
family of Section~\ref{sec:input}. Proposition~\ref{prop:realbasis}
uses Theorem~\ref{thm:main} to give examples with Dirichlet values,
double sums and elliptic integrals in the same list.
The lower bound
in Section~\ref{sec:subspace} is uniform in all delays.

For the upper bound we must find rows that give small errors
and retain the predicted denominators at the same time. Fix
$0<d\nu<\delta$. Start each grid at $An$ and ask for errors
below $\tfrac12(M/X)^{1/d}X^\nu$. The counting argument of
Section~\ref{sec:counts} and the coprimality sieve of
Section~\ref{sec:fractions} leave $\gg X^{d\nu}$ rows.
The denominator estimate of Section~\ref{sec:den} discards
only $O((\log X)^4)$ of them at logarithmic tolerance
$\asymp X/\log X$. This comparison yields the common rows in
Section~\ref{sec:loop}, where we also show how to select them
by rational arithmetic. Proposition~\ref{prop:residues} gives a
further power saving in the mean along and across the original grid.

Two refinements concern the original grid. Theorem~\ref{thm:seven}(i)
gives infinitely many corrected errors of order $1/(nQ_n)$ on
each parity without using the OpenAI results. In the other direction, even
allowing every later start, Theorem~\ref{thm:list} in
Appendix~\ref{sec:search} lists $O(\log Y)$ candidates covering every
case with sufficiently large $n\le Y$ and cleared error at most $\exp(n/4)$.
Its search takes $Y(\log Y)^{O(1)}$ bit operations and makes no
assumption on the irrationality of $\zeta(7)$.

\subsection{The polynomial construction}
We developed the polynomial construction while studying the
irrationality of $\zeta(7)$, before using the OpenAI manuscripts.
Berkove and Brilleslyper~\cite{BB} use polynomial division to study
partial sums of power series with recurrent coefficients. We derive
the fixed-coefficient identity in Section~\ref{sec:division} directly.
Well-poised hypergeometric series have long been used
to construct linear forms in zeta values, as in \cite{Zudilin}.
The finite array obtained here also arises by coefficient extraction
from a Hurwitz zeta identity of Hessami Pilehrood and Hessami
Pilehrood \cite[Corollary~1]{HH}. Proposition~\ref{prop:steps}
makes this identification precise. Our question concerns the fractional parts of the normalized errors.
The use of restricted prime factors in discrepancy estimates has a
precedent in the work of Drmota, Hofer and Larcher \cite{DHL} on
Halton--Kronecker sequences with an algebraic rotation parameter.

%% file: coeff.tex
\section{A single surviving coefficient}\label{sec:coeff}

\subsection{The quotient and its remainder}\label{sec:division}
We first compute a fixed coefficient of the quotient on division
by $x-1$ and retain the remainder in the resulting identity.

Let $P(x)=\sum_{i=0}^{k+1} b_i x^i$, allowing zero coefficients,
and put $K(x)=x^{k+1}P(1/x)$. Euclidean division gives
\[
 [x^k]\operatorname{quo}_{x-1}(K(x)x^j)
 =\sum_{i=0}^{\min(j,k+1)} b_i=:w_j .
\]
Indeed the quotient of $x^a$ by $x-1$ contains $x^k$ precisely for
$a\ge k+1$. Put $A_M(x)=\sum_{j=0}^M x^j/(j+1)^s$. With
$D_M=(KA_M)(1)$ the exact remainder, one has
\[
 \sum_{j=0}^M\frac{w_j}{(j+1)^s}
 =[x^k]\frac{KA_M}{x-1}-[x^k]\frac{D_M}{x-1}.
\]
Both coefficients on the right are taken at the origin. In fact,
writing $H_i^{(s)}=\sum_{\ell=1}^i\ell^{-s}$ with $H_0^{(s)}=0$,
we have for every $M\ge0$
\[
 [x^k]\frac{KA_M}{x-1}
   =-\sum_{i=0}^{k+1} b_i H_{\min(i,M+1)}^{(s)},\qquad
 -[x^k]\frac{D_M}{x-1}=P(1)H_{M+1}^{(s)} .
\]
Indeed the exponent $k+1-i+j$ is at most $k$ exactly when $j<i$,
and every coefficient of $(x-1)^{-1}$ at the origin is $-1$.
The first expression stabilizes at $M=k$. The remainder therefore
supplies the entire zeta term in the limit. Since the weights are
bounded and have generating function $P(x)/(1-x)$, absolute
convergence permits termwise integration in \eqref{eq:I}, giving
\begin{equation}\label{eq:divide}
 I_s(P)=\sum_{j\ge0}\frac{w_j}{(j+1)^s}
       =P(1)\zeta(s)-\sum_{i=0}^{k+1} b_i H_i^{(s)} .
\end{equation}

\subsection{The centered derivative}
For $n\ge1$ expand
\[
 F_n(u)=\frac{(n!)^4}{\prod_{k=0}^n(u+k)^4}
  =\sum_{k=0}^n\sum_{\ell=1}^4\frac{a_{k,\ell}}{(u+k)^\ell}.
\]
The dependence of $a_{k,\ell}$ on $n$ is suppressed. Let $K_n$
be the fourfold convolution on the positive half-line of
$t\mapsto(1-e^{-t})^n$. The beta integral and partial fractions give
\[
 \int_0^\infty e^{-ut}K_n(t)\dd t=F_n(u)\quad(u>0),\qquad
 K_n(t)=\sum_{h=0}^3 t^h V_h(e^{-t}),\qquad
 V_h(x)=\frac1{h!}\sum_{k=0}^n a_{k,h+1}x^k .
\]
Set $V_4=0$ and, for $1\le h\le4$, define
\begin{align}
 W_h(x)&=hV_h(x)+(n/2-x\partial_x)V_{h-1}(x),\notag\\
 L_n(t)&=t\big(K_n'(t)+(n/2)K_n(t)\big)
       =\sum_{h=1}^4 t^h W_h(e^{-t}).\label{eq:L}
\end{align}

\begin{lemma}\label{lem:Z}
One has $W_1(1)=W_2(1)=W_4(1)=0$ and $W_3(1)=Z_n$.
\end{lemma}
\begin{proof}
We use a finite form of the Markov--WZ pair in the proof of
\cite[Theorem~1]{HH}. Set the auxiliary parameter $a$ there to
zero and let $\beta$ tend to $\alpha$, as in \cite[Corollary~1]{HH}.
We give the polynomial check, since the same identity controls
reduction modulo primes in Section~\ref{sec:den}.

Put $F_0(x)=x^{-4}$, $Z_0=1/2$, and define
\[
 B_n(x)=(2x+n)F_n(x),\qquad
 d(n,x)=2(x-1)^2+6n(x-1)+5n^2.
\]
For $n\ge1$ one has
\begin{align}
 n B_n(x)={}&-(4n-2)B_{n-1}(x)+d(n,x)F_{n-1}(x)\notag\\
  &\hspace{20mm}-d(n,x+1)F_{n-1}(x+1).
 \label{eq:wz}
\end{align}
Indeed, division by $F_n(x)/n^4$ reduces this to
\[
 n^5(2x+n)
 =\big(d(n,x)-(4n-2)(2x+n-1)\big)(x+n)^4-d(n,x+1)x^4 ,
\]
which follows by expansion. Define $\mathcal E_0=0$ and
\[
 n\mathcal E_n(x)=-(4n-2)\mathcal E_{n-1}(x)+d(n,x)F_{n-1}(x).
\]
Since $nZ_n=-(4n-2)Z_{n-1}$, induction gives
\begin{equation}\label{eq:diffpole}
 B_n(x)=4Z_n x^{-3}+\mathcal E_n(x)-\mathcal E_n(x+1).
\end{equation}
The function $\mathcal E_n$ is proper with poles among $0,-1,\ldots,1-n$
of order at most four. Write its principal parts as
$\sum_{j,h}e_{j,h}(x+j)^{-h}$. For each $h$ the generating
polynomial of the principal coefficients of $B_n$ is
$2(h-1)!\,W_h(X)$ by the definition of $W_h$. Uniqueness of
partial fractions in \eqref{eq:diffpole} gives
\begin{equation}\label{eq:EulerW}
 2(h-1)!\,W_h(X)=4Z_n\mathbf 1_{h=3}
       +(1-X)\sum_{j=0}^{n-1} e_{j,h}X^j .
\end{equation}
Evaluation at $X=1$ proves the assertion.
\end{proof}

\subsection{The explicit input}
Let $s\ge4$ and set
\[
 U_h(x)=\frac{W_h(x)-W_h(1)}{1-x},\qquad
 u_{h,j}^*=[x^j]U_h(x),\qquad
 b_{s,h}=\frac{(s-4+h)!}{(s-1)!}.
\]
Use the rational polynomial
\begin{equation}\label{eq:P}
 \begin{split}
 c_{s,j}&=\sum_{h=1}^4 b_{s,h}u_{h,j}^*(n+j)^{3-h},\\
 P_{s,n}(x)&=Z_n x^{n-1}+
       (1-x)\sum_{j=0}^{n-1}c_{s,j}x^{n+j-1}.
 \end{split}
\end{equation}
For this input one may take $k=2n-2$ in the quotient formula. Each
term with factor $1-x$ changes just one weight. In particular
\begin{equation}\label{eq:Rfinite}
 R_{s,n}=H_{n-1}^{(s)}
 -\frac{1}{Z_n}\sum_{j=0}^{n-1}\sum_{h=1}^4
       \frac{b_{s,h}u_{h,j}^*}{(n+j)^{s-3+h}}.
\end{equation}

\begin{proposition}\label{prop:integral}
One has
\begin{equation}\label{eq:Jn}
 0<J_{s,n}:=I_s(P_{s,n})=
 \frac1{(s-1)!}\int_0^\infty
   \frac{t^{s-4}e^{-nt} L_n(t)}{1-e^{-t}}\dd t
 =Z_n(\zeta(s)-R_{s,n}).
\end{equation}
\end{proposition}
\begin{proof}
In \eqref{eq:L} replace $W_h(x)$ by $W_h(1)+(1-x)U_h(x)$.
Lemma~\ref{lem:Z} leaves the endpoint term
$Z_n(\zeta(s)-H_{n-1}^{(s)})$ in the integral, since $b_{s,3}=1$.
Integrating the remaining monomials gives the double sum in
\eqref{eq:Rfinite} with positive sign before the sum. This also
equals the correction in \eqref{eq:P} by \eqref{eq:divide}.
For positivity change variables in the convolution to obtain
\[
 K_n(t)=t^3\int_{\substack{v_1,v_2,v_3\ge0\\v_1+v_2+v_3\le1}}
       \prod_{i=1}^4(1-e^{-tv_i})^n\dd v_1\dd v_2\dd v_3 ,
 \qquad v_4=1-v_1-v_2-v_3 .
\]
The integrand increases with $t$ in the interior. Thus
$tK_n'(t)\ge3K_n(t)>0$ and $L_n(t)>0$.
\end{proof}

\begin{example}\label{ex:one}
For $s=7,n=1$, one obtains $Z_1=-1$ and
$P_{7,1}(x)=-1+\tfrac54(1-x)$. The weights begin with $1/4$
and equal $-1$ thereafter, so $J_{7,1}=5/4-\zeta(7)$.
For $n=2$ formula \eqref{eq:Rfinite} gives
$R_{7,2}=152423077/151165440$.
\end{example}

\subsection{Independent orders and starting indices}
We separate the starting index $N$ from the convolution order
$r$. For $N,r\ge1$ take $F_r,K_r,L_r,Z_r,W_h,U_h$ as above at
order $r$. Define $P_{s;N,r}$ by \eqref{eq:P} with $Z_n$ replaced by
$Z_r$, $0\le j<r$, and every $n+j$ and $n-1$ in the powers and
abscissas replaced by $N+j$ and $N-1$, respectively. Denote by
$R_{s;N,r}$ the corresponding rational in \eqref{eq:Rfinite}, using
$H_{N-1}^{(s)}$. Thus $R_{s;n,n}=R_{s,n}$. The same calculation gives
\begin{equation}\label{eq:rectangle}
 J_{s;N,r}=I_s(P_{s;N,r})=
 \frac{1}{(s-1)!}\int_0^\infty
 \frac{t^{s-4}e^{-Nt}L_r(t)}{1-e^{-t}}\dd t
 = Z_r(\zeta(s)-R_{s;N,r})>0.
\end{equation}
In particular the side of approximation depends only on $r$.

Appendix~\ref{sec:search} uses the order-three formula to recover
the order and starting index from two row values. It can also be
used for the ordinary coordinate $n\zeta(3)$. For $s=3$, put
\begin{equation}\label{eq:third}
 R_{3;N,r}=H_{N-1}^{(3)}-\frac{\mathcal E_r(N)}{4Z_r},\qquad
 4Z_r(\zeta(3)-R_{3;N,r})=\sum_{u\ge N}B_r(u).
\end{equation}
The second identity follows by summing \eqref{eq:diffpole},
since $\mathcal E_r(u)\to0$.

\begin{proposition}[Two finite differences]\label{prop:steps}
Write $k=s-3$, $\Delta_k=2(k+1)(k+2)$, and $R_{s;u,0}=H_{u-1}^{(s)}$.
For all $u,n\ge1$ and $s\ge3$,
\begin{align}
 \Delta_k Z_n(R_{s;u+1,n}-R_{s;u,n})
   &=[X^k]B_n(u-X), \label{eq:stepN}\\
 \Delta_k n Z_n(R_{s;u,n}-R_{s;u,n-1})
   &=-[X^k]d(n,u-X)F_{n-1}(u-X).\label{eq:stepR}
\end{align}
\end{proposition}
\begin{proof}
For $s\ge4$, \eqref{eq:EulerW} gives $e_{j,h}=2(h-1)!\,u_{h,j}^*$.
Extracting the coefficient of $X^k$ in each pole gives
\[
 R_{s;u,n}=H_{u-1}^{(s)}
       -\frac{[X^k]\mathcal E_n(u-X)}{\Delta_k Z_n}.
\]
This formula includes $s=3$ by \eqref{eq:third}.
For the first difference use \eqref{eq:diffpole} and
$4[X^k](u-X)^{-3}=\Delta_k/u^s$. For the second, divide the recurrence
for $\mathcal E_n$ by $nZ_n$ and use the recurrence for $Z_n$.
\end{proof}

In particular, the finite correction to the harmonic sum is obtained
by expanding the first $n$ terms of the accelerated Hurwitz series
in \cite[Corollary~1]{HH} at $a=0$, $\alpha=u-X$, then taking
$[X^k]/\binom{k+2}{2}$. Indeed the $j$th summand at these parameters
is $-d(j,u-X)F_{j-1}(u-X)/(4jZ_j)$.
For $s\ge4$ this identifies the truncation selected by the polynomial
input. The two differences will control reduction along each axis of
the finite array.

\begin{proposition}\label{prop:entropy}
Fix $s\ge3$. Let $M=N+r$, $\sigma=r/M$, and
$\mathcal H(t)=-t\log t-(1-t)\log(1-t)$ with continuous endpoint
values. Uniformly for $N,r\ge1$,
\[
 \log|\zeta(s)-R_{s;N,r}|
   =-M\big(4\mathcal H(\sigma)+2\sigma\log 2\big)+O_s(\log M).
\]
As $M\to\infty$, the optimal decay rate per unit of $M$ is
$4\log(1+\sqrt2)$, attained in the limit precisely when $r/N\to\sqrt2$.
\end{proposition}
\begin{proof}
For $s=3$ and $u\ge N$ we have
$B_r(u)/B_r(N)\le(u/N)(N/u)^4$, using just the first factor
of $F_r(u)/F_r(N)$. The sum in \eqref{eq:third} lies between
$B_r(N)$ and $(1+N/2)B_r(N)$. Thus
$\log|\zeta(3)-R_{3;N,r}|=\log(F_r(N)/|Z_r|)+O(\log M)$.

For $s\ge4$ divide the integrand defining $J_{s;N,r}$ by the density
$e^{-Nt}K_r(t)/F_r(N)$ and take expectations. By the simplex formula,
\[
 3\le tK'_r(t)/K_r(t)\le4r+3 ,
\]
since $0\le y/(e^y-1)\le1$ for $y\ge0$ by continuity. The random
variable $T$ with this density is a sum of four exponentials of each
rate $N,\ldots,N+r$, as follows from $F_r(N-z)/F_r(N)$. Its fixed
nonnegative integer moments are $O_s(M^{O_s(1)})$ by comparison
with $4(r+1)$ independent rate-one exponentials. Also
$\mathbb E(1/T)\le N/3$ by retaining just four terms of rate $N$.
As $(1-e^{-t})^{-1}\le1+1/t$, this bounds $J_{s;N,r}/F_r(N)$ by
a polynomial in $M$. For the lower bound use
$3\mathbb E(T^{s-4})/(s-1)!$ and retain one term of rate $N$.
Consequently $\log J_{s;N,r}=\log F_r(N)+O_s(\log M)$.
In both cases $F_r(N)=[N\binom{M}{r}]^{-4}$, so Stirling's formula
and \eqref{eq:third} or \eqref{eq:rectangle} give the estimate. Strict concavity and
differentiation give the maximizing ratio and value.
\end{proof}

\begin{lemma}[An integer clearing factor]\label{lem:clear}
For $s\ge4$ set $d_j=\operatorname{lcm}(1,\ldots,j)$, $d_0=1$,
$D_{N,r}=\operatorname{lcm}(N,\ldots,N+r-1)$ and
$c_s=2(s-1)(s-2)$. For
$L=c_s\operatorname{lcm}(d_{N-1}^s,D_{N,r}^{s+1})$ one has
\[
 LZ_rR_{s;N,r}\in\Z,\qquad LJ_{s;N,r}\in\Z+\Z\zeta(s).
\]
\end{lemma}
\begin{proof}
Suppress $r$ in the pole coefficients. The polynomial of principal
coefficients is obtained by truncating
\begin{equation}\label{eq:G}
 G_{r,k}(v)=\binom rk^4
 \prod_{\substack{0\le j\le r\\ j\ne k}}
       (1+v/(j-k))^{-4},\qquad
 a_{k,h}=[v^{4-h}]G_{r,k}(v),\quad 1\le h\le4 .
\end{equation}
With $a_{k,5}=0$ put
\[
 d_{r,k,h}=a_{k,h+1}+(r/2-k)a_{k,h}=(h-1)![x^k]W_h.
\]
Thus $2d_r^{4-h}d_{r,k,h}$ is integral. In fact
\[
 \frac{b_{s,h}}{(h-1)!}=\frac{\binom{s-4+h}{h-1}}{(s-1)(s-2)} .
\]
The coefficients of $U_h$ are partial sums of those of $W_h$
after subtracting the endpoint, or the negatives of the remaining
tails. Hence the factor $c_s$ clears the factorial ratios and
the centering factor. Also
$d_r\mid D_{N,r}$ since any interval of $r$ consecutive integers
contains a multiple of every prime power at most $r$. The powers
in the correction sum add to $(4-h)+(s-3+h)=s+1$.
Since $d_{N-1}^s$ clears the harmonic sum, \eqref{eq:Rfinite}
gives the first assertion and \eqref{eq:rectangle} the second.
\end{proof}

To compare the resulting phase with $n\zeta(7)$ we need the
independence of the two slopes in the introduction.

\subsection{The column of the polynomial integral}

For odd $s\ge 3$ and $P\in\Q[x]$ put $y=x_1\cdots x_s$ and
$\Omega=dx_1\wedge\cdots\wedge dx_s$. The identity
\begin{equation}\label{eq:cube}
 I_s(P)=\int_{[0,1]^s}\frac{P(y)}{1-y}\Omega
\end{equation}
follows from the moments $\int y^j\Omega=(j+1)^{-s}$. In the
relative de Rham group the class of $y^j\Omega$ is
$(j+1)^{-s}v_0$. In each variable replace $x^j dx$ by
$dx/(j+1)$, whose difference has primitive $(x^{j+1}-x)/(j+1)$
vanishing at both endpoints. The resulting primitives of degree
$s-1$ restrict to zero on every face and also on the exceptional
divisor, which maps to a point. Hence the column for
\eqref{eq:cube} is
\[
  \left(-\sum_i b_iH_i^{(s)},\ P(1)\right)^t
\]
in $U_s$, since $v_s$ is represented by $\Omega/(1-y)$.
For odd $s\ge5$ the column for \eqref{eq:rectangle} is
$Z_r(-R_{s;N,r},1)^t$. This identifies the polynomial calculation
in the relative group before evaluating the period.
Here $v_0,v_s$ are the de Rham basis vectors from
Section~\ref{sec:input} and the $b_i$ are the coefficients of $P$.

\begin{corollary}\label{cor:jointconst}
Assume the hypotheses of Theorem~\ref{thm:independence}.
Choose one pair $(N_s,r_s)$ for each of finitely
many distinct odd orders $s\ge5$. For any finite set of primes
$\mathcal P$, the numbers
\[
 \pi,\qquad (\log p)_{p\in\mathcal P},\qquad (J_{s;N_s,r_s})_{s\in A}
\]
are algebraically independent, where $A$ denotes the chosen orders.
If $2\in\mathcal P$ one may replace $\log 2$ by $\kappa_7$.
In particular every $J_{7;N,r}$ is transcendental.
\end{corollary}
\begin{proof}
Equation \eqref{eq:rectangle} is an invertible rational affine
change in each zeta coordinate. The replacement of $\log 2$ by a
nonzero rational multiple of its fourth power preserves algebraic
independence by substitution.
\end{proof}

%% file: analytic.tex
\section{The asymptotic expansion and unconditional selection}\label{sec:analytic}

For $s\ge4$ put $t_0=4\log 2$ and $g(t)=t^{s-3}/(1-e^{-t})$, extended
smoothly to zero. In the next display all derivatives are taken
at $t_0$. Define
\begin{equation}\label{eq:coeffs}
 \begin{split}
 \kappa_s&=\frac{3g(t_0)}{2(s-1)!}
          =\frac{8(4\log 2)^{s-3}}{5(s-1)!},\\
 \lambda_s&=\frac{7g'+3g''}{2(s-1)!},\\
 \rho_s&=\frac{3g'+45g''+34g'''+6g^{(4)}}{8(s-1)!}.
 \end{split}
\end{equation}

\begin{proposition}\label{prop:asymp}
For fixed $s\ge4$ one has
\begin{equation}\label{eq:asymp}
 u_{s,n}=\kappa_s n+\lambda_s+\rho_s/n+O_s(n^{-2}).
\end{equation}
All three coefficients lie in $\Q[\log 2]$.
\end{proposition}
\begin{proof}
Since $F_n(n)=n^{-4}\binom{2n}{n}^{-4}$, one has $Q_n=|Z_n|/F_n(n)$.
Let $T_n$ have probability density $e^{-nt}K_n(t)/F_n(n)$ on
$t>0$. Integration by parts in \eqref{eq:Jn} gives
\begin{equation}\label{eq:mean}
 (s-1)!\,u_{s,n}=\tfrac32 n\,\mathbb E g(T_n)-\mathbb E g'(T_n).
\end{equation}
The boundary terms vanish since $K_n(t)=O_n(t^{4n+3})$ at zero
and $K_n(t)\le t^3/6$ at infinity. The moment generating function
is
\[
 \frac{F_n(n-z)}{F_n(n)}
    =\prod_{k=n}^{2n}(1-z/k)^{-4},\qquad z<n .
\]
Thus $T_n$ is a sum of four independent exponential variables of
each rate $k=n,\ldots,2n$, all mutually independent. Put $Y=T_n-t_0$.
Its mean is $4(H_{2n}^{(1)}-H_n^{(1)}+1/n)-t_0$, and its cumulants of order
$j\ge2$ equal $4(j-1)!\sum_{k=n}^{2n}k^{-j}$. Expansion of the sums
by Euler--Maclaurin gives mean $3/n+1/(4n^2)+O(n^{-3})$, variance
$2/n+5/(2n^2)+O(n^{-3})$ and third cumulant $3/n^2+O(n^{-3})$.
Consequently
\[
 \begin{array}{ll}
 \mathbb E Y^2=2/n+23/(2n^2)+O(n^{-3}),&
 \mathbb E Y^3=21/n^2+O(n^{-3}),\\
 \mathbb E Y^4=12/n^2+O(n^{-3}),&
 \mathbb E Y^5=O(n^{-3}).
 \end{array}
\]
For each fixed $j\ge1$, $\mathbb E Y^{2j}=O_j(n^{-j})$.
Indeed, in the moment--cumulant expansion a part of size $r$
costs at least $\lceil r/2\rceil$ powers of $1/n$.

Taylor expansion through degree five for $g$ and degree three for
$g'$ gives
\begin{align*}
 \mathbb E g(T_n)&=g(t_0)+\frac{3g'+g''}{n}
 +\frac{g'/4+23g''/4+7g'''/2+g^{(4)}/2}{n^2}
 +O_s(n^{-3}),\\
 \mathbb E g'(T_n)&=g'+\frac{3g''+g'''}n+O_s(n^{-2}).
\end{align*}
The derivatives on $[0,\infty)$ have at most polynomial growth,
so the even moment bounds control both remainders. Substitution
in \eqref{eq:mean} proves \eqref{eq:asymp}. Finally
$e^{-t_0}=1/16$, giving the coefficient assertion.
\end{proof}

\begin{corollary}\label{cor:equid}
For distinct integers $s_1,\ldots,s_d\ge4$, the vectors
$\mathbf u_n=(u_{s_1,n},\ldots,u_{s_d,n})$ are uniformly
distributed modulo one on every fixed infinite arithmetic progression
of positive integers.
\end{corollary}
\begin{proof}
Hermite--Lindemann implies the transcendence of $\log 2$.
The $\kappa_{s_i}$ are nonzero rational multiples of distinct positive
powers of $\log 2$, so $1,\kappa_{s_1},\ldots,\kappa_{s_d}$ are
linearly independent over $\Q$. Each nonconstant Fourier character
has mean zero along the affine progression by the geometric sum.
The $O(1/n)$ perturbation leaves each limiting mean unchanged.
Weyl's criterion gives the result.
\end{proof}

\subsection{Changing the starting ratio}
For integers $s\ge4$ and $B\ge2$, put $A=B-1$, $P=AB$, $h=A+1/2$ and
$t_B=4\log(B/A)$. The initial start $An$ changes the point at
which the derivatives in \eqref{eq:coeffs} are evaluated.

\begin{proposition}\label{prop:rays}
Fix $s,B$ and $C>0$. Uniformly for integers $0\le e\le C\log n$,
\begin{equation}\label{eq:rayphase}
 (B/A)^{4e}U_{s,B}(n,e)=
 \alpha n+\lambda(e)+\rho(e)/n+O((1+e)^b/n^2)
\end{equation}
for a fixed $b\ge4$. Put $D_e=\partial_t-e$. At $t_B$ the coefficients
are given by
\begin{align*}
 (s-1)!\alpha&=h g(t_B),\\
 (s-1)!\lambda(e)&=P^{-1}\big((3P+1)D_e+2hD_e^2\big)g,\\
 6P^2(s-1)!\rho(e)&=L(D_e)g,\\
 L(z)&=(4P+1)z+18h(2P+1)z^2+2(22P+7)z^3+12hz^4 .
\end{align*}
In particular $\lambda,\rho\in\Q[t_B][e]$ have degrees at most
two and four in $e$, and $\rho(e)\ne0$ for every integral $e\ge0$.
\end{proposition}
\begin{proof}
Use the density $e^{-Ant}K_n(t)/F_n(An)$, with random variable
$T$ and $Y=T-t_B$. Since $Q_{B,n}=|Z_n|/F_n(An)$, integration by
parts as in \eqref{eq:mean} gives the exact identity
\[
 (s-1)!(B/A)^{4e}U_{s,B}(n,e)
 =hn\,\mathbb E f(T)-\mathbb E f'(T),\qquad
 f(t)=\exp(-e(t-t_B))g(t).
\]
The four copies of each rate now run from $An$ to $Bn$. The
first three cumulants of $Y$ are
\[
 \frac{4h}{Pn}+\frac{2h}{3P^2n^2},\qquad
 \frac4{Pn}+\frac{2(2P+1)}{P^2n^2},\qquad
 \frac{8h}{P^2n^2},
\]
each up to $O(n^{-3})$, by Euler--Maclaurin. In particular the
coefficient of $n^{-2}$ in $\mathbb E Y^3$ is $56h/P^2$ and
in $\mathbb E Y^4$ it is $48/P^2$. Substitution in the Taylor
expansions used above gives the stated operators since
$f^{(j)}(t_B)=D_e^j g(t_B)$. To bound the remainders uniformly,
the product formula for the moment generating function gives
$\log\mathbb E\exp(uY)=O((|u|+u^2)/n)$ for sufficiently large $n$ and $|u|\le 4C\log n$.
In particular $\mathbb E\exp(4e|Y|)=O(1)$. Cauchy--Schwarz and
the even moment bounds therefore cost only a polynomial in $1+e$.
Expanding through degrees nine and seven in $f,f'$ gives two
further terms $a_2(e)/n^2+a_3(e)/n^3$ with polynomial coefficients
in $e$ and remainder $O((1+e)^{b'}/n^4)$ for some $b'$.

Write $w(t)=(1-e^{-t})^{-1}$ and $k=s-3$. Once $e^{-t_B}=(A/B)^4$
has been substituted, the coefficient of $t_B^{k-1}$ in $L(D_e)g$
is $kL'(D_e)w$ evaluated at $t_B$. This is nonzero.
Indeed $w^{(j)}/w$ is an integral polynomial in
$e^{-t}/(1-e^{-t})$ by differentiation, and $B^4-A^4$ is odd.
Since $L'(z)\equiv1\bmod 2$ in $\Z[z]$, the ratio
$(L'(D_e)w)/w$ is a rational unit at two. The transcendence of
$t_B$ now proves the assertion.
\end{proof}

\begin{corollary}\label{cor:slopes}
For polynomial coordinates at one prime $B$ the independence
condition \eqref{eq:initialLI} holds unconditionally. Given the
hypotheses of Theorem~\ref{thm:independence}, it holds for any
number of prime grids together with any distinct odd zeta values
from $\zeta(3)$ onward as ordinary slopes.
\end{corollary}
\begin{proof}
Each polynomial slope is a nonzero rational multiple of
$t_B^{s-3}$. For one $B$ the transcendence of $t_B$ follows from
Hermite--Lindemann. In general include all prime logarithms up to
the largest $B$ in the list. The passage from $\log B$ to $t_B$ is
triangular with diagonal four, since each prime divisor of $B-1$ is
smaller. Theorem~\ref{thm:independence} now gives the assertion
for distinct monomials in these logarithms and the indicated odd
zeta values. In the absence of grids the theorem applies directly.
\end{proof}

\subsection{A rational test for order seven}
\begin{theorem}[The seventh value]\label{thm:seven}
\textup{(i)} Write $\kappa=\frac{128}{225}(\log 2)^4$. Then $u_{7,n}\sim\kappa n$.
There is a sequence of explicitly computable rationals $A_n$
such that, for $m_n=\lfloor A_n\rfloor$ and all sufficiently large $n$,
\begin{equation}\label{eq:sign}
 \{A_n\}+\frac1n <u_{7,n}-m_n<\{A_n\}+\frac2n .
\end{equation}
On each parity the test $\{A_n\}\le1-2/n$ has relative density one.
On all sufficiently large rows passing this test, the two numbers
$R_{7,n}+(-1)^n(m_n+j)/Q_n$, $j=0,1$, strictly bracket $\zeta(7)$.

On infinitely many rows of each parity one has
\begin{equation}\label{eq:gain}
 \frac1{nQ_n}<
 (-1)^n\left(\zeta(7)-R_{7,n}-\frac{(-1)^n m_n}{Q_n}\right)
 <\frac{14}{nQ_n}.
\end{equation}

\textup{(ii)} Assume \textup{(C)}. For every $\epsilon>0$ and all
sufficiently large $n$ one has $E_7(n)>n^{-1-\epsilon}$. Moreover,
\[
 \min_{X\le n<2X} E_7(n)=X^{-1+o(1)} .
\]
The last formula holds also on either parity separately.
\end{theorem}

The initial absolute error is asymptotic to $\kappa n/Q_n$.
Thus \eqref{eq:gain} improves it by a factor of order $n^2$.
We prove part~\textup{(i)} here by continued fractions. The proof
of optimality in part~\textup{(ii)} uses the subspace theorem of
Section~\ref{sec:subspace} and follows Theorem~\ref{thm:joint}.

In \eqref{eq:coeffs}, first express the derivatives in terms of
$t_0$ and $e^{-t_0}=1/16$. Define $A_n$ by replacing $t_0$ in the
resulting polynomial for $\kappa_7 n+\lambda_7$ by
\[
 t_n^*=8\sum_{j=0}^{n-1}\frac{3^{-2j-1}}{2j+1}.
\]
The series for the inverse hyperbolic tangent gives
$0<t_0-t_n^*<9/(3^{2n+1}(2n+1))$. In particular
$A_n=\kappa_7 n+\lambda_7+O(n9^{-n})$. The coefficient satisfies
\begin{equation}\label{eq:rho}
 1.172<\rho_7<1.173 .
\end{equation}
For a rational check, the values of the derivatives of
$(1-e^{-t})^{-1}$ at $t_0$, starting with order zero, are
\[
 \frac{16}{15},\quad-\frac{16}{225},\quad
 \frac{272}{3375},\quad-\frac{1712}{16875},\quad
 \frac{37808}{253125}.
\]
Apply the product rule with $t^4$, then bound each power of $t_0$
between the corresponding powers of $t_{18}^*$ and
$t_{18}^*+9/(37\cdot3^{37})$, reversing bounds for negative
coefficients. This yields \eqref{eq:rho}.

\begin{proof}[Proof of Theorem~\ref{thm:seven}\textup{(i)}]
Equations \eqref{eq:asymp} and \eqref{eq:rho} imply \eqref{eq:sign}.
On a passing row this places $u_{7,n}$ strictly between $m_n$ and
$m_n+1$. On either parity the fractional parts of $A_n$ are uniformly
distributed by the same argument as in Corollary~\ref{cor:equid}.
For every $\eta>0$ the failing rows eventually lie in $[1-\eta,1)$
in phase, so their upper relative density is at most $\eta$.

Let $p/q$ be a convergent of $2\kappa_7$. In $q\le n<3q$ there are
exactly $q$ rows of each parity. On either parity replace the common
difference $2\kappa_7$ of the affine phases by $p/q$, keeping the
first term fixed. The resulting points form a translated grid of mesh
$1/q$, and the displacement of each point is less than $1/q$.
The replacement of the affine phases by $A_n$ adds $o(1/q)$.
A grid point lies in $[3/(2q),5/(2q)]$. Hence for large $q$ the
row minimizing $\{A_n\}$ on that parity has $\{A_n\}<4/q$.
Use \eqref{eq:sign} and $n<3q$ to obtain \eqref{eq:gain}.
\end{proof}

%% file: reduction.tex
\section{What survives reduction of the fractions}\label{sec:den}

There is a substantial difference between the spacing of the grid
and the denominators of its points. We give an unconditional bound
that survives arbitrary integral corrections on two adjacent starting indices.
For $e=0,1$ write
\[
 R_e=R_{7;n+e,n},\qquad
 q_e(m)=\operatorname{den}\big(R_e+m/Q_n\big),
\]
where $\operatorname{den}$ denotes the positive reduced denominator.
The order $n$ and the spacing are kept fixed when $e$ changes.

\begin{theorem}\label{thm:den}
Uniformly in $m_0,m_1\in\Z$,
\begin{equation}\label{eq:denbound}
 \log\big(q_0(m_0)q_1(m_1)\big)
      \ge (28-10\log 2-o(1))n .
\end{equation}
Consequently, on a set of $n$ of density one, for every pair of
integer corrections,
\begin{equation}\label{eq:primitivegap}
 \max_{e=0,1} q_e(m_e)
     \left|\zeta(7)-R_e-\frac{m_e}{Q_n}\right|
 \ge \exp\big((14-15\log 2-o(1))n\big).
\end{equation}
For $m_0=m_1=0$ this holds for all sufficiently large $n$.

Using the subspace theorem of Section~\ref{sec:subspace}, we
obtain \eqref{eq:primitivegap} for all sufficiently large $n$
simultaneously for every pair of integer corrections.
\end{theorem}

\subsection{Primes with a carry}
Fix $0<\epsilon<1$ and consider primes $\epsilon n<p\le2n$.
For large $n$ these satisfy $p>7$ and $p^2>2n+2$. We may discard
$p\mid n$ at logarithmic cost $O(\log n)$. Write $n=mp+a$,
$0<a<p$. The exponent of $p$ in $\binom{2n}{n}$ is
$c=\mathbf 1_{2a\ge p}$, and $v_p(Q_n)=5c$.

\begin{lemma}\label{lem:carry}
If $c=1$, then $v_p(R_1-R_0)=-9$ for all sufficiently large $n$
depending on $\epsilon$.
\end{lemma}
\begin{proof}
Use \eqref{eq:stepN} at $u=n$, where $\Delta_4=60$. Since
$F_n(n)=[n\binom{2n}{n}]^{-4}$, one has $v_p(F_n(n))=-4$.
The multiples of $p$ among $n,\ldots,2n$ are $jp$ with
$m+1\le j\le2m+1$. Thus
\[
 \frac{F_n(n-pX)}{F_n(n)}
   \equiv\prod_{j=m+1}^{2m+1}(1-X/j)^{-4}\pmod p
\]
coefficientwise. The coefficients on the left are $p$-integral.
The coefficient of $X^4$ on the right is a positive rational
depending only on $m\le 1/\epsilon$, hence a unit for sufficiently
large $p$. The extra factor in $B_n(n-pX)$ is $3n-2pX$, whose
constant term is a unit. Removing the scaling of $X$ gives
$v_p([X^4]B_n(n-X))=-8$. Now $v_p(Z_n)=1$, giving the result.
\end{proof}

\subsection{A range of starting points}
The order difference \eqref{eq:stepR} permits a reduction of the
whole rational row. In particular it avoids a termwise expansion
of the principal coefficients modulo $p^2$.

\begin{lemma}[Reduction to a smaller row]\label{lem:nocarry}
Let $p>7$ be prime, $2n<p^2$, $n=mp+a$ with $0\le a<p$.
For every integer $u$ with
\[
 mp+1\le u\le (m+1)p-a
\]
one has
\begin{equation}\label{eq:window}
 p^7 R_{7;u,n}\equiv R_{7;m+1,m}\pmod p .
\end{equation}
For every fixed $\epsilon>0$ and all sufficiently large $n$,
if $\epsilon n<p\le2n$ and $0<2a<p$, then
$v_p(R_e)=-7$ for $e=0,1$.
\end{lemma}
\begin{proof}
First let $u_0=mp+1$. For $1\le q\le n$ write
$K_q^*(X)=F_{q-1}(u_0-X)$. Then
\[
 K_q^*(pX)=\left[q\binom{mp+q}{q}\right]^{-4}
    \prod_{i=1}^q\left(1-\frac{pX}{mp+i}\right)^{-4}.
\]
The binomial is a unit by Lucas' theorem, since
$m+\lfloor q/p\rfloor\le2m<p$. All the factors in the product
have integral coefficients at $p$ as $mp+q<p^2$.
For $p\nmid q$, equation \eqref{eq:stepR} gives
\[
 v_p\!\left(p^7(R_{7;u_0,q}-R_{7;u_0,q-1})\right)\ge7-4-1=2,
\]
where $v_p(Z_q)\le1$ because $2q<p^2$.

If $q=p\ell$, precisely the factors with $i$ divisible by $p$
remain after reduction. Lucas' theorem and $2\ell<p$ give
\[
 p^4K_{p\ell}^*(pX)\equiv F_{\ell-1}(m+1-X),\qquad
 Z_{p\ell}\equiv Z_\ell\not\equiv0\pmod p .
\]
The quadratic in \eqref{eq:stepR} satisfies the exact identity
\[
 d(p\ell,mp+1-pX)=p^2 d(\ell,m+1-X).
\]
Consequently $p^7$ times the order difference at $p\ell$ reduces
to the order difference at $\ell$ with starting point $m+1$.
Indeed the powers of $p$ sum to $7-4-1+2-4=0$ from scaling the
row, extracting the coefficient, dividing by $q$, and rescaling
the quadratic and the product. Summing over $q$ and using
$p^7H_{mp}^{(7)}\equiv H_m^{(7)}$ proves \eqref{eq:window} at $u_0$.

Now take $v=mp+b$ with $1\le b<p-a$. Since $a+b<p$ and $2m<p$,
$F_n(v)=[v\binom{v+n}{n}]^{-4}$ is a unit at $p$ and $v+n<p^2$.
The coefficients of $F_n(v-pX)$ are again integral at $p$.
Equation \eqref{eq:stepN} shows that the change on replacing $v$
by $v+1$, after multiplying by $p^7$, has valuation at least two.
This proves the entire interval assertion, including the right endpoint.

When $c=0$ and $0<a<p$, both $n$ and $n+1$ are in the interval.
For $p\le2n$ we also have $m\ge1$. We show that the smaller rational
is positive. For odd $m$ this follows from \eqref{eq:rectangle}.
For even $m\ge2$ we use the coefficient bound
\[
 [X^k]F_m(v-X)\le [X^k](v-X)^{-4},\qquad
 [X^k](v-X)F_m(v-X)\le [X^k](v-X)^{-3}.
\]
To see both inequalities put $r_j=j/(v+j-X)$.
The difference between consecutive products is obtained by
multiplying the earlier product by
\[
 1-r_j^4=\frac{v-X}{v+j-X}(1+r_j+r_j^2+r_j^3).
\]
The numerator cancels one initial pole and all remaining
coefficients are nonnegative. Thus for $v\ge m+1$,
\[
 0<\frac{[X^4]B_m(v-X)}{60}
    \le \frac{1/2+7m/(12v)}{v^7}\le\frac{13}{12v^7}.
\]
Summing \eqref{eq:stepN} over $v\ge m+1$ yields
$J_{7;m+1,m}\le(13/12)\zeta(7)<Z_m\zeta(7)$ since $Z_m\ge3$.
Here $R_{7;v,m}\to\zeta(7)$ by the finite formula at fixed $m$.
Only finitely many $m$ occur for fixed $\epsilon$, so the positive
rationals on the right of \eqref{eq:window} are units for large $p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:den}]
At a prime with $c=1$ the difference of the corrected numbers
still has valuation $-9$ since the corrections have valuation at
least $-5$. At least one reduced denominator therefore contains
$p^9$. When $c=0$ both contain $p^7$ by Lemma~\ref{lem:nocarry}.
The logarithmic mass of the carry primes in the range considered
is $2n\log2+O(\epsilon n)+o(n)$ by the valuation formula for
$\binom{2n}{n}$ and Stirling's formula. Indeed the dropped primes
up to $\sqrt{2n}$ contribute $O(\sqrt n\log n)$, and the remaining
small primes contribute $O(\epsilon n)$ by the prime number theorem.
The total mass is $2n+O(\epsilon n)+o(n)$. The weights $9$ and $14$
give \eqref{eq:denbound} on letting $\epsilon$ decrease to zero.

For $e=0$ the phase is given by \eqref{eq:asymp}. For $e=1$ use the
same density as in \eqref{eq:mean} and integrate once more by parts.
\[
 (-1)^n Q_n(\zeta(7)-R_1)
 =\frac{(3n/2)\mathbb E f(T_n)-\mathbb E f'(T_n)}{720},
 \qquad f(t)=e^{-t}\frac{t^4}{1-e^{-t}} .
\]
Thus it has the same three-term expansion with $g$ replaced by $f$,
of slope $\kappa_7/16$. Each phase is uniformly distributed, so
outside a set of density zero both distances to the integers exceed
$1/n$. Without correction both phases grow linearly.

For the last assertion, Lemma~\ref{lem:quadratic}
of Section~\ref{sec:second} applies separately to the two phases,
whose coefficients lie in $\Q[\log 2]$ and whose slopes
$\kappa_7$ and $\kappa_7/16$ are transcendental. Both distances
therefore exceed $n^{-2}$ for all sufficiently large $n$.
In all three cases take the larger denominator in \eqref{eq:denbound}
and use $\log Q_n=10n\log2+O(\log n)$ to obtain \eqref{eq:primitivegap}.
\end{proof}

The estimate concerns two starting indices at a fixed order.
We now follow each starting index separately as the order varies.

\subsection{Denominators on the grids of the main theorem}
In this subsection $B\ge2$ is any fixed integer, $A=B-1$ and
$s\ge4$ is fixed. We suppress $B$ in the notation
\[
 x_{n,e}(a)=R_{s;An+e,n}+a/Q_{B,n},\quad
 q_{n,e}(a)=\operatorname{den}x_{n,e}(a),\quad
 C_{n,e}=\min_{a\in\Z}q_{n,e}(a)|\zeta(s)-x_{n,e}(a)|.
\]
The minimum exists since the absolute errors tend to infinity
with $|a|$. To select rows by rational arithmetic we use the integer
\[
 W_n=\left(\prod_{p\le Bn}p\right)^s
       \binom{Bn}{n}\prod_{p\mid\gcd(\binom{Bn}{n},\binom{2n}{n})}p ,
\]
where both products run over primes. The last product measures
carries common to the two binomial coefficients. Put
\begin{equation}\label{eq:carryoverlap}
 J_B=\sum_{m\ge0}\sum_{i=\lceil B/2\rceil}^{B-1}
 \left(\frac1{m+i/B}-\frac1{m+i/A}\right).
\end{equation}

\begin{theorem}[Individual rows]\label{thm:single}
Fix $C>0$. Uniformly for integers $0\le e\le C\log X$ and
$X^{2/3}\le\Delta\le X$,
\begin{equation}\label{eq:raytail}
 \card{X\le n<2X:\ \sup_{a\in\Z}
   |\log(q_{n,e}(a)/W_n)|\ge\Delta}
 \ll_{s,B,C}(X/\Delta)^3(1+\log(X/\Delta)).
\end{equation}
For each fixed $e\ge0$ and $\epsilon>0$, all but $O_{s,B,e,\epsilon}(1)$
indices in $[X,2X)$ satisfy, simultaneously for every $a\in\Z$,
\begin{align}
 |n^{-1}\log q_{n,e}(a)-(sB+H_B+J_B)|&<\epsilon,\label{eq:singleheight}\\
 C_{n,e}>0,\quad
 |n^{-1}\log C_{n,e}-(sB-3H_B+J_B-2\log2)|&<\epsilon.
 \label{eq:singlecost}
\end{align}
\end{theorem}

For $B=2$ the carries coincide, so $J_2=H_2$. In particular at
$s=7$ the two rates are $14+4\log 2$ and $14-6\log 2$.
The center $W_n$ in \eqref{eq:raytail} retains prime fluctuations.

\begin{proof}
\noindent\textit{Local orders.}
Choose a cutoff $P$ between a fixed positive multiple of $X^{2/3}$
and $X$. Primes up to $P$ cost $O_{s,B}(P+\sqrt X\log X)$ in
either logarithm. Indeed Lemma~\ref{lem:clear} applied to the rational
part, and the binomial valuation formula for $Q_{B,n}$, bound the
order at $p$ by $O_{s,B}(\log X/\log p)$. Split at a constant
multiple of $\sqrt X$ and use the prime number theorem.
Also discard primes dividing $n$ or any integer within $C\log X+2$
of $An$ or $Bn$, of total weight $O_{B,C}(\log^2 X)$.

At a remaining prime $P<p\le Bn$ put
$m=\lfloor n/p\rfloor$, $\ell=\lfloor An/p\rfloor$ and
\[
 c=v_p\binom{2n}{n},\qquad d=v_p\binom{Bn}{n}.
\]
Both are zero or one, and $v_p(Q_{B,n})=4d+c$.
For $d=0$, Lemma~\ref{lem:nocarry} gives, with the changes below,
\[
 p^sR_{s;An+e,n}\equiv R_{s;\ell+1,m}\pmod p.
\]
Start at $\ell p+1$ and replace $7,4,60$ by $s,k=s-3,\Delta_k$.
The Lucas condition is $\ell+\lfloor j/p\rfloor\le\ell+m<p$
for $j\le n$. The two exponents in the order difference are
$s-k-1=2$ and $s-k-1+2-4=0$, and the start differences vanish
after scaling through the no-carry interval. Here $\ell\ge m$.
If $m=0$ the smaller row is $H_\ell^{(s)}$ with $\ell\ge1$.
Odd $m$ gives positivity by the sign of $Z_m$. For every $m\ge1$
the coefficient bounds in the same lemma give
\[
 J_{s;\ell+1,m}\le
 \sum_{v\ge m+1}\left(\tfrac12+\frac{sm}{12v}\right)v^{-s}
 \le\frac{s+6}{12(s-1)}m^{1-s}<1.
\]
Thus the smaller rows are positive. Outside the prime factors
of their numerators the denominator order is exactly $s$.

For $d=1$ the order is at most $s+1+c$, by Lemma~\ref{lem:clear}.
Call the prime missing if $p^{s+1+c}R_{s;An+e,n}\equiv0\bmod p$.
At every other such prime the order is exactly $s+1+c$ for all
corrections since $4+c<s+1+c$. We shall use
\[
 \Lambda_{\ell,m,k}=[z^k]\prod_{i=\ell+1}^{\ell+m+1}(1-z/i)^{-4}.
\]
Discard prime factors of its numerator as well. Both this number
and the smaller row above have numerator logarithm $O_{s,B}(m+1)$.
For the first, clear $d_{\ell+m+1}^k$ and bound the sum of reciprocals
by one. For the second use Lemma~\ref{lem:clear} and the preceding
bounds, or the harmonic sum for $m=0$. Denominator primes are
below $P$ for large $X$. Since $\ell=Am+O_B(1)$ and $m\le 2X/P$,
all numerator exclusions cost $O_{s,B}((X/P)^2)$.

\smallskip
\noindent\textit{A short difference.}
No remaining prime above $Bn$ occurs. Thus the expected order
$s+d+cd$ agrees with $W_n$ away from missing and discarded primes.
To compare $n$ and $n+h$ at the same delay, write
\begin{align*}
 U_t(j)&=\prod_{i=0}^{t-1}\left(\frac{Aj+i}{Bj+1+i}\right)^4,\\
 T_{j,e}&=\sum_{t=e}^{e+A-1}((2A+1)j+2t)U_t(j)
       +\frac{d(j+1,Aj+A+e)}{4j+2}U_{e+A}(j),\\
 A_{n,h,e}&=\sum_{j=n}^{n+h-1}(-1)^{j-n}\frac{Q_{B,n}}{Q_{B,j}}T_{j,e}.
\end{align*}
Here $d(j+1,x)$ denotes the quadratic in \eqref{eq:wz}.
Suppose no multiple of $p$ is crossed in any of the four ranges
from $n,2n,An,Bn$ to $n+h,2(n+h),A(n+h)+e,B(n+h)+e$,
including the endpoints. If $d=1$ at the first order, it stays
equal to one and $c$ is constant throughout. In this case
\begin{equation}\label{eq:twocarry}
 \begin{split}
 &p^{s+1+c}(R_{s;A(n+h)+e,n+h}-R_{s;An+e,n})\\
 &\hspace{8mm}\equiv
 \frac{(-1)^n p^{4+c}}{\Delta_k Q_{B,n}}
       \Lambda_{\ell,m,k}\, A_{n,h,e}\pmod p .
 \end{split}
\end{equation}
Indeed take $A$ start steps followed by one order step in
\eqref{eq:stepN}--\eqref{eq:stepR}. The ratio of
$F_j(Aj+t-pz)$ to $F_j(Aj-pz)$ reduces to $U_t(j)$.
The scaled kernel at $Aj$ contributes the common coefficient
$\Lambda_{\ell,m,k}$ as in Lemma~\ref{lem:carry}, and
$F_j(Aj)/Z_j=(-1)^j/Q_{B,j}$. The order step has a plus sign by
$(j+1)Z_{j+1}=-(4j+2)Z_j$. The calculation only needs the four intervals to contain no
multiple of $p$, with $d=1$, $p>s-1$ and $p^2>B(n+h)+e$.

For $1\le h\le X$ the alternating sum is positive and $O_B(X)$.
In fact $T_{j,e}/(j(A/B)^{4e})$ tends uniformly to a positive
constant, by expanding the products of $O(\log X)$ factors.
Also $Q_{B,j+1}/Q_{B,j}\to4\exp(4H_B)>1$.
We have
\begin{equation}\label{eq:shortheight}
 \log\operatorname{num}(A_{n,h,e})\ll_{B,C}
 h(1+\log(X/h))+\log^2 X ,
\end{equation}
where $\operatorname{num}$ denotes the positive numerator.
Indeed let $L$ be the lcm of the integers in the four closed ranges
just used. In Legendre's formula a prime power contributes at most
one to the increase in either binomial valuation, and an increase
requires a multiple in one of the ranges. Thus $L^9$ clears the
ratios of $Q$'s. For a product in $U_t$ the counts of multiples of
any prime power in the two intervals differ by at most one,
so $2L^5$ clears all $T_{j,e}$. For $a\ge0$, $b\ge1$,
\[
 \operatorname{lcm}(a+1,\ldots,a+b)\mid d_b\binom{a+b}b .
\]
Each prime power larger than $b$ occurring in the interval
contributes one to the binomial valuation. Using $\log d_b=O(b)$
and the elementary binomial bound proves \eqref{eq:shortheight}.
For fixed $e$ all four intervals have length $O_{B,e}(h)$, so the
term $\log^2 X$ can then be omitted.
Consequently two rows have common missing weight at most the
right side of \eqref{eq:shortheight}, including primes dividing $L$.
For the others \eqref{eq:twocarry} forces divisibility of the numerator.

\smallskip
\noindent\textit{Counting losses.}
Take $P=c_0\Delta$ with $c_0$ small and first suppose
$\Delta\ge C_0 X^{2/3}$ with $C_0$ sufficiently large.
The discarded contribution is below $\Delta/2$. The remaining
missing weight at every exceptional index is $\gg_{s,B}\Delta$.
In a block of length $H$ with $K$ such indices write $W$ for
the sum of their missing weights. Cauchy--Schwarz applied to
prime multiplicities gives
\[
 W^2\ll_{s,B,C} X\bigl(W+K^2(H(1+\log(X/H))+\log^2 X)\bigr).
\]
Put $J=1+\log(X/\Delta)$ and $H=\lfloor c_1\Delta^2/(XJ)\rfloor$.
Since $1+\log(X/H)\ll (1+|\log c_1|)J$, choosing $c_1$ sufficiently
small absorbs the quadratic term by $W\gg K\Delta$.
Hence $K\ll X/\Delta$. Summation over the blocks gives
\eqref{eq:raytail}. Smaller $\Delta$ follow from the trivial count.

By the prime number theorem and Stirling's formula,
$\log W_n/n\to sB+H_B+J_B$. Indeed for $x=\{n/p\}$ the carry
$d=1$ occurs on $[i/B,i/A)$ for $1\le i\le A$, and $c=1$
there exactly for $i\ge\lceil B/2\rceil$, up to endpoints.
For $p>\eta n$ the finitely many intervals in $p$ therefore
give the corresponding terms of \eqref{eq:carryoverlap}, truncated
at $1/\eta$ in $n/p$. The other primes cost $O(\eta n)$ and
the series converges absolutely. Let $\eta$ tend to zero.
This proves \eqref{eq:singleheight} by taking $\Delta$ a sufficiently
small fixed multiple of $X$.

\smallskip
\noindent\textit{Cleared error.}
At fixed $e$ write $v_n=U_{s,B}(n,e)$. By the expansion through
$n^{-3}$ in the proof of Proposition~\ref{prop:rays}, the coefficient
$\rho=(A/B)^{4e}\rho(e)$ of $1/n$ is nonzero, and the remainder
after the cubic inverse power is $O_{s,B,e}(n^{-4})$.
Take integers $X\le x<y<z<2X$, and put $a=y-x$, $b=z-y$.
The difference between the chord and the middle value is
\[
 \frac{b v_x+a v_z}{a+b}-v_y
   =\frac{\rho ab}{xyz}+O_{s,B,e}(abX^{-4}).
\]
The linear part cancels. For the terms of degrees $-2,-3$ use
the second derivative bound for linear interpolation, and for the
remainder use $ab\ge1$. If $\dist{v_j}<X^{-4}$ at all three
indices, replacing $v_j$ by the nearest integers changes the chord
difference by at most $2X^{-4}$. The result is still nonzero.
After multiplying by $a+b$ it is an integer of absolute value
$O_{s,B,e}((z-x)^3/X^3)$, impossible when $z-x\le c'X$ for a sufficiently
small fixed $c'>0$. Partitioning the dyadic interval again leaves
only $O_{s,B,e}(1)$ exceptional indices.

On the remaining rows the least absolute error lies between
$X^{-4}/Q_{B,n}$ and $1/(2Q_{B,n})$. Apply \eqref{eq:singleheight} with a
smaller tolerance to all corrections for the lower bound and to a
nearest correction for the upper bound. Since
$\log Q_{B,n}=(4H_B+2\log2)n+O(\log n)$, this gives \eqref{eq:singlecost}.
\end{proof}

For the rest of this section we return to $B=2$.

\begin{corollary}[Three consecutive orders]\label{cor:three}
For each $e\in\{0,1\}$ and every fixed integer $s\ge4$,
\[
 \max_{n\le j\le n+2} C_{j,e}
   \ge \exp\big((2s-(s+8)\log2-o(1))n\big).
\]
In particular for $s=7$ the exponent is $14-15\log2>0$.
\end{corollary}
\begin{proof}
The slope $\kappa=16^{-e}\kappa_s$ is irrational. Differences of
the three phases tend, up to sign, to $\kappa$ or $2\kappa$.
Consequently at least two phases stay a fixed positive distance
from the integers, with the pair allowed to depend on $n$.
Fix $\eta>0$ and restrict to primes $p>\eta n$ as in the proof of
Theorem~\ref{thm:single}. For those two orders the missing sets overlap in weight $O(\log n)$
by the fixed-$e$ bound following \eqref{eq:shortheight}. Their combined weight is at most
$(2\log2+o(1))n$ after letting $\eta$ decrease to zero, since the
carry sets at bounded shifts differ only at primes dividing a
bounded number of integers of size $O(n)$. One row therefore loses
at most $((s+2)\log2+o(1))n$ in log denominator. Subtract
$\log Q_j$ from the resulting bound.
\end{proof}

The exponent in Corollary~\ref{cor:three} is positive for $s\ge5$.
For the global count, sum the exceptions in Theorem~\ref{thm:single},
\eqref{eq:singlecost}, over dyadic intervals.
Since $2s-6\log2>0$, for each $e=0,1$ and fixed $T>0$ one has
$\card{n\le X:C_{n,e}\le T}=O_{s,T}(\log X)$.
Appendix~\ref{sec:search} treats all later starts together at $s=7$.

\subsection{Carry residues and a power saving in the mean}

The leading residue at a carry is controlled by a single sum
independent of the zeta order. For $0<b,a<p$ with $a+b\ge p$ put
\[
 S_p(b,a)=\sum_{j=0}^{a+b-p-1}(2j-b)\binom bj^4,\qquad
 \Lambda_{\ell,m,k}=[z^k]\prod_{i=\ell+1}^{\ell+m+1}(1-z/i)^{-4}.
\]
The empty sum is zero. Write $\vartheta(x)=\sum_{p\le x}\log p$.

\begin{proposition}\label{prop:residues}
Let $s\ge4$, $k=s-3$, $p>s-1$ prime,
$n=mp+b$, $N=\ell p+a$, $0<b,a<p$,
$p^2>\max(2n,N+n)$, $a+b\ge p$, and $c=\mathbf1_{2b\ge p}$.
Then $p^{s+1+c}R_{s;N,n}$ is $p$-integral and
\begin{equation}\label{eq:carrysum}
 \Delta_k\frac{Z_n}{p^c}\,p^{s+1+c} R_{s;N,n}
 \equiv\frac{\Lambda_{\ell,m,k}\,S_p(b,a)}
 {((\ell+m+1)\binom{\ell+m}{m})^4}\pmod p .
\end{equation}
For each $p$ the number of zeros of $S_p(b,a)$ modulo $p$ for
fixed $b$ and varying $a$ is $O(p^{2/3})$. The same bound holds on each
diagonal $a=b+e$ with $e=0,1$.

For every fixed $s\ge4$ and $e=0,1$ put
\[
 D(n)=\sup_{a\in\Z}\left|\log q_{n,e}(a)
                    -s\vartheta(2n)-4n\log2\right|.
\]
Then
\[
 \sum_{X\le n<2X}D(n)\ll_s X^{5/3}.
\]
On any subinterval of length at least $(X/\log X)^{1/3}$ the
mean is $O_s(X^{2/3}(\log X)^{1/3})$. For
$X^{2/3}\le\Delta\le X$ one has
\[
 \card{X\le n<2X:D(n)\ge\Delta}
 \ll_s (X/\Delta)^3(1+\log(X/\Delta)).
\]

There is a corresponding estimate across starting points.
For $s\ge6$, $n\le N<3n$, put $M=N+n$ and
\[
 B_s(n,N)=s\vartheta(M)+\log\binom Mn+
   \sum_{\substack{p\le M\\p\mid\binom Mn,\ p\mid\binom{2n}n}}\log p .
\]
For every sufficiently large $n$,
\[
 \frac1n\sum_{N=n}^{3n-1}\sup_{a\in\Z}
 \left|\log\operatorname{den}(R_{s;N,n}+a/Q_n)-B_s(n,N)\right|
 \ll_s n^{2/3}.
\]
\end{proposition}

\begin{proof}
At $u_0=(\ell+1)p-b$ the proof of Lemma~\ref{lem:nocarry},
starting at $\ell p+1$, gives $p^sR_{s;u_0,n}$ integral at $p$.
Indeed $\ell+m+1<p$ and $2m<p$, so the smaller row is integral
there, including $m=0$. For $u=u_0+j<N$, the multiples of $p$ in
$[u,u+n]$ are precisely $ip$ for $\ell<i\le\ell+m+1$. Moreover
\[
 p^4 F_n(u)=\left(\frac{p(u-1)!\,n!}{(u+n)!}\right)^4
 \equiv\left(\frac{\ell!\,m!}{(\ell+m+1)!}\binom bj\right)^4
 \pmod p .
\]
This follows by removing multiples of $p$ from each factorial
and using Wilson's theorem on the full blocks and on
$(p-1-b+j)!(b-j)!$. In \eqref{eq:stepN} substitute $X=pz$ and
multiply by $p^{s+1}$. Since $s+1-k=4$ and $2u+n\equiv2j-b$,
summing from $u_0$ proves \eqref{eq:carrysum}. In particular, for
$p>\eta(N+n)$ with fixed $\eta>0$ and sufficiently large $N+n$,
the positive $\Lambda_{\ell,m,k}$ are units for any fixed finite
set of orders. The leading residue then vanishes simultaneously
for all those orders precisely at a zero of $S_p$.

For fixed $b$, two zeros at $a,a+h$ imply
\[
 \sum_{j=0}^{h-1}(2a+b+2j)
   \prod_{i=0}^{j-1}\left(\frac{a+i}{a+b+1+i}\right)^4
 \equiv0\pmod p
\]
by subtracting and dividing by $\binom b{a+b-p}^4$.
The denominators are units. Clearing the $h-1$ factors gives a
polynomial in $a$ of degree $4h-3$ with leading coefficient $2h$.
For the diagonal apply \eqref{eq:carrysum} with $s=4$, $n=b$,
$N=b+e$. A pair of zeros at $b,b+h$ forces
$A_{b,h,e}\equiv0\bmod p$ by \eqref{eq:twocarry} with $m=\ell=0$
and $\Lambda_{0,0,1}=4$. Here $2b>p$ except possibly at the single boundary $2b+e=p$,
which we discard. The four intervals now lie in $(0,p)$ or
$(p,2p)$, since $b+h+e<p$.

To see that the cleared polynomial is nonzero, use
$Q_j/Q_{j+1}=j^4(j+1)/(32(2j+1)^5)$.
For $e=0,1$ the denominator of $T_{j,e}$ divides
$32(2j+1)^5$ as a polynomial expression over the rationals.
After multiplication by $\prod_{i=0}^{h-1}(2b+2i+1)^5$
we obtain a polynomial of degree at most $5h+1$ over $\Z[1/2]$.
At $b=1/2-h$ only the last summand survives. Its quadratic factor
$d(j+1,j+e+1)$ at $j=-1/2$ is $1/4$ or $13/4$ respectively.
All earlier ratio numerators are nonzero there modulo $p$ for
$p>\max(13,2h+1)$. Thus either slice has $O(h)$ pairs at gap
$h\le p^{1/3}$ for large $p$. Among consecutive zeros at most
$p^{2/3}$ gaps are longer. Summing the short gaps proves both bounds.

For the mean, discard primes up to $P=X^{2/3}$, primes dividing
$n(n+e)(2n+e)$, and larger primes dividing any numerator of
$R_{s;m+1,m}$ for $1\le m\le4X/P$ or of $\Lambda_{m,m,k}$
for $0\le m\le4X/P$. Since $N=n+e$, excluding the prime divisors
of $2n+e$ removes the boundary $a+b=p$ at a cost of at most
$\log(2n+e)$ in logarithmic weight. The discarded contribution is uniformly
\[
 O_s(P+\sqrt X\log X+(X/P)^2+\log X).
\]
Indeed the smaller rationals are positive and bounded by the
proof of Theorem~\ref{thm:single}. Their numerator logarithms
are $O_s(m+1)$ by Lemma~\ref{lem:clear}. The same bound holds for
$\Lambda_{m,m,k}$ by clearing $d_{2m+1}^k$ and using
$\sum_{i=m+1}^{2m+1}1/i\le1$. Their denominators are supported
below $P$ for large $X$.

At every remaining prime $p\le2n$ the expected order is $s+2c$, with
loss possible only at a diagonal zero. Indeed the no-carry
calculation of Theorem~\ref{thm:single} applies when $c=0$.
For $c=1$ use \eqref{eq:carrysum} and $s+2>5$.
The expected sum is $s\vartheta(2n)+2\log\binom{2n}{n}$
up to the discarded weights. Counting zeros once per residue
block bounds the total remaining loss by
\[
 \ll_s\sum_{P<p\le4X}(1+X/p)p^{2/3}\log p\ll_s X^{5/3}
\]
by partial summation. Stirling's formula proves the mean estimate.

For the local estimates let $w_n$ be the remaining missing
weight and take any subset of $K$ indices in a block of length
$H<P/2$. For $W$ the sum of their $w_n$, Cauchy--Schwarz applied
to the multiplicities of the primes gives
\[
 W^2\ll_s X\bigl(W+K^2H(1+\log(X/H))\bigr).
\]
Indeed each pair has common weight $O_s(H(1+\log(X/H)))$ by
\eqref{eq:twocarry} and \eqref{eq:shortheight}.
Taking $H=\lfloor(X/\log X)^{1/3}\rfloor$ gives $W\ll_s X$.
Covering the interval by blocks gives the asserted local mean.

For the tail use \eqref{eq:raytail}. At $B=2$ Legendre's formula gives
$\log W_n=s\vartheta(2n)+4n\log2+O(\sqrt n\log n)$ for the integer
in Theorem~\ref{thm:single}. For $\Delta\ge 2X^{2/3}$ we may thus
use threshold $\Delta/2$ there. Smaller $\Delta$ are covered by
the trivial count.

Finally fix $n$ and take $P=n^{2/3}$. At each $N$, as $p>P$
varies, the pairs $(\lfloor N/p\rfloor,\lfloor n/p\rfloor)$
form a monotone chain of length $O(n^{1/3})$. Discard primes
dividing $nN$ and numerator factors of the corresponding
$\Lambda_{\ell,m,k}$ and $R_{s;\ell+1,m}$, using the latter only
when there is no carry in $N+n$ and $p\le M$. In this case
$\ell\ge m$ and $\ell\ge1$, so the smaller row is positive
by the same tail bound, or is $H_\ell^{(s)}$ for $m=0$.
Each numerator has logarithm $O_s(1+\ell+m)$ by the same
clearing argument. The total discarded weight, including the small
primes, is therefore $O_s(n^{2/3})$ at each $N$.

At the other primes up to $M$ the no-carry order is $s$, and
the carry order is $s+1+c$ unless $S_p$ vanishes. Here $a+b=p$
is a carry with $S_p$ an empty sum, already counted among the
zeros for fixed $b$. Both orders exceed
the grid order since $s>5$. Summing these orders gives $B_s(n,N)$
up to the discarded weight, since the first carry contributes
$\log\binom Mn$ up to small prime powers. For each $p>P$ there
are $O(1+n/p)$ blocks of starting points and $O(p^{2/3})$ zeros
in each, now by the fixed-$b$ bound. The same partial summation
over $p\le4n$ proves the claim.
\end{proof}

%% file: lower.tex
\section{A subspace estimate at the scale of the second correction}
\label{sec:subspace}

We turn from reduced denominators to lower bounds for the
normalized errors, ultimately allowing arbitrary delays.

Write $\F$ for the subfield of $\C$ generated over $\overline{\Q}$
by iterated integrals of regular algebraic one-forms on smooth
affine curves over $\overline{\Q}$. The paths are piecewise $C^1$
and have algebraic endpoints, as in \cite{CP}.
In particular
$\log 2=\int_1^2 dz/z$ on the multiplicative group lies in $\F$.

\smallskip
\noindent\textbf{Curve-period subspace theorem (C)} \cite{CP}.
For $r\ge2$, let $L_{1,\infty},\ldots,L_{r,\infty}$ be linearly
independent linear forms in $r$ variables with coefficients in $\F$.
For each $p$ in a fixed finite set $S$ take the coordinate forms at
$p$, with $|p|_p=p^{-1}$. For each $\eta>0$ the nonzero
$\mathbf x\in\Z^r$ satisfying
\begin{equation}\label{eq:C}
 \prod_{j=1}^r|L_{j,\infty}(\mathbf x)|
   \prod_{p\in S}\prod_{j=1}^r|x_j|_p
      \le \|\mathbf x\|_\infty^{-\eta}
\end{equation}
lie in finitely many proper rational linear subspaces.
\smallskip

This is the coordinate case of the integer-vector theorem in
\cite{CP}. At each finite place the identity matrix has algebraic
entries and independent rows. Its forms give exactly the second
product in \eqref{eq:C}. The norm on the right is the maximum of
the absolute values of the integer coordinates. The set $S$ may
be empty. Theorem~\ref{thm:independence} is not used in this
specialization.

\subsection{A loop for zeta values}
The following integral gives the normalization for the curve-period
calculation at order seven.

\begin{proposition}\label{prop:loop}
For every integer $s\ge2$, let $T=2\pi i$ and take the loop
\[
 w(t)=-4t(1-t)+Tt,\qquad z(t)=-e^{w(t)},\qquad 0\le t\le1
\]
on $\mathbb P^1\setminus\{0,1,\infty\}$. With $B_s$ the Bernoulli
polynomial in the convention $B_1(x)=x-1/2$, one has
\begin{equation}\label{eq:loop}
 \zeta(s)=\frac{(-1)^s}{(1-2^{1-s})T}
  \int_{z}\frac{T^s}{s!}B_s(w/T)\,\frac{dz}{1-z}.
\end{equation}
In particular $\zeta(s)\in\F$.
\end{proposition}
\begin{proof}
For $0<t<1$ one has $0<|z(t)|=e^{-4t(1-t)}<1$. Write $A=dz/(1-z)$
and $B=dz/z$. Then $w(t)$ is the integral of $B$ up to $t$, so
$T=\int_z B$ lies in $\F$. Put
$P_j(w)=T^jB_j(w/T)/j!$. For $m\ge1$ set
$I_{j,m}=\int_z P_j(w)z^m\dd w$. Then $I_{0,m}=0$. Integration
by parts, using $P_{j+1}'=P_j$ and the endpoint differences of
Bernoulli polynomials \cite[Eqs.~(24.4.1), (24.4.34)]{DLMF}, gives
\[
 mI_{j+1,m}=\mathbf 1_{j=0}\,T(-1)^m-I_{j,m}.
\]
Thus $I_{s,m}=(-1)^{s-1}T(-1)^m/m^s$.
For the partial geometric sum the error in replacing
$\int_z P_s(w)A$ by $\sum_{m=1}^M I_{s,m}$ is
$\int_z P_s(w)z^M A$. Its integrand tends to zero for $0<t<1$
and is dominated by the absolute value of the continuous pullback
of $P_s(w)A$. Dominated convergence and
$\sum_{m\ge1}(-1)^m/m^s=-(1-2^{1-s})\zeta(s)$ prove
\eqref{eq:loop}. Each $\int_z w^j A/j!$ is the iterated integral
of $j$ copies of $B$ followed chronologically by $A$. Both forms
are regular on the given affine curve. The endpoints are algebraic,
and division by the nonzero period $T$ is allowed in the field.
\end{proof}

At order seven the polynomial is
$B_7(x)=x^7-\tfrac72 x^6+\tfrac72 x^5-\tfrac76 x^3+\tfrac16 x$,
and the prefactor in \eqref{eq:loop} is $-64/(63T)$.

\subsection{The effect of the second correction}\label{sec:second}

For the remainder of this section assume \textup{(C)}.

\begin{lemma}[The inverse-linear term]\label{lem:quadratic}
Let $\alpha,\beta,\gamma\in\F\cap\R$, with
$\alpha$ transcendental. If
\[
 y_n=\alpha n+\beta+\gamma/n+O(n^{-1-\tau}),\quad \tau>0,
\]
then $\dist{y_n}>n^{-1-\epsilon}$ for every $\epsilon>0$ and all
sufficiently large $n$.
\end{lemma}
\begin{proof}
If the inequality fails infinitely often, take nearest integers $m$
on those rows. Write $L=m-\alpha n-\beta$. Then
$L=O(n^{-1})$ and $nL-\gamma=O(n^{-\min(\epsilon,\tau)})$.
Consider the integer vector
\[
 (1,n,m,n^2,nm,m^2)
\]
and the following six linear forms on its coordinates, displayed
by their values:
\begin{equation}\label{eq:quadforms}
 1,\quad n,\quad L,\quad n^2,\quad nL-\gamma,\quad L^2.
\end{equation}
They are independent. In the polynomial space of total degree at most
two the change from $(n,m)$ to $(n,L)$ is invertible, and subtracting
$\gamma$ times the constant from $nL$ is an elementary row operation.
The product is $O(n^{-\min(\epsilon,\tau)})$, since the factors
$n\cdot n^2$ balance $L\cdot L^2$. The height is $\asymp n^2$.
Theorem (C) with $S=\varnothing$ gives a nonzero rational
polynomial $P(n,m)$ of degree at most two vanishing on infinitely
many of these pairs. If $P_j$ is its highest nonzero homogeneous
part, division by $n^j$ and $m/n\to\alpha$ give $P_j(1,\alpha)=0$.
This contradicts transcendence.
\end{proof}

The affine approximation alone has a remainder of order $1/n$.
At precisely that scale an estimate for its distance to an integer
does not exclude cancellation. The fifth form in \eqref{eq:quadforms}
retains the coefficient $\gamma$.

\begin{proposition}[A product bound]\label{prop:prod}
Fix a finite set $S$ of primes, possibly empty.
Let $y_{i,n}$, $1\le i\le d$, satisfy the
hypotheses of Lemma~\ref{lem:quadratic}, with coefficients
$\alpha_i,\beta_i,\gamma_i$. Suppose $1,\alpha_1,\ldots,\alpha_d$
are linearly independent over $\Q$. For nearest integers $m_i$ to
$y_{i,n}$ and every $\epsilon>0$,
\[
 \prod_{i=1}^d \dist{y_{i,n}}>
 \frac{n^{-\epsilon}}{n^{(S)}}\prod_i (m_i)_S
\]
for all sufficiently large $n$.
\end{proposition}
\begin{proof}
Take nearest integers $m_i$ to $y_{i,n}$ and put
$L_i=m_i-\alpha_i n-\beta_i$. For each $\eta>0$, eventually
\begin{equation}\label{eq:affine}
 n^{(S)}\prod_i |L_i|> n^{-\eta}\prod_i(m_i)_S .
\end{equation}
Indeed use $(1,n,m_1,\ldots,m_d)$, with real forms taking values
$1,n,L_1,\ldots,L_d$. All $m_i$ are eventually nonzero. Retaining every finite
factor in \eqref{eq:C} gives precisely $1/(n_S\prod_i(m_i)_S)$. A violation along an infinite sequence would put infinitely
many vectors of height $\asymp n$ into one proper rational subspace.
Dividing a rational relation by $n$ rules out every nonconstant
coefficient by independence, and the remaining constant must vanish.

Fix $C_0\ge1$ with $|y_{i,n}-m_i+L_i|\le C_0/n$ for all large $n$.
If $|L_i|>2C_0/n$ then $\dist{y_{i,n}}\ge |L_i|/2$.
For each other index Lemma~\ref{lem:quadratic} gives
$\dist{y_{i,n}}\ge n^{-\eta}|L_i|/(2C_0)$ for large $n$.
Multiply these bounds and apply \eqref{eq:affine} with
$(d+1)\eta<\epsilon$.
\end{proof}

\begin{corollary}[Eventual exact rounding]\label{cor:round}
Fix an integer $s\ge4$. Replace $t_0$ by $t_n^*$ in the polynomials giving
$\kappa_s n+\lambda_s+\rho_s/n$ after setting $e^{-t_0}=1/16$.
The resulting rational number has the same floor and nearest integer
as $u_{s,n}$ for all sufficiently large $n$.
\end{corollary}
\begin{proof}
The error is $O_s(n^{-2})$. Apply Lemma~\ref{lem:quadratic} with
$\epsilon=1/2$ to $u_{s,n}$ and $u_{s,n}-1/2$. No integer or
half-integer can lie between the predictor and the true phase for
large $n$. The argument gives no explicit threshold.
\end{proof}

\subsection{Uniformity in all the starting indices}

\begin{theorem}\label{thm:freestarts}
Fix the coordinates and the finite set $S$ as in
Theorem~\ref{thm:common}. For every $\epsilon>0$, all sufficiently
large $n$, all delays and all nonzero integers $m_i$,
\begin{equation}\label{eq:freestarts}
  \prod_i |y_i-m_i|>n^{-1-\epsilon}n_S\prod_i(m_i)_S .
\end{equation}
\end{theorem}

\begin{proof}
The ordinary slopes belong to $\F$ by hypothesis, and the polynomial
slopes do by the logarithm integral. We will use \eqref{eq:initialLI}
for the last step.

First consider a single polynomial coordinate with correction $a\ne0$.
Write $v=U_{s,B}(n,e)$, $r=(B/A)^4$ and $m=r^e a$.
On a sequence violating \eqref{eq:freestarts},
$|v-a|\le n^{-\epsilon}|a|$, so $|v|\ge1/2$ eventually.
The positive tail decreases with $e$. At $e=\lceil C\log n\rceil$
with $C>2/\log r$, \eqref{eq:rayphase} gives $v=o(1)$.
Thus $e=O(\log n)$ and $m/n\to\alpha$.
For $L=m-\alpha n-\lambda(e)$ and $R=r^e n_S(a)_S$ we have
\[
 n|L|\ll Rn^{-\epsilon}+(\log n)^b,\qquad
 |nL-\rho(e)|\ll Rn^{-\epsilon}+(\log n)^b/n .
\]

Use $S'=S\cup\{p:p\mid AB\}$. We may apply (C) to vectors with
denominators supported on $S'$ by multiplying all entries by one
common $S'$-supported denominator. The real and finite scaling
factors cancel exactly in the product. Below the multiplier can
be taken to be $A^{8e}$, of polynomial size in $n$, so a saving
of any fixed power of $n$ still suffices. For instance
$\prod_{p\in S'}|m|_p=r^{-e}/(a)_{S'}$.

On a subsequence with $e\to\infty$, take the fourteen coordinates
\[
  (e^j)_{0\le j\le4},\qquad (ne^j,me^j)_{0\le j\le2},
  \qquad n^2,nm,m^2 .
\]
At infinity replace $m$ by $L$ throughout, then subtract $\rho(e)$
from $nL$. This is invertible since the span consists of all
monomials of weighted degree at most four with weights $1,2,2$
on $e,n,m$. All coefficients lie in $\F$ by
Proposition~\ref{prop:rays}. The real product is
$e^{16}(n|L|)^5|nL-\rho(e)|$. There are six powers each of $n,m$
in the finite product, giving a factor at most $R^{-6}$.
Since $R\ge1$, the resulting bound is
$O((\log n)^{O(1)}n^{-\min(1,\epsilon)})$.
A nonzero rational relation therefore holds on an infinite
subsequence. Divide by $n^2$. Transcendence of $\alpha$ kills
the quadratic part. In the remaining relation
$nP(e)+mQ(e)+T(e)=0$, divide by $n$ times the highest power
of $e$ occurring in $P,Q$. Irrationality forces both leading
coefficients to vanish. Thus $P=Q=0$ and the unbounded values of
$e$ force $T=0$, a contradiction.

If $e$ is constant, take the six coordinates of
Lemma~\ref{lem:quadratic}. In $1,n,m,n^2,nm,m^2$ each of $n,m$
occurs to total degree four. The full product is at most
\[
 \frac{(n|L|)^3|nL-\rho(e)|}{R^4}
 \ll(\log n)^{O(1)} n^{-\min(1,\epsilon)} .
\]
The same contradiction follows by the highest homogeneous part.

For a single ordinary coordinate $n\xi$, a violation gives
$|n\xi-m|\le n^{-\epsilon}|m|$. Thus $|m|\asymp n$ and $m/n\to\xi$.
The two forms $n,m-\xi n$ on $(n,m)$ have product, including
the finite factors,
\[
                  \frac{n|m-\xi n|}{n_S(m)_S}\le n^{-\epsilon}.
\]
Apply \textup{(C)} with a slightly smaller exponent. A recurring
rational line forces $\xi\in\Q$, contrary to \eqref{eq:initialLI}.

Now suppose the product bound fails. Pass to a subsequence on
which each ratio $|y_i-m_i|/|m_i|$ tends to zero or stays bounded
below by a positive constant. Discard the latter coordinates.
This costs at most a constant factor because $(m_i)_S\le |m_i|$,
and at least one coordinate remains. For each remaining coordinate
write $a_i=m_i$ for its original integer and $m_i'=r_i^{e_i}a_i$
for the rescaled one. On each ordinary coordinate take $r_i=1$,
$e_i=0$, $\lambda_i=0$ and $\alpha_i=\xi_i$.
As above, $e_i=O(\log n)$ and
$m_i'/n\to\alpha_i$. With $L_i=m_i'-\alpha_i n-\lambda_i(e_i)$
the single-coordinate result gives, for each $\nu>0$,
\[
 |L_i|\ll_\nu n^\nu r_i^{e_i}|y_i-a_i|.
\]
Indeed the extra $O((\log n)^b/n)$ term is absorbed by applying
that result with $\nu/2$.

Choose a rational subspace of least dimension containing the vector
$(1,(e_i,e_i^2)_i)$ for infinitely many indices $n$ of this
subsequence. Restrict to those indices. Choose
coordinate projections forming coordinates there, then adjoin
$n$ and the $m_i'$. At infinity replace each $m_i'$ by $L_i$.
This is invertible because the offsets $\lambda_i(e_i)$ are linear
in the chosen projections. Enlarge $S$ by all primes dividing the
fixed $A_iB_i$ of the polynomial coordinates and clear denominators
as before. The height is polynomial in $n$, and the product is
\[
 \ll(\log n)^{O(1)}
 \frac{n\prod_i|L_i|}{n_S\prod_i r_i^{e_i}(a_i)_S}
 \ll(\log n)^{O(1)}n^{d\nu-\epsilon}.
\]
Take $d\nu<\epsilon$. A recurring rational relation has zero
coefficients on $n,m_i'$ by division by $n$ and independence of
the slopes with $1$. The remaining relation contradicts minimality.
\end{proof}

%% file: counts.tex
\section{Counting on arithmetic progressions}\label{sec:counts}

Throughout this section assume \textup{(C)}.

\subsection{Local conditions on all the rounded integers}
We can also impose congruences on the integers used to correct
several approximants at once. Let $d\ge1$ and suppose
\begin{equation}\label{eq:phasefamily}
 y_i(n)=\alpha_i n+\beta_i+O(1/n),\qquad
 \alpha_i\in\F\cap\R,\quad \beta_i\in\R,\quad 1\le i\le d,
\end{equation}
where $1,\alpha_1,\ldots,\alpha_d$ are linearly independent over
$\Q$. Let $m_i(n)=\lfloor y_i(n)+1/2\rfloor$ and $e_i(n)=\dist{y_i(n)}$.
For a negative integer $m$ put $m_S=(|m|)_S$. All $m_i(n)$ are
nonzero for large $n$.

\begin{theorem}[Simultaneous local conditions]\label{thm:local}
Suppose \eqref{eq:phasefamily} holds with the stated independence.
Fix a finite set $S$ of primes, possibly empty.
For positive $S$-supported integers $D,P_1,\ldots,P_d$ and real
$0<h_i\le1/2$, write
\[
 M=D\prod_i P_i,\qquad V=\frac X M\prod_i(2h_i),\qquad
 \omega_S=\prod_{p\in S}(1-p^{-1}).
\]
For real $X$ tending to infinity, count the integers $X\le n<2X$
with $e_i(n)<h_i$ for all $i$. With the additional
restrictions
\[
 n\equiv a\pmod D,\qquad m_i(n)\equiv b_i\pmod {P_i}\quad(1\le i\le d),
\]
the count is $V+O_\epsilon(X^\epsilon)$. If instead we require
\begin{equation}\label{eq:localparts}
 n_S=D,\qquad m_i(n)_S=P_i\quad(1\le i\le d),
\end{equation}
the count is $\omega_S^{d+1}V+O_\epsilon(X^\epsilon)$.
Both estimates hold for every $\epsilon>0$, uniformly in the
moduli, residues and widths.
The constants may depend on $S$ and the fixed phases.

Suppose further that every $\alpha_i$ is transcendental and that
$y_i(n)=\alpha_i n+\beta_i+\gamma_i/n+O(n^{-1-\tau})$ for some
$\tau>0$, with $\beta_i,\gamma_i\in\F\cap\R$. Fix $\delta>0$.
Uniformly for $M\le X^{1-\delta}$,
\begin{equation}\label{eq:localmin}
 \min_n\prod_i e_i(n)=\frac M X X^{o(1)},\qquad
 \min_n\max_i e_i(n)=\left(\frac M X\right)^{1/d}X^{o(1)},
\end{equation}
where both minima run over $X\le n<2X$ satisfying \eqref{eq:localparts}.
\end{theorem}

The moduli may share primes. In particular one may specify the exact
power of two dividing the row and each correction independently.
For $y_i(n)=u_{s_i,n}$ with distinct orders $s_i\ge4$, the
independence of the slopes with $1$ follows from Hermite--Lindemann.
For $(y_1(n),y_2(n))=(n\zeta(7),u_{7,n})$ we use
Theorem~\ref{thm:independence}.
In Theorem~\ref{thm:graph} one can further require coprimality
between any selected pairs of these integers whenever their prescribed
parts permit it. In particular several fractions with the same
denominator can each be required to be in lowest terms.

We prove a uniform box estimate with a different denominator in
each frequency coordinate. The cost of a small divisor is offset
by the small width of the corresponding arc. This is the step
needed when the rounded integers also satisfy congruences.

\begin{lemma}[Weighted dual estimate]\label{lem:dual}
Let $1,\alpha_1,\ldots,\alpha_d$ be rationally
independent real elements of $\F$. Fix a finite set $S$ of primes,
possibly empty. Suppose that $D,P_i$ are positive
$S$-supported integers. For $\mathbf k\in\Z^d\setminus\{0\}$ put
\[
 H=\max(2,D,P_1,\ldots,P_d,\|\mathbf k\|_\infty),\qquad
 r_{\mathbf P}(\mathbf k)=\prod_i\max(P_i,|k_i|).
\]
Then, for every $\eta>0$,
\begin{equation}\label{eq:dual}
 r_{\mathbf P}(\mathbf k)
 \dist{D\sum_i k_i\alpha_i/P_i}\gg_{\eta,\boldsymbol\alpha,S} H^{-\eta}.
\end{equation}
\end{lemma}
\begin{proof}
Take $L=\operatorname{lcm}(P_1,\ldots,P_d)$ and a nearest integer
$p$ to the expression inside the distance. Set
\[
 x_i=DLk_i/P_i,\quad x_{d+1}=Lp,\qquad
 A(\mathbf x)=\sum_{i=1}^d\alpha_i x_i-x_{d+1}.
\]
The vector is integral, nonzero and of height $O(H^{d+2})$.
Its last form has absolute value $L$ times the distance in
\eqref{eq:dual}. No nonzero rational vector is killed by $A$.

If the estimate fails, take a sequence with $H\to\infty$ on which
the left side is at most $H^{-\eta}$. Choose a rational subspace
$W$ of least dimension $b$ containing infinitely many terms of this
sequence. Choose $b$ coordinate projections giving coordinates
$\mathbf y$ on $W$. Include $x_{d+1}$ if it is nonzero as a
functional on $W$. Each chosen coordinate is then nonzero on all
but finitely many terms in $W$ by minimality.

Express $A|_W$ in the chosen rational coordinates. Its coefficients
still belong to $\F$. At infinity take $A$ and all the chosen coordinates except one,
omitting $x_{d+1}$ if present. These forms are independent, since
$A$ is nonzero on each vector of the rational basis dual to the
chosen coordinates. At finite places take all the chosen coordinates.
Every coordinate retained at infinity besides $A$ contributes
\[
 |x_i|\prod_{\ell\in S}|x_i|_\ell\le |k_i|.
\]
If the omitted coordinate is $x_{d+1}$, its finite factor is at
most $1/L$. Otherwise $x_{d+1}$ vanishes on $W$ and the omitted
$x_j$ contributes at most $P_j/(DL)$. In the latter case the extra
factor $P_j/D$ is bounded by $\max(P_j,|k_j|)$, which has not yet
been used. In both cases the full product is at most the left side
of \eqref{eq:dual}.

For $b=1$ the product is $c|y_1|/(|y_1|)_S\ge c$ with a fixed
$c>0$. Thus it cannot tend to zero. For $b\ge2$, apply (C) in the $\mathbf y$ coordinates with
exponent $\eta/(2(d+2))$. The height bound gives the required
inequality for large $H$. Pulling back the finitely many proper
subspaces contradicts minimality of $W$.
\end{proof}

\begin{proof}[Proof of the counting assertions of Theorem~\ref{thm:local}]
If $D>X$, at most one index occurs. If some $P_i>X$, only $O(1)$
possible $m_i(n)$ occur in the specified class, as $|m_i(n)|=O(X)$.
Each occurs for $O(1)$ indices since $\alpha_i\ne0$. In both cases
$V\le1$. We may thus assume $D,P_i\le X$.

On $n\equiv a\bmod D$ there are $N=X/D+O(1)$ indices. For the
specified residue of $m_i(n)$ we require
\[
 \dist{(y_i(n)-b_i)/P_i}<h_i/P_i.
\]
This equivalence uses the strict inequality, which excludes ties.
Replacing $y_i(n)$ by $\alpha_i n+\beta_i$ moves the point by
at most $C_0/(XP_i)$ on the circle. We allow arbitrary arc centers
in the argument that follows.

For clarity we give the smoothing step of the box discrepancy
argument (compare \cite[Theorem~1.21]{DT}). Set $\sigma=X^{-2}$.
Enlarge or shrink each target arc at each end by
$C_0/(XP_i)+\sigma$, clipping the length to $[0,1]$, and convolve
its indicator with the uniform probability density on $[-\sigma,\sigma]$.
Use the constant zero or one at the two extremes. The products
of the resulting functions bound the required indicator from
below and above on the affine phases. Their constant coefficients
differ from $\prod_i(2h_i/P_i)$ by $O(1/X)$.

The Fourier coefficient at $k\ne0$ in coordinate $i$ is bounded
in absolute value by
\[
 C\min\{1/P_i,\ 1/|k|,\ 1/(\sigma k^2)\}.
\]
Indeed the interval length is $O(1/P_i)$ and integration of an
exponential gives the other two bounds, using the convolution for
the last one. The zero coefficient is also $O(1/P_i)$. Each
one-dimensional series has absolute sum $O(\log(2X))$. Discarding
frequencies with $\|\mathbf k\|_\infty>X^5$ therefore costs
$O_d(X(\log(2X))^{d-1}/(\sigma X^5))=O_d(1)$ in the count.
The geometric sum on the progression bounds the remaining
nonconstant contribution by a constant times
\begin{equation}\label{eq:etk}
 \sum_{0<\|\mathbf k\|_\infty\le X^5}
 \frac{1}{r_{\mathbf P}(\mathbf k)
             \dist{D\sum_i k_i\alpha_i/P_i}} .
\end{equation}

Group the frequencies according to
$H_i\le\max(P_i,|k_i|)<2H_i$, with $H_i$ powers of two. Within a
group put $R=\prod_i H_i$. Every frequency and every nonzero
difference has weight $O_d(R)$ and sup norm at most $2X^5$.
By Lemma~\ref{lem:dual} the circle points are separated from
zero and from each other by $\gg X^{-5\eta}/R$. In order of
increasing distance from zero the $j$th distance is therefore
$\gg jX^{-5\eta}/R$. Since the weights are at least $R$, each
group contributes $O(X^{5\eta}\log(2X))$. There are
$O_d((\log(2X))^d)$ groups. Taking $5\eta<\epsilon$ proves the
congruence estimate.

For exact parts start with the zero residue classes. For every
$\ell\in S$ exclude divisibility by $\ell D$ in the index and by
$\ell P_i$ in coordinate $i$, independently. Finite inclusion and
exclusion gives the factor $\omega_S^{d+1}$, even if some of the
moduli share primes. The error changes by at most a fixed factor.
\end{proof}

\begin{proof}[Proof of \eqref{eq:localmin}]
Proposition~\ref{prop:prod} gives
$\prod_i e_i(n)\gg_\epsilon (M/X)X^{-\epsilon}$ for the prescribed
parts. The maximum is at least the geometric mean. For the upper
bounds choose $2h_i=(M/X)^{1/d}X^\nu$ with $0<d\nu<\delta$.
Then $V=X^{d\nu}$, so the count for exact parts is positive for
large $X$ by taking $\epsilon<d\nu$. Let $\nu$ decrease to zero.
\end{proof}

\subsection{The original grid on progressions}

\begin{theorem}[Joint distribution and minima]\label{thm:joint}
Fix a finite set $S$ of primes, possibly empty,
and $d\ge1$ distinct integers $s_1,\ldots,s_d\ge4$. Put
$\mathbf u_n=(u_{s_1,n},\ldots,u_{s_d,n})$. Uniformly in
$1\le D\le X$ supported on $S$, $a\in\Z$ and boxes $B\subset\T^d$
that are products of intervals,
\begin{equation}\label{eq:disc}
 \card{X\le n<2X:\ n\equiv a\bmod D,\ \mathbf u_n\bmod1\in B}
   =\frac XD\,|B|+O_{\epsilon}(X^\epsilon)
\end{equation}
for every $\epsilon>0$ as $X$ tends to infinity through real values.
The implied constant may also depend on the orders and $S$.

Let $\theta_1,\ldots,\theta_d$ be fixed real elements of the
curve-period field $\F$ defined in Section~\ref{sec:subspace}.
For every $\epsilon>0$ and all sufficiently large $n$,
\begin{equation}\label{eq:prod}
 \prod_{i=1}^d\dist{u_{s_i,n}-\theta_i}
       >\frac{n^{-\epsilon}}{n^{(S)}} .
\end{equation}
In particular, uniformly for the same $D$,
\begin{align}
 \min_{\substack{X\le n<2X\\ D\mid n}}
 \prod_i\dist{u_{s_i,n}-\theta_i}
   &=\frac DX\,X^{o(1)},\label{eq:minprod}\\
 \min_{\substack{X\le n<2X\\ D\mid n}}
 \max_i\dist{u_{s_i,n}-\theta_i}
   &=\left(\frac DX\right)^{1/d}X^{o(1)} .\label{eq:minmax}
\end{align}
\end{theorem}

For example, taking $s_1=5$, $s_2=7$, $D=1$ and zero shifts gives
\[
  \min_{X\le n<2X}\max\{E_5(n),E_7(n)\}=X^{-1/2+o(1)} .
\]
If $D$ is a power of two of size $\asymp X^{1/3}$
and we require $D\mid n$, the optimal common exponent becomes $1/3$.

\begin{proof}[Proof of \eqref{eq:disc}]
By \eqref{eq:asymp} the slopes lie in $\Q[\log 2]\subset\F$.
They are transcendental and linearly independent with $1$ over
$\Q$ by the proof of Corollary~\ref{cor:equid}. Take $P_i=1$ in
the congruence argument of Theorem~\ref{thm:local}. Translating
the target arcs changes only the arguments of the Fourier
coefficients. The same upper and lower approximations cover
all endpoint conventions, including degenerate intervals.
\end{proof}

\begin{proof}[Proof of \eqref{eq:prod}--\eqref{eq:minmax}]
Apply Proposition~\ref{prop:prod} to $y_{i,n}=u_{s_i,n}-\theta_i$
using Proposition~\ref{prop:asymp} and discard the factors $(m_i)_S\ge1$
to obtain \eqref{eq:prod}.

If $D\mid n$, then $n_S\ge D$. Hence \eqref{eq:prod} bounds the
product below by $\gg_\epsilon(D/X)X^{-\epsilon}$. The maximum is
at least the geometric mean. For the upper bounds take a box
centered at $\boldsymbol\theta$ with equal sides and volume
$V=(D/X)X^{2\eta}$. If $V<1$, equation \eqref{eq:disc} counts
$X^{2\eta}+O_\eta(X^\eta)$ points in that box. Otherwise any
multiple of $D$ in the block suffices. Let $\eta$ decrease to zero.
This proves \eqref{eq:minprod} and \eqref{eq:minmax}, completing
Theorem~\ref{thm:joint}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:seven}\textup{(ii)}]
Take $s_1=7$ and $\theta_1=0$ in dimension one.
Equation \eqref{eq:prod} with $S=\varnothing$ gives the lower bound.
For the upper bound apply \eqref{eq:disc} with $S=\{2\}$, $D=2$
and $a=0,1$. An interval about zero of length $X^{-1+2\eta}$,
$0<\eta<1/2$, contains $X^{2\eta}/2+O_\eta(X^\eta)$ phases of
each parity. Let $\eta$ decrease to zero.
\end{proof}

\begin{corollary}\label{cor:hits}
For $0<b<1$ the test on the rational phases $A_n$
\[
 X^{-b}<\{A_n\}<2X^{-b}-2/X
\]
selects $\sim X^{1-b}/2$ rows of each parity in $[X,2X)$, all with
$X^{-b}<u_{7,n}-\lfloor A_n\rfloor<2X^{-b}$ for large $X$.
\end{corollary}
\begin{proof}
The affine estimate in the proof of \eqref{eq:disc} also applies to
$A_n$ by the same strip argument. Take $\epsilon<1-b$ and use
\eqref{eq:sign}.
\end{proof}

%% file: fractions.tex
\section{Approximants with prescribed numerator and denominator parts}
\label{sec:fractions}

Throughout this section we assume \textup{(C)}, except for the
second count in Theorem~\ref{thm:graph}.

To require coprimality, we first count reduced fractions with
exact prime powers dividing numerator and denominator. The next
statement uses $S$-parts of ordinary integers, with $S$ fixed.

\begin{theorem}[Prescribed prime powers]\label{thm:fractions}
Fix a positive irrational $\xi\in\F$.
Let $P,D$ be relatively prime positive integers supported on $S$.
Put
\[
 c_S=\frac1{\zeta(2)}\prod_{\ell\in S}\frac{\ell-1}{\ell+1}.
\]
For $X\ge2$, $1\le H\le X/(PD)$, put $\Delta=PDH/X$.
For every $\epsilon>0$,
\begin{equation}\label{eq:count}
 \#\left\{(p,q)\in\Z_{>0}^2:
 \begin{array}{c}
 X\le q<2X,\quad (p,q)=1,\quad p_S=P,\ q_S=D,\\
 |q\xi-p|<\Delta
 \end{array}\right\}
 =2c_S H+O_{\xi,S,\epsilon}(X^\epsilon\sqrt H).
\end{equation}
For each fixed $\delta>0$, uniformly in $PD\le X^{1-\delta}$,
\begin{equation}\label{eq:best}
 \min_{\substack{X\le q<2X,\ p>0,\ (p,q)=1\\p_S=P,\ q_S=D}}
       |\xi-p/q|=\frac{PD}{X^2}\,X^{o(1)} .
\end{equation}
\end{theorem}

We prove this using only a two-variable
approximation inequality of Ridout type. In particular the counting
argument also applies unconditionally to positive real algebraic
irrationals by the classical theorem \cite{Ridout}. For $\zeta(7)$
and the order-seven integrals in \eqref{eq:rectangle}, the precise
dependence on external results is given in Corollary~\ref{cor:mu}.

We use the following property of a positive irrational $\xi$. For
every $\eta>0$ there is $c>0$ such that for nonzero integers $p,q$
with $|q\xi-p|\le 3$,
\begin{equation}\label{eq:ridout}
 |q|\,|q\xi-p|\ge c\, (|pq|)_S\,|q|^{-\eta}.
\end{equation}
By (C), this holds for every such $\xi\in\F$. Use the forms
$q,\xi q-p$ at infinity and the two coordinate forms at the finite
places. The height is comparable to $|q|$ in this strip. A rational
line contains only finitely many points of the strip because its
direction has nonzero image under $\xi q-p$. The exceptional points
can be absorbed in $c$. For algebraic irrational $\xi$ the same
estimate follows from Ridout's theorem \cite{Ridout} for primitive
pairs. Multiplying a primitive pair by $g$ multiplies the left side
by $g^2$ and its $S$-part factor on the right by at most $g^2$.

\begin{proof}[Proof of Theorem~\ref{thm:fractions}]
Let $\Pi_S=\prod_{\ell\in S}\ell$, with empty product one. Write
$p=Pa$, $q=Db$. The exact local conditions and coprimality together
amount to
\begin{equation}\label{eq:primitive}
 (a,\Pi_S)=(b,\Pi_S)=1,\qquad (a,b)=1.
\end{equation}
Indeed the first two conditions give the exact $S$-parts and $(P,D)=1$
excludes a common factor in $S$. For large $X$ positivity of $p$
follows from the strip conditions. The bounded range of $X$ can be
absorbed in the error term.

Map $\Z^2$ to the lattice
\[
 \Lambda=\left\{
   \left(\frac{Db}{X},\frac{Db\xi-Pa}{\Delta}\right):a,b\in\Z
 \right\},\qquad
 \det\Lambda=\frac{PD}{X\Delta}=\frac1H .
\]
The target region is the rectangle $\mathcal R=[1,2)\times(-1,1)$.
We first control the shape of $\Lambda$. Let $\ell_1$ be the length
of a shortest nonzero Euclidean lattice vector. For any $\eta>0$,
\begin{equation}\label{eq:short}
 \ell_1\gg_{\xi,S,\eta} X^{-\eta}/\sqrt H .
\end{equation}
It suffices to consider vectors of length $r<1$.
If $a=0$ or $b=0$ the second coordinate has absolute value at least
$\min(1,\xi)$, since $\Delta\le1$. Otherwise \eqref{eq:ridout}
with exponent $2\eta$ gives
\[
 r^2 X\Delta\ \ge\ |Db|\,|Db\xi-Pa|
    \gg PD\, X^{-2\eta},
\]
which proves \eqref{eq:short}.

A shortest vector is primitive in the lattice. Complete it to a basis,
and subtract an integer multiple of it from the second vector so that
the parallel projection has length at most $\ell_1/2$. The perpendicular
component has length $1/(H\ell_1)$. By minimality,
$\ell_1^2\le \ell_1^2/4+1/(H\ell_1)^2$, so $\ell_1\ll H^{-1/2}$.
Hence a fundamental parallelogram has diameter
$O_{\xi,S,\eta}(X^\eta/\sqrt H)$.

For $(g,\Pi_S)=1$ let $N_g$ count points in $\mathcal R$ with $g\mid a,b$
and the first two conditions in \eqref{eq:primitive}. There are
$\varphi(\Pi_S)^2$ admissible pairs of classes for $(a/g,b/g)$ modulo
$\Pi_S$. Each gives a translate of $g\Pi_S\Lambda$. Its cells have area
$(g\Pi_S)^2/H$ and diameter $O_S(g X^\eta/\sqrt H)$, with the fixed
dependence on $\xi,\eta$ understood. The area within distance $t$ of
the boundary of $\mathcal R$ is $O(t+t^2)$. Comparing the rectangle
with the cells based at the points counted gives
\begin{equation}\label{eq:Ng}
 N_g=2H\left(\frac{\varphi(\Pi_S)}{\Pi_S}\right)^2\frac1{g^2}
       +O_{\xi,S,\eta}\left(\frac{X^\eta\sqrt H}{g}+X^{2\eta}\right).
\end{equation}
This comparison also covers points on the boundary.

By \eqref{eq:short}, $N_g=0$ for $g>G=C X^\eta\sqrt H$ with
$C$ sufficiently large, since $\mathcal R$ is bounded and omits zero.
M\"obius inversion gives the desired count as
$\sum_{g\le G,\,(g,\Pi_S)=1}\mu_{\rm M}(g)N_g$, where $\mu_{\rm M}$ is
the M\"obius function. Extending the main sum to infinity costs
$O(H/G)$. Its constant after dividing by $2H$ is
\[
 \left(\frac{\varphi(\Pi_S)}{\Pi_S}\right)^2
       \prod_{\ell\ {\rm prime},\,\ell\notin S}(1-\ell^{-2})
 =\frac1{\zeta(2)}\prod_{\ell\in S}\frac{\ell-1}{\ell+1}.
\]
The errors in \eqref{eq:Ng} sum to
$O(X^\eta\sqrt H\log(2G)+X^{2\eta}G)$. Take $0<\eta<\epsilon/4$.

For \eqref{eq:best} use $H=X^\nu$ for arbitrarily small fixed
$0<\nu<\delta$, with $\epsilon<\nu/2$ in \eqref{eq:count}.
The main term dominates, giving the upper bound. Inequality
\eqref{eq:ridout} gives the lower bound for $|q\xi-p|\le3$. Otherwise
$|\xi-p/q|>3/(2X)$ already suffices.
\end{proof}

\subsection{Primitive simultaneous approximations}
For linear phases the local count also gives a common-denominator
version of Theorem~\ref{thm:fractions}. Here primitivity refers to
the whole vector. Individual fractions may reduce.

\begin{theorem}\label{thm:primitive}
Take $y_i(n)=n\alpha_i$ in \eqref{eq:phasefamily} with $d\ge2$
and $1,\alpha_1,\ldots,\alpha_d$ linearly independent over $\Q$.
Use the notation of
Theorem~\ref{thm:local}. Suppose $\gcd(D,P_1,\ldots,P_d)=1$.
Among the integers $X\le n<2X$ satisfying \eqref{eq:localparts} and $e_i(n)<h_i$
for all $i$, the number for which $\gcd(n,m_1(n),\ldots,m_d(n))=1$
is
\begin{equation}\label{eq:primitivecount}
 \omega_S^{d+1}\prod_{\ell\ {\rm prime},\,\ell\notin S}
 (1-\ell^{-d-1})\, V
 + O_\epsilon\bigl(X^\epsilon(1+V^{1/(d+1)})\bigr).
\end{equation}
For each fixed $\delta>0$, uniformly for $M\le X^{1-\delta}$, both minima in
\eqref{eq:localmin} have the same orders with this additional
primitivity constraint. Here linear independence with $1$ suffices.
\end{theorem}
\begin{proof}
For $q\ge1$, integers $p_i\ne0$ and $|q\alpha_i-p_i|\le1/2$,
the forms $q,q\alpha_i-p_i$ in (C) give, for any $\eta>0$,
\begin{equation}\label{eq:homogeneous}
 q\prod_i|q\alpha_i-p_i|
  \gg_\eta q^{-\eta}q_S\prod_i(p_i)_S .
\end{equation}
Indeed the height is comparable to $q$. Infinitely many exceptions
would give a rational linear relation on a subsequence, and
division by $q$ would contradict independence. Bounded $q$ yield
only finitely many tuples, with nonzero errors.

A common divisor $g$ is prime to $\Pi_S=\prod_{\ell\in S}\ell$.
Dividing the vector by $g$ preserves the specified parts. The
new index lies in $[X/g,2X/g)$ and the widths become $h_i/g$.
Conversely, multiplying such a vector by $g$ gives a vector counted
before imposing primitivity, since the strict inequalities still
force the nearest integers. Applying \eqref{eq:homogeneous} to the
divided vector gives
\[
 M(2X)^{-\eta}\ll_\eta
 \frac{n}{g}\prod_i\left|\frac{n\alpha_i-m_i(n)}{g}\right|
 <\frac{2X\prod_i h_i}{g^{d+1}} .
\]
Thus $g^{d+1}\ll_\eta VX^\eta$.

Take $G=\max(1,C_\eta(VX^\eta)^{1/(d+1)})$ with $C_\eta$ sufficiently
large and $0<\eta<1$. Since $V\le X$, $G=o(X)$.
M\"obius inversion and Theorem~\ref{thm:local} give the count
\[
 \omega_S^{d+1}V\sum_{\substack{g\le G\\(g,\Pi_S)=1}}
   \frac{\mu_{\rm M}(g)}{g^{d+1}}+O_{\nu}(G X^\nu).
\]
The tail costs $O_d(V/G^d)$. Take $\nu+\eta/(d+1)<\epsilon$ to
obtain \eqref{eq:primitivecount}. For the minima use
\eqref{eq:homogeneous} for the lower bounds and the same widths as
in the proof of \eqref{eq:localmin} for the upper bounds. With
$V=X^{d\nu}$ the main term dominates on choosing
$\epsilon<d^2\nu/(d+1)$.
\end{proof}

\subsection{Coprimality of selected pairs}
For simultaneous approximations one may want each fraction to be
reduced. A graph specifies the pairs required to be coprime, and
also allows restrictions between different numerators.
For unrestricted boxes the corresponding local factors are classical,
see T\'oth~\cite[Theorem~1]{Toth} and the references there.
Here the coordinates are constrained by the approximation errors.

\begin{theorem}\label{thm:graph}
Suppose \eqref{eq:phasefamily} holds with the stated independence.
Use the notation of
Theorem~\ref{thm:local}, put $r=d+1$, $m_0(n)=n$, $P_0=D$, and fix a
simple graph $G$ on $\{0,\ldots,d\}$. Suppose $\gcd(P_i,P_j)=1$ on
every edge $ij$. Let $\delta_p$ be the proportion of vectors in
$(\Z/p\Z)^r$ vanishing at both ends of at least one edge.
Among the integers $X\le n<2X$ satisfying \eqref{eq:localparts} and $e_i(n)<h_i$
for $1\le i\le d$, the number satisfying
$\gcd(m_i(n),m_j(n))=1$ on every edge is
\begin{equation}\label{eq:graphcount}
 \omega_S^r V\prod_{p\notin S}(1-\delta_p)
     +O_\epsilon\bigl(X^\epsilon(1+V^{1-1/r})\bigr),
\end{equation}
where the product runs over primes. The estimate is uniform in
the moduli and widths. Under the additional hypotheses for
\eqref{eq:localmin}, both minima there have the same orders with
these coprimality conditions. For $y_i(n)=n\alpha_i$ the minima
require only the original independence with $1$ and \textup{(C)}.

A second estimate uses a finite-type bound in place of (C).
Suppose that, for some fixed $a\ge1$, every nonzero
$\mathbf b\in\Z^r$ satisfies
\[
 |b_0+\textstyle\sum_i b_i\alpha_i|\gg\|\mathbf b\|_\infty^{-a}.
\]
Here $S$ may vary with $X$, subject to $\Pi_S=\prod_{p\in S}p\le X^A$
for fixed $A$. Put $W=\operatorname{lcm}(D,P_1,\ldots,P_d)$,
$h_*=\min_i h_i$. If $W\le X^\gamma$, $h_*\ge c X^{-\sigma}$
for fixed $c>0$ and $\gamma,\sigma\ge0$ with $(a+1)\gamma+a\sigma<1$,
the count has the same main term with error
\begin{equation}\label{eq:finiteerror}
 O_\epsilon\left(V X^\epsilon W (Xh_*^a)^{-1/(a+1)}\right).
\end{equation}
The constant is uniform in $S$, the moduli and the widths.
In particular this is a relative power saving for small $\epsilon$.
It applies unconditionally to $y_i(n)=u_{s_i,n}$ for distinct
$s_i\ge4$ with some $a$ depending only on the orders.
\end{theorem}

For the star with edges $0i$ every $m_i(n)/n$ is reduced and
$\delta_p=p^{-1}(1-(1-p^{-1})^d)$. For the complete graph,
$1-\delta_p=(1-p^{-1})^{r-1}(1+(r-1)/p)$.

\begin{proof}
We first prove a geometric estimate for $D,P_i\le X$ and
$\Pi_S\le X^A$. No subspace theorem is used in this estimate.
Let $\eta>0$ be small.

\smallskip
\noindent\textit{A short basis and a partition into cubes.}
For $\mathbf a\in\Z^r$ put $n=D a_0$ and $m_i=P_i a_i$ for $i>0$.
The image lattice of
\[
 T\mathbf a=\left(\frac nX,
       \left(\frac{\alpha_i n-m_i}{h_i}\right)_{i=1}^d\right)
\]
has determinant $2^d/V$. The target box is a translate of
$[1,2)\times(-1,1)^d$ by $(0,(-\beta_i/h_i)_i)$.
Let $\rho$ be the shortest nonzero Euclidean length in the
dual lattice. Its vectors are
\[
 \left(X\left(k_0/D+\sum_{i=1}^d\alpha_i k_i/P_i\right),
             (-h_i k_i/P_i)_{i=1}^d\right),\qquad \mathbf k\in\Z^r .
\]
For $1\le L\le\rho$ we claim an error $O_\epsilon(VX^\epsilon/L)$.
A volume argument gives $\rho\ll_r V^{1/r}$ and
$\rho^2\ll Xh_i/(DP_i)$ by restricting to $k_0,k_i$ in the second
case. Indeed a ball of volume greater than the lattice determinant
has two points differing by a nonzero lattice vector.

The original lattice has a basis of lengths $O_r(1/L)$.
To see this, project perpendicular to a shortest vector.
It is primitive, so the projected lattice has rank $r-1$ and
its dual embeds in the original dual. Lift a short basis obtained
by induction, reducing components along the shortest vector
to at most half its length. Comparing any lift with that shortest
vector bounds the latter by $O_r(1/L)$ as well. The rank-one
case is immediate.

Write the basis matrix as $A_0=TU$ with $U$ integral unimodular,
and $\mathbf a=Uz$. Replacing the phases by their affine parts
changes only points in bounded face strips of thickness
$O(1/(Xh_i))=O(L^{-2})$ in the scaled box. This includes ties
at half-integers. Fundamental cells about these points enlarge
the strips by $O_r(1/L)$. Dividing by the cell volume bounds
the change by $O(V/L)$, even before imposing coprimality.

The inverse image $\Omega$ of the affine box under $A_0$ has
volume $V$ and contains a ball of radius $\gg_r L$.
It meets $O_r(V/L^r)$ half-open cubes of side $L$, since adding
a ball of radius $\sqrt r L$ enlarges its volume by a bounded
factor by convexity. The entries of $U$ are $O(X)$ by recovering
$n,m_i$ from the short basis. Hence $U^{-1}$ has polynomial size
in $X$, and so does $z$ in $\Omega$. In each cube work with its
convex intersection $K$ with $\Omega$.

\smallskip
\noindent\textit{Small divisors.}
Write $U_i$ for row $i$ of $U$ and $\Pi_S=\prod_{p\in S}p$.
The exact parts require every $U_i z$ to be a unit modulo $\Pi_S$.
All remaining failures of coprimality come from primes $p\nmid \Pi_S$
dividing $U_i z,U_j z$ for some edge $ij$. Call these primes bad
for $z$. For large $X$ all the $U_i z$ are nonzero in $\Omega$.
Use inclusion and exclusion over squarefree products $q$ of bad primes.
For squarefree $q$ prime to $\Pi_S$, the number of classes modulo
$q$ with every $p\mid q$ bad is $q^r\delta(q)$, where
\[
 \delta(q)=\prod_{p\mid q}\delta_p\le C_G^{\omega(q)}q^{-2}
\]
by unimodularity and the union bound. Here $\omega(q)$ counts
distinct prime factors and $C_G=\max(1,|E(G)|)$.

For $q\le L$ write each such class as $z=z_0+qv$.
Impose the units at $\Pi_S$ by inclusion and exclusion with
$b_i\mid \Pi_S$, $b_i\mid U_i z$ for $0\le i\le d$.
In the $v$ coordinates this is a lattice coset of index
$\prod_i b_i$ by unimodularity and $(\Pi_S,q)=1$.
Its count is
\[
 \frac{\operatorname{vol}K}{q^r\prod_i b_i}
         +O_r((L/q)^{r-1}).
\]
For the uniform error, take a lower triangular integral lattice
basis with positive diagonal $g_1,\ldots,g_r$. Starting from
the last coordinate, replace each sum by integration divided by
$g_j$. At fixed earlier coordinates and fixed later integration
variables, the section is an interval and the error is at most
one. The other coordinates cost $O_r((L/q)^{r-1})$ in total
since the diameter is $O_r(L/q)$ and all steps are at least one.

Summing over the $b_i$ supplies $\omega_S^r$ in the main term
and costs at most $\tau(\Pi_S)^r=X^{o(1)}$ in the error.
Summing over classes and $q\le L$ costs
$O(L^{r-1}X^{o(1)})$ in the error, since
$\sum_{q\le L}C_G^{\omega(q)}/q\le X^{o(1)}$.
Extending the main term to all squarefree $q$ prime to $\Pi_S$
gives the Euler product in \eqref{eq:graphcount} at cost
$O(\operatorname{vol}(K)L^{-1+o(1)})$.
We use $\tau(b)=b^{o(1)}$ and $C_G^{\omega(b)}\le\tau(b)^{O_G(1)}$.

\smallskip
\noindent\textit{Large divisors.}
We bound the number of pairs $(z,q)$ with $z\in K\cap\Z^r$
and $q>L$ a squarefree product of bad primes. We have
$q\mid\prod_i U_i z$, so $q\le X^{O_r(1)}$. For each $p\mid q$
choose one bad edge and designate one endpoint $i(p)$.
There exists an integral direction $w=(1,w_1,\ldots,w_d)$ with
$1\le w_j\le X^\eta$ and $U_{i(p)}w\not\equiv0\pmod p$ for all such $p$.
Group the primes by the last nonzero column of $U_{i(p)}$ modulo
$p$, which exists by unimodularity. Column zero needs no choice.
Choose the remaining $w_j$ in increasing order. Every prime in
group $j$ forbids one class. If $Q$ is their product, inclusion
and exclusion leaves
$X^\eta\varphi(Q)/Q+O(2^{\omega(Q)})>0$ choices for large $X$,
since $Q/\varphi(Q)\le2^{\omega(Q)}=X^{o(1)}$.

Sum over the $O(X^{d\eta})$ possible directions. For each write
$z=tw+z'$ with $z'_0=0$. There are $O(LX^{r\eta})$ possible
integers in each free coordinate of $z'$ and in $t$. For every
edge with $(U_i w,U_j w)\ne(0,0)$ form
\[
 F_{ij}(z')=(U_i w)U_j z'-(U_j w)U_i z'.
\]
This linear form is nonzero on the space $z'_0=0$, since it
annihilates $w$ and the two rows are independent. If any such
form vanishes, solving for one free coordinate leaves at most
$O((LX^{r\eta})^{r-1})$ possibilities including $t$, each with
at most $X^{o(1)}$ divisors $q$. Otherwise $q$ divides the nonzero
product of these forms, since every chosen edge occurs and its
form vanishes modulo the corresponding prime. This product has
size $X^{O_G(1)}$. For each fixed $z'$ there are therefore only
$X^{o(1)}$ choices of $q$ and of the designated edges and endpoints.
The congruences $U_{i(p)}(tw+z')\equiv0\pmod p$ fix $t$ modulo
$q$. Since $q>L$, they leave $O(X^{r\eta})$ possibilities.
The total per cube is $L^{r-1}X^{O_r(\eta)+o(1)}$.
Sum over the cubes and take $\eta$ sufficiently small to obtain
the claimed geometric estimate.

\smallskip
\noindent\textit{Lower bounds for the dual length.}
In the finite-type case take a shortest dual vector and put
$b_i=Wk_i/P_i$ for $0\le i\le d$. Its integer coefficients have
size $O(W\rho/h_*)$, including $b_0$ by the first coordinate.
Thus $W\rho/X\gg(W\rho/h_*)^{-a}$, giving
$\rho\gg (Xh_*^a)^{1/(a+1)}/W$. This grows by a fixed positive
power. Taking $L=\rho$ proves \eqref{eq:finiteerror}.
Since $\omega_S^{-1}\le\tau(\Pi_S)$ and the graph product is bounded
below by the product over all primes, the saving is relative.
For the stated grid slopes, clearing fixed denominators gives
a nonzero polynomial in $\log2$ of bounded degree and height
$O(\|\mathbf b\|_\infty)$. Apply \cite[Corollary~3.7]{Wald}.

For fixed $S$, Theorem~\ref{thm:local}
suffices when $V<1$. Otherwise $D,P_i\le X$ and $P_i/h_i\le2X$.
If only $k_0$ is nonzero in a shortest vector then $\rho\ge X/D\ge V$.
In all other cases its indices have polynomial size, and
Lemma~\ref{lem:dual} gives
\[
 X^{-\eta}\ll_\eta (D\rho/X)
       \prod_i\bigl(P_i\max(1,\rho)/h_i\bigr).
\]
For $\rho<1$ this forces $V\ll_\eta X^\eta$ and the local count
again suffices. Otherwise use $L=\rho\gg_\eta V^{1/r}X^{-\eta/r}$
and decrease the error parameters to obtain \eqref{eq:graphcount}.

The Euler product is positive since $\delta_p<1$ and
$\delta_p\ll_G p^{-2}$. The upper witnesses for the minima use
the widths in the proof of \eqref{eq:localmin}, with $V=X^{d\nu}$
and $\epsilon<d\nu/r$. The lower bounds follow from
Proposition~\ref{prop:prod}, or from \eqref{eq:homogeneous} for
linear phases.
\end{proof}

%% file: selection.tex
\section{Simultaneous approximation and rational selection}\label{sec:loop}

\subsection{Selecting the same rows on all grids}

\begin{proof}[Proof of Theorem~\ref{thm:common}]
Theorem~\ref{thm:freestarts} gives the lower bound for the product
and hence for the maximum, without any restriction on the delays.
Set all delays to zero for the reverse bounds. By
Proposition~\ref{prop:rays} and \eqref{eq:initialLI} the phases
satisfy the counting hypotheses
of Theorem~\ref{thm:local}. We use only its counting estimates
and \eqref{eq:graphcount}. The additional transcendence hypothesis
for \eqref{eq:localmin} is unnecessary here, so the ordinary slopes
may include algebraic irrationals. Fix $0<d\nu<\delta$ and take
$2h_i=(M/X)^{1/d}X^\nu$. The volume parameter in
Theorem~\ref{thm:graph} is $V=X^{d\nu}$. The prescribed
coprimality conditions leave $\gg X^{d\nu}$ rows by taking
$\epsilon<d\nu/(d+1)$ there.

Write $L_X=\lceil\log_2 X\rceil$ and $b_X=\lfloor X/L_X\rfloor$.
On each polynomial grid discard indices at which the fraction
corresponding to the nearest correction has reduced denominator
outside
\[
  2^{-b_X}W_n\le q_i\le 2^{b_X}W_n
\]
with the $W_n$ of that grid. Theorem~\ref{thm:single} with
$\Delta=b_X\log2$ discards only $O((\log X)^4)$ rows.
Even applying the test to every correction at every delay
$e\le C\log X$ would remove at most $O_C((\log X)^5)$ rows.
Consequently a common witness survives, with
\eqref{eq:mainheight} by the limit of $\log W_n/n$.
Letting $\nu$ decrease proves the asserted exponents. On these
rows each error separately has order $(M/X)^{1/d}X^{o(1)}$
by the product lower bound.

Suppose the ordinary slopes have the stated enclosures. Replace them
at $n$ by rational approximations within $n^{-4}$. If there are polynomial coordinates, let $B_{\max}$ be the largest
grid parameter in use and replace their $\zeta(s)$ by $R_{s;B_{\max}n,n}$.
By Proposition~\ref{prop:entropy}, the exponent of decay of the
substitution error before multiplication is
$4H_{B_{\max}+1}+2\log2$ per unit of $n$. Since $H_B$ is strictly
increasing and $\log Q_{B,n}=(4H_B+2\log2)n+O_B(\log n)$,
these phase errors are exponentially small. Thus the total error
in the maximum is $O(X^{-3})$ for each choice of integers.

On every row take a nearest integer to each rational phase.
Test \eqref{eq:mainparts}, coprimality, nonvanishing and the
displayed denominator bounds exactly. Minimize the largest
rational error over the surviving rows. A witness for the
upper bound with $0<d\nu<\delta$ has all errors $o(1)$, so its
integers are the unique nearest integers on its approximated
row for large $X$. It therefore survives the tests. The additional
$O(X^{-3})$ in comparing the selected row to the witness is
negligible even for $d=M=1$. The product lower bound applies
to the selected row. The search does not use $\nu$ and the
proof gives no effective threshold.
\end{proof}

For example, assume \textup{(C)} and the hypotheses of
Theorem~\ref{thm:independence}. Take the ordinary coordinate
$n\zeta(7)$ and two polynomial coordinates at $s=7$ with $B=2,3$.
Their leading terms involve $(\log2)^4$ and $(\log3-\log2)^4$.
With $S$ empty, the best common normalized error is
$X^{-1/3+o(1)}$ even if the ordinary fraction is reduced.
Applying Theorem~\ref{thm:common} again with only the ordinary
coordinate and the $B=2$ grid gives \eqref{eq:opening}.
On that grid $\log Q_n/n\to10\log2$, so \eqref{eq:mainheight}
gives the cleared error in Section~\ref{sec:approx}.

\subsection{Exponents and simultaneous approximation}

In this subsection assume \textup{(C)} and the hypotheses of
Theorem~\ref{thm:independence}.

\begin{corollary}\label{cor:mu}
For $\xi=\zeta(7)$ and for every fixed $\xi=J_{7;N,r}$ one has
$\mu(\xi)=2$, and both \eqref{eq:count} and \eqref{eq:best} hold.
\end{corollary}
\begin{proof}
For a real irrational $\xi$, let $\mu(\xi)$ be the supremum of
$w$ for which $|\xi-p/q|<q^{-w}$ for infinitely many reduced
fractions $p/q$, $q>0$. The lower bound two follows by continued
fractions. For a positive irrational $\xi\in\F$, inequality
\eqref{eq:ridout} with $S=\varnothing$ gives the reverse bound.
This special case also follows directly from the irrationality
exponent theorem in \cite{CP}.
Proposition~\ref{prop:loop} puts $\zeta(7)$ in $\F$.
By \eqref{eq:rectangle}, each $J_{7;N,r}$ is a positive element
of $\F$ and is irrational whenever $\zeta(7)$ is irrational, since
$Z_r\in\Q^\times$ and $R_{7;N,r}\in\Q$. Thus for the exponents
and Theorem~\ref{thm:fractions}, irrationality of the single value
suffices in addition to \textup{(C)}.
Theorem~\ref{thm:independence} supplies this irrationality.
\end{proof}

\begin{corollary}[The value and the normalized error]\label{cor:together}
For $D\le X$ supported on a
fixed finite set $S$, $a\in\Z$ and intervals $I,J$ in $\T$,
uniformly in the moduli, residues and endpoints,
\[
 \#\left\{X\le n<2X:
 \begin{array}{c}
 n\equiv a\pmod D,\quad n\zeta(7)\bmod1\in I,\\
 u_{7,n}\bmod1\in J
 \end{array}\right\}
 =\frac XD|I|\,|J|+O_\epsilon(X^\epsilon).
\]
Moreover, on $X\le n<2X$ with $D\mid n$,
\begin{equation}\label{eq:mixed}
 \begin{split}
 \min_n\bigl(\dist{n\zeta(7)} E_7(n)\bigr)&=(D/X) X^{o(1)},\\
 \min_n\max\{\dist{n\zeta(7)},E_7(n)\}&=(D/X)^{1/2}X^{o(1)}.
 \end{split}
\end{equation}
The counts and minima of Theorem~\ref{thm:local} also hold for
$(y_1(n),y_2(n))=(n\zeta(7),u_{7,n})$ with the moduli and ranges
specified there.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:independence}, both slopes are transcendental and
$1,\zeta(7),\kappa_7$ are rationally independent. The slopes lie
in $\F$ by Proposition~\ref{prop:loop} and \eqref{eq:coeffs}.
Apply Proposition~\ref{prop:prod} and the proof of
Theorem~\ref{thm:joint} to $n\zeta(7)$ and $u_{7,n}$. The first
sequence has zero constant and inverse-linear terms. For the
second, \eqref{eq:asymp} and \eqref{eq:coeffs} put both terms in
$\F$, so Theorem~\ref{thm:local} applies as well.
\end{proof}

In \eqref{eq:mixed} one approximation has prescribed denominator
$n$, and the other is chosen on the translated grid
$R_{7,n}+Q_n^{-1}\Z$. Their two errors are normalized by the
respective spacings. This simultaneous statement needs the slope
of the particular polynomial-division error. The expansion determines this slope explicitly.

\begin{corollary}[One denominator for several periods]\label{cor:family}
Let $\alpha_1,\ldots,\alpha_d$
be any $d\ge2$ distinct members of
\[
 \{\pi\}\ \cup\ \{\log p:p\ {\rm prime}\}\
 \cup\ \{\zeta(2j+1):j\ge1\}.
\]
Each of these numbers has irrationality exponent two.
Fix a finite set $S$ of primes and use the notation of
Theorem~\ref{thm:local}. Take $y_i(n)=n\alpha_i$ and suppose $\gcd(D,P_1,\ldots,P_d)=1$.
The minimum of $\max_i|\alpha_i-m_i(n)/n|$ on primitive vectors with
\eqref{eq:localparts} and $X\le n<2X$ is
\[
 X^{-1}(M/X)^{1/d}X^{o(1)}
 \qquad (M\le X^{1-\delta},\ \delta>0\ \text{fixed}).
\]
If $\gcd(D,P_i)=1$ for every $i$, the same bound holds with
every fraction $m_i(n)/n$ in lowest terms.
\end{corollary}
\begin{proof}
The logarithms are integrals of $dz/z$ from $1$ to $p$, and
$2\pi i$ is a loop integral of the same form. Proposition~\ref{prop:loop}
accounts for the remaining elements of $\F$. Theorem~\ref{thm:independence}
supplies the independence with $1$. The exponent argument in
Corollary~\ref{cor:mu} applies to each coordinate. Divide the maximum
error in Theorem~\ref{thm:primitive} by $n\asymp X$. For the last
assertion use the star in Theorem~\ref{thm:graph}.
\end{proof}

%% file: applications.tex
\section{Approximating special values with a common denominator}\label{sec:special}
\subsection{Ordinary paths and real coordinates}\label{sec:ordinary}

The endpoints in \textup{(C)} must be points of the affine curve.
We first show how to dispense with a tangential base point. Keep
the letters $F,Z$ of Section~\ref{sec:binary}.

\begin{lemma}\label{lem:regularpath}
Let $x\ne0,1$ be algebraic. Every coefficient of the series
$S_x$ of a path from the unit tangent at zero to $x$ belongs to $\F$.
\end{lemma}
\begin{proof}
Use the loop based at $x$ that returns along the path, circles zero
positively once and comes back to $x$. Its series is
$L=S_x^{-1}\exp(2\pi iZ)S_x$. This is the local monodromy calculation
of Section~\ref{sec:binary}. Equivalently one can cut off the path at
$\epsilon>0$ and use a circle of radius $\epsilon$. On the circle a
word involving $F$ is $O(\epsilon)$ at each fixed length, and the
powers of $Z$ give the exponential. The factors $\exp(\pm Z\log\epsilon)$
in the two regularizations commute with this exponential. Their
coefficients grow at most polynomially in $|\log\epsilon|$, so the
error tends to zero. The ordinary loops are homotopic for all small
$\epsilon$ and the two forms are closed with zero wedge product.
Thus $L$ has coefficients in $\F$.

Put $Y=(2\pi i)^{-1}\log L$. This formal logarithm is finite in each
length and $Y=Z+\text{terms of length at least two}$. In $ZS_x=S_xY$
compare the coefficient of $Zw$ for an arbitrary word $w$. The
left side gives $S_x(w)$. On the right all coefficients of $S_x$
have smaller length, except for $S_x(Zw')$ when $w=w'Z$.
Moving a final $Z$ to the front reduces the number of trailing
$Z$'s unless $w$ is a pure power. Those powers are known, since
$S_x(Z^n)=(\log x)^n/n!$ for the chosen branch of the logarithm.
This proves the lemma by induction on length and then on the
number of final $Z$'s.
\end{proof}

\begin{proposition}\label{prop:realbasis}
Assume the hypotheses of Theorem~\ref{thm:main}. In the list
$\mathcal D$ replace each pair for conjugate nonreal characters by
the real and imaginary parts of one value. Adjoin to this real list
the following entries.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item distinct $F_\nu$ with real characters, excluding $\nu_0$
      and the shifts $a=1/2,1$ in orders $k=1,2$
      (these exclusions give $J_*$ in each finite list),
\item all $B_{p,a,b}$,
\item powers $\Gamma(a/q)^q$ for positive integers $a,q$ with $q\nmid a$,
      choosing columns of \eqref{eq:gamma-weights} that are independent
      at a common denominator for each finite selection,
\item entries of \eqref{eq:beta} whose de Rham classes, taken together
      in one finite table, restrict to a linearly independent family on $D_R$,
\item the values of \eqref{eq:ell-list} for the chosen lists.
\end{enumerate}
The resulting list is algebraically independent over $\A$, lies
in $\F\cap\R$, and admits rational enclosures to arbitrary precision.
\end{proposition}
\begin{proof}
Taking real and imaginary parts is an invertible algebraic change of
the two conjugate coordinates. Positive integer powers preserve
algebraic independence. Theorem~\ref{thm:main} gives the first claim.

For membership in $\F$, expand the boundary values for nonprincipal
characters by Gauss sums. For the trivial character use
Proposition~\ref{prop:loop}. Apply the root filters to the interior
values and Corollary~\ref{cor:double} to the double sums, then
Lemma~\ref{lem:regularpath}. The number $2\pi i$ and the logarithms
of primes are ordinary integrals on the multiplicative group.

For $z=a/q$ the beta factors telescope to give
\begin{equation}\label{eq:gamma-ordinary}
 \Gamma(z)^q=\Gamma(a)\prod_{j=1}^{q-1}B(z,jz).
\end{equation}
On $u^q+v^q=1$ make the change $x=u^q$. At the two endpoints,
the differential of a beta integral with positive parameters of
denominator dividing $q$ is regular, using $u$ and $v$ respectively
as local parameters. The same applies to the incomplete integrals.
On the elliptic curves remove the poles of the differentials,
and a point away from the path if necessary to make the curve
affine. The square roots $\sqrt x$ and $\sqrt{1-x}$ give local
parameters at the branch points above $0$ and $1$, respectively.
At an interior endpoint $x-s_i$ is a local parameter since $y_i\ne0$.
The poles of the third-kind differentials lie off the path.

At $j>1$ the Dirichlet series has tail at most $N^{1-j}/(j-1)$
after $N$ terms. At $j=1$ summation by parts bounds the tail for
a nonprincipal character of conductor $f$ by $f/(N+1)$.
The tail of \eqref{eq:damped} starting at $N$ is at most
$p^{-N}/((1-1/p)(N+a)^k)$, and for the double sums one may use
$\sum_{m>N}mp^{-m}$. Use the alternating arctangent series for
$\pi$ and the series in $(p-1)/(p+1)$ for $\log p$. Split the
integrals at an interior point and use the appropriate integral
power substitution at each singular end. After cancellation the
denominators are nonzero and the radicands can be taken strictly
positive on the closed subintervals. Rational interval sums on finer
partitions converge by uniform continuity.
\end{proof}

\subsection{A finite test for linear independence}
Fix a finite list from Proposition~\ref{prop:realbasis}, including
the logarithms of primes needed for the grid slopes. Use these numbers
as formal variables, using a single variable for each $\log p$
wherever it occurs in either an ordinary slope or a grid slope.
For the ordinary slopes take rational functions
with real algebraic coefficients and formally nonzero denominators.
Write each $\log(B/(B-1))$ in terms of the prime logarithms by integer
factorization. Clear a common denominator for $1$, the proposed
ordinary slopes and the grid slopes. Expand in monomials and express
each coefficient in a rational basis of one number field. Full
column rank over $\Q$ is equivalent to \eqref{eq:initialLI}, since
a nonzero polynomial stays nonzero on specialization. Refining the
enclosures eventually excludes zero from each denominator interval,
so the rational search in Section~\ref{sec:loop} applies.

\begin{corollary}\label{cor:four}
Under the hypotheses of Proposition~\ref{prop:realbasis} and
\textup{(C)}, put
$(\xi_1,\xi_2,\xi_3)=(\Li_3(1/3),B_{3,3,2},K_{1/3})$. As $X\to\infty$,
\begin{equation}\label{eq:four}
 \min_{\substack{X\le n<2X,\ a\in\Z\setminus\{0\}\\
                 b_i\in\Z,\ (b_i,n)=1\ (1\le i\le3)}}
 \max\Big\{\max_{1\le i\le3}|n\xi_i-b_i|,\ |u_{7,n}-a|\Big\}
  =X^{-1/4+o(1)} .
\end{equation}
Rows giving this order of magnitude can also be chosen so that the
reduced denominator $q$ of the corrected fraction satisfies
$\log q/n=14+4\log 2+o(1)$.
\end{corollary}
\begin{proof}
By \eqref{eq:four-slopes} and Proposition~\ref{prop:realbasis} the
membership and independence hypotheses of Theorem~\ref{thm:common}
hold. Take $S=\varnothing$ and join $n$ to each $b_i$ in the
coprimality graph. Now $d=4$ and $M=1$, so \eqref{eq:main} and
\eqref{eq:mainheight} give both conclusions.
\end{proof}

Equation~\eqref{eq:four} measures four errors at the same index,
each in units of its own step. To recover the ordinary absolute
errors divide by $n$, and for the corrected polynomial fraction
divide by $Q_n$. Sections~\ref{sec:coeff} and~\ref{sec:den} determine
the exponential decay of this step and the growth of the actual
reduced denominator, respectively.

%% file: radical.tex
\section{Radical rotations and the multiplicative rank for primitive characters}
\label{app:radical}

This appendix concerns only the multiplicative group of algebraic
numbers. We use
\[
 V=\A^\times\otimes_\Z\A,\qquad
 V_{\rm ab}=(\Q^{\rm ab})^\times\otimes_\Z\A\subset V,\qquad T=2\pi i .
\]
Automorphisms act on the numbers inside the brackets. All external
coefficients are held fixed.

\begin{proposition}\label{prop:radical-rank}
Let $p$ be prime, $e>1$, $1\le h<2e$, $(h,e)=1$, and let $\psi$
be a primitive Dirichlet character. For a finite list of such
indices take $M$ twice a common multiple of the conductors. For
each $p,e$ put
\[
 Q=eM,\qquad \xi=\exp(T/Q),\qquad t=p^{-1/(2e)},\qquad
 x_b=t\xi^b,\quad \eta_b=\xi^{eb},\quad \lambda_b=\eta_b^2 .
\]
The vectors
\begin{equation}\label{eq:radical-column}
       \sum_{b\bmod Q}\widehat\psi(\lambda_b)\xi^{-hb}[1-x_b]
                   \quad\text{in }V/V_{\rm ab}
\end{equation}
are jointly linearly independent for distinct $(p,e,h,\psi)$.
\end{proposition}

Enlarging the common multiple only inserts terms with zero
coefficient. We prove the proposition in the following steps.

\subsection{Separating primes and rotation characters}
\label{subsec:radical-rotation}

For each $p$ let $E_p$ be the least common multiple of the $e$
occurring at that prime. Over $\Q^{\rm ab}$ one can multiply the
numbers $p^{-1/(2E_p)}$ independently by arbitrary $E_p$th roots
of unity. Indeed the Galois group obtained by adjoining these
radicals embeds into $\prod_p\mu_{E_p}$. A proper image would be
annihilated by a nontrivial character $(b_p\bmod E_p)_p$. The
positive real number $\prod_p p^{-b_p/(2E_p)}$ would then belong
to $\Q^{\rm ab}$. Since complex conjugation is central there, all
its conjugates would be real. They differ by roots of unity, so its
square would be rational. Taking a common power and comparing prime
valuations gives $E_p\mid b_p$ for all $p$, a contradiction.

Multiplying $t$ by $\exp(T/e)$ shifts $b$ by $M$. The eigenvalue
on \eqref{eq:radical-column} is $\exp(Th/e)$ and has exact order
$e$. Project a putative relation to one such character of the
finite rotation group. The $V_{\rm ab}$ term disappears. We are
left with a relation in $V$ for a single $p,e$ and a fixed frequency
$1\le s<e$ with $(s,e)=1$. We retain both $h=s,s+e$.

A primitive character of conductor $m$ has additive Fourier support
only on phases of exact order $m$. For each proper divisor $d\mid m$,
the character is nontrivial on the kernel of reduction of units
modulo $d$, whereas multiplication by that kernel fixes each
additive character of order $d$. In particular $m\equiv2\bmod4$
cannot be a primitive conductor, since reduction to $m/2$ is then
an isomorphism on units.

For each $h$ write the corresponding linear combination of characters
as $F_h(n)=\sum_\lambda A_h(\lambda)\lambda^n$. The relation becomes
\[
 \sum_b w_b[1-x_b]=0,\qquad
 w_b=\sum_{h=s,s+e}A_h(\lambda_b)\xi^{-hb},\qquad
 W_v=\sum_{b\bmod Q}w_b\xi^{bv}.
\]
Summation over each fiber of $\lambda_b$ gives
\begin{equation}\label{eq:radical-transform}
 \begin{aligned}
 W_v&=0\quad(v\not\equiv s\bmod e),&
 W_{h+2en}&=2e F_h(n),\\
 w_{z+Mj}&=c_z\exp(-Tsj/e),&
 c_z&=\xi^{-sz}\big(A_s(\lambda_z)+\eta_z^{-1}A_{s+e}(\lambda_z)\big).
 \end{aligned}
\end{equation}
The two square roots of each $\lambda$ give an invertible pair of
equations. If $W=0$, both $F_h$ vanish. Orthogonality on the unit
group modulo the least common multiple of all the conductors then
gives zero for each original coefficient, since distinct primitive
characters induce distinct characters on that group. Suppose henceforth
that $W\ne0$. Reduce $M$ to twice the least common multiple of the
phase orders in the actual support.

\subsection{A divisor contributed by each maximal order}
\label{subsec:radical-places}

Let $S$ be the set of orders $m>1$ maximal under divisibility in the
support. Each is at least three. For each $m\in S$ choose $c_z\ne0$
with $\lambda=\lambda_z$ of order $m$ and write $\eta=\eta_z$,
$\alpha=\eta/\sqrt p$, $u=\varphi(m)$. The quadratic character
$\chi_f$ of $\sqrt p$ has conductor $f=8$ for $p=2$, $f=p$ for
$p\equiv1\bmod4$, and $f=4p$ for $p\equiv3\bmod4$, by the quadratic
Gauss sum formula.

For odd $m$ one has $\alpha\in\Q(\lambda)$ precisely if $f\mid m$,
that is, $p\equiv1\bmod4$ and $p\mid m$. For $4\mid m$ the element
$\eta$ generates the quadratic cyclotomic extension from $m$ to $2m$.
Thus $\alpha\in\Q(\lambda)$ precisely if $f\mid2m$ and $f\nmid m$,
which means $p=2$ and $m=4b$ with $b$ odd. Call these the split
cases. Otherwise the two signs of $\alpha$ are conjugate over
$\Q(\lambda)$.

Denote the cyclotomic polynomial by $\Phi_m$ and put
\begin{equation}\label{eq:radical-factor}
 A=\begin{cases}
 p^{u/2}N_{\Q(\lambda)/\Q}(1-\alpha),& m\text{ odd and split},\\
 \Phi_m(p),&\text{otherwise},
 \end{cases}
 \qquad B_m=\frac{A}{\gcd(A,m)} .
\end{equation}
In the first case $A$ is the norm of $\sqrt p-\eta$, a positive
integer by conjugate pairing. The value $A'$ for the other sign
satisfies $AA'=\Phi_m(p)$.

For an odd prime $\ell\ne p$ put $d=\operatorname{ord}_\ell(p)$.
Binomial expansion gives
$v_\ell(p^{dv}-1)=v_\ell(p^d-1)+v_\ell(v)$.
Factoring into cyclotomic polynomials gives the full initial valuation
at order $d$ and valuation one at $d\ell^j$, $j\ge1$, with no other
contributions. For odd $p$, above order two the factor $2$ occurs
only at $2^j$, $j\ge2$, and then just once. Indeed it can occur
only at powers of two by reduction in characteristic two, and
$p^{2^{j-1}}+1\equiv2\bmod4$. Thus all primes retained in $B_m$
have $\operatorname{ord}_\ell(p)=m$. In particular the $B_m$ for
distinct orders are pairwise coprime and $B_m>1$ implies $B_m>m$.

We claim that
\begin{equation}\label{eq:radical-divisor}
                          \prod_{m\in S} B_m\mid e .
\end{equation}
Suppose that $\ell\mid B_m$ with $c=v_\ell(B_m)>a_0=v_\ell(e)$.
Take the place of $\Q(\lambda)$ reducing $\lambda$ to $p$ and
normalize $v(\ell)=1$. Since $m\mid\ell-1$, there is a unique such
place, the completion is $\Q_\ell$, and the $m$th roots of unity
have distinct reductions. Exactly one sign of $\alpha$ reduces to
one. In the odd split case $\ell\mid A$ ensures that it is the
chosen sign. Indeed, a positive valuation of $1-\alpha$ is possible
only at this place, and the other sign then contributes nothing.
In the nonsplit case choose the extension of the place giving the
desired sign. In the even split case take whichever sign reduces
to one. In each case the sign so obtained satisfies
\[
 v(1-\alpha)=v(1-\lambda/p)=v_\ell(\Phi_m(p))=c.
\]
Any other phase reducing to $p$ would have order $m\ell^j$ with
$j>0$, since reduction preserves the prime-to-$\ell$ part of the
order. Maximality excludes these orders. Thus only the roots of
$x^e=\alpha$ for this sign can contribute a nonzero valuation.

Simple-root lifting in $\alpha^2=\lambda/p$ gives
$\alpha\in1+\ell\Z_\ell$. The logarithm and exponential on this
group give a root $x_*$ with $v(1-x_*)=c-a_0\ge1$. The other roots
are $x_*\epsilon$, $\epsilon\in\mu_e\setminus\{1\}$. They give zero
valuation unless $\epsilon$ has order $\ell^i$, in which case
\[
           v(1-x_*\epsilon)=v(1-\epsilon)=1/\varphi(\ell^i)<1 .
\]
This follows from $\Phi_{\ell^i}(1)=\ell$ and local conjugacy.
Relative to the coefficient of $x_*$, the weights in
\eqref{eq:radical-transform} form a primitive character of $\mu_e$.
They sum to $-1$ on the multipliers of order $\ell$, when present,
and to zero on those of exact order $\ell^i$ for $i>1$, by subtracting
successive full root sums. The resulting valuation is the coefficient
of $x_*$ times
\[
                 c-a_0-\frac{\mathbf1_{a_0>0}}{\ell-1}>0 .
\]
The relation forces the coefficient on this lift to vanish.

Only $p=2$, $m=4b$ with $b$ odd still requires the other sign.
Each primitive character of conductor $4b$ has the nontrivial
character $\chi_{-4}$ on its component modulo four. Multiplication by
$1+m/2$ sends a primitive phase $\lambda$ to $-\lambda$, whence
$A_h(-\lambda)=-A_h(\lambda)$. Apply the valuation argument separately
at $\lambda$ and $-\lambda$ to kill one lift of each. By
\eqref{eq:radical-transform} this gives
$A_{s+e}(\lambda)=-\eta A_s(\lambda)$ for one square root $\eta$
of $\lambda$, and the same identity with $\eta$ replaced by
$\pm i\eta$. Both terms vanish. Thus every case contradicts the
original choice of a nonzero coefficient, proving
\eqref{eq:radical-divisor}. The argument at a particular $\ell$
also applies to a nonmaximal $m$ provided no $m\ell^j$, $j>0$,
occurs in the support.

\subsection{The equations at infinity}\label{subsec:radical-infinity}

For $v\equiv s\bmod e$ write $g=\gcd(v,Q)$. Then $g$ divides the
largest divisor $M'$ of $M$ coprime to $e$. Lift $v/g\bmod Q/g$
to a unit $d$ modulo $\operatorname{lcm}(Q,f)$, so $dg\equiv v\bmod Q$.
Take an embedding sending $\xi$ to $\xi^d$ and $t$ to $\gamma t$,
where $|\gamma|=1$ and $\gamma^e=\chi_f(d)$. Applying the logarithm
of the absolute value at this embedding to the relation and using
the absolutely convergent power series gives
\begin{equation}\label{eq:radical-log}
         \sum_{\substack{n\ne0\\ n\equiv g\bmod e}}
             \frac{t^{|n|}\gamma^n}{|n|} W_{dn}=0 .
\end{equation}
The negative indices come from the conjugate power series. The
congruence follows from \eqref{eq:radical-transform}. For odd $e$
we can take $\gamma=\chi_f(d)$ by the rotations over $\Q^{\rm ab}$.

Let $0<x=g/e<1$. Divide \eqref{eq:radical-log} by the coefficient at
$n=g$. For a set $I$ of positive integers, the sum of the absolute
coefficients at $n=g\pm ej$, $j\in I$, is
\[
    A_I(x)=\sum_{j\in I}p^{-j/2}x
                  \left(\frac1{j+x}+\frac{p^x}{j-x}\right).
\]
Each summand increases with $x$ and is nonincreasing in $p$ when
$j\ge2x$. The subscripts $\mathrm a,\mathrm o,\mathrm e,4$ denote
all positive integers, the odd integers, the even integers and the
multiples of four, respectively. We use the following strict bounds.
\begin{equation}\label{eq:radical-tail}
\begin{array}{c|c|c|c}
 p&x&I&\text{upper bound for }A_I(x)\\ \hline
 2&8/25&\mathrm a&0.99\\
 \ge3&3/8&\mathrm a&0.98\\
 2,3&3/13&\mathrm e,\mathrm o&0.19,\ 0.49\\
 2,3&6/13&4,\mathrm o&0.09,\ 1.30\\
 2,3&2/5&\mathrm e&0.35\\
 2,3&12/13&\mathrm e,4&1.35,\ 0.23
\end{array}
\end{equation}
For a rational verification take $p=3$ on the second line and
$p=2$ on the other lines. Replace $p^x$ by
$B=5/4,151/100,6/5,7/5,4/3,2$, respectively, as verified by raising
to the denominator of $x$. For $I=\{a+di:i\ge0\}$ put
$q=p^{-a/2}$, $r=p^{-d/2}$, $H(j)=x((j+x)^{-1}+B(j-x)^{-1})$.
The required bounds follow on substituting in
\[
      q\left(\sum_{i=0}^{N-1}r^i H(a+di)
                 +\frac{r^N}{1-r}H(a+Nd)\right).
\]
Take $N=6$ on the first two lines and $N=2$ otherwise. Use
$1/\sqrt2<0.708$ and $1/\sqrt3<0.578$ for half powers and keep
integral powers exact. For instance the fifth line is bounded by
$H(2)/2+H(4)/4+H(6)/4<0.35$. All terminating decimals denote rationals.

At a nonzero maximum of $|W_v|$ the first two lines of
\eqref{eq:radical-tail} and \eqref{eq:radical-log} force
\begin{equation}\label{eq:radical-bound}
 e<C_pM',\qquad C_2=25/8,\qquad C_p=8/3\quad (p\ge3).
\end{equation}
More generally a relation whose Fourier support lies entirely in
$g/e\le1/C_p$ must vanish.

If $S$ is empty, only conductor one occurs. Set $M=2$. All the
Fourier coefficients of $b\mapsto\log|1-t\xi^b|$ on the $2e$-cycle
are strictly negative,
\[
 c'_u=-\frac12\sum_{n\ge1}
   (\mathbf1_{n\equiv u\bmod 2e}+\mathbf1_{n\equiv-u\bmod 2e})
                                      \frac{t^n}{n}<0 .
\]
With $\xi$ fixed we have all even shifts of $t$. Next take a
cyclotomic automorphism negating $\sqrt p$, with exponent $d$ on
$\xi$. The rotations give all odd shifts with this same $d$.
Take Fourier coefficients in the shift variable on each of these
two cosets. By \eqref{eq:radical-transform}, with
$u\equiv d^{-1}s\bmod 2e$, the resulting equations are
\[
  c'_s W_s+c'_{s+e}W_{s+e}=0,\qquad
  c'_u W_s-c'_{u+e}W_{s+e}=0 .
\]
The determinant is strictly negative, a contradiction.

Assume now $S\ne\varnothing$. Once we show that every $B_m>m$,
\eqref{eq:radical-divisor} and \eqref{eq:radical-bound} give
\begin{equation}\label{eq:radical-sieve}
 \prod_{m\in S} B_m\le e<2C_p\operatorname{lcm}_{m\in S}m,
 \qquad B_m<2C_pm\quad(m\in S).
\end{equation}
The individual bound follows by dividing out the other factors,
whose product is at least the product of their orders.

\subsection{The finite list for the primes two and three}
\label{subsec:radical-small}

Let $p=2,3$. The divisor product for the cyclotomic polynomial gives
$\Phi_m(p)>p^{\varphi(m)}/4$. Indeed the product of the numerator
correction factors is bounded below by $\prod_{j\ge1}(1-2^{-j})$,
which exceeds $1/4$ by keeping its first two factors and bounding the
remaining product below by $1-\sum_{j\ge3}2^{-j}$. The denominator
factors are at most one. Test the inequality $B_m<2C_pm$ directly.
This covers every possibility with $B_m=1$. Necessarily
\[
                  p^{\varphi(m)}<8C_pm^2\le25m^2.
\]
The prime power formula gives $\varphi(m)\ge\sqrt{m/2}$. At $m=2048$
the ratio $2^{\sqrt{m/2}}/(25m^2)$ already exceeds one and is
increasing thereafter. Thus $m<2048$ and $\varphi(m)\le26$.
At most four distinct primes divide $m$, giving
$\varphi(m)\ge8m/35$ and $m\le113$. Substitution then yields
$\varphi(m)\le18$, so there are at most three distinct prime factors.
Hence $\varphi(m)\ge4m/15$ and $m\le67$. Using the evenness of
$\varphi(m)$ one last time gives $\varphi(m)\le16$ for $p=2$
and $\varphi(m)\le10$ for $p=3$.

For $3\le m\le67$ with $m\not\equiv2\bmod4$, multiplying the
prime power totients gives the following list with $\varphi(m)\le16$,
\[
 3,4,5,7,8,9,11,12,13,15,16,17,20,21,24,28,32,36,40,48,60 .
\]
Apply $p^{\varphi(m)}<25m^2$, compute
$\Phi_m(p)=(p^m-1)/\prod_{d\mid m,\,d<m}\Phi_d(p)$ successively,
and divide out the greatest common divisor with $m$. This gives
\[
\begin{array}{c|rrrrrrrrr}
 p=2,\ m&3&4&5&7&8&9&11&12&13\\
 B_m&7&5&31&127&17&73&2047&13&8191\\
 m&15&16&20&21&24&28&36&60\\
 B_m&151&257&41&337&241&3277&4033&80581\\ \hline
 p=3,\ m&3&4&5&7&8&9&12&20&24\\
 B_m&13&5&121&1093&41&757&73&1181&6481
\end{array}
\]
Thus $B_m>m$ for every admissible order.
By \eqref{eq:radical-sieve}, at $2$ only $3,4,5,8,12,20$ remain,
and at $3$ only $3,4,8$. Distinct maximal orders cannot divide one
another, and each pair satisfies
$B_iB_j<2C_p\operatorname{lcm}(i,j)$. At $2$ the possible pairs are
$(3,4),(3,8),(3,20)$, with no triple. At $3$ there is no pair.
Testing the multiples of $\prod_{m\in S}B_m$ against
\eqref{eq:radical-bound} gives the complete list
\begin{equation}\label{eq:radical-list}
\begin{array}{c|c|r|l}
 p&S&M&e\\\hline
 2&3&6&7\\
 2&4&8&5,15\\
 2&5&10&31\\
 2&8&16&17\\
 2&12&24&13,65\\
 2&20&40&41,123\\
 2&3,4&24&35\\
 2&3,8&48&119\\
 2&3,20&120&287\\ \hline
 3&3&6&13\\
 3&4&8&5,15\\
 3&8&16&41
\end{array}
\end{equation}
For an even multiple, $M'$ loses the full power of two, so already
the smallest even multiple is too large. Among the odd multiples
satisfying $e<C_pM$, one must still remove $e=39$ at $p=2$,
$S=\{12\}$, since $M'=8$. Every $e$ in \eqref{eq:radical-list}
is odd and coprime to its $M$.

\subsection{Odd orders and pairs of maximal orders}
\label{subsec:radical-odd}

For each row of \eqref{eq:radical-list}, write $V_r=W_v/(2e)$ with
$v\equiv s\bmod e$ and $v\equiv r\bmod M$. Thus $g=\gcd(r,M)$.
If $d$ is a unit modulo $\operatorname{lcm}(Q,f)$ with
$d\equiv1\bmod e$, the vector
\begin{equation}\label{eq:radical-action}
                         V'_r=\chi_f(d)^r V_{dr}
\end{equation}
also comes from a relation at the same frequency. Indeed the
embedding $\xi\mapsto\xi^d$, $t\mapsto\chi_f(d)t$ sends the label
$b$ to $db$ or $db+Q/2$, giving the formula upon Fourier
transformation. We can apply \eqref{eq:radical-log} to $V-V'$
whether or not the difference comes from primitive characters.
The original vector satisfies, by \eqref{eq:radical-transform},
\begin{equation}\label{eq:radical-profile}
 V_r=C_h+\sum_{m>1}F_{m,h}(n),\qquad
           n\equiv e^{-1}\frac{r-h}{2}\pmod{M/2}.
\end{equation}
Here $h\in\{s,s+e\}$ has the parity of $r$, and one divides the
integer $r-h$ by two before reduction. The constant $C_h$ comes from
conductor one and $F_{m,h}$ is a linear combination of primitive
characters of conductor $m$.

First apply the last observation of Section~\ref{subsec:radical-places}.
For maximal order $8$, remove order $4$ at $\ell=5$, since $5\nmid e$
and no order $4\cdot5^j$ occurs for $j>0$. Under $12$ remove order
$3$ at $\ell=7$, since $7$ divides neither $13$ nor $65$ and no
$3\cdot7^j$ occurs. Under $20$ remove order $5$ at $\ell=31$, since
$31$ divides none of $41,123,287$ and no $5\cdot31^j$ occurs.
We retain order $4$ under $12$ and $20$.

Suppose that the only maximal order is $m=3$ or $5$. In
\eqref{eq:radical-action} let $d$ vary over the units modulo $m$
while keeping $\chi_f(d)=1$. At $p=2$ impose $d\equiv1\bmod8$.
At $p=3,m=3,e=13$ take the same sign modulo $4$ as modulo $3$.
The difference is supported where $m\nmid r$, so $g\le2$ there
and $2/e\le2/7<8/25$. By \eqref{eq:radical-tail} it vanishes.
For fixed parity, $V_r$ is therefore constant where $m\nmid r$.
Consequently $F_{m,h}(n)$ is constant except possibly at
$n=-h/(2e)\bmod m$. It vanishes at zero and its sum over a full
period is zero, since it consists of nonprincipal characters.
These two conditions force it to vanish everywhere, even if the
exceptional residue is zero.

For paired maximal orders vary only the residue of $d$ modulo $3$,
fixing the other components modulo $M$ and the component modulo $e$.
Then $\chi_8(d)=1$. On the support of the difference $g\le M/3$
and $M/(3e)\le8/35<8/25$, so the difference vanishes. Other orders
are prime to $3$ and their contributions to \eqref{eq:radical-profile}
are unchanged. The preceding argument removes order $3$. The new
$M$ is divided by three, so \eqref{eq:radical-bound} eliminates
the remaining vector.

\subsection{The remaining even orders at two and three}
\label{subsec:radical-even}

There remains a single maximal order $4,8,12$ or $20$. We first
prove that, with $B$ the constant $C_h$ for even $h$, one has
\begin{equation}\label{eq:radical-even}
 \begin{aligned}
 V_r&=0 &&(r\text{ odd}),\\
 V_r&=B+Z_r &&(r\text{ even}),\\
 Z_r&=0 &&(r\equiv2\bmod4),\\
 Z_{r+M/2}&=-Z_r &&(r\text{ even}).
 \end{aligned}
\end{equation}

\smallskip
\noindent\emph{Maximal order $m=4b$, with $b=1,3,5$.}
Here $M=8b$ and $b/e\le3/13$. Every nonconstant term has conductor
$4$ or $4b$, so
\[
                       V_r=C_h+\chi_{-4}(n)H_h(n\bmod b).
\]
Use \eqref{eq:radical-action} with $d\equiv-1\bmod8$,
$d\equiv1\bmod b$, $d\equiv1\bmod e$. At $p=2$ the sign is positive.
At $p=3$ we have $b=1$. If $3\nmid e$ require also
$d\equiv-1\bmod3$, so the sign is positive. If $3\mid e$ then
$e=15$ and the sign is negative.

The two vectors agree at $4\mid r$. Let $O,E$ denote the maxima
of the absolute difference on the odd and even indices. On the
odd support $g\le b$ and on the even support $g\le2b$. In
\eqref{eq:radical-log} the parity changes in $n=g\pm ej$ precisely
for odd $j$. Starting at $g\equiv2\bmod4$, an even $j$ can contribute
only if $4\mid j$, since otherwise $4\mid n$. Multiplication by an
odd unit preserves these properties. The middle two lines of
\eqref{eq:radical-tail} therefore give
\[
                O\le0.19O+0.49E,\qquad E\le0.09E+1.30O .
\]
Since $0.49\cdot1.30<0.81\cdot0.91$, both maxima vanish.

This involution fixes $n\bmod b$ and sends $n\bmod4$ to
$-n-he^{-1}$. For odd $h$ it interchanges the two parities of $n$.
At each fixed $n\bmod b$ all four classes modulo four occur.
Summing over them first gives $C_h=0$ when the sign is negative.
Comparing odd and even $n$ then kills $H_h$ for either sign. Only in
the positive-sign case can an odd-index constant remain. In this
case take $d\equiv5\bmod8$ and $d\equiv1\bmod b,e$. For $p=3$
we now have $e=5$, so we can also impose $d\equiv-1\bmod3$.
The new sign is negative. The even indices are
unchanged. The difference at odd indices is twice the constant
and has $g\le b$ on its support, so this constant also vanishes.

For even $h$ the sign factor in \eqref{eq:radical-action} is
always one. If $h\equiv0\bmod4$, the reflection changes the sign
of $\chi_{-4}(n)$, leaving only $B$. If $h\equiv2\bmod4$, the
nonconstant part is supported at odd $n$, hence at $4\mid r$.
Adding $4b$ to $r$ adds $2be^{-1}\bmod4b$ to $n$, preserving its
class modulo $b$ and adding two modulo four. Thus the nonconstant
part changes sign.

\smallskip
\noindent\emph{Maximal order eight.}
Here $M=16$, $e=17$ or $41$, and order four has been removed.
A primitive character modulo eight has value $-1$ at $5$ since
$5$ generates the kernel of reduction modulo four. Thus $n\mapsto n+4$
changes its sign, both sides vanishing for even $n$. It follows that
$r\mapsto r+8$ negates the nonconstant part. Take $d\equiv5\bmod16$,
$d\equiv1\bmod e$ and, at $p=3$, $d\equiv-1\bmod3$. The sign is
negative. The difference vanishes at $4\mid r$, so $g\le2$ on its
support and \eqref{eq:radical-tail} gives equality everywhere.
For odd $r$ apply the transformation twice. As $5^2\equiv9\bmod16$
we obtain $V_r=V_{r+8}$. The nonconstant part vanishes there,
and applying the transformation once more kills the odd constant.
At $r\equiv2\bmod4$ multiplication by $5$ adds eight and the sign
factor is positive, so the nonconstant part again vanishes.
This proves \eqref{eq:radical-even}.

\smallskip
\noindent\emph{Elimination of the even part.}
Let $Y=\max_{2\mid r}|Z_r|$. Use $r=2$ in \eqref{eq:radical-log},
so $g=2$. All odd $j$ terms vanish, while the other terms have $n$
even and $\gamma^n=1$. The leading term has no contribution from
$Z$. Since $e\ge5$, it follows that
\[
    |B|\le\frac{A_{\mathrm e}(2/e)}{1+A_{\mathrm e}(2/e)}Y
                  \le\frac{0.35}{1.35}Y\le0.26Y .
\]
If $Y>0$, of a maximizing pair $r,r+M/2$ choose an index nonzero
modulo $M$. Both indices are divisible by four, so $4\mid g$,
$g\le M/2$, and in each remaining row $M/(2e)\le12/13$.
In \eqref{eq:radical-log} every even $j$ contributes the constant
but only $4\mid j$ can contribute a $Z$ term. Thus
\[
 Y\le(1+A_{\mathrm e}(g/e))|B|+A_4(g/e)Y
             \le(2.35\cdot0.26+0.23)Y<Y .
\]
We obtain $Y=B=0$, contradicting $W\ne0$.

\subsection{The finite list for the larger primes}
\label{subsec:radical-large}

Suppose $p\ge5$ and put $u=\varphi(m)$. Since
$\prod_{j\ge1}(1-p^{-j})>1-\sum_{j\ge1}p^{-j}\ge3/4$, we have
$\Phi_m(p)>(3/4)p^u$.

In the nonsplit case $m$ is odd or divisible by four, so multiplying
the prime power bounds gives $m\le u^2$. Thus
$B_m>(3/4)p^u/m>1$. If $B_m<16m/3$, then
$5^u<(64/9)u^4$, which fails from $u=6$ onwards by monotonicity
of the ratio. The admissible orders with $u=2,4$ are $3,4,5,8,12$.
When $u=4$ and $p\ge7$ the lower bound already exceeds $64$.
At $p=5$ order $5$ splits and orders $8,12$ give $313,601$.
Order $3$ gives $31$ at $p=5$ and at least $19$ for larger primes.
Order $4$ gives $(p^2+1)/2$. Only $(p,m,B_m)=(5,4,13)$ survives.

In the split case $m$ is odd, $p\equiv1\bmod4$ and $p\mid m$.
Since $p\nmid A$ and the other sign has $A'\le(\sqrt p+1)^u$,
we get
\begin{equation}\label{eq:radical-split-bound}
               B_m>\frac{3p}{4m}
                     \left(\frac p{\sqrt p+1}\right)^u.
\end{equation}
Now $m\le u^{3/2}$. Indeed in the prime power product for
$m/u^{3/2}$ only the factor at $3$ can exceed one, by at most
$3/2^{3/2}$, and the factor at $p$ is at most $5/8$.
If $p\ge13$, then $u\ge12$, $p/(\sqrt p+1)>2$ and
$9p\,2^u>64u^3$, giving $B_m>16m/3$. If $p=5$ use
$p/(\sqrt p+1)>3/2$ and $45(3/2)^u>64u^3$ from $u=28$ on.
The ratios of the exponential bounds to the polynomials increase
from the stated initial values.

For $p=5$ and $u<28$ write $m=5^a b$, where $b$ is odd and
$5\nmid b$. At $a=1$ one has $\varphi(b)<7$, giving $b=1,3,7,9$.
At $a=2$ only $b=1$ is possible, and no larger $a$ works.
The orders are $5,15,25,35,45$. For the last three $u\ge20$
and \eqref{eq:radical-split-bound} exceeds
$(3/4)(3/2)^{20}\cdot5/45>240$. At $5$ and $15$ it already gives
$B_m>1$. At order $15$ we have $\Phi_{15}(5)=315121$. The only
candidates $1<B_m\le80$ congruent to one modulo $30$ are $31,61$,
and $315121$ has remainders $6,56$ modulo these numbers.
At order $5$, $\Phi_5(5)=781=11\cdot71$. Both orbit norms are
greater than one and prime to five, so only the orbit with $B_m=11$
survives.

This proves $B_m>m$ in every case. By \eqref{eq:radical-sieve}
the two candidate orders cannot coexist since
$13\cdot11>(16/3)\cdot20$. Neither has a proper divisor greater
than one which can be a primitive conductor. By
\eqref{eq:radical-divisor} and \eqref{eq:radical-bound} we have only
\[
               (p,m,M,e)=(5,4,8,13),\qquad (5,5,10,11).
\]
In the second case $e=22$ is excluded because $M'=5$. Repeating
the orbit selection for any nonzero label shows that the labels of
order $5$ all belong to the same orbit with $B_m=11$.

\subsection{The last two cases at five}\label{subsec:radical-five}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:radical-rank}]
For $m=4$ we have $5\nmid Q=104$. Varying only $d$ modulo $5$ in
\eqref{eq:radical-log} permits both signs $\gamma=\pm1$.
Normalize by the leading term and average the two equations. Only
even $j$ survive. Here $x\le8/13$. By $5^{8/13}<3$, bounding the
denominators below by the first ones and using
$\sum_{i\ge1}5^{-i}=1/4$ bounds the sum of the absolute tail
coefficients by
\[
              \frac{8/13}{4}
                   \left(\frac{13}{34}+3\frac{13}{18}\right)<1.
\]
This excludes a nonzero maximum.

For $m=5$, $5\mid Q=110$ and we have no free choice of sign.
The labels $z$ modulo ten are restricted to $0,5$ and one of
$\{\pm1,\pm2\}$ and $\{\pm3,\pm4\}$. Indeed the conjugates of
$\exp(T/5)/\sqrt5$ are $\chi_5(d)\exp(Td/5)/\sqrt5$,
$1\le d\le4$, and the other orbit is their negative.
Put $X_r=W_v$ for $v\equiv s\bmod11$, $v\equiv r\bmod10$.
In the expansion of $W_v$ from \eqref{eq:radical-transform},
increasing $v$ by $11$ multiplies the term at $z$ by $\exp(Tz/10)$.
Thus the Fourier support of $X$ satisfies the same restriction.
If the missing pairs are $\pm j,\pm k$ with $j$ odd and $k$ even,
then $X$ is orthogonal to both $c_j(r)=\cos(\pi jr/5)$ and $c_k(r)$.
Their sum and difference take the respective pairs of values
$(2,0)$ and $(0,-2)$ at $0,5$. On the other eight positions each
has squared norm $5+5-4=6$. With $H=\max_{r\ne0,5}|X_r|$,
Cauchy--Schwarz gives
\[
                       \max(|X_0|,|X_5|)\le\sqrt{12}\,H .
\]
On those eight positions $g\le2$. Put $y=2/11$,
$R=9/20>1/\sqrt5$, $B'=27/20>5^y$ and
$J(b)=y((b+y)^{-1}+B'(b-y)^{-1})$. Then
\[
 A_{\mathrm a}(g/11)
    < R J(1)+\frac{R^2}{1-R}J(2)
    =\frac{162801}{572000}<\frac27<\frac1{\sqrt{12}}.
\]
Applying \eqref{eq:radical-log} at an index attaining $H$ on these
eight positions forces $H=0$, so $X=0$. All cases contradict the
nonzero relation in \eqref{eq:radical-transform}.
\end{proof}

%% file: search.tex
\section{A bounded search over all later starting points}
\label{sec:search}
Return to the original grid. Fix the order $n$ and keep the
spacing $1/Q_n$ as the starting point $N$ varies. In this appendix put $Q=Q_n$,
$R_N=R_{7;N,n}$ and
\[
 q_N(a)=\operatorname{den}(R_N+a/Q),\qquad
 c_N(a)=q_N(a)|\zeta(7)-R_N-a/Q| .
\]

\begin{theorem}[A bounded list]\label{thm:list}
There is an absolute constant $K$ and a procedure using only rational
arithmetic which, for each sufficiently large $n$, returns a list of at most
$K$ pairs $(N,a)$ containing every solution of
\[
 N\ge n,\qquad a\in\Z,\qquad c_N(a)\le\exp(n/4).
\]
All returned starting points are below $3n$, with at most two
corrections per starting point. Over all sufficiently large orders
$n\le Y$ the total output has size $O(\log Y)$.

The starting points $(n,N)$ come from two lists. The phase list
through order $Y$ can be found in $(\log Y)^{O(1)}$ bit operations.
Distinct points of the denominator list with $X\le n<2X$ have
$\ell^1$ distance $\gg X$. The complete search, including the
corrections, takes $Y(\log Y)^{O(1)}$ bit operations.
\end{theorem}

A returned pair need not satisfy the inequality. The procedure
does not exclude an infinite sequence of isolated solutions.

\begin{proof}
Write $M=N+n$, $\mathcal T_{N,n}=\binom{M}{n}$ and $\mathcal T_{n,n}=\binom{2n}{n}$.
Put $QR_N=A/H$ in lowest terms with $H>0$, and let $U$ be the
largest divisor of $Q$ coprime to $H$. Since $A+aH$ is coprime to
$H$, the minimum denominator on this grid is
\begin{equation}\label{eq:gridmin}
 q_*=\min_a q_N(a)=HQ/U,\qquad
 q_N(a)=HQ/\gcd(A+aH,U).
\end{equation}
Indeed $A+aH\equiv0\bmod U$ is soluble. The value of $U$ can be
found by repeatedly dividing out the gcd with $H$.

\smallskip
\noindent\textit{The primes that persist at every start.}
Fix $\eta>0$ and consider $\eta M<p\le M$, $p\nmid nN$. Write
$n=mp+b$, $N=\ell p+a_0$ with $0<b,a_0<p$, and put
$c=\mathbf1_{2b\ge p}$, $d=\mathbf1_{a_0+b\ge p}$. For large $n$
these are the valuations of $\mathcal T_{n,n},\mathcal T_{N,n}$ respectively and $v_p(Q)=5c$.
If $d=0$ then
\[
 p^7R_N\equiv R_{7;\ell+1,m}\pmod p,\qquad v_p(q_*)=7 .
\]
Indeed, adapt the proof of Lemma~\ref{lem:nocarry} by starting
at $\ell p+1$.
The Lucas condition becomes $\ell+\lfloor q/p\rfloor\le\ell+m<p$
for $q\le n$, and the start steps are valid through
$(\ell+1)p-b$. The smaller row is positive by the proof there,
since $\ell\ge m$ and the positive integral decreases with the
start. If $m=0$ it is $H_\ell^{(7)}$ with $\ell\ge1$.
Only finitely many pairs $(\ell,m)$ occur for fixed $\eta$, and
$5c<7$. Summing gives, uniformly for $N\ge n$,
\begin{equation}\label{eq:horizlow}
 \log q_*\ge 7(M-\log \mathcal T_{N,n})-o(M).
\end{equation}
Here and below the discarded primes cost $O(\eta M)+o(M)$ in
logarithmic weight. The prime number theorem gives the total,
and Legendre's formula gives the carry weight $\log \mathcal T_{N,n}$ up to this
error, as in Theorem~\ref{thm:single}. We then let $\eta$ decrease.

By Proposition~\ref{prop:entropy}, with $v_N=Q(\zeta(7)-R_N)$,
\begin{equation}\label{eq:horizphase}
 \log |v_N|=-4\log(\mathcal T_{N,n}/\mathcal T_{n,n})+O(\log M).
\end{equation}
Put $x=N/n$ and $f(x)=(x+1)\log(x+1)-x\log x$.
For $x\ge3$ the continuous ratio $(f(x)-f(1))/\log(1+x)$ is positive
and tends to one. Thus $\log(\mathcal T_{N,n}/\mathcal T_{n,n})=n(f(x)-f(1))+O(\log M)$ grows
faster than $\log M=\log n+\log(1+x)$ uniformly there. Hence zero
is the nearest correction for $N\ge3n$, giving
$\log c_N(a)\ge 7M-11\log \mathcal T_{N,n}-2n\log2-o(M)$ for every $a$.
The function
$7(x+1)-11f(x)-2\log2$ exceeds $1$ at $3$ and has derivative
greater than $3$ for $x\ge3$. This excludes the entire tail.

\smallskip
\noindent\textit{The near-integer phases.}
Put $E=\lceil\log_2 n\rceil$. For $e=N-n\le C\log n$, with
any fixed $C>0$, Proposition~\ref{prop:rays} at $B=2$
takes the uniform form
\begin{equation}\label{eq:shiftedphase}
 (-1)^n16^e v_{n+e}
 =\kappa_7 n+\lambda_e^*+\rho_e^*/n+A_e/n^2+B_e/n^3
 +O((1+e)^b/n^4)
\end{equation}
with a fixed $b$ and coefficients polynomial in $e$. In particular
\[
 \lambda_e^*=\frac{(7-6e)g'+3g''+(3e^2-7e)g}{2\cdot6!}.
\]
In $\rho_e^*$ replace each derivative in \eqref{eq:coeffs} by the
corresponding power of $\partial_t-e$. The coefficient of $e^4$
is $6g(t_0)/(8\cdot6!)>0$. For each integer $e$, the constant
coefficient as a polynomial in $t_0$ is
$6\cdot4!\cdot(16/15)/(8\cdot6!)$. Thus
$\inf_{e\in\Z_{\ge0}}|\rho_e^*|>0$ by transcendence.

For $e\le E$ let $y_e$ be the displayed polynomial part of
\eqref{eq:shiftedphase} evaluated with $t_0$ replaced by
$t^*_{4E}$, after using $e^{-t_0}=1/16$. The coefficients are
computable from the moment expansion above by retaining powers
through $n^{-3}$. The truncation of $t_0$ costs $O(n^{-5})$
even after multiplication by $n$ and fixed powers of $E$.
These rationals have $O(\log n)$ bits, since the denominators in
the truncated series divide $3^{8E}d_{8E}$.
Call the start a phase exception if $e\le E$ and
$\dist{y_e}\le n^{-7/2}$. The test is rational after squaring.
At fixed $n$ there is at most one such start for large $n$.
Otherwise subtract the expansions at two different shifts $e,j$.
After subtracting an integer of size
$O((\log n)^2)$ and clearing fixed denominators we obtain a polynomial
in $\log 2$ of height $O((\log n)^2)$ and absolute value
$O((\log n)^b/n)$, increasing $b$ if necessary.
Its cubic coefficient is nonzero, from $-6(e-j)g'$.
This contradicts Waldschmidt's transcendence measure
\cite[Corollary~3.7]{Wald}. At each fixed degree a nonzero integral
polynomial of height at most $H_0\ge16$ has absolute value at
$\log 2$ at least $c_1 H_0^{-c_2}$ for positive constants depending
only on the degree.

We next bound these occurrences as $n$ varies. For each fixed
offset $e\ge0$, in $X\le n\le X^{1+\delta}$ at most
four indices can be phase exceptions, uniformly in $e$
for small fixed $\delta>0$. Suppose there are five, and let $m$
at each index be a nearest integer to $y_e$.
No three of the five points $(n,m)$
are collinear. Indeed the smooth part of the expansion has second
derivative $2\rho_e^*/n^3+O((1+e)^b/n^4)$ of constant sign.
The error in the integer values is $O(X^{-7/2})$, smaller
than the chord defect $\gg X^{-3(1+\delta)}$ for three distinct
integer arguments if $\delta<1/6$.

The five evaluation rows on $1,n,m,n^2,nm,m^2$ have rank five.
For each point a product of two lines through the other four
separates it. The signed maximal minors therefore give a nonzero
integral quadratic $P(n,m)$ vanishing on all five. To bound its
height write $L=m-\kappa_7 n-\lambda_e^*$ and use the columns
\[
  1,\quad n,\quad L,\quad n^2,\quad
  nL-\rho_e^*-(A_e/\rho_e^*)L,\quad L^2 .
\]
Up to powers of $\log X$, their bounds are
$1,X^{1+\delta},X^{-1},X^{2+2\delta},X^{-2},X^{-2}$.
The inverse column change also costs at most powers of $\log X$.
Hence the original minors have height at most
$H_0=X^{3\delta}(\log X)^{O(1)}$.
The quadratic part $P_2$ is nonzero and
$|P_2(1,\kappa_7)|\ll H_0(\log X)^{O(1)}/X$ by division by $n^2$.
Since $\kappa_7=128(\log 2)^4/225$, Waldschmidt's bound at degree
eight contradicts this for $3\delta(1+c_2)<1$.
Take $X_{j+1}=X_j^{1+\delta}$ from a sufficiently large $X_0$.
On the $j$th interval there are $O(\log X_{j+1})$ possible
offsets. Since the logarithms form a geometric progression, the
total through the last interval meeting $[X_0,Y]$ is $O(\log Y)$.

We can find these exceptions without visiting every order. On
$X<n\le2X$ for a power of two $X$, keep $e$ fixed. Here $E$ is
constant and $y_e=\alpha n+\beta+\gamma/n+\delta_2/n^2+\delta_3/n^3$
with rational coefficients of $O(\log X)$ bits and magnitude
$(\log X)^{O(1)}$. By continued fractions choose coprime $a,q$
with $1\le q\le X$ and $|q\alpha-a|\le1/X$. For a phase exception
and the corresponding integer $m$,
\[
 |qm-an-q\beta|\le3+|\gamma|+|\delta_2|+|\delta_3|.
\]
Enumerate the possible integers $j=qm-an$. Each gives one progression
for $n$ modulo $q$, on which $m=(an+j)/q$. The remaining test
$n^7(y_e-m)^2\le1$ is a polynomial inequality of degree at most
nine. To solve it on the progression, partition by the signs of the
first difference and bisect on the monotone pieces. Recursing on the
degree takes only a bounded number of bisections, with constant
polynomials handled directly. Thus all phases passing this test in
the interval are found in $(\log X)^{O(1)}$ bit operations, including
the loop over $e$ and the bounded output per offset.

\smallskip
\noindent\textit{A smaller denominator threshold.}
Write $P_*=E^2+4E$ and $C_n=(9/7)^n>\exp(n/4)$, the latter
inequality following from $\log(9/7)=2\operatorname{arctanh}(1/8)$.
Outside the phase exceptions, for $n\le N<3n$,
\[
 \dist{v_N}\ge 2^{-P_*}(\mathcal T_{n,n}/\mathcal T_{N,n})^4 .
\]
For $e\le E$ use $\dist{16^e v_N}\le16^e\dist{v_N}$
and the $o(n^{-7/2})$ error of $y_e$. For $e>E$ the phase
has absolute value at most $|v_{n+E}|\ll n^{-3}$ by positivity
and \eqref{eq:shiftedphase}, so use \eqref{eq:horizphase}.
As $c_N(a)=q_N(a)|v_N-a|/Q$, we take for the denominator list
all pairs in $n\le N<3n$ satisfying
\[
 q_*\le\mathcal B(n,N):=2^{P_*}C_n Q(\mathcal T_{N,n}/\mathcal T_{n,n})^4 .
\]
This ceiling can be tested exactly. We now show how to locate
these points in the two-dimensional array.

\smallskip
\noindent\textit{Two reliable residues on a majority of primes.}
Consider primes $N<p<N+n$ and let $K_0$ be the product of those
with $v_p(R_N)\le-7$. They each contribute at least seven orders
to $q_*$, in addition to the disjoint no-carry primes used for
\eqref{eq:horizlow}. Thus at a point at or below the ceiling,
\[
 \frac{7\log K_0}{n}\le
 \log(36/7)+11f(x)-7(1+x)+o(1)<3 .
\]
Indeed the maximum of the main term is
$\log(36/7)-11\log(\exp(7/11)-1)<3$, by differentiation.
One may use $\exp(7/11)-1>8/9$ and $(36/7)(9/8)^{11}<20<\exp(3)$.
The full interval has log weight $n+o(n)$.

Consider a box of side at most $h=o(X)$ meeting
$X\le n<2X$, $n\le N<3n$. With integer corners
$(n_0,N_0)$ and $(n_1,N_1)$ use the primes
\[
 \max(n_1,N_1)<p<n_0+N_0,\qquad p\notin[2n_0,2n_1] .
\]
Their product $\mathcal M$ has logarithm $n+o(n)$ at every
point of interest in the box, by the prime number theorem.
For each of these primes $d=1$ and $c$ is constant on the box.

Write $G_{j,u}(z)=F_j(u-z)/Z_j$ and $G=G_{n_0,N_0}$.
From the lower corner first raise the start to $N$, then the
order to $n$. At $(j,u)$ the respective step multipliers are
\[
 2u+j-2z,\qquad \frac{d(j+1,u-z)}{4j+2},
\]
and the ratios of the next kernel to $G_{j,u}$ are
\[
 \left(\frac{u-z}{u+j+1-z}\right)^4,\qquad
 -\frac{(j+1)^5}{(4j+2)(u+j+1-z)^4}.
\]
Let $G(z)P(z)$ be the sum of the current kernels times their
step multipliers. By Proposition~\ref{prop:steps},
\[
 [z^k](GP)=\Delta_k(R_{k+3;N,n}-R_{k+3;N_0,n_0}).
\]
We use $k=4$ to derive the congruence modulo $p^2$ below, then
$k=0$ and $k=1$ to recover the two rational values.

We need a common denominator $D$ of $P_i=[z^i]P(z)$ for $i=0,1$,
independent of the target in the box. Put $J=n_1-n_0+N_1-N_0$.
Let $\Lambda$ be the lcm of the integers in
\[
 [N_0,N_1),\quad(n_0,n_1],\quad(2n_0,2n_1],\quad
 (n_0+N_0,n_1+N_1],
\]
with empty lcm one. Take $D=2^{J+1}\Lambda^{11}$.
In any initial product of the ratios at zero, count multiples of
each odd prime power separately. Along the start steps the two
counts differ by at most one, at cost at most four powers of the
prime per level. Along the order steps the three progressions
$j+1,2j+1,u+j+1$ have equal lengths and counts differing by
at most one, at cost at most five powers per level.
For the prime two, charge the factor $2$ in $4j+2$ separately.
The counts for $j+1,u+j+1$ still differ by at most one.
Logarithmic differentiation of a product costs at most one more
factor $\Lambda$, and a step multiplier or its derivative costs
at most $2\Lambda$. This proves the clearing assertion.

No prime in $\mathcal M$ divides $D$. The short lcm bound used
in \eqref{eq:shortheight} gives
$\log D=O((J+1)(1+\log(X/(J+1))))=o(X)$.
Each ratio and its derivative at zero have absolute value at most
one and four respectively. Each multiplier and its derivative
are bounded by $L=13(n_1+N_1)^2$. Thus
\[
 |DP_i|\le H_0:=D(1+JL(1+4J))=\exp(o(X)).
\]

Compute at the corner
\[
 a_p=60p^{8+c}R_{7;N_0,n_0},\qquad
 g_{p,i}=[z^i]p^{4+c}G(pz)\quad(i=3,4)
 \pmod{p^2}.
\]
The first quantity is integral at $p$ by the clearing calculation in
Lemma~\ref{lem:clear}. The sole multiple of $p$ in
$[N_0,N_0+n_0]$ is $p$, so the scaled kernel reduces to a unit
times $(1-z)^{-4}$. Its third and fourth coefficients are units
for $p>7$. All forward ratios and multipliers are $p$-integral
coefficientwise. At each prime
outside $K_0$, taking the fourth coefficient of the difference
gives
\[
 a_p+g_{p,4}P_0+p g_{p,3}P_1\equiv0\pmod{p^2}.
\]
Here the target contributes zero since $8+c-6\ge2$.
Read $DP_0$ modulo $p$ first. Once this integer has been recovered,
multiply the congruence by $D$, subtract the known terms and divide
by $p$ to read $DP_1$ modulo $p$. Supply any residue when the
division fails. Both lists are correct off the same exceptional
prime set, with no independence assumption.

\smallskip
\noindent\textit{Recovery with erroneous residues.}
We give the short determinant argument, related to the
error-tolerant reconstruction of B\"ohm et al.~\cite{BDFP}.
For a residue $r$ modulo $M'>1$ and $1\le H'<M'$ the extended
Euclidean algorithm gives
\[
 v\equiv ru\pmod{M'},\qquad
 0<|u|<\sqrt{M'/H'},\qquad |v|\le\sqrt{M'H'}.
\]
Start with $M'$ and the least nonnegative representative of $r$.
Stop at the first remainder $v$ below or equal to the last bound,
including zero. Its multiplier $u$ satisfies
$|u|v_{\rm prev}+|u_{\rm prev}|v=M'$, proving the first bound.

Take $r$ to be the Chinese remainder lift of either list and
$(M',H')=(\mathcal M,H_0)$. For the true integer $b=DP_i$,
the integer $ub-v$ is divisible by the product of the good primes,
at least $\mathcal M/K_0$. Its absolute value is at most
$2\sqrt{\mathcal M H_0}<\mathcal M/K_0$ by the strict margin
above. Thus $b=v/u$. Reject a nonintegral value or one beyond
the height bound. The two recovered coefficients determine the
required rational rows
\[
 r_3=R_{3;N_0,n_0}+G(0)P_0/4,\qquad
 r_4=R_{4;N_0,n_0}+(G'(0)P_0+G(0)P_1)/12 .
\]

\smallskip
\noindent\textit{Inverting the two rows.}
Let $S_i=\sum_{u\ge N}[z^i]B_n(u-z)$ for $i=0,1$.
Summing \eqref{eq:stepN} over $u\ge N$ and using
$R_{i+3;u,n}\to\zeta(i+3)$ gives
$S_i/(\Delta_iZ_n)=\zeta(i+3)-R_{i+3;N,n}$.
Put $\mathcal A=S_0/|Z_n|$.
Write $w_n(u)=B_n(u)/|Z_n|$ and
\[
 g_n(u)=4\sum_{i=0}^n\frac1{u+i}-\frac2{2u+n}.
\]
Then $\mathcal A=\sum_{u\ge N}w_n(u)$ and
$\mathcal C:=S_1/|Z_n|=\sum_{u\ge N}w_n(u)g_n(u)$.
The function $g_n(u)$ decreases strictly in $u$ and increases
strictly in $n$. For the first assertion the decrease of $4/u$
alone dominates the increase of the last term. The weights
are positive and decrease strictly in $n$, since
\[
 \frac{w_{n+1}(u)}{w_n(u)}
 =\left(1+\frac1{2u+n}\right)
 \left(\frac{n+1}{u+n+1}\right)^4\frac{n+1}{4n+2}<1.
\]
Thus $\mathcal A$ decreases strictly in either index.

For $n'>n$ and \emph{every} $N'\ge1$, put $g=g_n(N)$. Then
\[
 \mathcal C(n',N')-g\mathcal A(n',N')
 >\mathcal C(n,N)-g\mathcal A(n,N).
\]
Indeed each common term strictly increases. Its old factor
$g_n(u)-g$ is nonpositive, the weight decreases and the factor
increases. Any omitted terms are nonpositive and any added terms
are positive. This also proves injectivity of $(\mathcal A,\mathcal C)$.
At fixed $n$, replacing $N$ on the right by $N+1$ leaves that
expression unchanged.

Consequently a pair of rows $(r_3,r_4)$ determines at most one
point. The sign of $\zeta(3)-r_3$ fixes the parity there.
To avoid comparing a rational with $\zeta(3)$, try each parity
$\sigma=(-1)^n$ and write
$\mathcal A_*=4\sigma(\zeta(3)-r_3)$ and
$\mathcal C_*=12\sigma(\zeta(4)-r_4)$.
Differences from $\mathcal A,\mathcal C$ at a trial order of the
same parity are rational. Bisect on these orders. At the middle
order $n$, if $\mathcal A_*$ exceeds the range over starts in
the box then the target order must be smaller, and if below the
range it must be larger. Otherwise bisect in the start to obtain
\[
 \mathcal A(n,j)\ge\mathcal A_*\ge\mathcal A(n,j+1).
\]
For a single start use strict decrease in the order directly.
The sign of
\[
 \mathcal C_*-\mathcal C(n,j)
 -g_n(j)(\mathcal A_*-\mathcal A(n,j))
\]
is the sign of the target order minus $n$, whenever a target exists.

For a larger target order this is the strict inequality proved
above. For a smaller order $n'$ the target start $N'$ must be at
least $j+1$. Interchange the orders in that inequality and compare
the target to $(n,j+1)$. This gives
\[
 \mathcal C_*-\mathcal C(n,j+1)
 < g_{n'}(N')(\mathcal A_*-\mathcal A(n,j+1)).
\]
The right side can only increase on replacing $g_{n'}(N')$ by
$g_n(j)$. The comparison is then unchanged on passing from
$j+1$ to $j$. At equal orders only $j$ and $j+1$ are possible,
and both give zero. Check both rational rows at the recovered
point, the region and the exact denominator ceiling. This also
discards spurious decodings from empty boxes.

Thus a box of side $o(X)$ cannot contain two distinct points
at or below the denominator ceiling along any sequence $X\to\infty$.
Otherwise both would give the same decoded rows. This proves the
asserted separation, since its failure would give such a sequence
of boxes. In particular there are only $O(1)$ such points per
dyadic interval. Together with the phase count this gives
$O(\log Y)$ starting points through order $Y$. Use the union of
the two lists, counting a common point only once.

\smallskip
\noindent\textit{Recovering the corrections.}
We first prove, uniformly on $n\le N<3n$,
\begin{equation}\label{eq:heightmargin}
 H/(8\sqrt U)>\exp(n/4).
\end{equation}
Let $w$ be $1/n$ times the log weight of primes $p\le M$ with
$p^2>M$, $p\nmid nN$, $c=1$ and $d=0$. Fix $\eta>0$. For all
sufficiently large $n$ depending on $\eta$, each such prime above
$\eta M$ has $v_p(R_N)=-7$ by the reduction used in
\eqref{eq:horizlow}. Since $v_p(Q)=5$, it contributes two orders
to $H$ and none to $U$. In the same range the primes with
$c=d=0$ and $p\nmid nN$ contribute seven orders to $H$.
Primes below the cutoff have total log weight $O(\eta n)$ since
$M\le4n$. Taking $n\to\infty$ first and then $\eta\downarrow0$
gives, with $u(x)=x+1-f(x)$,
\[
 \log H/n\ge7u(x)-5w-o(1),\qquad
 \log U/n\le10\log2-5w+o(1).
\]
Consequently
\[
 n^{-1}\log(H/\sqrt U)
 \ge 7u(x)-5\log2-\tfrac52 w-o(1).
\]

For $1\le x\le2$, primes above $n$ counted in $w$ must satisfy
$M/2<p\le N$. For $x\le3/2$, primes counted in $w$ that lie
in $(n/2,2n/3]$ must satisfy $M/4<p\le N/2$. Indeed $N/p<3$
and $\lfloor N/p\rfloor=1$ would give $N-p\ge n-p>p/2$,
contradicting $d=0$.
The two full carry bands have weights $n+o(n)$ and $n/6+o(n)$.
The total carry weight for $\mathcal T_{n,n}$ is $2n\log2+o(n)$. Hence
\[
 w\le 2\log2+o(1)+
 \begin{cases}
  3(x-1)/4-7/6 & 1\le x\le3/2,\\
  (x-1)/2-1 & 3/2<x\le2,\\
  0 & 2<x\le3 .
 \end{cases}
\]
On the first two intervals use $u(x)\ge u(1)+(1-\log2)(x-1)$.
The resulting lower bounds increase on each interval and their
values at the left endpoints by continuity exceed $0.28$ and $0.31$, respectively.
On the third use $7u(2)-10\log2>0.70$. This proves
\eqref{eq:heightmargin}.

Set $L=U$ and $\beta=AH^{-1}\bmod L$, with $\beta=0$ when
$L=1$. Return an integer $m$ nearest to $(-1)^n y_e/16^e$ for
$e\le E$, and zero otherwise. Then $|v_N-m|\le3/4$.
For any solution $a$, put $g_L=\gcd(\beta+a,L)$. By
\eqref{eq:gridmin} and \eqref{eq:heightmargin},
\[
 \frac{|v_N-a|}{g_L}=\frac{c_N(a)}H<\frac1{8\sqrt L}.
\]
For $a\ne m$ put $t=L/g_L$, $z=t(a-m)$. Then
\[
 z\equiv-(\beta+m)t\pmod L,\qquad
 1\le t\le |z|\le4t|v_N-a|<\sqrt L/2 .
\]
This is impossible for $L=1$. Otherwise apply the same Euclidean
procedure with $(M',H',r)=(L,1,-\beta-m)$. The determinant
$uz-vt$ is divisible by $L$ and smaller than $L$ in absolute
value, so return $m+v/u$ if integral and different from $m$.

\smallskip
\noindent\textit{Bit complexity.}
Write $\widetilde O$ for a bound up to powers of the logarithm.
Use fast integer arithmetic, binary splitting and remainder trees
as in \cite{Brent}, and the selected Euclidean remainder algorithm
of \cite[Theorem~4.2 and Remark~4.3]{WP}. For a dyadic $X$,
partition $[X,2X)\times[X,6X)$ into boxes of side
$\lfloor X/(\log_2 X)^2\rfloor$ and retain those meeting
$n\le N<3n$. The lcm for a box is obtained by a balanced tree
of gcds and products in $\widetilde O(X)$ bit operations.
Each box needs $O(\log^2 X)$ exact row queries. A query starts
at order zero with the harmonic sums and $G_{0,N}(z)=2(N-z)^{-4}$.
Along the order steps use upper triangular matrices with top
entries the successive kernel ratio and the step multiplier,
and bottom row $(0,1)$, modulo $z^5$. Their product accumulates
the kernel ratio and the normalized difference simultaneously.
After clearing each matrix separately, the entries have $O(\log X)$
bits. The balanced product has $O(X\log X)$ bits per level in
total and thus costs $\widetilde O(X)$ bit operations. The same
bound applies to the harmonic sums, the binomials and $g_n(j)$.

Sieve the primes up to $8X$. At each corner reduce the fractions
by fast gcds before using remainder trees on the numerators and
denominators modulo $p^{11}$.
Apply the scalings in $a_p$ and $g_{p,i}$, cancel the $p$-part
of each denominator and invert only the remaining unit. Since
$8+c\le9$, at most nine digits are lost, leaving the required
residues modulo $p^2$. Both Chinese remainder
lifts and the Euclidean steps take $\widetilde O(X)$ bit
operations. For \eqref{eq:gridmin} compute
$U=Q/\gcd(Q,H^b\bmod Q)$ with $b$ the bit length of $Q$.
There are $O(\log^4 X)$ boxes. The phase search and subsequent
corrections fit the same bound per dyadic interval. Summing the
costs up to $Y$ proves the claim.
\end{proof}

\clearpage

%% file: formal.tex
\section{Results verified in Lean}\label{app:lean}
The formalization uses OddZeta~v3~\cite{OddZeta}, Lean~4.36.0 and Mathlib
revision \texttt{fc4f59e577fe}. The tables list the implications
checked by Lean. External inputs include finite generation in motivic
cohomology for $r\ge2$, rigidity and comparison modulo $2^a$, and
agreement of the marked geometric realizations with the standard
realization on pullbacks. The fixed line test, the curve-period
subspace theorem \textup{(C)} and the stated marking and image
conditions remain inputs where used. In Section~\ref{sec:oddext},
\texttt{OddZeta.V3.DyadicInjection.odd\_nonsplit\_of\_dyadic\_injection}
excludes nonzero invariant rows given a nontrivial character and
a cocycle that is not a coboundary.

\subsection{Joint independence and rank formulas}
In this subsection and the next, names are in the namespace
\texttt{OddZeta.V3}, except that the two table entries for
Section~\ref{sec:input} are in the namespace \texttt{OddZeta}.

\begin{center}
\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}p{.079\linewidth}p{.457\linewidth}p{.425\linewidth}@{}}
\toprule
Section & Lean declaration & Result and inputs\\
\midrule
2 & \texttt{PrimeLogs.prime\_rank} & Translation rank on fourth roots\\
2 & \texttt{IntegralExtension.Input.joint\_dual} & Joint row from realization and comparison data\\
3 & \texttt{Character.joint} & Independence of $\mathcal D$ from marked systems and fixed line tests\\
3, 4 & \texttt{TensorRow.move\_nilpotent} & Translation of a tensor row\\
4 & \texttt{Lerch.Canonical.finite\_degree} & Finite rank from comparison and product rows\\
5 & \texttt{Binary.Paths.Selection.reach} & Reachability for the specified word actions and normalized increments\\
6 & \texttt{GammaWeight.Arguments.degree} & Rank of monomials from separation data\\
7 & \texttt{IncompleteBeta.level\_eq} & Fixed-level reduction over a field containing algebraic numbers and their logarithms\\
7 & \texttt{AbelianSubvariety.}\newline\texttt{CompactRankData.eq71} & Relative degree from the affine coordinates and translation data\\
7 & \texttt{IncompleteBetaRank.}\newline\texttt{FullCompactBetaData.}\newline\texttt{full\_table\_trdeg}, \texttt{subtable\_rank} & $2\dim D_R$ for the full table and the rank of restricted classes for a selection, given the compact period data\\
7 & \texttt{FermatExplicit.rotation\_period\_ne\_zero}\newline\texttt{FermatExplicit.beta\_add\_complement} & Nonvanishing of rotated periods and the complementary endpoint identity\\
7 & \texttt{FermatDisk.coefficient\_bound}\newline\texttt{FermatTwoPrime.}\newline\texttt{disk\_series\_summable\_and\_unit} & Coefficient bound, convergence and unit value for the local series\\
7 & \texttt{FermatTwoPrime.cor75\_sequence\_exists}\newline\texttt{FermatCounting.proposition\_7\_6} & Construction of the prime sequence and the exceptional tuple estimate\\
7 & \texttt{EllipticCM.eq\_7\_10\_F}, \texttt{eq\_7\_10\_G}\newline\texttt{EllipticCM.cm\_periods\_mem\_D3} & Integral identities and inclusion in $D_3$ from the CM period relation\\
8 & \texttt{Symplectic.Planes.joint} & Joint cyclicity from the image and displacement data\\
8 & \texttt{Legendre.Forms.symmetry}\newline\texttt{Legendre.Forms.complete\_third} & Exchange identity and reduction of complete third-kind integrals\\
8 & \texttt{Legendre.Third.relative\_rank}\newline\texttt{Legendre.Third.square\_increment} & Label rank from independence of the triangle, and full increment from geometric tests\\
A & \texttt{Lerch.Primitive.actual\_local}\newline\texttt{Lerch.Rotation.Action.rank} & Local rank and separation by rotations\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
{\small
\noindent\textit{Dyadic realization and descent.}
\texttt{DyadicInjection.directed\_dyadic\_rational\_injective} proves rational injectivity in
\eqref{eq:ext-injection} for a cover by finitely generated $2$-saturated subgroups,
compatible reductions detecting divisibility modulo $2^a$ and a map
from the limit with $2$-primary torsion kernel.
For Lemma~\ref{lem:finite-tensor},
\texttt{TateObstruction.descending\_lifts\_span}
shows by descent that rational lifts span the arithmetic eigenspace.
Given the towers and compatible pullback obstructions,
\texttt{TateObstruction.tateComparisonOfDyadicTowers}
constructs \texttt{FilteredAction.TateComparison}.\par}

\subsection{Assembly and dependent endpoints}
In \texttt{JointMain}, the declarations \texttt{theorem\_1\_1\_part1}
through \texttt{theorem\_1\_1\_part4} give the four parts of
Theorem~\ref{thm:main} with their respective input data.
The first takes the character systems, fixed line tests and Lerch
comparison rows. The second uses the path tests over $D_1$ and
the Gamma comparison data over $D_2$. The third takes
\texttt{FullCompactBetaData} over $D_3$ and the fourth uses
\texttt{EllipticExplicitOverD4} for finite lists of curves and points.
Given independence at each step and membership in the next field,
\texttt{joint\_union\_independent} proves independence of the union
over $\A$. From the joint independence of $\log 2$, $\Li_3(1/3)$,
$B_{3,3,2}$ and $K_{1/3}$, the declaration
\texttt{eq\_9\_1\_linear\_independent} derives \eqref{eq:four-slopes}.

\smallskip
\noindent\textit{Special values in Section~\ref{sec:beta}.}
In \texttt{FermatExplicit}, the declarations
\texttt{value\_half\_third\_third} and \texttt{counterexample\_7\_18\_11\_18}
treat $B_{1/2}(1/3,1/3)$ and the complementary endpoints $7/18,11/18$.
In \texttt{EllipticCM}, \texttt{endpoint\_11\_14\_passes\_7\_7}
checks the arithmetic criterion at $11/14$.

\smallskip
\noindent\textit{The principal functions.}
In \texttt{Legendre.Third.Dependent}, \texttt{clearing\_exists}
gives the integral relations in \eqref{eq:pole-divisor}.
From these relations \texttt{constructedPrincipal} constructs the
normalized functions on the real oval, with their logarithmic
derivatives and algebraic endpoint values.
The declaration \texttt{constructedPrincipal\_closed} proves
continuity through the terminal point and the value $1$ there.
The resulting \texttt{canonicalDifferential} enters
\texttt{exact\_twice\_constructed}, which proves \eqref{eq:ell-affine}.
The declarations \texttt{Shear.change\_class} and
\texttt{Shear.rank\_eq} give the change of basis and rank invariance.

\smallskip
\noindent\textit{The field $D_4$.}
In \texttt{Legendre.LogBridge}, \texttt{towerD4\_from\_sections}
builds the tower from the Lerch comparisons, binary path data,
Gamma comparisons and compact beta tables collected in
\texttt{SectionInputs}. With the comparison for logarithms and
the geometric tests on the basis points, \texttt{selectedD4\_constructed}
and \texttt{fullD4\_constructed} then give \eqref{eq:dependent-rank}
and \eqref{eq:dependent-square}. After adjoining the logarithms,
\texttt{Differential.geometric\_adjoined} in
\texttt{Legendre.Third.Dependent} gives the symmetric rank.

\smallskip
\noindent\textit{Changing the base.}
In the same namespace, \texttt{Differential.ordinary\_formula}
gives \eqref{eq:kernel-rank} when the basis triangle is independent
over $k_{\log}(H)$. If $H$ is independent over $k(\mathcal K)$,
then \texttt{Differential.residual\_exchange} gives
\eqref{eq:kernel-exchange}. For $k\subseteq D_4^+$ under the geometric tests of
Theorem~\ref{thm:ordinary-triangle}, the specialization uses
\texttt{Differential.relative\_kernel}.

\smallskip
\noindent\textit{Examples.}
In \texttt{Legendre}, \texttt{Quintic.full\_symmetric} and
\texttt{QuinticDyadic.pair\_rank} give the Galois group and point
rank in Example~\ref{ex:ell-strict}. The declaration
\texttt{LogBridge.quintic\_pole\_rank} computes the logarithmic rank
of the two-point table. With the section inputs and logarithmic
comparison, \texttt{LogBridge.quinticD4\_constructed} proves that
\[
 d P_{1/3}(s,t)-\tfrac{1+d}{2} F_{1/3}(s)
\]
is transcendental over $D_4$ for the $d,s,t$ of that example.

At $m=3/4$ the integral identity is \texttt{Legendre.Overlap.quarter\_parameter}.
Given independence of $K_{3/4}$ and $\log 2$ over $\A(\pi)$,
\texttt{Legendre.Overlap.quarter\_example} verifies the change in degree
from one to zero.
For Example~\ref{ex:product}, \texttt{LogProduct.readings\_degree}
and \texttt{LogProduct.readings\_linear} give the product-field
calculation for two algebraically independent numbers.

\clearpage
\subsection{Polynomial division and simultaneous rational approximation}
Here names are in the namespace \texttt{OddZeta}. The counting and
simultaneous selection results use the curve-period subspace
theorem \textup{(C)} where indicated. The finite-type estimates
use a quantitative hypothesis on the slopes.

\begin{center}
\small\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}p{.079\linewidth}p{.457\linewidth}p{.425\linewidth}@{}}
\toprule
Section & Lean declaration & Result and inputs\\
\midrule
11 & \texttt{fixed\_quotient}, \texttt{finite\_division} & Fixed quotient coefficient and the exact remainder\\
11 & \texttt{Kernel.Entropy.optimal\_iff} & Optimal decay in two indices\\
12 & \texttt{Asym.Ray.rho\_ne} & Nonvanishing of the correction coefficient on a ray\\
13 & \texttt{SingleRow.individual\_rows\_real}\newline\texttt{SingleRow.cost\_global\_real} & Individual denominators and global exceptional count\\
13 & \texttt{SingleRow.carry\_simultaneous}\newline\texttt{SingleRow.diagonal\_mean\_real}\newline\texttt{SingleRow.moving\_mean} & Simultaneous carry calculation and mean bounds for fixed offsets and varying starts\\
14 & \texttt{V3.OrdinaryMix.free\_product} & Product lower bound with ordinary coordinates and arbitrary delays under \textup{(C)}\\
15 & \texttt{Asym.residue\_discrepancy}\newline\texttt{Asym.exact\_discrepancy}\newline\texttt{Asym.joint\_distribution} & Congruences, exact prime parts and joint distribution under \textup{(C)}\\
16 & \texttt{GraphSieve.fixed\_real}\newline\texttt{GraphSieve.grid\_typed\_orders} & Graph conditions under \textup{(C)} and the finite-type estimate using a measure for $\log 2$\\
10, 17 & \texttt{V3.OrdinaryMix.simultaneous}\newline\texttt{V3.OrdinaryMix.computed\_rows} & Common rows under \textup{(C)}, period membership and initial independence, with rational selection given enclosures\\
18 & \texttt{V3.OrdinaryMix.WindowValues.}\newline\texttt{Seven.selected} & Selection for ordinary values and the seventh-order grid\\
18 & \texttt{V3.OrdinaryMix.Examples.}\newline\texttt{four\_mem}, \texttt{four\_selected}, \texttt{mixed} & Period membership, simultaneous estimates and rational search in Corollary~\ref{cor:four}\\
B & \texttt{Search.Split.bounded\_list}\newline\texttt{Search.Work.total\_bound} & Coverage and list size given a measure for $\log 2$, and work under the stated cost model\\
\bottomrule
\end{tabular}
\end{center}

In \texttt{V3.OrdinaryMix.Examples.four} the ordinary coordinates
of Corollary~\ref{cor:four} occur in the order
$(\xi_3,\xi_2,\xi_1)$, followed by the seventh-order grid.
The selection uses \textup{(C)}, the character and Lerch comparisons,
and the path and elliptic tests.

\medskip
\noindent\textit{Recovery in Appendix~\ref{sec:search}.}
Under the stated distance bounds,
\texttt{Recovery.small\_vector} constructs the short vector.
Uniqueness follows from \texttt{Recovery.unique\_small\_correction}.
Given the block congruences and size bounds,
\texttt{BlockDigits.two\_digits} identifies the two successive digits.
With the tail identities and monotonicity conditions,
\texttt{RowInverse.Tails.injective} and \texttt{RowInverse.Tails.decision}
give uniqueness and the sign test for inversion.

\medskip
\noindent\textit{Verification.}
The build and axiom audit covered 1,697 modules and 29,778 project
constants, including 20,761 theorem entries. The recursively collected
axioms were \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The audit also checked the safe specification
of the compiler-generated constructor index for the binary tree.

%% file: credit.tex
\section*{Author and AI contributions}

Jiaming Zhang proposed the initial polynomial long-division construction
and the idea of computing a fixed quotient coefficient from the
contributions of individual terms. OpenAI's ChatGPT and Codex carried
out most of the subsequent mathematical development, including the
derivations, proof drafts, computational checks and preparation of the
manuscript. Codex and Antigravity developed and verified the Lean~4 formalization
described in Appendix~\ref{app:lean}. Google's Gemini~4 Neon, used
through Antigravity, explored alternative approaches, reviewed
intermediate arguments and proposed the carry congruence
\eqref{eq:carrysum}, a short-interval argument using common missing
primes, and the use of the upper prime interval for reconstruction at
fixed order. A further review through Antigravity suggested the real
branch normalization in the proof of Theorem~\ref{thm:dependent},
the elimination formula \eqref{eq:kernel-rank} and the product
counterexample in Example~\ref{ex:product}.

%% file: versions.tex
\section*{Version history}
\href{https://hexagonmath.org/pdf/2612.01560v1}{Version 1}
introduced the polynomial division construction for odd zeta values
and proved the joint algebraic independence of $\pi$, prime logarithms
and odd zeta values under the fixed line and comparison hypotheses.
\href{https://hexagonmath.org/pdf/2612.01560v2}{Version 2}
treated simultaneous approximation on several grids at a common
index, with prescribed prime powers, coprimality conditions and
estimates for the reduced denominators after correction.

Version 3 extends the argument of Theorem~3.1 in both earlier versions
to noncritical values of primitive Dirichlet $L$-functions.
The earlier result is Theorem~\ref{thm:independence} here.
Theorem~\ref{thm:main} gives joint independence and rank formulas
for the enlarged family including twisted Lerch values, double
polylogarithms, Gamma values, incomplete beta integrals and elliptic
integrals of the three kinds. Theorem~\ref{thm:common} extends the
ordinary coordinates of Theorem~1.1 of Version~2 from odd zeta
values to real elements of the curve-period field satisfying
\eqref{eq:initialLI}. Corollary~\ref{cor:four} applies this result
to $\Li_3(1/3)$, $B_{3,3,2}$ and $K_{1/3}$ together with the normalized
error of the seventh-order construction.